\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=green!50!black,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{conelemma}{Cone identity}
\newtheorem{mainthm}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\renewcommand{\P}{\mathbb P}
\newcommand{\e}{\mathbf e}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Ree}{Re}
\DeclareMathOperator{\Imm}{Im}

\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\vol}{vol}

\DeclareMathOperator{\rank}{rank}

\title[Fourier zeros and the Schottky problem II]{Fourier zeros and the Schottky problem II:\\ From theta divisors to Fourier transforms of Voronoi cells}
\author{Ryo Nishimura}
\email{rrnishimura@gmail.com}
\date{December 2026}
\subjclass[2020]{Primary 14H42, 14K25; Secondary 14H40, 14T20, 52B20}
\keywords{Schottky problem, theta divisor, Gauss map, Jacobians, degenerations of curves, Voronoi cells, Fourier transform, tropical Jacobians}

\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\hypersetup{pdftitle={Fourier zeros and the Schottky problem II: From theta divisors to Fourier transforms of Voronoi cells},pdfauthor={Ryo Nishimura}}
\newcommand{\RaggedCol}{\raggedright\arraybackslash\hyphenpenalty=10000\exhyphenpenalty=10000}
\begin{document}
\begin{abstract}
We associate to a regular fibre of the Gauss map of a theta divisor an entire function $\Psi_{\tau,b}$, the Gauss trace, which sums translated theta functions over the fibre with the weights $\lambda^{g-2}/\det\mathrm{II}$. On a Jacobian it is, up to a nowhere vanishing factor, the determinant of an interpolation problem on the curve, between ordinary and twisted differentials at the zeros of a differential. Under maximal degeneration this determinant converges, after normalization, to $z^g$ times the Fourier transform of the Voronoi cell of the graph lattice; the antisymmetric term of the graph determinant comes from the gluing of residues at the nodes. For arbitrary principally polarized abelian varieties the same limit holds at simplicial cusps and, in regular regimes, at general Delaunay cells. The proof identifies the sum over the Gauss fibre with the Brion--Lawrence vertex expansion, by trace identities on Gauss fibres and their tropical analogues. At exceptional directions the trace over the smooth locus of the theta divisor can lose terms which the curve keeps. For every principally polarized abelian variety and every direction we define a completed trace by local traces on the conormal variety of the theta divisor. On every Jacobian it is, up to a nowhere vanishing factor, the interpolation determinant, in every direction; on products it is given by a product rule which degenerations in general directions produce, and it is not continuous in the direction at decomposable points. The reality of the zeros is a property of the limit only: on a smooth curve of genus two all zeros of the trace can be non-real except those at which the twisted line bundle is trivial, among them the origin, a zero of order at least $g$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\section*{Research process and use of AI}
This series was produced by AI systems, namely Claude Opus~5.5 and Claude Fable~5.2 (Anthropic) and ChatGPT~6.2 Astra (OpenAI): the construction of the theory itself, the choice of objects and definitions, the statements, the proofs, the numerical and exact computations, and the text. The author's mathematical contribution was a single elementary question in analysis at the very beginning; everything after that was done by the AI systems. The author has not verified the proofs and does not understand the details of the paper.

The work began with the author's question whether AI can go beyond solving open problems and build a new theory, in particular one that connects different fields. To the author, the AI systems seemed to extend the theory \textbf{recursively}: each theorem led them to new questions, which they answered and made into further theorems. This matters only if the resulting theory has real value; the author cannot judge that, and therefore makes the results public.

\section{Introduction}\label{sec:intro}

\noindent\textbf{The question.} In \cite{Core} the tropical Schottky problem was solved by a Fourier-analytic criterion \cite[Theorem~1.1]{Core}. A positive definite quadratic form $Q$ on $\R^g$ is the period form of a metric graph if and only if the Fourier transform of the Voronoi cell of $(\Z^g,Q)$ has only real zeros along every line. The mechanism on the side of graphs is a Hermitian determinant \cite[Theorem~6.2]{Core}. Along a circulation $f$, the Fourier transform is, up to explicit factors, $\det(L_{y(z)}+i\Lambda_f)$: a weighted Laplacian plus $i$ times the antisymmetric flow matrix. This paper asks which object on a smooth curve degenerates to this matrix, and in particular where the antisymmetric term $i\Lambda_f$ comes from; more generally, what the criterion means for the classical Schottky problem, that is, for theta functions of principally polarized abelian varieties and for Riemann surfaces. The easiest candidate fails: no individual theta quotient can have the Fourier transform as a limit (Remark~\ref{rem:noquotient}).

\medskip\noindent\textbf{The Gauss trace.} We show that the right classical object is a weighted push-forward under the Gauss map of the theta divisor. For a period matrix $\tau=X+iY$ and $b\in\R^g$ put $v=iY^{-1}b$, and let $\Gamma\colon\Theta_{\mathrm{sm}}\to\P^{g-1}$ be the Gauss map. Define
\[
\Psi_{\tau,b}(z)=\sum_{\zeta\in\Gamma^{-1}([v])}\frac{\lambda_\zeta^{g-2}}{\det\mathrm{II}_\zeta}\,e^{iz\Ree\langle v,\zeta\rangle}\,\theta\Bigl(\frac{z}{2\pi}b-\zeta\Bigr),\qquad z\in\C,
\]
Here $\nabla\theta(\zeta)=\lambda_\zeta v$ and $\mathrm{II}_\zeta$ is the Hessian restricted to $v^\perp$. We take a finite regular fibre in the smooth locus. Each summand is independent of its lift. A common basis of $v^\perp$ fixes the scalar normalization. The bordered Hessian of de Jong \cite{dJ07} gives an equivalent expression for the weight.

\medskip\noindent\textbf{Why this object.} Five features make $\Psi$ natural, and each has a tropical counterpart (Table~\ref{tab:dictionary}). The weight $\lambda^{g-2}/\det\mathrm{II}$ is the inverse Jacobian of the Gauss map, and degenerates to the Brion coefficient of a vertex of the Voronoi cell. The phase $e^{iz\Ree\langle v,\zeta\rangle}$ comes from the trivialization of a flat line bundle, and degenerates to the phases along the edges of a graph. On a Jacobian the sum is an interpolation determinant on the curve, which degenerates to the transport determinant $\det(L_y+i\Lambda_f)$ of \cite{Core}. At exceptional directions the sum over the smooth locus is replaced by residues on the conormal variety, which at non-simplicial cells become the cell sums. And the whole trace degenerates to the Fourier transform of the Voronoi cell. The main results describe one object in four respects: its intrinsic construction, its realization on curves, its tropical specialization, and its behaviour on products.

\medskip\noindent\textbf{Main results.} Three functions of $z$ have to be kept apart: the interpolation determinant $\Delta_{C,\kappa}$ of a curve, the Gauss trace $\Psi_{\tau,b}$, a sum over the part of a Gauss fibre in the smooth locus of $\Theta$, and the Fourier transform $F_Q$ of a Voronoi cell. Theorem~\ref{main:intrinsic} defines the completed trace $\widehat\Psi$ from the theta function alone, for every direction. Theorem~\ref{main:curves} identifies it on every smooth curve with $\Delta_{C,\kappa}$. Theorem~\ref{main:trop} gives its limit at the cusps, for curves and for abelian varieties, and Theorem~\ref{main:products} its behaviour at decomposable points. Theorem~\ref{main:banana} shows that the completion is needed: at exceptional directions the trace over the smooth locus loses terms and acquires non-real zeros, while $\Delta$ keeps the Fourier limit. On these exceptional curve paths the limit is recovered in the sense of zero divisors (Corollary~\ref{cor:bananadivisor}, Theorem~\ref{thm:jaccompleted}); whether the completed trace, with one normalization, converges there as a function is open (Remark~\ref{rem:bananascope}). The Taylor coefficients of $\Psi$ at the origin, which give Schottky-type equations in genus $4$, are the subject of the sequels \cite{GaussR,GaussZ}.

\medskip\noindent\textbf{Statements.} We state the results in the form in which they are proved below. The notation is that of Sections~\ref{sec:interp} and~\ref{sec:degen}: for a smooth curve $C$ and a real class $\kappa\ne0$, $Z(C,\kappa)$ is the zero divisor in $\C$ of the interpolation determinant $\Delta_{C,\kappa}$; for a metric graph $\Gamma$ and a circulation $f$, $F_{\Gamma,f}$ is the Fourier transform of the Voronoi cell of $(H_1(\Gamma,\Z),Q_\Gamma)$ along $f$.

\begin{mainthm}[the completed Gauss trace]\label{main:intrinsic}
\leavevmode\begin{enumerate}
\item[(a)] For an indecomposable principally polarized abelian variety and every $b\ne0$, the local traces of the weight form on the closure of the conormal variety of $\Theta_{\mathrm{sm}}$, with the phase frozen on each connected component of the fibre, define an entire function $\widehat\Psi_{\tau,b}$. It agrees with $\Psi_{\tau,b}$ when the fibre consists of simple points over $\Theta_{\mathrm{sm}}$, and with the completion of \textup{(b)} when $\Theta$ is smooth.
\item[(b)] If $\Theta$ is smooth, the trace has a completion $\widehat\Psi_{\tau,b}$ defined by local residues for every direction. It is entire, agrees with $\Psi_{\tau,b}$ on regular fibres, and is continuous at all $(\tau,b)$ whose multiple Gauss points have corank one; for $g=2$ it is continuous everywhere.
\end{enumerate}
\textup{(}Definition~\ref{def:conormaltrace}, Proposition~\ref{prop:conormalcompat}, Theorems~\ref{thm:completed}, \ref{thm:collide}.\textup{)}
\end{mainthm}

\begin{mainthm}[curves]\label{main:curves}
\leavevmode\begin{enumerate}
\item[(a)] If the canonical divisor of the differential with real part in $\kappa$ is reduced, then $Z(C,\kappa)$ is the zero divisor of the Gauss trace $\Psi_{\tau,b}$; indeed $\Delta_{C,\kappa}=u\,\Psi_{\tau,b}$ term by term, with $u$ entire and nowhere zero.
\item[(b)] For every smooth curve and every $b\ne0$, $\Delta_{C,\kappa}=u\,\widehat\Psi_{\tau,b}$ with $u$ entire and nowhere zero. There is no hypothesis on the canonical divisor, and $\Delta_{C,\kappa}\equiv0$ is allowed.
\item[(c)] On a fixed curve $Z(C,\kappa)$ is continuous in $\kappa$ where $\Delta_{C,\kappa}\not\equiv0$. At a direction with non-reduced canonical divisor it is the limit of the zero divisors of $\Psi_{\tau,b'}$ from general directions $b'$.
\end{enumerate}
\textup{(}Theorems~\ref{thm:A}, \ref{thm:jaccompleted}, Proposition~\ref{prop:dircompletion}.\textup{)}
\end{mainthm}

\begin{mainthm}[tropical specialization]\label{main:trop}
\leavevmode\begin{enumerate}
\item[(a)] \textup{(}Curves.\textup{)} Let $C_s$ be the smooth fibres of a plumbing of a stable curve with rational components and dual graph $\Gamma$, in the setting of Section~\ref{sec:degen} \textup{(}in particular $\Gamma$ is connected and has no loops\textup{)}, with $|s_e|=e^{-t\ell_e}$, let $f\in H_1(\Gamma,\R)$ have $f_e\ne0$ for all edges, and let $\kappa_s$ be the class with vanishing $A$-periods and $B$-periods $-Q_\Gamma(c_j,f)$. As $t\to\infty$, $Z(C_s,\kappa_s)$ converges on every compact subset of $\C$ to the zero divisor of $z^gF_{\Gamma,f}$, uniformly in the arguments of $s$ and for markings in a compact set. In particular, for every compact $K\subset\C\setminus\R$, $Z(C_s,\kappa_s)\cap K=\emptyset$ for $t$ large. No condition on the zeros of the limiting differential is imposed. For every $f$ outside a proper real algebraic subset, the canonical divisor is reduced for $t$ large, and then $Z(C_s,\kappa_s)$ is the zero divisor of $\Psi$.
\item[(b)] \textup{(}Abelian varieties.\textup{)} Let $Q>0$ and $\tau_t=X_t+\frac{it}{2\pi}Q_t$ with $Q_t\to Q$ and $X_t$ real symmetric, and let $f$ be generic. If the Delaunay subdivision of $Q$ is simplicial, there are constants $N_t\ne0$ with $N_t\Psi_{\tau_t,Q_tf}(z)\to z^gF_Q(z)$ locally uniformly on $\C$, uniformly in $X_t$, and $\Theta_{\tau_t}$ is smooth for $t$ large. Hence every non-real zero of $F_Q$ along $f$ is a limit of zeros of $\Psi_{\tau_t,Q_tf}$, and such zeros exist for some $f$ whenever $Q$ is not the period form of a metric graph.
\item[(c)] For arbitrary Delaunay cells the same limit holds on paths in one secondary cone, or with $t\|Q_t-Q\|$ bounded, as long as the model Gauss systems of the cells have simple roots, of the full number, in a compact set. For the completed trace of Theorem~\ref{main:intrinsic}\textup{(b)} the roots may collide, with corank one: only the loss of a root has to be excluded, and the theta divisors on these paths are smooth.
\end{enumerate}
\textup{(}Theorems~\ref{thm:B}, \ref{thm:Bgeneral}, \ref{thm:troplimit}, \ref{thm:troplimit3}, Proposition~\ref{prop:genericsimple}, Corollaries~\ref{cor:classical}, \ref{cor:circuitcollide}.\textup{)}
\end{mainthm}

\medskip\noindent\textbf{Horizontal bands.} Theorem~\ref{main:trop}(a) controls the zeros on compact sets only. At trivalent cusps the zeros of $\Delta$ avoid a whole band $\varepsilon\le|\Imm z|\le R$ for $t$ large (Theorem~\ref{thm:hband}), by the definiteness of the imaginary part of the limiting matrix $L_\eta+i\Lambda_f$, the mechanism of Part~I. This is not a consequence of the convergence on compact sets: at the cusp of $K_{3,3}$ there are fourfolds which are not Jacobians, with the same limit $z^4F_{Q,f}$ on compact sets, whose zeros enter a fixed band at real parts of order $t$ (Theorem~\ref{thm:K33bands}).

\begin{mainthm}[products]\label{main:products}
\leavevmode\begin{enumerate}
\item[(a)] Let indecomposable varieties degenerate to a product $A_1\times A_2$ with smooth theta divisors, along an arc whose transverse derivative $\sigma$ lies outside a proper algebraic set. For general $b$ the Gauss traces, in residue normalization, converge to $-\Psi^{\mathrm{res}}_{A_1}\Psi^{\mathrm{res}}_{A_2}$. The same holds for the rank-one $\sigma$ of a separating node between two curves of genus two. This product rule defines $\widehat\Psi$ on products.
\item[(b)] No completion which satisfies the product rule is continuous in the direction at decomposable points: on $E\times J(C)$, with $E$ an elliptic curve and $C$ a real curve of genus two, its limits along rays towards $(b_1,0)$ are finite but depend on the ray.
\end{enumerate}
\textup{(}Propositions~\ref{prop:productgeneric}, \ref{prop:rankone}, \ref{prop:raydiff}, Theorem~\ref{thm:productlimit}.\textup{)}
\end{mainthm}

\noindent The completion is needed, and the curve-side object $\Delta$ is the one which keeps the Fourier limit in all directions:

\begin{mainthm}[exceptional directions]\label{main:banana}
For every banana graph of genus $g\ge3$ and every direction $f$ outside finitely many hyperplanes there is a path of smooth hyperelliptic Jacobians $\tau_t=\frac{it}{2\pi}Q+U_t$, $U_t$ convergent, on which the Gauss fibre in the smooth locus of $\Theta$ over the direction of $f$ has exactly two points, both regular, and $N_t\Psi_{\tau_t,Q_tf}$ converges to the sum of the two simplicial Brion packets, which is not proportional to $z^gF_Q$. For $g=4$ and $f=(12,6,3,-11,-10)$ the trace has zeros converging to a non-real point, while all zeros of $F_Q$ are real. On the same path $Z(C_t,\kappa_t)$ converges to the zero divisor of $z^gF_Q$. \textup{(}Theorem~\ref{thm:banana}, Corollaries~\ref{cor:banananonreal}, \ref{cor:bananadivisor}.\textup{)}
\end{mainthm}

\noindent Together with \cite[Theorem~1.1]{Core} and Theorem~\ref{thm:nojac}, Theorem~\ref{main:trop}(a) and~(b) give an asymptotic form of the Schottky problem: near the cusp of a form $Q$ there are Jacobians if and only if $Q$ is a graph form, along maximal degenerations of curves the divisors $Z$ become real, and at simplicial non-graph cusps the trace of every abelian variety has non-real zeros in suitable directions. This is not a solution of the Schottky problem. All three statements concern neighbourhoods of cusps; away from them the reality of the zeros fails already in genus two (Example~\ref{ex:finite}), and the equivalence of Jacobians and graph forms near the cusps is Theorem~\ref{thm:nojac}, which does not use the Gauss trace.

\medskip\noindent\textbf{Outline of the proofs.} On a Jacobian the Laplace expansion of the interpolation determinant over subsets of the zeros of $\Omega$ matches the sum over the Gauss fibre term by term, because the Hessian of $\theta$ at a Gauss point is diagonal in the basis given by the points of the subset (Proposition~\ref{prop:hessdiag}). Under maximal degeneration the transport matrix of \cite{Core} appears from the gluing of residues at the nodes (Remark~\ref{rem:transport}); the limit holds for every circulation with non-zero coordinates, uniformly in the plumbing (Theorem~\ref{thm:Bgeneral}), and for trivalent graphs cell by cell, where the Fay relation survives as a three-term relation among products of packets (Theorem~\ref{thm:cellwise}, Corollary~\ref{cor:tropfay}). When the components have positive genus, the limit of $\Delta$ is the product of the graph factor and the interpolation determinants of the components (Theorem~\ref{thm:partial}). For abelian varieties the cusp limit at non-simplicial cells rests on one cancellation, the case $k=1$ of a family of trace identities on Gauss fibres (Proposition~\ref{prop:c1}, Theorem~\ref{thm:tropCB}), which is proved by residues on the cone over a cell (Theorems~\ref{thm:cellmodel} and~\ref{thm:cluster}). For Theorems~\ref{main:intrinsic}(a), \ref{main:curves}(b) and~\ref{main:products}, the local traces on the conormal variety are holomorphic because the theta divisor of an indecomposable variety has canonical singularities \cite{EL97}; on a Jacobian the traces in nearby reduced directions converge to the conormal trace, the phases on a cluster being replaced by a holomorphic function through the interpolation estimate of Lemma~\ref{lem:critvalues}, and the comparison unit of Theorem~\ref{thm:A} stays bounded and bounded away from zero at $z=0$. The product rule comes from the local model $xy+tu$ at the intersection $\Theta_1\times\Theta_2$, and the failure of continuity from the scaling of the trace of a factor in its direction. Which information in $\Psi$ recognizes Jacobians on the smooth side is the subject of \cite{GaussR}, \cite{GaussZ} and \cite{GaussS}. Appendix~\ref{sec:nodepos}, apart from this line, recovers positions of nodes from the corrections to the limits (Proposition~\ref{prop:twodirections}, Theorem~\ref{thm:resonance4}).

\medskip\noindent\textbf{Relation with \cite{Core}.} Table~\ref{tab:dictionary} compares the classical and tropical constructions; the results of \cite{Core} used here are listed in Section~\ref{subsec:twopapers}. Besides the failure of real-rootedness at finite $t$, one feature does not transfer: $c_2$ has trivial tropical limit, since $z^4F_Q$ has no $z^2$ term; the equations which it gives are studied in \cite{GaussR,GaussZ}.

\begin{table}[ht]
\centering\small
\caption{The principle of the paper: each ingredient of $\Psi$ degenerates to an ingredient of $F_Q$}\label{tab:dictionary}
\begin{tabular}{>{\RaggedCol}p{0.44\textwidth}>{\RaggedCol}p{0.48\textwidth}}
\toprule
tropical side&classical side\\
\midrule
Fourier transform $F_Q$ of the Voronoi cell&normalized $\Psi_{\tau_t,Q_tf}\to z^gF_Q$ (Theorems~\ref{thm:troplimit}, \ref{thm:troplimit2}, \ref{thm:troplimit3})\\
Brion--Lawrence vertex sum&Gauss-fibre sum with weight $\lambda^{g-2}/\det\mathrm{II}$ (Proposition~\ref{prop:vertexsum})\\
Brion coefficient of a vertex&weight $\lambda^{g-2}/\det\mathrm{II}$, the inverse Jacobian of the Gauss map (Section~\ref{sec:gausstrace})\\
phases along the edges&trivialization of the flat bundle $L_z$, phase $e^{iz\Ree\langle v,\zeta\rangle}$ (Section~\ref{sec:proofB})\\
cell sums at non-simplicial cells&residues on the conormal variety, the completed trace (Theorems~\ref{thm:troplimit3}, \ref{main:intrinsic})\\
transport determinant $\det(L_y+i\Lambda_f)$ \cite[Theorem~6.2]{Core}&interpolation determinant on a smooth curve and its nodal limit (Theorems~\ref{thm:A} and~\ref{thm:B})\\
real zeros on all lines characterize graph lattices \cite[Theorem~1.1]{Core}&asymptotic Schottky criterion (Corollary~\ref{cor:classical}, Theorem~\ref{thm:nojac})\\
relatively dense non-real zeros \cite[Theorem~A.1, Proposition~B.3]{Core}&recurrence in a horizontal strip for fixed $t$ (Corollary~\ref{cor:classical}(iii))\\
second-order test at the nodes \cite[Proposition~8.1]{Core}&Taylor coefficient $c_2$ at the origin \cite[Proposition~4.2]{GaussR}; its tropical limit is zero\\
periodic trace identities for $1\le k\le g+1$ (Theorem~\ref{thm:tropCB})&fibre traces and $\mathcal T$ (Proposition~\ref{prop:c1}, \cite[Theorem~3.1]{GaussCB}); limits on regular paths (Theorems~\ref{thm:cellmodel} and~\ref{thm:cluster})\\
Delaunay cells and their phases&local models of the theta divisor \cite[Section~15]{GaussZ}\\
reality of Fourier zeros&the zero divisor on one admissible line recovers $\tau$ (\cite[Theorem~3.3]{GaussR})\\
\bottomrule
\end{tabular}
\end{table}

\medskip\noindent\textbf{Relation with other work.} The Gauss map of the theta divisor is a classical tool in the Schottky problem \cite{CGS,CK,Kr,ACS}. What is new here is the weighted push-forward $\Psi$ of theta values over a Gauss fibre, its meaning on curves and its tropical limit. Earlier work passed from classical criteria to tropical ones \cite{CKS,Man,Ji}; here the passage goes the other way. Section~\ref{sec:outlook} gives details.

\medskip\noindent\textbf{The series.} This paper is Part~II of the series \emph{Fourier zeros and the Schottky problem}. How the five parts are related is shown in \cite[Figure~3]{Core}; the series as a whole, its point of view and the two companion papers \cite{FayP,GaussCB} are described in the introduction of Part~I \cite{Core}. This part uses the results of Part~I listed below; it uses Parts~III, IV and~V only for pointers to further results and not in proofs. Of the results of Part~I, the Fourier--Schottky theorem \cite[Theorem~1.1]{Core} is used only in Corollary~\ref{cor:classical} and Theorem~\ref{thm:nojac}; the transport determinant \cite[Theorem~6.2]{Core} is used in Theorem~\ref{thm:B}, \cite[Corollary~6.5]{Core} in Corollary~\ref{cor:forward}, and \cite[Theorem~13.1]{Core} in Corollary~\ref{cor:onedir}. The main theorem of Part~I does not depend on this paper. The parts were written together; citations such as \cite[Theorem~1.1]{Core} refer to their versions dated December 2026.

\medskip\noindent\textbf{What is proved and what is not.} Table~\ref{tab:status} lists the status of the main results. Theorem~\ref{thm:nojac} uses results of \cite{ABr,BMV,MV} on the extended Torelli map. No statement of this paper rests on a numerical computation; the finite computation in Theorem~\ref{thm:K33bands} is exact rational arithmetic.

\begin{table}[ht]
\centering\footnotesize
\caption{Scope of the main results}\label{tab:status}
\begin{tabular}{>{\RaggedCol}p{0.36\textwidth}>{\RaggedCol}p{0.56\textwidth}}
\toprule
result&hypotheses and scope\\
\midrule
Theorem~\ref{thm:A}&reduced canonical divisor; the twist dependence from the determinantal construction of the theta divisor\\
Theorems~\ref{thm:B}, \ref{thm:forni}, \ref{thm:Bgeneral}, Propositions~\ref{prop:dircompletion}, \ref{prop:genericsimple}&maximal rational degeneration; for the divisor $Z(C,\kappa)$ no hypothesis on the zeros, uniformly in parameters\\
Theorem~\ref{thm:hband}&maximal rational degeneration; (a) trivalent graphs, no bound on $\Ree z$; (b) arbitrary valences, $|\Ree z|\le ct$\\
Theorem~\ref{thm:partial}, Corollary~\ref{cor:partialdivisor}&components of positive genus; non-zero flow, simple zeros of the component differentials, the vertex phase condition (P2), $z$ where no component bundle is trivial\\
Theorem~\ref{thm:cellwise}, Corollary~\ref{cor:tropfay}&trivalent graphs; part (6) allows higher valence\\
Theorems~\ref{thm:troplimit}, \ref{thm:troplimit2}, \ref{thm:troplimit3}, Corollaries~\ref{cor:classical}--\ref{cor:onedir}&simplicial cusps in every genus; circuit and arbitrary cells under the regularity hypotheses of Theorem~\ref{thm:troplimit3}; Corollary~\ref{cor:onedir} uses \cite[Theorem~13.1]{Core}\\
Theorem~\ref{thm:K33bands}&one ray at the cusp of $K_{3,3}$ and one direction; exact rational computation of the cells and of one coefficient\\
Theorem~\ref{thm:nojac}&(1)$\Leftrightarrow$(2) from the extended Torelli map \cite{ABr,BMV,MV}; (3) is \cite[Theorem~1.1]{Core}; does not use the Gauss trace\\
Theorem~\ref{thm:banana}, Corollaries~\ref{cor:banananonreal}, \ref{cor:bananadivisor}&banana graphs of genus $\ge3$, a path of smooth hyperelliptic Jacobians adapted to the direction; uses \cite{Fay,HN}\\
Proposition~\ref{prop:c1}, Theorems~\ref{thm:tropCB}, \ref{thm:cellmodel}, \ref{thm:cluster}&smooth theta divisor and regular fibres; periodic triangulations and lattice cell models in every dimension\\
Theorems~\ref{thm:completed}, \ref{thm:collide}&smooth theta divisors; continuity where multiple points have corank one, and everywhere for $g=2$\\
Section~\ref{sec:allppav}&indecomposable varieties and every direction, uses \cite{EL97,KM98}; Jacobians of all smooth curves; products of two factors with smooth theta divisors under the conditions of Theorem~\ref{thm:productlimit}\\
Propositions~\ref{prop:boundarymatrix}, \ref{prop:crossratio}, \ref{prop:twodirections}&Appendix~\ref{sec:nodepos}, on which no other result depends; fixed plumbing coordinates, simple zeros; uses \cite{Fay,HN}; terms of exponential size are not seen; one stable curve of genus three for the cross-ratio\\
Proposition~\ref{prop:resonance}, Theorem~\ref{thm:resonance4}&as for Theorem~\ref{thm:partial}, with one simple common zero of the graph factor and one component factor; $t\to\infty$ first for fixed nodes; one family of genus four, local and one-sided recovery; the component of genus two from Proposition~\ref{prop:genus2resonant}\\
\bottomrule
\end{tabular}
\end{table}

\medskip\noindent\textbf{Organization.} Figure~\ref{fig:road} shows the main results, with their sections, and how they are connected. Section~\ref{sec:trace}, on trace identities, does not depend on Sections~\ref{sec:interp}--\ref{sec:degen}, and Section~\ref{sec:allppav} on the completed trace uses only Sections~\ref{sec:jacgauss} and~\ref{subsec:multiple}. The appendices are not used by the main theorems: Appendix~\ref{sec:refine} is used in Part~V and in \cite{FayP}, and no proof of the series depends on Appendix~\ref{sec:nodepos}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,inner sep=3pt,minimum height=0.9cm},
  arr/.style={-{Stealth[length=2mm]},thick}]
\node[box,text width=3.5cm] (A) at (0,3) {$\Psi$ on a Jacobian is an interpolation determinant\\ Thm~\ref{thm:A} \textup{(}\S\ref{sec:jacgauss}\textup{)}};
\node[box,text width=3.5cm] (B) at (0,1.2) {degeneration to a graph curve\\ Thms~\ref{thm:B}, \ref{thm:Bgeneral} \textup{(}\S\ref{sec:degen}\textup{)}};
\node[box,text width=3.5cm] (cw) at (0,-0.6) {limits of the branches, tropical Fay relation\\ Thm~\ref{thm:cellwise}, Cor~\ref{cor:tropfay}};
\node[box,text width=3.7cm] (lim) at (5,3) {cusp limit of $\Psi$ for abelian varieties\\ Thms~\ref{thm:troplimit}, \ref{thm:troplimit2}, \ref{thm:troplimit3} \textup{(}\S\ref{sec:cusp}\textup{)}};
\node[box,text width=3.7cm] (tr) at (5,-0.6) {trace identities on Gauss fibres and their tropical form\\ Prop~\ref{prop:c1}, Thms~\ref{thm:tropCB}, \ref{thm:cellmodel}, \ref{thm:collide}, \ref{thm:completed} \textup{(}\S\ref{sec:trace}\textup{)}};
\node[box,text width=3.3cm,very thick] (con) at (10.2,1.2) {zeros near the cusp, with Part~I\\ Cors~\ref{cor:classical}, \ref{cor:onedir}, Thm~\ref{thm:nojac},\\ Thms~\ref{thm:hband}, \ref{thm:K33bands} \textup{(}\S\ref{sec:zeros}\textup{)}};
\draw[arr] (A) -- (B);
\draw[arr] (B) -- (cw);
\draw[arr] (B.east) -- (con.west);
\draw[arr] (lim.east) -| (con.north);
\draw[arr] (tr.north) -- (lim.south);
\node[box,text width=3.3cm] (cmp) at (10.2,-1.0) {completed trace on all abelian varieties\\ Thms~\ref{thm:jaccompleted}, \ref{thm:productlimit} \textup{(}\S\ref{sec:allppav}\textup{)}};
\draw[arr] (tr.east) -- (cmp.west);
\end{tikzpicture}
\caption{The main results of this paper. Left: curves and their degenerations. Middle: abelian varieties near a cusp, and the trace identities which explain the limit at arbitrary Delaunay cells. Right: the statements obtained together with the real-zero theorem of \cite{Core}, and the completed trace for all principally polarized abelian varieties, which recovers the interpolation determinant on every Jacobian.}
\label{fig:road}
\end{figure}

\section{The Gauss trace}\label{sec:gausstrace}
Let $\tau=X+iY$, $b\in\R^g\setminus\{0\}$, $v=iY^{-1}b$ and $e_z=zb/(2\pi)$. Write $\Gamma(\zeta)=[\nabla\theta(\zeta)]$ on $\Theta_{\mathrm{sm}}$. Suppose the fibre over $[v]$ is finite and regular. Write $\nabla\theta(\zeta)=\lambda_\zeta v$ and take the determinant of the restricted Hessian $\mathrm{II}_\zeta$ in a fixed basis of $v^\perp$. Define
\[
\Psi_{\tau,b}(z)=\sum_{\Gamma(\zeta)=[v]}\frac{\lambda_\zeta^{g-2}}{\det\mathrm{II}_\zeta}\,e^{iz\Ree(v^{\mathsf T}\zeta)}\,\theta(e_z-\zeta).
\]
Under translation by $\tau m$ the phase acquires $e^{-izb^{\mathsf T}m}$. The theta translate acquires the inverse exponential and the ordinary theta multiplier at $\zeta$, which cancels against the weight. Integral translations also preserve the summand. The resulting function is entire in $z$. At a critical fibre the displayed quotient requires a separate extension argument, since the height in the exponential depends on $\Ree(v^{\mathsf T}\zeta)$. For smooth theta divisors this extension is the completed trace of Definition~\ref{def:completed}, and for all principally polarized abelian varieties the conormal trace of Definition~\ref{def:conormaltrace}; on curves the divisor $Z(C,\kappa)$ of Section~\ref{sec:interp} plays this role.

On a Jacobian the smooth points of the fibre correspond to the non-special subdivisors of degree $g-1$ of the canonical zero divisor. For a general canonical section this gives $\binom{2g-2}{g-1}$ points on a non-hyperelliptic curve and $2^{g-1}$ on a hyperelliptic curve. A regular fibre of a smooth theta divisor has $g!$ points.

\medskip\noindent\emph{On the form of the definition.} Three features of the definition need comment.
\begin{enumerate}
\item[(i)] \emph{The phase.} Only $\Ree(v^{\mathsf T}\zeta)$ enters the phase, and this makes each summand independent of the lift. For real $z$ the factor $e^{izb^{\mathsf T}m}$, by which the theta translate changes, is a unitary character of the lattice. The phase converts between the holomorphic and the unitary trivialization of the corresponding flat line bundle. On a Jacobian this flat bundle is the bundle $L_z$ of Section~\ref{sec:interp}, and the phase becomes the frame~$1$ in which the interpolation map is read (proof of Theorem~\ref{thm:A}). By Proposition~\ref{prop:phaseforced} this phase is the only real-linear one that makes the summand a section of $\mathcal O(\Theta)$, and its direction $v$ is the direction of the fibre. So $\Psi$ is holomorphic in $z$, but only real-analytic in $\tau$ and in the points of the fibre. We do not know a formulation which is holomorphic in $\tau$.
\item[(ii)] \emph{The weight.} The weight $\lambda^{g-2}/\det\mathrm{II}$ is the inverse Jacobian of the Gauss system, so $\Psi$ is a sum of local residues; the weight is not chosen to fit the cusp limit. At a cusp the model Gauss system of a Delaunay simplex is again summed by residues. Its local residues are the Brion coefficients of the vertices, and the number of its solutions is the normalized volume of the simplex (Proposition~\ref{prop:vertexsum}, Theorem~\ref{thm:troplimit}).
\item[(iii)] \emph{The domain.} The definition over regular fibres is the one used in most of the paper. For smooth theta divisors it is extended to all fibres in Definition~\ref{def:completed}. The conormal trace of Definition~\ref{def:conormaltrace} is defined by local traces on the conormal variety for every direction. It agrees with $\Psi$ on regular fibres (Theorem~\ref{main:intrinsic}(a)), and the reader may take it as the definition; by Proposition~\ref{prop:residuecurrent} it is the value of a residue current at the fibre on the summand form itself. By Theorem~\ref{main:products}(b), no extension with the product rule is continuous at decomposable points, so this discontinuity is not an artefact of the normalization.
\end{enumerate}

\medskip\noindent\emph{Bordered Hessian.} In a basis $(\hat v,e_2,\dots,e_g)$ which is orthonormal for the complex bilinear form, with $\hat v=v/(v^{\mathsf T}v)^{1/2}$, one has $\det\begin{pmatrix}\nabla^2\theta&\nabla\theta\\\nabla\theta^{\mathsf T}&0\end{pmatrix}=-\lambda^2(v^{\mathsf T}v)\det\mathrm{II}$, so the weight is $-(v^{\mathsf T}v)\lambda^g/\eta(\zeta)$; note $v^{\mathsf T}v=-|Y^{-1}b|^2<0$ since $v=iY^{-1}b$ with $\eta$ the bordered Hessian studied by de Jong \cite{dJ06,dJ07}, who relates it on Jacobians to the Arakelov Green's function and to the ramification of the Gauss map.

\medskip\noindent\emph{Notation.} The following symbols are used throughout.
\begin{center}\small
\begin{tabular}{ll}
\toprule
$\tau=X+iY$&period matrix of the principally polarized abelian variety $(A_\tau,\Theta)$\\
$b\in\R^g$, $v=iY^{-1}b$&a real direction and the corresponding Gauss direction $[v]\in\P^{g-1}$\\
$e_z=\frac z{2\pi}b$&the point with parameter $z$ on the line in direction $b$\\
$\Gamma$&the Gauss map $\zeta\mapsto[\nabla\theta(\zeta)]$ of the smooth part of $\Theta$\\
$\lambda_\zeta$&the factor in $\nabla\theta(\zeta)=\lambda_\zeta v$ at a point $\zeta$ of the fibre over $[v]$\\
$\mathrm{II}_\zeta$&the Hessian of $\theta$ at $\zeta$, restricted to $v^\perp$\\
$\Psi_{\tau,b}$&the Gauss trace\\
$F_Q$&the Fourier transform of the Voronoi cell of a positive definite form $Q$ \cite{Core}\\
\bottomrule
\end{tabular}
\end{center}

\section{The interpolation determinant of a curve}\label{sec:interp}
Let $C$ be a compact Riemann surface of genus $g\ge2$ and $\kappa\in H^1(C,\R)$, $\kappa\ne0$. Let $\eta$ be the harmonic representative of $\kappa$ and $\Omega$ the holomorphic differential with $\Ree\Omega=\eta$. Let $D=(\Omega)_0$, a divisor of degree $2g-2$. In Theorem~\ref{thm:A} it is reduced, but multiple zeros are allowed in the definition. For $z\in\C$ let $L_z$ be the trivial $C^\infty$ line bundle with the holomorphic structure $\bar\partial+iz\eta^{0,1}$; it underlies the flat connection $d+iz\eta$, whose holonomy along a loop $\gamma$ is $e^{-iz\int_\gamma\kappa}$. The constant section $1$ (\emph{frame $1$}) identifies every fibre of $K_C\otimes L_z$ with the fibre of $K_C$. Fix a point $R\notin D$.

\begin{definition}\label{def:interp}
$\widetilde E_{C,\kappa}(z)\colon\bigl(H^0(K_C)/\C\Omega\bigr)\oplus H^0\bigl(K_C\otimes L_z(R)\bigr)\to K_C|_D\oplus(L_z)_R$, $([\alpha],\beta)\mapsto\bigl((\beta-\alpha)|_D,\ \Res_R\beta\bigr)$, values read in frame $1$.
\end{definition}

\noindent\emph{Multiple zeros.} At a zero $p$ of multiplicity $m$, $K_C|_D$ means $K_C\otimes\mathcal O_{mp}$, and the restriction of $\beta$ is defined as follows. Let $H$ be the primitive of $\Omega$ near $p$ with $H(p)=0$. Since $\eta^{0,1}=\frac12\overline\Omega$, the function $\varepsilon_p=e^{-\frac{iz}2\overline H}$ is a holomorphic frame of $L_z$ near $p$, and $\varepsilon_p=1+O(|x|^{m+1})$ in a coordinate $x$ at $p$. We restrict the holomorphic germ $\beta/\varepsilon_p$ to $mp$. For $m=1$ this is the value in frame $1$. So frame $1$ is holomorphic to order $m+1$ at the zeros of $\Omega$; this is why no choice is involved.

Both sides have dimension $2g-1$: $H^1(K_CL_z(R))=H^0(L_z^{-1}(-R))^\vee=0$, so $h^0(K_CL_z(R))=g$ for every $z$. The map is well defined because $\Omega|_D=0$. Its determinant in bases depending holomorphically on $z$ is an entire function $\Delta_{C,\kappa}(z)$, determined up to a nowhere vanishing factor; its zero divisor $Z(C,\kappa)$ is intrinsic and does not depend on $R$. Explicitly: if $L_z$ is holomorphically non-trivial, $\Res_R$ is onto with kernel $H^0(K_CL_z)$ and $\ker\widetilde E\cong\ker E$, where $E$ is the problem without $R$ (both sides of dimension $2g-2$); if $L_z$ is trivial, $\Res_R\equiv0$ by the residue theorem and $\Delta(z)=0$.

\begin{proposition}[the pairing criterion]\label{prop:pairing}
For $L_z$ non-trivial, the kernel of the interpolation map is canonically the left kernel, modulo $\C\Omega$, of the complex bilinear pairing
\[
\mathcal B_z(\alpha,\gamma)=\frac i2\int_C(\alpha/\Omega)\,\gamma\wedge\overline\Omega,\qquad\gamma\in H^0(K_CL_{-z}),
\]
where $\gamma$ is read in frame $1$. At zero the first obstruction is the Forni form $B_\Omega$ given by the same integral on ordinary differentials. Thus $\ord_0\Delta\ge g+\dim\ker B_\Omega$, with order exactly $g$ if and only if $B_\Omega$ is non-degenerate.
\end{proposition}
\begin{proof}
Write $\beta=\alpha+q\Omega$ in frame $1$. Away from $D$ the equation for $q$ is
\[
\bar\partial_zq=-\tfrac{iz}2(\alpha/\Omega)\,\overline\Omega.
\]
Its right side is bounded at every zero of $\Omega$, of any multiplicity, since $|\overline\Omega/\Omega|=1$. Serre duality pairs this $(0,1)$-form with $\gamma\in H^0(K_CL_{-z})$ by wedge product, giving precisely the obstruction $\mathcal B_z(\alpha,\gamma)$. A solution lies in $W^{1,p}$ for finite $p>2$, hence is continuous. Multiplication by $\Omega$ gives the required interpolation (at a zero of multiplicity $m$, $\beta/\varepsilon_p-\alpha=\alpha(\varepsilon_p^{-1}-1)+q\Omega/\varepsilon_p=O(|x|^m)$ is holomorphic, so it vanishes on $mp$), and elliptic regularity makes $\beta$ holomorphic for the twisted structure. Conversely interpolation gives a bounded quotient, whose equation extends across the punctures in distributions. Uniqueness follows from $H^0(L_z)=0$; replacing $\alpha$ by $\alpha+c\Omega$ replaces $q$ by $q-c$.

At $z=0$ the kernel of the enlarged matrix consists of $([\beta],\beta)$ for $\beta\in H^0(K_C)$. To lift this vector to first order, the residue derivative must vanish, and the derivative of the difference at $D$ must vanish. Dividing that difference by $\Omega$ gives $\bar\partial q_1=-\frac i2(\beta/\Omega)\overline\Omega$. Its obstruction against ordinary differentials is $B_\Omega(\beta,\cdot)$. Thus precisely $\dim\ker B_\Omega$ of the $g$ positive Smith exponents are at least two. This gives the asserted bound and equality criterion (with infinite order allowed for an identically zero determinant).
\end{proof}

\section{Gauss points of Jacobians and the interpolation determinant}\label{sec:jacgauss}
The decisive input is the following elementary description of the second fundamental form of $\Theta$ at the Gauss points of a Jacobian.

\begin{proposition}[the Hessian at a Gauss point is diagonal]\label{prop:hessdiag}
Let $S=s_1+\dots+s_{g-1}$ be a reduced non-special divisor, $\zeta=A(S)-\Delta_R$, $\Omega_S$ the differential vanishing on $S$ with coefficient vector $v$, and $\nabla\theta(\zeta)=\lambda v$. Then the vectors $\omega(s_i)=(\omega_k(s_i))_k$ form a basis of $T_\zeta\Theta=v^\perp$, and
\[
\nabla^2\theta(\zeta)\bigl(\omega(s_i),\omega(s_j)\bigr)=-\delta_{ij}\,\lambda\,\Omega_S'(s_i)
\]
\textup{(}derivatives in the local coordinates used to write $\omega(s_i)$\textup{)}.
\end{proposition}
\begin{proof}
Near $S$, $u(x_1,\dots,x_{g-1})=\sum A(x_k)-\Delta_R$ parametrizes $\Theta$, and by Riemann's theorem $\sum_k\partial_k\theta(u(x))\,\omega_k(y)$ is a differential vanishing at $y=x_1,\dots,x_{g-1}$; so $\nabla\theta(u(x))\cdot\omega(x_i)=0$ identically in $x$. Differentiating in $x_j$, $j\ne i$, gives $\nabla^2\theta(u(x))(\omega(x_j),\omega(x_i))=0$; differentiating in $x_i$ gives $\nabla^2\theta(\omega(x_i),\omega(x_i))+\nabla\theta\cdot\omega'(x_i)=0$, and at $x=S$ the second term is $\lambda\Omega_S'(s_i)$.
\end{proof}

The comparison of the Gauss-fibre sum with the interpolation determinant uses the following identity between complementary minors.

\begin{lemma}[complementary minors]\label{lem:plucker}
Let $\omega_1',\dots,\omega_{g-1}'$ represent a basis of $H^0(K_C)/\C\Omega$ and write $\det[\omega'(S)]$ for the minor on the rows $S\subset D$. Fix an ordering of $D$, and for $|S|=g-1$ and $T=D\setminus S$ let $\epsilon(S,T)$ be the sign of the permutation that lists $S$ and then $T$, each in increasing order. Then
\[
\det[\omega'(S)]=\epsilon(S,T)\,c_0\prod_{s\in S}\Omega'(s)\cdot\det[\omega'(T)]
\]
with a constant $c_0\ne0$ independent of $S$.
\end{lemma}
\begin{proof}
The evaluation image $\mathcal A=\mathrm{ev}_DH^0(K_C)\subset\C^D$ has dimension $g-1$ and is its own orthogonal for the form $\langle a,b\rangle=\sum_da_db_d/\Omega'(d)$, by the residue theorem applied to $\alpha\alpha'/\Omega$. With $Q=\operatorname{diag}(\Omega'(d))$ this says $\mathcal A=Q\mathcal A^\perp$, $\perp$ for the standard form. For a subspace $W\subset\C^n$ of dimension $k$ with Pl\"ucker coordinates $p_I$, the coordinates of $W^\perp$ are $p^\perp_J=c\,\epsilon(J^c,J)\,p_{J^c}$ with a common factor $c$ (the Hodge star). Multiplying by $Q$ multiplies the coordinate of $S$ by $\prod_{s\in S}\Omega'(s)$. With $k=g-1$, $\epsilon(T,S)=(-1)^{(g-1)^2}\epsilon(S,T)$, and the sign $(-1)^{(g-1)^2}$ goes into $c_0$.
\end{proof}

\begin{theorem}[the interpolation determinant]\label{thm:A}
Let $C$ have genus $g\ge2$, $\kappa(A_k)=0$, $\kappa(B_j)=-b_j$, and let $D=(\Omega)_0$ be reduced. For each contributing subdivisor $S$ the point $\zeta_S=A(S)-\Delta_R$ is smooth, with $\nabla\theta(\zeta_S)=\lambda_Sv$. In holomorphic frames there is a nowhere vanishing entire function $u$ such that the Laplace term indexed by $S$ equals
\[
u(z)\,\frac{\lambda_S^{g-2}}{\det\mathrm{II}_{\zeta_S}}\,e^{iz\Ree(v^{\mathsf T}\zeta_S)}\,\theta(e_z-\zeta_S).
\]
In particular $\Delta_{C,\kappa}$ and $\Psi_{\tau,b}$ have the same zero divisor on $\C$, with multiplicities. On a hyperelliptic curve the contributing subsets choose one point from each conjugate pair.
\end{theorem}

\begin{proof}
Fix an ordering of $D$ and put $T=D-S$. Let $p_S=\det[\omega'(S)]$ and let $m_T(z)$ denote the minor of the twisted columns on $T$ and the residue row. Up to one sign common to all $S$, the Laplace term is $\epsilon(S,T)p_Sm_T(z)$.

\emph{The minors as theta functions.} Let $T=t_1+\dots+t_{g-1}$ be any divisor of $g-1$ distinct points of $C\setminus\{R\}$, and let $m_T(z)$ be the minor of the twisted columns on the rows of the $t_i$, read in local coordinates, and the residue row. Read the twisted sections in a flat frame of $L_z$, normalized at a base point $x_0$, on the surface cut along the $a$- and $b$-cycles. A section $\beta$ becomes a multiplicative differential $\beta^\flat$ with $\beta=e^{-izH}\beta^\flat$ in frame $1$, where $H(x)=\Ree\int_{x_0}^x\Omega=\Ree v^{\mathsf T}A(x)$. The multipliers of $\beta^\flat$ are $1$ on the $A$-cycles and $e^{-izb_j}$ on the $B$-cycles, which gives the class $-e_z$. Let $m^\flat_T$ be the minor of the values $\beta^\flat(t_i)$, so that $m_T=\prod_ie^{-izH(t_i)}\,m^\flat_T$, and put $\zeta_T=\Delta_R-A(T)$. For $T=D-S$ this is $\zeta_S$, since $A(S)+A(T)=A(D)=2\Delta_R$. Evaluation of $K_CL_z(R)$ on $T+R$, using the residue at $R$, has kernel sheaf $M_z=K_CL_z(-T)$. Its square evaluation complex represents the cohomology of $M_z$, since $H^1(K_CL_z(R))=0$. The determinantal construction of the theta divisor on $\operatorname{Pic}^{g-1}(C)$ is local in families, and the class of $M_z$ corresponds to the point $\zeta_T-e_z$. It therefore identifies $m^\flat_T$, as a function of $(z,t_1,\dots,t_{g-1})$, with $\theta(\zeta_T-e_z)=\theta(e_z-\zeta_T)$ up to local holomorphic units, including scheme multiplicities. So
\[
q(z,T)=\frac{m^\flat_T(z)}{\theta(e_z-\zeta_T)}
\]
is holomorphic and nowhere zero on $\C\times\widetilde U$. Here $\widetilde U$ is the space of lifts of $(t_1,\dots,t_{g-1})$ to the universal cover with distinct images in $C\setminus\{R\}$; it is connected.

\emph{Separation of the variables.} Fix $z$ and $t_2,\dots,t_{g-1}$, put $T_0=t_2+\dots+t_{g-1}$, and let $x=t_1$ vary. Expanding along the row of $x$ gives $m^\flat_{T_0+x}=\sigma^\flat(x)$. Here $\sigma$ is the combination of the twisted basis whose coefficients are the cofactors. Its residue at $R$ is a determinant with two equal residue rows, so $\sigma\in H^0(K_CL_z)$, and it vanishes on $T_0$. Put
\[
\Phi(x)=\frac{\sigma^\flat(x)}{\theta\bigl(e_z+A(x)+A(T_0)-\Delta_R\bigr)}.
\]
For $x\notin T_0$ this is $q(z,T_0+x)$, so it is holomorphic and non-zero there. Its multipliers are $1$ along the $A$-cycles. Along $B_j$, the factor $e^{-izb_j}$ of $\sigma^\flat$ cancels the $z$-dependent part $e^{-2\pi i(e_z)_j}$ of the factor of automorphy of the theta function. So $\Phi$ is a meromorphic section of a line bundle $N$ of degree $(2g-2)-g=g-2$ which does not depend on $z$. For $(z,T_0)$ in the dense open set where $\theta(e_z+A(t_j)+A(T_0)-\Delta_R)\ne0$ for $j\ge2$, $\Phi$ is holomorphic and vanishes at the points of $T_0$, where two rows coincide. Its divisor is therefore $T_0$, and $\Phi=c(z,T_0)\,\Phi_{T_0}$ for a fixed section $\Phi_{T_0}$ of $N$ with divisor $T_0$. Consequently $\partial_z\log q(z,T)$ does not depend on $t_1$. By the symmetry of the minor in its rows, it does not depend on any $t_i$, first on a dense open set and then everywhere. Hence $q(z,T)=C(z)G(T)$ on $\C\times\widetilde U$, with $C$ entire and nowhere zero. Since $\prod_ie^{-izH(t_i)}=e^{iz\Ree(v^{\mathsf T}\zeta_T)}e^{-iz\Ree(v^{\mathsf T}\Delta_R)}$, we obtain
\[
m_T(z)=C_1(z)\,G(T)\,e^{iz\Ree(v^{\mathsf T}\zeta_T)}\,\theta(e_z-\zeta_T),\qquad C_1(z)=C(z)\,e^{-iz\Ree(v^{\mathsf T}\Delta_R)} .
\]
For $T=D-S$ the Laplace term is therefore $C_1(z)\,c_S\,e^{iz\Ree(v^{\mathsf T}\zeta_S)}\theta(e_z-\zeta_S)$ with $c_S=\epsilon(S,T)p_SG(T)$ independent of $z$. Lifting the points along other paths changes $\zeta_T$ by a period $\tau m+n$. The phase changes by $e^{-iz\Ree(v^{\mathsf T}\tau m)}=e^{izb^{\mathsf T}m}$ and the theta value by the inverse factor, as in Section~\ref{sec:gausstrace}. For a contributing $S$ the derivative of $\theta(e_z-\zeta_S)$ at $z=0$ is $-\lambda_Sv^{\mathsf T}b/(2\pi)\ne0$, so this zero is simple. This justifies comparing first derivatives at zero.

\emph{Relative constants and signs.} At zero choose the twisted basis $(\Omega,\omega_1',\dots,\omega_{g-1}')$. The residue row vanishes and the first column vanishes on $T$. Expanding along the derivative of the residue row gives $m_T'(0)=r\,p_T$ with $r$ independent of $T$, including the cofactor sign. The preceding determinant comparison gives $r\ne0$ for a contributing minor. Lemma~\ref{lem:plucker} now yields
\[
\epsilon(S,T)\,p_S\,m_T'(0)=r c_0^{-1}\frac{p_S^2}{\prod_{s\in S}\Omega'(s)} .
\]
On the theta side, Proposition~\ref{prop:hessdiag} writes the restricted Hessian in the evaluation basis as $\operatorname{diag}(-\lambda_S\Omega'(s))_{s\in S}$. The determinant of the basis change is a fixed constant times $p_S$, so
\[
\frac{\lambda_S^{g-1}}{\det\mathrm{II}_{\zeta_S}}=c\,\frac{p_S^2}{\prod_{s\in S}\Omega'(s)}
\]
with the same $c\ne0$ for all $S$. The derivative of the phased theta translate contributes $-\lambda_Sv^{\mathsf T}b/(2\pi)$. The ratios are therefore independent of $S$ with their signs. The common unit yields the termwise identity on $\C$.

\emph{Hyperelliptic fibres.} The simple canonical zeros occur in $g-1$ conjugate pairs. In a coordinate from the quotient line the evaluation rows at conjugate points are opposite. A subset containing both points has $p_S=0$ and $h^0(S)\ge2$. A transversal subset has $h^0(S)=1$ and gives one of the $2^{g-1}$ smooth Gauss points. This identifies exactly the terms to which the preceding calculation applies.
\end{proof}

\begin{theorem}[genus two]\label{thm:genus2}
Assume $g=2$ and that $\Omega$ has simple zeros. The zero divisors of $\Delta_{C,\kappa}$ and $\Psi_{\tau,b}$ on $\C$ agree, including multiplicities. For the two Gauss points $\pm\zeta$, put $h=\Ree\langle v,\zeta\rangle$. Up to a common non-zero constant,
\[
\Psi_{\tau,b}(z)=e^{izh}\theta(e_z-\zeta)+e^{-izh}\theta(e_z+\zeta).
\]
\end{theorem}

\begin{proof}
Take opposite lifts. Evenness of $\theta$ gives the same restricted Hessian at $\zeta$ and $-\zeta$ in a common basis of $v^\perp$; their Gauss images agree. The numerator of the weight is $\lambda^{g-2}=1$ at both points. The two summands therefore have equal weight and the relative sign is positive. In dimension two the general differential has two simple zeros, and the one-point divisors index precisely these two smooth Gauss points. The termwise comparison of Theorem~\ref{thm:A}, including its hyperelliptic case, gives the same common entire unit on both terms. Consequently the two entire functions have the same zero divisor even at parameters where the flat bundle is holomorphically trivial. No limiting choice of relative sign is needed.
\end{proof}

\section{Degenerations of the interpolation determinant}\label{sec:degen}

\noindent\textbf{Graph data.} Let $\Gamma=(V,E)$ be a connected graph without loops in which every vertex has degree at least $3$, with genus $g=|E|-|V|+1\ge2$. Orient each edge, $e\colon p_e\to q_e$. Let $\ell\in(0,\infty)^E$ and $Q_\Gamma(a,b)=\sum_e\ell_ea_eb_e$ on $H_1(\Gamma,\R)\subset\R^E$. Fix $f\in H_1(\Gamma,\R)$ with $f_e\ne0$ for all $e$ (so $\Gamma$ is bridgeless). Put
\[
\theta_e(z)=\tfrac12\ell_ef_ez,\qquad h_e(z)=e^{-2i\theta_e(z)}=e^{-iz\ell_ef_e},\qquad y_e(z)=f_e\cot\theta_e(z)=|f_e|\cot\bigl(\tfrac12\ell_e|f_e|z\bigr),
\]
let $L_y$ be the weighted Laplacian and $\Lambda_f$ the antisymmetric matrix of $\Lambda_f(\psi,\chi)=\sum_ef_e(\psi(p_e)\chi(q_e)-\psi(q_e)\chi(p_e))$, both with the row and column of a root $v_0$ removed, and
\[
F_{\Gamma,f}(z)=c_0\,z^{|V|-1}\prod_e\operatorname{sinc}\theta_e(z)\cdot\det\bigl(L_{y(z)}+i\Lambda_f\bigr),\qquad F_{\Gamma,f}(0)=1.
\]
By \cite[Theorem~6.2 and Corollary~6.5]{Core} this is the Fourier transform of the Voronoi cell of $(H_1(\Gamma,\Z),Q_\Gamma)$ along $f$, and all its zeros are real. It is an even entire function.

\medskip\noindent\textbf{Degenerations.} Let $C_0$ be the stable curve with components $C_v\cong\P^1$, $v\in V$, in which a point $x_e^+\in C_{p_e}$ is glued to a point $x_e^-\in C_{q_e}$ for each edge. Fix coordinates $\xi_e$ at $x_e^+$ and $\zeta_e$ at $x_e^-$ on disjoint unit discs, and let $\pi\colon\mathcal X\to\Delta_r^E$ be the plumbing family, $\xi_e\zeta_e=s_e$ near the node $e$; $\mathcal X$ is a complex manifold, $\pi$ is proper and flat, and $C_s=\pi^{-1}(s)$ is smooth for $s\in(\Delta_r^*)^E$. Fix $0<\varepsilon<1$ and $r<\varepsilon^2$; the \emph{thick part} $U_v\subset C_v$ is the complement of the discs $|\xi_e|<\varepsilon$, $|\zeta_e|<\varepsilon$, and it embeds in every fibre; the \emph{collar} of $e$ in $C_s$ is $N_e(s)=\{\xi\zeta=s_e,\ |\xi|\le\varepsilon,\ |\zeta|\le\varepsilon\}$.

Let $\sigma_e\subset C_s$ be the circle $|\xi_e|=\varepsilon$. Choose a basis $c_1,\dots,c_g$ of $H_1(\Gamma,\Z)$, cycles $B_j\subset C_s$ running through the thick parts and collars along $c_j$, and $A_k$ in the span of the $\sigma_e$ with $A_k\cdot B_j=\delta_{kj}$; with suitable orientations $[\sigma_e]=\sum_k(c_k)_eA_k$. Write $f=\sum_kf_k^\flat c_k$ and $b=Qf^\flat$, where $Q_{jk}=Q_\Gamma(c_j,c_k)$. On $C_s$ let $\kappa_s$ be the class with
\begin{equation}\label{eq:kappas}
\kappa_s(A_k)=0,\qquad\kappa_s(B_j)=-b_j=-Q_\Gamma(c_j,f).
\end{equation}
It is invariant under the monodromy of the family (which adds vanishing cycles to the $B_j$), so it is well defined on every smooth fibre. We let $s\to0$ along $|s_e|=e^{-t\ell_e}$, $t\to\infty$, with arbitrary arguments $\arg s_e$.

\begin{theorem}\label{thm:B}
Assume that the stable differential $\omega_f$ on $C_0$ with residues $f_e$ at $x_e^+$ and $-f_e$ at $x_e^-$ has simple zeros \textup{(}automatic if $\Gamma$ is trivalent\textup{)}. Then for $t$ large the zeros of $\Omega_s$ are simple, and for every compact $K\subset\C$ the zero divisor of $\Delta_{C_s,\kappa_s}$ on $K$ converges, as $t\to\infty$ and uniformly in the arguments of $s$, to the zero divisor of $z^gF_{\Gamma,f}(z)$ on $K$. More precisely, in suitable bases $\Delta_{C_s,\kappa_s}(z)\to u(z)\,e^{-\frac{iz}2\sum_e\ell_ef_e}z^gF_{\Gamma,f}(z)$ locally uniformly on $\C$, with $u$ holomorphic and nowhere zero.
\end{theorem}

\begin{corollary}[forward direction, curve-intrinsic]\label{cor:forward}
For every compact $K\subset\C\setminus\R$ there is $T$ such that $\Delta_{C_s,\kappa_s}$ has no zeros in $K$ for $t>T$, uniformly in the arguments of $s$.
\end{corollary}
\begin{proof}
All zeros of $z^gF_{\Gamma,f}$ are real \cite[Corollary~6.5]{Core}; apply Hurwitz's theorem to Theorem~\ref{thm:B}.
\end{proof}

Corollary~\ref{cor:forward} concerns an individual, curve-intrinsic object; by Remark~\ref{rem:noquotient} no individual normalized theta quotient can play this role. For $\Delta$ the hypothesis of simple zeros in Theorem~\ref{thm:B} is removed in Theorem~\ref{thm:Bgeneral}. For the trace $\Psi$ it cannot be omitted: see Theorem~\ref{thm:banana}. The real-rootedness is genuinely asymptotic: Example~\ref{ex:finite} is a smooth curve of genus $2$ for which $Z(C,\kappa)\cap\R$ consists only of points where $L_z$ is trivial and all other zeros are non-real.

\subsection{The graph side}
\begin{lemma}[the residue system]\label{lem:residue}
Let $\mathcal B_\Gamma(z)$ be the square matrix of the linear system in the unknowns $r\in\C^E$, $\psi\in\C^{V\setminus v_0}$ \textup{(}$\psi_{v_0}:=0$\textup{)}
\begin{equation}\label{eq:residue}
(h_e-1)\,r_e=f_e\,(\psi_{p_e}-h_e\psi_{q_e})\quad(e\in E),\qquad(Br)_v=0\quad(v\ne v_0).
\end{equation}
Then $\det\mathcal B_\Gamma(z)=C\,e^{-\frac{iz}2\sum_e\ell_ef_e}\,z^gF_{\Gamma,f}(z)$ with a constant $C\ne0$.
\end{lemma}
\begin{proof}
Where all $h_e\ne1$ we may solve for $r$. With $h_e=e^{-2i\theta_e}$ one has $\frac{1+h_e}{h_e-1}=i\cot\theta_e$, and
\[
-2i\,r_e=y_e(\psi_p-\psi_q)+if_e(\psi_p+\psi_q).
\]
Summing over the edges at $v$ with the signs of $B$: the first terms give $(L_y\psi)_v$; the diagonal part of the second is $i(\operatorname{div}f)(v)\psi_v=0$; the off-diagonal part is $+if_e$ in position $(p_e,q_e)$ and $-if_e$ in $(q_e,p_e)$, i.e.\ $(i\Lambda_f\psi)_v$. Hence by the Schur complement $\det\mathcal B_\Gamma=c\prod_e(h_e-1)\det(L_y+i\Lambda_f)$. Since $h_e-1=-2ie^{-i\theta_e}\sin\theta_e=-2ie^{-i\theta_e}\theta_e\operatorname{sinc}\theta_e$, the right-hand side is $c'e^{-i\sum\theta_e}z^{|E|}\prod\operatorname{sinc}\theta_e\det(L_y+i\Lambda_f)=c''e^{-i\sum\theta_e}z^gF_{\Gamma,f}$, first on a dense open set and then everywhere because both sides are entire.
\end{proof}

\begin{example}[$K_4$: a zero produced by the circulation term]\label{ex:K4}
Vertices $1,2,3,4$, edges $12,13,14,23,24,34$ oriented upwards, $f=(1,2,-3,4,-3,6)$ (a circulation), $\ell_e=2/|f_e|$, so $\theta_e=\pm z$ and $y_e=|f_e|\cot z$. With root $4$ and $c=\cot z$,
\[
L_y+i\Lambda_f=c\begin{pmatrix}6&-1&-2\\-1&8&-4\\-2&-4&12\end{pmatrix}+i\begin{pmatrix}0&1&2\\-1&0&4\\-2&-4&0\end{pmatrix},\qquad\det=12c(35c^2-13),\quad\det(cL)=420c^3.
\]
At $z_*=\operatorname{arccot}\sqrt{13/35}\approx1.02346$ no edge is resonant ($h_e=e^{\mp2iz_*}\ne1$), the holonomy is non-trivial (triangle $123$: $e^{-2iz_*}$), and $\det(cL)\ne0$: the simple zero is produced by $i\Lambda_f$. It persists, real and simple, under small changes of the lengths, which can be made generic. By Theorem~\ref{thm:B} the smooth curves of any such degeneration have, for $t$ large, exactly one zero of $\Delta_{C_s,\kappa_s}$ near $z_*$, and it is a zero of the uncorrected problem $E_{C_s,\kappa_s}$ because $L_z$ is non-trivial there. The determinant is obtained by hand: for a symmetric $A$ and an antisymmetric $N$ with axial vector $n$, $\det(cA+N)=c^3\det A+c\,n^{\mathsf T}An$; here $\det A=420$, $N=i\Lambda_f$ has axial vector $i(-4,2,-1)$, and $n^{\mathsf T}An=-156$.
\end{example}

\subsection{The nodal curve}\label{sec:nodal} On $C_0$ we use the line bundle $\mathcal L_0$ which is trivial on each $C_v$, with frame $e_v$, glued at the node $e$ by declaring that the frame $n_e=e_{p_e}$ near the $p$-branch equals $h_e^{-1}e_{q_e}$ near the $q$-branch (see Section~\ref{sec:proofB} for why this is the right gluing). A section of $\omega_{C_0}\otimes\mathcal L_0$ is then a family of rational differentials $\beta_v$ on $C_v$ with at most simple poles at the nodes such that
\begin{equation}\label{eq:gluing}
\Res_{x_e^-}\beta_{q_e}=-h_e^{-1}\Res_{x_e^+}\beta_{p_e}.
\end{equation}
Let $D_0=(\omega_f)_0$ and let $\widetilde E_0(z)$ be the map of Definition~\ref{def:interp} for $(C_0,\omega_f,\mathcal L_0)$, values read in the frames $e_v$; $R\in U_{v_0}$.

\begin{proposition}\label{prop:nodalkernel}
For every $z_0\in\C$ and $k\ge1$, with $A=\C\{z-z_0\}/(z-z_0)^k$, the kernel of $\widetilde E_0\otimes A$ is isomorphic to the kernel of $\mathcal B_\Gamma\otimes A$. Consequently $\det\widetilde E_0=u\cdot\det\mathcal B_\Gamma$ with $u$ entire and nowhere zero.
\end{proposition}
\begin{proof}
All sheaves involved have vanishing $H^1$ on $C_0$ for every $z$ ($H^0(C_0,\mathcal L_0^{-1}(-R))=0$: a section vanishes on $C_{v_0}$, where the degree is $-1$, is constant on every other component, and the gluing propagates the vanishing along the connected graph), so their spaces of sections commute with $\otimes A$. Let $([\alpha],\beta)$ be in the kernel over $A$. Then $\beta$ has no pole at $R$. On $C_v$, $\beta_v-\alpha_v$ is a section of $\omega_{\P^1}(N_v)\otimes A$, $N_v$ the nodes on $C_v$, vanishing on $D_0\cap C_v$, which consists of $\deg N_v-2$ simple points. Since $\omega_{\P^1}(N_v-D_0\cap C_v)\cong\mathcal O$, the sections vanishing there are $A\cdot\omega_{f,v}$ (the evaluation sequence is split exact over $\C$, so stays exact over $A$): $\beta_v-\alpha_v=\psi_v\omega_{f,v}$ with $\psi_v\in A$. Let $r_e=\Res_{x_e^+}\alpha$; then $\Res_{x_e^-}\alpha=-r_e$, the residue theorem on each $C_v$ gives $Br=0$, and conversely every $r$ with $Br=0$ comes from a unique $\alpha$ (rational differentials on $\P^1$ with prescribed simple poles and residues summing to zero). The residues of $\beta$ are $r_e+f_e\psi_{p_e}$ at $x_e^+$ and $-r_e-f_e\psi_{q_e}$ at $x_e^-$, and \eqref{eq:gluing} becomes $r_e+f_e\psi_{q_e}=h_e^{-1}(r_e+f_e\psi_{p_e})$, i.e.\ $(h_e-1)r_e=f_e(\psi_{p_e}-h_e\psi_{q_e})$. Conversely any solution $(r,\psi)$ defines $\alpha$ and $\beta_v=\alpha_v+\psi_v\omega_{f,v}$ in the kernel. Replacing $\alpha$ by $\alpha+c\,\omega_f$ changes $(r,\psi)$ by $c(f,-\mathbf1)$, and $(f,-\mathbf1)$ solves the system; each class modulo $A(f,-\mathbf1)$ has exactly one representative with $\psi_{v_0}=0$. This identifies the two kernels over $A$; no division by $h_e-1$ is used. The lengths of the kernels over all $A$ determine the orders of the elementary divisors of a square matrix over $\C\{z-z_0\}$, so $\det\widetilde E_0$ and $\det\mathcal B_\Gamma$ vanish to the same order at every point; since $\det\mathcal B_\Gamma\not\equiv0$ (Lemma~\ref{lem:residue}), the quotient is holomorphic and nowhere zero.
\end{proof}

\begin{remark}[origin of $i\Lambda_f$]\label{rem:transport}
In this computation the antisymmetric term arises as follows: an ordinary differential has opposite residues on the two branches of a node; regluing the two branches with the holonomy $h_e$ produces, besides the term $y_e(\psi_p-\psi_q)$ in the difference of the vertex values, the term $if_e(\psi_p+\psi_q)$ in their sum, whose diagonal part is cancelled by $\operatorname{div}f=0$. This is an independent derivation of the matrix of \cite[Theorem~6.2]{Core}, with the same sign convention, without spanning trees.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:B}}\label{sec:proofB}
\begin{lemma}[collars]\label{lem:collars}
Let $\theta$ be a holomorphic section, depending continuously on parameters in a compact set, of $\omega_{\mathcal X/\Delta}$ \textup{(}or of $\omega_{\mathcal X/\Delta}\otimes\mathcal L$ for a line bundle trivial on the chart\textup{)} on the chart $\{\xi\zeta=s_e,\ |\xi|,|\zeta|<1\}$. Then on $N_e(s)$, $\theta=(\rho_e(s)+\rho)\,d\xi/\xi$ with $\rho_e(s)=\frac1{2\pi i}\int_{\sigma_e}\theta$ and $|\rho|\le C(|\xi|+|\zeta|)$, with $C$ independent of $s$ and of the parameters.
\end{lemma}
\begin{proof}
$\omega_{\mathcal X/\Delta}$ is generated by $d\xi/\xi=-d\zeta/\zeta$; write $\theta=\varphi(\xi,\zeta,s)\,d\xi/\xi$ and $\varphi=\varphi(0,0,s)+\xi a+\zeta b$ with $a,b$ holomorphic and bounded on a smaller bidisc. On the fibre the constant Laurent coefficient of $\varphi(\xi,s_e/\xi)$ is $\varphi(0,0,s)+O(|s_e|)$, and $|s_e|=|\xi||\zeta|\le\varepsilon\min(|\xi|,|\zeta|)$ on $N_e(s)$.
\end{proof}

\begin{lemma}[normalized differentials and periods]\label{lem:periods}
\textup{(a)} $\pi_*\omega_{\mathcal X/\Delta}$ is locally free of rank $g$, and the $A$-period map is an isomorphism onto $\mathcal O^g$ near $s=0$ \textup{(}on $C_0$, $\int_{\sigma_e}$ means $2\pi i\Res_{x_e^+}$\textup{)}. Hence the normalized $\omega_k$ form a holomorphic frame on all of $\Delta_r^E$; on $C_0$, $\omega_k^0$ is the stable differential with residue $(c_k)_e/2\pi i$ at $x_e^+$. \textup{(b)} $\Imm\tau(s)=\frac t{2\pi}Q+O(1)$ uniformly in the arguments, where $\tau_{jk}=\int_{B_j}\omega_k$.
\end{lemma}
\begin{proof}
(a) Grauert, since $h^0(\omega_{C_s})=g$ for all $s$. If a stable differential on $C_0$ has all $A$-periods zero, then by $[\sigma_e]=\sum_k(c_k)_eA_k$ all its residues vanish, so it is zero on every $\P^1$. (b) Along $B_j$ the thick segments contribute $O(1)$. A crossing of the collar of $e$ in the direction of $c_j$, from $|\xi|=\varepsilon$ to $|\xi|=|s_e|/\varepsilon$, contributes by Lemma~\ref{lem:collars} $\frac{(c_k)_e}{2\pi i}\log(s_e/\varepsilon^2)+O(\varepsilon)$. Summing, $\tau_{jk}=\frac1{2\pi i}\sum_e(c_j)_e(c_k)_e\log s_e+O(1)$, and $-\log|s_e|=t\ell_e$.
\end{proof}

\noindent\emph{Step 1: $\Omega_s$ and $D_s$.} By \eqref{eq:kappas}, $\Omega_s=i\,(Y^{-1}b)^{\mathsf T}\omega$ with $Y=\Imm\tau$: its $A$-periods $iY^{-1}b$ are imaginary and the real parts of its $B$-periods are $\Ree(i\tau Y^{-1}b)=-b$. By Lemma~\ref{lem:periods}(b), $tY^{-1}b=2\pi Q^{-1}b+O(1/t)=2\pi f^\flat+O(1/t)$, so $t\Omega_s=2\pi i\,(f^\flat)^{\mathsf T}\omega+O(1/t)$ in the frame $\omega$, which converges to $2\pi i(f^\flat)^{\mathsf T}\omega^0=\omega_f$ (residue $\sum_kf_k^\flat(c_k)_e=f_e$ at $x_e^+$). On the collar, by Lemma~\ref{lem:collars}, $t\Omega_s=(f_e+O(1/t)+\rho)\,d\xi/\xi$ with $|\rho|\le2C\varepsilon$; choosing $\varepsilon$ with $2C\varepsilon<\min|f_e|/2$, $\Omega_s$ has no zeros in the collars, and by Hurwitz on the thick parts its $2g-2$ zeros are simple and converge to $D_0$.

\medskip\noindent\emph{Step 2: the twisted bundle on the family.} Cover $\mathcal X$ by the sets $W_v\supset U_v$ and the collar charts $N_e$ and define $\mathcal L$ on $\mathcal X\times\C_z$ by the frames $e_v$ on $W_v$, $n_e$ on $N_e$, and the constant transitions $n_e=e_{p_e}$ on $N_e\cap W_{p_e}$, $n_e=h_e(z)^{-1}e_{q_e}$ on $N_e\cap W_{q_e}$ (no triple overlaps). $\mathcal L$ is flat along the fibres, trivial around each $\sigma_e$, with holonomy $\prod_eh_e^{-(c_j)_e}=e^{izb_j}$ along $B_j$. The flat bundle $(C_s\times\C,d+iz\eta_s)$ has holonomy $e^{-iz\kappa_s(B_j)}=e^{izb_j}$ along $B_j$ and $1$ along the $A_k$; hence there

is an isomorphism of flat bundles $\Phi_s\colon L_z\to\mathcal L|_{C_s}$, unique up to a constant, and in particular $L_z\cong\mathcal L|_{C_s}$ holomorphically. The restriction of $\mathcal L$ to $C_0$ is $\mathcal L_0$ of Section~\ref{sec:nodal}.

\emph{Step 3: frame $1$ versus the frames $e_v$.} Since $\kappa_s$ vanishes on the $\sigma_e$, $\eta_s$ has primitives $H_v$ on $W_v\cap C_s$ and $H_e$ on $N_e(s)$. Normalize $H_v(b_v)=0$ at base points $b_v\in U_v$. As $|\Omega_s|=O(1/t)$ on the thick parts, $H_v=O(1/t)$ on $U_v$. Choose $H_e=H_{p_e}$ on the $p$-side overlap; by Lemma~\ref{lem:collars} applied to $t\Omega_s$, the increment of $H_e$ across the collar is
\[
\Delta_e=\Ree\Bigl[\frac{f_e+O(1/t)}t\log\frac{s_e}{\varepsilon^2}\Bigr]+O(1/t)=-\ell_ef_e+O(1/t),
\]
so $H_e-H_{q_e}=\Delta_e+O(1/t)$ on the $q$-side overlap. Flat sections of $d+iz\eta$ are $e^{-izH}\cdot1$; write $\Phi_s(e^{-izH_v}\cdot1)=\lambda_ve_v$ on $W_v$. Comparing on the two overlaps of $N_e$ gives $\lambda_{q_e}=\lambda_{p_e}h_e^{-1}e^{iz(H_e-H_{q_e})}=\lambda_{p_e}e^{iz\ell_ef_e}e^{-iz\ell_ef_e+O(1/t)}=\lambda_{p_e}(1+O(1/t))$. Normalizing $\lambda_{v_0}=1$ and propagating along a spanning tree, $\lambda_v=1+O(1/t)$ for all $v$, uniformly for $z$ in compact sets (for the non-tree edges the comparison is automatic, because the holonomies agree exactly). Consequently, if $\beta=b\,e_v$ on $U_v$, its coefficient in frame $1$ is $b\lambda_v^{-1}e^{-izH_v}=b\,(1+O(1/t))$ on $U_v$.

\emph{Step 4: convergence of the matrices.} $H^1(C_s,\omega\otimes\mathcal L(R))=0$ for all $s$ (including $s=0$, Proposition~\ref{prop:nodalkernel}) and all $z$, so by Grauert $\pi_*(\omega_{\mathcal X/\Delta}\otimes\mathcal L(R))$ is locally free of rank $g$ on $\Delta_r^E\times\C$ with base change; choose a holomorphic frame $\beta_1,\dots,\beta_g$. Choose $k_0$ with $f^\flat_{k_0}\ne0$; then $\{\omega_k\}_{k\ne k_0}$ represents a basis of $H^0(K)/\C\Omega_s$ for all large $t$ and of $H^0(\omega_{C_0})/\C\omega_f$. Order the points of $D_s$ so that they converge to those of $D_0$ (Step~1) and read values in the fixed coordinates of the thick parts. By Steps 1--3 every entry of the matrix of $\widetilde E_{C_s,\kappa_s}(z)$ in these bases converges, uniformly in the arguments of $s$ and in $z\in K$, to the corresponding entry of $\widetilde E_0(z)$ (the residue row at $R$ differs only by the factor $\lambda_{v_0}^{-1}e^{-izH_{v_0}(R)}\to1$). Hence $\Delta_{C_s,\kappa_s}\to\det\widetilde E_0$ locally uniformly.

\emph{Step 5.} By Proposition~\ref{prop:nodalkernel} and Lemma~\ref{lem:residue}, $\det\widetilde E_0=u\cdot C\,e^{-\frac{iz}2\sum\ell_ef_e}z^gF_{\Gamma,f}$, and Hurwitz's theorem gives the convergence of the zero divisors.\qed

\begin{remark}\label{rem:proofB}
The class $\kappa_s$ is the class with fixed periods \eqref{eq:kappas}; its harmonic representative is of size $O(1/t)$ on the thick parts, so that the bundles $L_z$, which do not depend on $t$, become concentrated on the collars, where the twist produces the factors $h_e$.
\end{remark}

\subsection{Forni forms and the twisted pairing on curves}
\begin{theorem}[Forni forms]\label{thm:forni}
In the situation of Theorem~\ref{thm:B} let $\int_{A_j}\omega_k=\delta_{jk}$ and put $B_\Omega(\alpha,\beta)=\frac i2\int_C(\alpha/\Omega)\,\beta\wedge\overline\Omega$. Then
\[
\frac1{2\pi t}B_{\Omega_s}\bigl(2\pi i\,\omega_j,2\pi i\,\omega_k\bigr)\longrightarrow Q_{jk},\qquad\frac{\det B_{\Omega_s}(2\pi i\omega_j,2\pi i\omega_k)}{(2\pi t)^g}\to\det Q=\sum_T\prod_{e\notin T}\ell_e>0,
\]
uniformly in the arguments of $s$. In particular $B_{\Omega_s}$ is non-degenerate for $t$ large.
\end{theorem}

\begin{proof}
Put $\alpha_j=2\pi i\omega_j$. On the $e$-collar write $\alpha_j=a_j\,d\xi/\xi$ and $t\Omega_s=\varphi\,d\xi/\xi$. The coefficient of the bilinear integrand in $dA/|\xi|^2$ is $a_ja_k\bar\varphi/\varphi$. Lemmas~\ref{lem:collars} and~\ref{lem:periods} give $a_j=(c_j)_e+O(|\xi|+|\zeta|)$ and $\varphi=f_e+O(t^{-1}+|\xi|+|\zeta|)$. As $f_e$ is real and non-zero, the leading coefficient is $(c_j)_e(c_k)_e$. The collar has logarithmic area $2\pi t\ell_e+O(1)$, while the integral of $(|\xi|+|s_e/\xi|)\,dA/|\xi|^2$ stays bounded. The thick parts contribute $O(1)$ by the pointwise bound by $|\alpha_j||\alpha_k|$. Summation yields $2\pi tQ_{jk}+O(1)$ uniformly in the plumbing arguments. The determinant follows from the cotree formula.
\end{proof}

\begin{remark}\label{rem:hodge}
The same computation shows that the Hodge form $\frac i2\int\alpha_j\wedge\bar\alpha_k$ is also $2\pi tQ_{jk}+O(1)$; near this cusp the Forni form and the Hodge form agree to leading order.
\end{remark}

\begin{proposition}[twisted length pairing]\label{prop:twisted}
Let $B$ be the incidence matrix of $\Gamma$ \textup{(}column $e$ equal to $\mathbf e_{p_e}-\mathbf e_{q_e}$\textup{)}, $B_h$ the twisted incidence matrix \textup{(}column $\mathbf e_{p_e}-h_e\mathbf e_{q_e}$\textup{)}, and $w_e(z)=\int_0^{\ell_e}e^{-izf_ex}\,dx$. Let $z\ne0$ be such that the holonomy $\gamma\mapsto e^{-izQ_\Gamma(f,\gamma)}$ is non-trivial on $H_1(\Gamma,\Z)$. Then $\dim\ker B_h=g-1$, the pairing $\mathcal B^\Gamma_z(a,s)=\sum_ew_e(z)a_es_e$ on $(\ker B/\C f)\times\ker B_h$ is well defined, and
\[
F_{\Gamma,f}(z)=0\iff\mathcal B^\Gamma_z\text{ is degenerate}.
\]
This holds also when $h_e(z)=1$ for some edges. At $z=0$ the weights are $w_e(0)=\ell_e$: the pairing is a deformation of the length form $Q_\Gamma$.
\end{proposition}

\begin{proof}
$B_h^{\mathsf T}\psi=0$ means $\psi_{p_e}=h_e\psi_{q_e}$ for all $e$, which has a non-zero solution if and only if the holonomy is trivial; so $\rank B_h=|V|$ and $\dim\ker B_h=|E|-|V|=g-1$. Summing the coordinates of $B_hs=0$ gives $\sum_e(1-h_e)s_e=0$, i.e.\ $\mathcal B^\Gamma_z(f,s)=\frac1{iz}\sum(1-h_e)s_e=0$. The left kernel consists of the $a\in\ker B$ with $(w_ea_e)_e\in(\ker B_h)^\perp=\operatorname{im}B_h^{\mathsf T}$, i.e.\ $(1-h_e)a_e=izf_e(\psi_{p_e}-h_e\psi_{q_e})$ for some $\psi$; with $r=-a/(iz)$ these are the equations \eqref{eq:residue} without the normalization of $\psi$, and $a\in\C f$ corresponds to $\psi$ constant. Hence the left kernel modulo $\C f$ is $\ker\mathcal B_\Gamma(z)$, and the claim follows from Lemma~\ref{lem:residue}, since both factors of the pairing have dimension $g-1$. No division by $h_e-1$ occurred.
\end{proof}

\begin{remark}\label{rem:forniconsistent}
Theorems~\ref{thm:B} and~\ref{thm:forni} are consistent with Proposition~\ref{prop:pairing}: the limit $z^gF_{\Gamma,f}$ vanishes to order exactly $g$ at $0$, and so does $\Delta_{C_s,\kappa_s}$ for large $t$, which forces $B_{\Omega_s}$ to be non-degenerate; Theorem~\ref{thm:forni} gives this directly with the limit matrix.
\end{remark}

\subsection{Multiple zeros: the limit without hypotheses on the zeros}\label{subsec:multiple}
With $D$ taken as a scheme (Section~\ref{sec:interp}), Theorem~\ref{thm:B} needs no hypothesis on the zeros of $\omega_f$. The only new point is the comparison of frame $1$ with holomorphic frames on a cluster of zeros. It rests on an estimate for the critical values of a primitive of $\Omega$.

\begin{lemma}[conjugate critical values]\label{lem:critvalues}
Let $x_1,\dots,x_m$ be points of the closed unit disc, not necessarily distinct, of diameter $\delta$, and $P=\prod_j(x-x_j)$. Let $u$ be holomorphic on $|x|<2$ with $|u|\le1$, and $h'=uP$. Let $q$ be the polynomial of degree $<m$ with $q\equiv\overline{h(x_j)}$ modulo $(x-x_j)^{m_j}$ for every $j$, where $m_j$ is the multiplicity of $x_j$. Then the coefficients of $q-\overline{h(x_1)}$ are bounded by $C_m\delta^2$.
\end{lemma}
\begin{proof}
Put $\kappa_j=\overline{h(x_j)}$. For a multiset $S$ of nodes let $[S]$ be the divided difference of the data which are locally constant, equal to $\kappa_j$ near $x_j$: $[x_j]=\kappa_j$, $[S]=0$ if $|S|\ge2$ and all nodes of $S$ coincide, and
\[
[S]=\frac{[S\setminus\{b\}]-[S\setminus\{a\}]}{x_a-x_b}\qquad\text{for }x_a\ne x_b\text{ in }S .
\]
The Newton form of the Hermite interpolation polynomial is $q=\sum_{k=1}^m[x_1,\dots,x_k]\prod_{i<k}(x-x_i)$. Let $\delta_S$ be the diameter of $S$ and $M_S$ the supremum over the convex hull of $S$ of $\prod_{i\notin S}|x-x_i|$, the product over the complementary multiset. We claim that $|[S]|\le2^{|S|}\delta_S^2M_S$ for $|S|\ge2$. If $S=\{a,b\}$ with $x_a\ne x_b$, integrate $uP$ along the segment: there $|P(x)|\le|x-x_a||x-x_b|M_S$, so $|\kappa_a-\kappa_b|\le\delta_S^3M_S$. If $|S|\ge3$ and $\delta_S>0$, choose $a,b$ in $S$ at distance $\delta_S$. For $T=S\setminus\{b\}$ the hull of $T$ lies in that of $S$, where $|x-x_b|\le\delta_S$, so $M_T\le\delta_SM_S$ and $\delta_T\le\delta_S$; the same holds for $S\setminus\{a\}$. By induction the numerator of the recursion is at most $2\cdot2^{|S|-1}\delta_S^3M_S$. Since $M_S\le3^m$, all divided differences of order $\ge1$ are $O(\delta^2)$.
\end{proof}

\begin{theorem}[the limit for arbitrary zeros]\label{thm:Bgeneral}
Theorem~\ref{thm:B} and Corollary~\ref{cor:forward} hold without the assumption that $\omega_f$ has simple zeros, for every $f\in H_1(\Gamma,\R)$ with $f_e\ne0$ for all $e$. They hold uniformly in the following more general situation.
\begin{enumerate}
\item[(a)] The stable curve and the plumbing depend holomorphically on parameters in a compact set: the components are $\P^1$, the dual graph is $\Gamma$, and near the node $e$ the family is $\xi_e\zeta_e=s_e$ in coordinates depending holomorphically on the parameters.
\item[(b)] The classes $\kappa_s$ have $\kappa_s(A_k)=0$ and $\kappa_s(B_j)=-b_{s,j}$ with $b_s\to Qf^\flat$ as $t\to\infty$.
\end{enumerate}
Thus for every compact $K\subset\C$ the divisor $Z(C_s,\kappa_s)\cap K$ converges to the zero divisor of $z^gF_{\Gamma,f}$ on $K$, and for every compact $K\subset\C\setminus\R$ the curves $C_s$ have $Z(C_s,\kappa_s)\cap K=\emptyset$ for $t$ large.
\end{theorem}
\begin{proof}
We indicate the changes in Section~\ref{sec:proofB}.

\emph{The nodal curve.} Define $\widetilde E_0$ with the scheme $D_0=(\omega_f)_0$. Proposition~\ref{prop:nodalkernel} holds with the same proof: simplicity was used only for the statement that the sections of $\omega_{\P^1}(N_v)\otimes A$ vanishing on $D_0\cap C_v$ are the multiples of $\omega_{f,v}$, and this holds for the scheme, since $\omega_{\P^1}(N_v-D_0\cap C_v)\cong\mathcal O$.

\emph{Parameters.} Put $f_s=Q^{-1}b_s\to f$ and define $\mathcal L$ with $h_e=e^{-iz\ell_ef'_e}$, $f'$ in a neighbourhood of $f$ in $H_1(\Gamma,\C)$. All direct images are taken over the product of the base with $\C_z$, this neighbourhood, and the parameter space of (a); Lemmas~\ref{lem:collars} and~\ref{lem:periods} and Steps 1--3 hold with constants uniform on compact sets, with $f_s$ in place of $f$. In Step~1 the zeros of $t\Omega_s$ lie in the thick parts and converge to $D_0$ with multiplicities.

\emph{Step 4 on a cluster.} Let $p\in D_0$ have multiplicity $m$, and let $x$ be a coordinate on a disc $B_p$ in the thick part, with $|x|<2$ on $B_p$ and $x(p)=0$. For large $t$, $D_s\cap B_p$ is the zero scheme of a monic polynomial $P_s$ of degree $m$, $P_s\to x^m$, and $t\Omega_s=u_sP_s\,dx$ with $u_s$ holomorphic and bounded. Let $h_s$ be the primitive of $t\Omega_s$ on $B_p$ vanishing at one root $x_*$ of $P_s$. A section $\beta$ has frame-$1$ coefficient $\tilde\beta\,e^{-\frac{iz}{2t}\overline{h_s}}$ with $\tilde\beta$ holomorphic; by Step~3, $\tilde\beta=b\,(1+O(1/t))$ if $\beta=b\,e_v$. At a root $x_j$ of multiplicity $m_j$ the frame of Section~\ref{sec:interp} is $\varepsilon_j=e^{-\frac{iz}{2t}(\overline{h_s}-\overline{h_s(x_j)})}$, so the restriction of $\beta-\alpha$ to $m_jx_j$ is the class of $\tilde\beta E_j-\alpha$ with the constant $E_j=e^{-\frac{iz}{2t}\overline{h_s(x_j)}}$. Multiplying the block of $x_j$ by $E_j^{-1}$ and using $\C[x]/P_s\cong\bigoplus_j\C[x]/(x-x_j)^{m_j}$, we see that $\widetilde E_{C_s,\kappa_s}(z)$ has, up to invertible factors entire in $z$, the same determinant as the map with the block
\[
([\alpha],\beta)\longmapsto\bigl(\tilde\beta-G_s\,\alpha\bigr)\bmod P_s ,
\]
where $G_s$ is any holomorphic function with $G_s\equiv E_j^{-1}$ modulo $(x-x_j)^{m_j}$ for all $j$. Take $G_s=e^{\frac{iz}{2t}q_s}$ with $q_s$ the polynomial of Lemma~\ref{lem:critvalues} for $h_s$ (after normalizing $u_s$). Its coefficients are bounded, so $G_s\to1$ uniformly on $B_p$ and for $z$ in compact sets. The remainder modulo a monic polynomial with roots in the unit disc is given by a contour integral over $|x|=3/2$ and depends continuously on the function and on the polynomial. Hence the block converges to $(b-\alpha)\bmod x^m$, the block of $\widetilde E_0$. The other entries converge as before, and Step~5 is unchanged.
\end{proof}

\begin{proposition}[directional completion of the divisor]\label{prop:dircompletion}
Let $C$ be a smooth curve and $\kappa\ne0$ with $\Delta_{C,\kappa}\not\equiv0$. Then $Z(C,\kappa')\to Z(C,\kappa)$ on every compact subset of $\C$ as $\kappa'\to\kappa$. In particular, if $\kappa$ has vanishing $A$-periods and $B$-periods $-b$, and $(\Omega_\kappa)_0$ is not reduced, then $Z(C,\kappa)$ is the limit of the zero divisors of the Gauss traces $\Psi_{\tau,b'}$ for $b'\to b$ with $(\Omega_{b'})_0$ reduced; these $b'$ form a dense open set.
\end{proposition}
\begin{proof}
The spaces $H^0(K_C\otimes L_z(R))$, realized as spaces of forms in frame $1$, are the kernels of the operators $\bar\partial+iz\eta_{\kappa'}^{0,1}$, a family of surjective Fredholm operators which is real-analytic in $\kappa'$ and holomorphic in $z$. They form a vector bundle of rank $g$ over the space of $(\kappa',z)$. Choose local frames continuous in $\kappa'$ and holomorphic in $z$, and the basis $\{\omega_k\}_{k\ne k_0}$ of $H^0(K_C)/\C\Omega_{\kappa'}$. Near a zero $p$ of $\Omega_\kappa$ of multiplicity $m$ the zeros of $\Omega_{\kappa'}$ form the zero scheme of a monic polynomial $P_{\kappa'}\to x^m$. The argument of Step~4 in the proof of Theorem~\ref{thm:Bgeneral}, with $h$ the primitive of $\Omega_{\kappa'}$ vanishing at a root and $G=e^{\frac{iz}2q}$, applies: by Lemma~\ref{lem:critvalues} the coefficients of $q$ are $O(\delta^2)$, and the diameter $\delta$ of the cluster tends to $0$. So the matrices converge locally uniformly in $z$ to the matrix of $\widetilde E_{C,\kappa}$, and Hurwitz's theorem applies. The real classes with vanishing $A$-periods correspond to the differentials $i(Y^{-1}b')^{\mathsf T}\omega$, which are Zariski dense in $H^0(K_C)$, and the general canonical divisor is reduced. For reduced divisors Theorem~\ref{thm:A} identifies $Z(C,\kappa')$ with the zero divisor of $\Psi_{\tau,b'}$.
\end{proof}

\begin{proposition}[general directions on a given degeneration]\label{prop:genericsimple}
Let $C_0$ be a stable curve with rational components and dual graph $\Gamma$, as in Theorem~\ref{thm:B}. The $f\in H_1(\Gamma,\R)$ for which $\omega_f$ has a multiple zero lie in a proper real algebraic subset. Hence, for $f$ outside this subset and the hyperplanes $f_e=0$, Theorems~\ref{thm:A} and~\ref{thm:B} apply to every plumbing of $C_0$: for $t$ large $\Psi_{\tau(C_s),b}$ is defined, and its zero divisor converges on compact sets to that of $z^gF_{\Gamma,f}$.
\end{proposition}
\begin{proof}
On a component $C_v$ of valence $d$ the differentials $\omega_{f,v}$, $f\in H_1(\Gamma,\C)$, form a linear system of sections of $\omega_{\P^1}(N_v)\cong\mathcal O(d-2)$. It has no base point outside $N_v$: since $\Gamma$ is bridgeless and has no loops, each edge $e$ at $v$ lies on a simple cycle, which passes through exactly one other edge $e'$ at $v$, and its differential on $C_v$ has residues $\pm1$ at the two nodes and no others, so as a section of $\omega_{\P^1}(N_v)$ it vanishes only at the remaining nodes. By Bertini's theorem the general member has no multiple zero outside $N_v$, and it vanishes at a node $e$ only if $f_e=0$. The exceptional $f$ form a proper algebraic subset of $H_1(\Gamma,\C)$, and the real points are Zariski dense.
\end{proof}

\subsection{Components of positive genus}\label{subsec:partial}
In Theorem~\ref{thm:B} all components are rational. We now let the components have positive genus. Then the determinant splits in the limit into the graph factor of Lemma~\ref{lem:residue} and the interpolation determinants of the components.

\medskip\noindent\textbf{Setting.} Let $\Gamma=(V,E)$ be a connected graph without loops, with first Betti number $b_1\ge1$, $\ell\in(0,\infty)^E$, and $f\in H_1(\Gamma,\R)$ with $f_e\ne0$ for every $e$; $h_e$ and $\mathcal B_\Gamma$ are as in Lemma~\ref{lem:residue}, whose proof does not use the degrees of the vertices. Let $C_0$ be the stable curve whose components $C_v$ are smooth of genus $h_v\ge1$, glued along $\Gamma$ at points $x_e^\pm$ as in Section~\ref{sec:degen}; its genus is $g=b_1+\sum_vh_v$. For each $v$ fix $\kappa_v\in H^1(C_v,\R)\setminus0$, let $\omega_v=\Omega_{C_v,\kappa_v}$ be the holomorphic differential of Section~\ref{sec:interp}, and fix on $C_v$ a symplectic system of cycles $a_{v,i},b_{v,i}$ in the thick part. We assume:
\begin{enumerate}
\item[(P1)] the zeros $D_v$ of $\omega_v$ are simple and lie in the thick part, so $\omega_v(x)\ne0$ at the nodes $x$ of $C_v$;
\item[(P2)] \textup{(}vertex phases\textup{)} there are paths in $C_v$, disjoint from the cycles $a_{v,i},b_{v,i}$, from one node of $C_v$ to each other node, along which $\Ree\int\omega_v=0$;
\item[(P3)] $K\subset\C$ is a compact set on which the bundles $L_{C_v,z}$ of Section~\ref{sec:interp} are holomorphically non-trivial for every $v$.
\end{enumerate}
Take the plumbing family of Section~\ref{sec:degen} with $|s_e|=e^{-t\ell_e}$, the cycles $A_k$ in the span of the $\sigma_e$, and cycles $B_j$ along the cycles $c_j$ of $\Gamma$ which run through the collars and, inside the components, along the paths of (P2). Together with the $a_{v,i},b_{v,i}$ they form a symplectic basis. Let $\kappa_s$ be the class on $C_s$ with $\kappa_s=\kappa_v$ on the $a_{v,i},b_{v,i}$, $\kappa_s(A_k)=0$ and $\kappa_s(B_j)=-Q_\Gamma(c_j,f)$; it is invariant under the monodromy of the family. Condition (P3) excludes $z=0$. For $h_v=1$ the map $E$ of $(C_v,\kappa_v)$ is between zero spaces, its matrix $B_v$ below is empty, and we put $\Delta_{C_v,\kappa_v}=1$. Figure~\ref{fig:partial} shows these cycles.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[>=Stealth,scale=1]
\draw[thick] (-3,0) ellipse (1.5 and 1.15);
\draw[thick] (3,0) ellipse (1.5 and 1.15);
\draw[thick] (-3.55,0.05) arc[start angle=200,end angle=340,radius=0.55];
\draw[thick] (-3.42,-0.08) arc[start angle=150,end angle=30,radius=0.38];
\draw[thick] (2.45,0.05) arc[start angle=200,end angle=340,radius=0.55];
\draw[thick] (2.58,-0.08) arc[start angle=150,end angle=30,radius=0.38];
\draw[green!50!black] (-3,-0.02) ellipse (0.78 and 0.42); \node[green!50!black,font=\scriptsize] at (-3,-0.62) {$a_{v,1}$};
\draw[green!50!black] (3,-0.02) ellipse (0.78 and 0.42); \node[green!50!black,font=\scriptsize] at (3,-0.62) {$a_{v',1}$};
\node at (-3,0.85) {$C_v$}; \node at (3,0.85) {$C_{v'}$};
\foreach \y/\e in {0.7/e_1,0/e_2,-0.7/e_3}{
 \draw[thick] (-1.62,\y+0.1) .. controls (-0.5,\y+0.04) and (0.5,\y+0.04) .. (1.62,\y+0.1);
 \draw[thick] (-1.62,\y-0.1) .. controls (-0.5,\y-0.04) and (0.5,\y-0.04) .. (1.62,\y-0.1);
}
\node[font=\scriptsize] at (0,0.92) {$e_1$};
\node[font=\scriptsize] at (0,-0.92) {$e_3$};
\node[font=\scriptsize] at (-0.33,0.2) {$e_2$};
\draw[blue,dashed] (0,0.7) ellipse (0.07 and 0.16);
\draw[blue,dashed] (0,0) ellipse (0.07 and 0.16);
\node[blue,font=\scriptsize] at (0.33,0.2) {$\sigma_{e_2}$};
\draw[red,thick,densely dotted] (-1.3,0.7) -- (1.3,0.7) .. controls (2.1,0.65) and (2.1,0.05) .. (1.3,0) -- (-1.3,0) .. controls (-2.1,0.05) and (-2.1,0.65) .. (-1.3,0.7);
\node[red,font=\scriptsize] at (-2.15,0.35) {$B_j$};
\end{tikzpicture}
\caption{A partial degeneration with two components of genus one and three edges, near $s=0$. The cycles $\sigma_e$ around the collars span the cycles $A_k$, on which $\kappa_s$ vanishes. A cycle $B_j$ runs through the collars and, inside the components, along the paths of \textup{(P2)}. The cycles $a_{v,i},b_{v,i}$ of the components (only $a_{v,1}$ is drawn) carry the classes $\kappa_v$, whose $a$-periods need not vanish.}\label{fig:partial}
\end{figure}

\begin{theorem}[partial degenerations]\label{thm:partial}
Under \textup{(P1)--(P3)}, for $t$ large and in bases depending continuously on $s$ and holomorphically on $z$,
\[
\Delta_{C_s,\kappa_s}(z)\longrightarrow u(z)\,\det\mathcal B_\Gamma(z)\prod_{v\in V}\Delta_{C_v,\kappa_v}(z)
\]
uniformly on $K$ and in the arguments of $s$, with $u$ holomorphic and nowhere zero on $K$. By Lemma~\ref{lem:residue}, $\det\mathcal B_\Gamma(z)$ is a unit times $z^{b_1}F_{\Gamma,f}(z)$.
\end{theorem}

\begin{corollary}\label{cor:partialdivisor}
If no $\Delta_{C_v,\kappa_v}$ vanishes identically, then on the interior of $K$ the zero divisor of $\Delta_{C_s,\kappa_s}$ converges, as $t\to\infty$ and uniformly in the arguments of $s$, to the sum of the zero divisor of $F_{\Gamma,f}$ and the divisors $Z(C_v,\kappa_v)$. In particular, at a zero of the limit of total multiplicity $k$, exactly $k$ zeros of $\Delta_{C_s,\kappa_s}$, counted with multiplicity, converge to it.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:partial} and Hurwitz's theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:partial}]
\emph{Step 1: the differential $\Omega_s$.} As in Lemma~\ref{lem:periods}(a), the normalized differentials for the basis above form a frame of $\pi_*\omega_{\mathcal X/\Delta}$ near $s=0$. On $C_0$ the component differentials $\omega^0_{v,i}$ are the normalized differentials of $C_v$, extended by $0$, and the graph differentials $\omega^0_k$ have residues $(c_k)_e/2\pi i$ at $x_e^+$ and zero $a_{v,i}$-periods. The period matrix has the blocks $\tau_c(s)$ and $\tau_m(s)$ for the component cycles and the mixed periods, which are continuous at $s=0$, and the graph block $\tau_g=\frac1{2\pi i}\sum_e(c_j)_e(c_k)_e\log s_e+O(1)$ (proof of Lemma~\ref{lem:periods}(b)). Write $\Omega_s=\sum\nu_{v,i}\omega_{v,i}+\sum\nu_k\omega_k$, and let $a$ be the vector of the $A$-values of $\kappa_s$ and $b$ the vector of minus its $B$-values. The conditions $\Ree\nu=a$ and $\Ree(\tau\nu)=-b$ give
\[
\nu=a+iY^{-1}(b+Xa).
\]
The vector $a$ vanishes on the $A_k$, and its component part $(\kappa_v(a_{v,i}))$ is fixed. The component and mixed blocks of $\tau$ are bounded, the graph block of $Y$ is $\frac t{2\pi}Q+O(1)$ and that of $X$ is bounded, so $b+Xa$ is real and bounded. A Schur complement gives $\nu_{v,i}\to\nu^0_{v,i}$, the coefficients of $\omega_v$, and $t\nu_k=O(1)$. Since $a_k=0$, the graph coefficients $\nu_k=i\bigl(Y^{-1}(b+Xa)\bigr)_k$ are imaginary. So the residue $\rho_e=\frac1{2\pi i}\sum_k(c_k)_e\nu_k$ of $\Omega_s$ at the collar of $e$ is real, and $t\rho\in H_1(\Gamma,\R)$ is bounded. Integrate $\Ree\Omega_s$ along $B_j$. A crossing of the collar of $e$ contributes $\Ree(\rho_e\log s_e)=-\ell_et\rho_e$, plus the parts of $\Ree\int\omega_{p_e}$ and $\Ree\int\omega_{q_e}$ between the thick parts and the node, up to $o(1)$; the thick parts contribute $\Ree\int\omega_v$ up to $o(1)$. Together with the collar parts these are the integrals along the paths of (P2), which vanish. So $Q_\Gamma(c_j,t\rho)=Q_\Gamma(c_j,f)+o(1)$ for all $j$, and $t\rho_e\to f_e$. Put $\Omega_{v,s}=\sum_i\nu_{v,i}\omega_{v,i}$ and $\Omega_{g,s}=\sum_k\nu_k\omega_k$. Then $\Omega_{v,s}\to\omega_v$ on $C_v$ and $\Omega_{v,s}\to0$ on the other thick parts, $\Omega_{v,s}$ has zero residues at all collars, and $t\Omega_{g,s}$ converges to the stable differential with residues $f_e$ at $x_e^+$ and zero $a_{v,i}$-periods.

\emph{Step 2: the zeros.} On the thick parts $\Omega_s\to\omega_v$, so by (P1) and Hurwitz's theorem $\Omega_s$ has simple zeros converging to $D_v$. On the collar of $e$ write $\Omega_s=\varphi\,d\xi/\xi$ and split the Laurent series, $\varphi=\rho_e+\xi a(\xi)+(s_e/\xi)\,b(s_e/\xi)$, with $a$ and $b$ bounded and converging, as $s\to0$, to the coefficients of $\omega_{p_e}$ in $d\xi$ and of $-\omega_{q_e}$ in $d\zeta$ at the node. Since $\rho_e\asymp1/t$ and $a(0),b(0)\ne0$ by (P1), Rouch\'e's theorem gives exactly one zero $\xi_e^+=-\rho_e/a(0)\,(1+o(1))$ with $|\xi|\le\varepsilon$ on the side of $p_e$, and exactly one zero on the side of $q_e$. In the middle, where $|\xi|$ and $|\zeta|$ are of order $|s_e|^{1/2}$, the term $\rho_e$ dominates. This gives $2|E|+\sum_v(2h_v-2)=2g-2$ zeros, which are all of them.

\emph{Step 3: the twisted bundle.} Define $\mathcal L$ on $\mathcal X\times K$ as in Step~2 of the proof of Theorem~\ref{thm:B}, with $L_{C_v,z}$ in place of the trivial bundle on the thick parts. Near the nodes use the flat frames of $L_{C_v,z}$ obtained by transport along the paths of (P2), and on the collars a frame which is flat for $\eta_s$. The transition is $1$ on the side of $p_e$ and $h_e^{-1}$ on the side of $q_e$. By (P2) transport along the paths changes no phase, so $\mathcal L|_{C_s}$ has the holonomies of $L_z$: those of $\kappa_v$ on the cycles of $C_v$, $1$ along the $\sigma_e$, and $e^{izb_j}$ along $B_j$, since the increment of $\Ree\Omega_s$ across the collar of $e$ is $\Ree(\rho_e\log s_e)$ plus the parts of $\Ree\int\omega_{p_e}$ and $\Ree\int\omega_{q_e}$ which the transports of the components already contain, and $\Ree(\rho_e\log s_e)=-\ell_ef_e+O(1/t)$. Hence $\mathcal L|_{C_s}\cong L_z$. On $C_0$, $\mathcal L$ restricts to the bundle $\mathcal L_0$ which is $L_{C_v,z}$ on $C_v$ and is glued at the node $e$ by $h_e$. Since every $L_{C_v,z}$ is non-trivial, $H^0(C_0,\mathcal L_0^{-1})=0$, hence $H^1(C_s,\omega\otimes\mathcal L)=0$ near $s=0$. So $L_z$ is non-trivial on $C_s$, $\Delta_{C_s,\kappa_s}$ is, up to a unit, the determinant of the map $E$ without the point $R$ (Definition~\ref{def:interp}), and $\pi_*(\omega\otimes\mathcal L)$ is locally free of rank $g-1$ with base change.

\emph{Step 4: frames.} On a thick part, $\eta_s-\Ree\omega_v=dG_v$ with $G_v=O(1/t)$, since both have the same periods there and $\Omega_s-\omega_v=O(1/t)$; so frame $1$ of $L_z$ and frame $1$ of $L_{C_v,z}$ differ by the factor $e^{izG_v}$ times a constant $\lambda_v$. Comparing across the collars as in Step~3 of the proof of Theorem~\ref{thm:B}, and propagating along a spanning tree, gives $\lambda_v=1+O(1/t)$. At the zero $\xi^+_e$, whose distance to the node is $O(1/t)$, the factor between frame $1$ and the node frame of $\mathcal L$ is $1+O(\log t/t)$, because $\Ree\int\Omega_s$ from the node frame to $\xi_e^+$ differs from the transport of $L_{C_{p_e},z}$ by $\Ree(\rho_e\log\xi^+_e)+O(1/t)$.

\emph{Step 5: bases and rows.} Choose a root $v_0$. In $H^0(K_{C_s})/\C\Omega_s$ take the basis consisting of the $\omega_k$, of $t\,\Omega_{v,s}$ for $v\ne v_0$, and, for each $v$, of $h_v-1$ combinations of the $\omega_{v,i}$ which together with $\Omega_{v,s}$ span them; this is a basis since $\Omega_s=\sum_v\Omega_{v,s}+\Omega_{g,s}$. In $H^0(K_{C_s}\otimes L_z)$ take a frame which at $s=0$ consists of, for each edge, the section with residue $1$ at $x_e^+$, residue $-h_e^{-1}$ at $x_e^-$ and no other poles, normalized modulo $H^0(K_{C_v}L_{C_v,z})$, and of bases of $H^0(K_{C_v}L_{C_v,z})$. These exist because $H^1(K_{C_v}L_{C_v,z}(N_v))=0$ and $H^1(K_{C_v}L_{C_v,z})=0$, so the residues at the nodes $N_v$ can be prescribed and $h^0(K_{C_v}L_{C_v,z})=h_v-1$. Read the rows at the interior zeros in fixed coordinates of the thick parts, and multiply the row at a collar zero $\xi_*$ by $\xi_*$. By the Laurent splitting of Step~2, for a section $\theta$ in the frames, $\xi_*\theta/d\xi$ at $\xi_*$ equals the residue of $\theta$ at the collar up to $O(1/t)$. For $t\Omega_{v,s}$, whose residue is $0$, it equals $t\xi_*a(\xi_*)\to-f_e$ at $\xi^+_e$ if $v=p_e$, and $+f_e$ at the zero on the side of $q_e$ if $v=q_e$, and it tends to $0$ at the collar zeros of the other components. With the factors of Step~4, all entries converge, uniformly on $K$ and in the arguments of $s$.

\emph{Step 6: the limit matrix.} Order the rows as the $2|E|$ collar rows and then the interior rows, and the columns as the $2|E|=|E|+b_1+(|V|-1)$ \emph{graph columns} ($\omega_k$, $t\Omega_{v,s}$, edge sections) and then the $\sum_v2(h_v-1)$ \emph{internal columns}. The internal columns have no residues, so their collar entries tend to $0$. The limit matrix is
\[
\begin{pmatrix}G&0\\ J&\bigoplus_vB_v\end{pmatrix},
\]
where $B_v$ is the matrix of the map $E$ of $(C_v,\kappa_v)$ without $R$, read in frame $1$, so $\det B_v$ is a unit times $\Delta_{C_v,\kappa_v}$ by (P3). The matrix $G$ is the residue system: if $r_e$ is the residue of the ordinary part, $\psi_v$ the coefficient of $t\Omega_{v,s}$ and $R_e$ the coefficient of the edge section, the two rows of the edge $e$ read $R_e=r_e-f_e\psi_{p_e}$ and $R_e=h_e(r_e-f_e\psi_{q_e})$. Eliminating $R_e$ gives $(h_e-1)r_e=f_e(h_e\psi_{q_e}-\psi_{p_e})$, which is \eqref{eq:residue} with $\psi$ replaced by $-\psi$; and $r$ runs through the cycle space, which is $Br=0$. So $\det G$ is a non-zero constant times $\det\mathcal B_\Gamma$. The determinant of the limit matrix is $\det G\prod_v\det B_v$, and the multiplications of rows and columns by powers of $t$ and by $\xi_*$ are units in $z$.
\end{proof}

\noindent Under (P2) the graph enters only through $h_e$ and $f_e$, as in Theorem~\ref{thm:B}; without it the transports between the nodes of one component multiply the $h_e$ by phases $e^{-iz\Ree\int\omega_v}$, and the residue of $\Omega_s$ is determined by $b$ and the mixed periods, as the proof of Step~1 shows. At points of $K$ where a component factor and the graph factor vanish together, Corollary~\ref{cor:partialdivisor} counts the zeros. When both have a simple zero there, Section~\ref{subsec:resonance} describes how the two zeros split. The motion of simple zeros at order $1/t$ is not treated for components of positive genus.

\section{Trace identities on Gauss fibres and cell models}\label{sec:trace}
This section contains the identities on which the cusp limit of Section~\ref{sec:cusp} rests. It does not use the earlier sections. The first part is classical: on every principally polarized abelian variety with smooth theta divisor, not only on Jacobians, the $g!$ points of a regular Gauss fibre, with the weights $\lambda^{g-1-k}/\det\mathrm{II}$, satisfy one linear relation on each linear system $|k\Theta|$, $k\le g$ (Proposition~\ref{prop:c1}); this relation is the only one for $k=g$, and at $k=g+1$ the weighted sum is a direction-independent invariant $\mathcal T$ \cite[Section~3]{GaussCB}. The second part is tropical: the same identities for periodic triangulations (Theorem~\ref{thm:tropCB}). The third part concerns the models of the theta divisor at a Delaunay cell: the sum over the solutions of the model Gauss system equals the sum computed from a triangulation of the cell (Proposition~\ref{prop:circuitmodel} for cells with one relation, Theorem~\ref{thm:cellmodel} in general), and the corrections cancel between neighbouring cells (Theorem~\ref{thm:cluster}). The case $k=1$ of Theorem~\ref{thm:cellmodel} is used in the proof of Theorem~\ref{thm:troplimit3}; that the classical identities degenerate to the tropical ones at the cusp is shown in Section~\ref{sec:tracelimits}. The case $k=1$ of Proposition~\ref{prop:c1} is the vanishing of the coefficient $c_1$ of \cite[Section~4]{GaussR}.

\begin{proposition}[trace identities for Gauss fibres]\label{prop:c1}
Let $g\ge2$, let $\Theta$ be smooth and let $[v]$ be a regular value of the Gauss map.
\begin{enumerate}
\item[(a)] For $1\le k\le g$ and every holomorphic section $s$ of $\mathcal O(k\Theta)|_\Theta$,
\[
\sum_{\zeta\in\Gamma^{-1}([v])}\frac{\lambda_\zeta^{\,g-1-k}}{\det\mathrm{II}_\zeta}\,s(\zeta)=0,
\]
each summand being independent of the lift of $\zeta$. In particular this holds for the restriction to $\Theta$ of every theta function of order $k$.
\item[(b)] For $k=1$ and $s=\partial_j\theta$ this is
\[
\sum_{\zeta\in\Gamma^{-1}([v])}\frac{\lambda_\zeta^{g-1}}{\det\mathrm{II}_\zeta}=0,
\]
so $c_1(\tau,b)=0$. In particular $\Psi_{\tau,b}$ vanishes to order $\ge3$ at $z=0$ for every principally polarized abelian variety of dimension $3$ with smooth theta divisor.
\item[(c)] (Moments of the second fundamental form.) Let $\mathrm{II}_\zeta(u)=u^{\mathsf T}\nabla^2\theta(\zeta)u$ for $u\in v^\perp$. For $2\le k\le g$ and all $u_1,\dots,u_k\in v^\perp$ with $u_1+\dots+u_k=0$,
\[
\sum_{\zeta\in\Gamma^{-1}([v])}\frac{\lambda_\zeta^{\,g-1-k}}{\det\mathrm{II}_\zeta}\,\prod_{j=1}^k\mathrm{II}_\zeta(u_j)=0 .
\]
For $k=2$ this says $\sum_\zeta\lambda_\zeta^{g-3}\,\mathrm{II}_\zeta\otimes\mathrm{II}_\zeta/\det\mathrm{II}_\zeta=0$ in $\operatorname{Sym}^4(v^\perp)^*$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Since $K_A$ is trivial, $K_\Theta=\mathcal O(\Theta)|_\Theta$. The Gauss map is given by the sections $\partial_1\theta,\dots,\partial_g\theta$ of $\mathcal O(\Theta)|_\Theta$, which have no common zero on the smooth $\Theta$, so $\Gamma^*\mathcal O_{\P^{g-1}}(1)\cong\mathcal O(\Theta)|_\Theta$. Hence $\mathcal O(k\Theta)|_\Theta\cong K_\Theta\otimes\Gamma^*\mathcal O(k-1)$. For smooth $\Theta$ the Gauss map is finite \cite[Proposition~4.4.2]{BL}, hence flat, and the trace of top-degree forms gives, by the projection formula, a map
\[
\Gamma_*\colon H^0\bigl(\Theta,K_\Theta\otimes\Gamma^*\mathcal O(k-1)\bigr)\to H^0\bigl(\P^{g-1},K_{\P^{g-1}}(k-1)\bigr)=H^0\bigl(\P^{g-1},\mathcal O(k-1-g)\bigr)=0
\]
for $k\le g$. Explicitly, choose a linear form $\ell$ with $\ell(v)\ne0$. Then $\alpha_s=s\,\ell(\nabla\theta)^{-(k-1)}\operatorname{Res}_\Theta(dz_1\wedge\dots\wedge dz_g/\theta)$ is a meromorphic $(g-1)$-form on $\Theta$ with poles only on $\Gamma^{-1}\{\ell=0\}$; the factors of automorphy of $s$, of $\ell(\nabla\theta)^{k-1}$ and of the residue cancel. Its trace is a meromorphic form on $\P^{g-1}$ with a pole of order $\le k-1$ along $\{\ell=0\}$ only, that is, $\ell^{-(k-1)}$ times a section of $K_{\P^{g-1}}(k-1)$; so it vanishes. Near the regular value $[v]$, with an affine chart and $\sigma=du_1\wedge\dots\wedge du_{g-1}$, the trace is $\sum_\zeta(\alpha_s/\Gamma^*\sigma)(\zeta)\,\sigma$. At $\zeta$, in the chart $u_i=p_i/p_g$ and coordinates $z_1,\dots,z_{g-1}$ on $\Theta$ (assuming $v_g\ne0$), $\operatorname{Res}_\Theta(dz/\theta)=\pm dz_1\wedge\dots\wedge dz_{g-1}/(\lambda_\zeta v_g)$ and $\Gamma^*\sigma=c(v)\,\lambda_\zeta^{-(g-1)}\det\mathrm{II}_\zeta\,dz_1\wedge\dots\wedge dz_{g-1}$. Here $c(v)\ne0$ depends only on $v$ and on the basis of $v^\perp$ used for $\det\mathrm{II}$, because the differential of $\Gamma$ on $T_\zeta\Theta$ is $\lambda_\zeta^{-1}$ times the second fundamental form. Since $\ell(\nabla\theta(\zeta))=\lambda_\zeta\ell(v)$, we get
\[
0=\pm\frac{1}{v_g\,c(v)\,\ell(v)^{k-1}}\sum_\zeta\frac{\lambda_\zeta^{g-1-k}}{\det\mathrm{II}_\zeta}\,s(\zeta).
\]
Lift-independence: under $\zeta\mapsto\zeta+m+\tau n$, $s$ acquires the $k$-th power of the factor of automorphy of $\theta$, $\lambda_\zeta$ the first power, and $\det\mathrm{II}_\zeta$ the $(g-1)$-st power, and $k+(g-1-k)-(g-1)=0$.

(b) is (a) with $s=\partial_j\theta=\lambda_\zeta v_j$ on the fibre, for $j$ with $v_j\ne0$.

(c) For $\varepsilon\in\C$ the function $s_\varepsilon(z)=\prod_j\theta(z+\varepsilon u_j)$ is a section of $\mathcal O(k\Theta)$, because $\sum_j\varepsilon u_j=0$. At $\zeta\in\Theta$ with $\nabla\theta(\zeta)=\lambda_\zeta v$ and $u\in v^\perp$, we have $\theta(\zeta+\varepsilon u)=\varepsilon\lambda_\zeta\ip vu+\frac{\varepsilon^2}2\mathrm{II}_\zeta(u)+O(\varepsilon^3)=\frac{\varepsilon^2}2\mathrm{II}_\zeta(u)+O(\varepsilon^3)$. So the identity of (a) for $s_\varepsilon$, which holds for every $\varepsilon$, has $2^{-k}\varepsilon^{2k}$ times the stated sum as its lowest-order term.
\end{proof}

\noindent The holomorphic part $\frac12\sum_\zeta w_\zeta e^{\mathsf T}\nabla^2\theta(\zeta)e$ of $c_2$ is a first moment, with $k=1$ and a vector $e\notin v^\perp$, and it is not constrained by~(c).

\noindent For even $g$ the identity~(b) is also immediate from $\zeta\mapsto-\zeta$; for odd $g$ it is not. The argument is an instance of the trace (global residue) principle, in the form of the Euler--Jacobi type identity $\sum1/\mathrm{Hess}=0$ over the critical points of a linear function on a hypersurface \cite[Chapter~5]{GrH}; we do not claim that the identities~(a) are new. For Jacobians it also follows from \cite[Theorem~4.1]{GaussR}. The higher coefficients ($c_2$ for $g=4$, $c_3$ for $g=5$) are not traces of holomorphic forms in this way, and they are where the Jacobian condition enters.

\noindent\emph{Exterior-power identities.} A second family of identities holds under the same hypotheses and does not involve sections of $\mathcal O(k\Theta)$: for $0\le m\le g-2$,
\[
\sum_{\zeta\in\Gamma^{-1}([v])}\frac{\lambda_\zeta^{\,g-1-m}}{\det\mathrm{II}_\zeta}\,\wedge^m\mathrm{II}_\zeta=0\qquad\text{in }\wedge^m(v^\perp)^*\otimes\wedge^m(v^\perp)^* .
\]
For $m=0$ this is (b); for $m=1$ it reads $\sum_\zeta\lambda_\zeta^{g-2}\,\mathrm{II}_\zeta/\det\mathrm{II}_\zeta=0$. For the proof let $\zeta_j(v')$ be the local branches of $\Gamma^{-1}$ near $[v]$, lifted to $\C^g$. Differentiating $\nabla\theta(\zeta_j)=\lambda_jv'$ gives $d\zeta_j\in v^\perp$ and $\mathrm{II}_j\,d\zeta_j=\lambda_j\,dv'|_{v^\perp}$. For $k\ge1$ and a translation-invariant holomorphic $k$-form $\alpha$ on $A$, the trace of $\alpha|_\Theta$ under the finite map $\Gamma$ is a holomorphic $k$-form on $\P^{g-1}$, hence zero; so $\sum_j\wedge^k(d\zeta_j)=\sum_j\lambda_j^k\wedge^k(\mathrm{II}_j^{-1})=0$. The $k\times k$ minors of $\mathrm{II}^{-1}$ are the complementary minors of $\mathrm{II}$ divided by $\det\mathrm{II}$, which gives the statement with $m=g-1-k$. In terms of the support functions $h_j(v')=\langle v',\zeta_j(v')\rangle$ of the branches, whose Hessians are the $d\zeta_j$, these are sheet-wise versions of Minkowski's relations for the curvature measures of a convex body: both come from the closedness of the forms $\wedge^k(d\zeta)$. They hold on every principally polarized abelian variety with smooth theta divisor. On Jacobians more is true, because $\Theta$ is a Minkowski sum of curves (\cite[Theorem~7.1]{GaussZ} and the remark on Minkowski sums in \cite[Section~15.1]{GaussZ}).

\noindent The identities of Proposition~\ref{prop:c1}(a) are sharp, and for $k=g+1$ the weighted sum is a non-zero invariant whose tropical counterpart is the first non-vanishing term of the tropical trace below; both facts are proved in \cite{GaussCB}.

\medskip\noindent\textbf{The tropical trace identities.} We now show what Proposition~\ref{prop:c1}(a) becomes at a simplicial cusp, and prove the limit identities directly, in greater generality.

\emph{Notation.} For an affinely independent set $S=\{m_0,\dots,m_g\}\subset\R^g$ and $f\in\C^g$, let $x^S(f)$ be the solution of $\sum_ix_i=0$, $\sum_ix_im_i=f$. Thus $x^S_i(f)=\ip{\nabla\lambda^S_i}f$ with $\lambda^S_i$ the barycentric coordinates. Let $N_S=g!\vol(\operatorname{conv}S)$. For $u\in\C^g$ put
\[
\varphi_S(u;f)=\sum_{i=0}^gx^S_i(f)\,e^{i\ip{m_i}u},\qquad\Phi_S(u_1,\dots,u_k;f)=\frac{\prod_{j=1}^k\varphi_S(u_j;f)}{N_S\prod_{i=0}^gx^S_i(f)},
\]
and for a triangulation $T$ put $\Phi_T=\sum_{S\in T}\Phi_S$. A \emph{periodic triangulation} is a triangulation of $\R^g$ by simplices, with arbitrary real vertices, that is invariant under translation by a lattice $\Lambda$. The Delaunay subdivision of a generic $Q$ with $g\le4$ is a periodic unimodular triangulation for $\Lambda=\Z^g$; then $N_S=1$ for all $S$.

\begin{lemma}[the second fundamental form as a Gram determinant]\label{lem:CB}
Let $m_0,\dots,m_n\in\R^g$ affinely span $\R^g$, let $x\in\C^{n+1}$ with $\sum_ix_i=0$ and $f=\sum_ix_im_i\ne0$, and let $M$ be the $(n+1)\times(g+1)$ matrix with rows $(1,m_i)$. Then, in an orthonormal basis of $f^\perp$,
\[
\det\Bigl(\sum_ix_im_im_i^{\mathsf T}\Bigr)\Big|_{f^\perp}=-\frac1{|f|^2}\sum_{|S|=g+1}\det(M_S)^2\prod_{i\in S}x_i .
\]
Here $S$ runs over the $(g+1)$-element subsets, and $|\det M_S|=N_S$ for affinely independent $S$.
\end{lemma}

\begin{proof}
For a symmetric $A$, $\det(A|_{f^\perp})=-|f|^{-2}\det\begin{pmatrix}0&f^{\mathsf T}\\f&A\end{pmatrix}$. With $A=\sum x_im_im_i^{\mathsf T}$, $\sum x_i=0$ and $\sum x_im_i=f$, the bordered matrix is $M^{\mathsf T}\operatorname{diag}(x)M$. Its determinant is given by the Cauchy--Binet formula.
\end{proof}

\noindent For a simplex $S$ this is $\det\bigl(\sum_ix_im_im_i^{\mathsf T}\bigr)|_{f^\perp}=-N_S^2\prod_ix_i/|f|^2$.

\begin{theorem}[tropical trace identities]\label{thm:tropCB}
Let $T$ be a periodic triangulation of $\R^g$ with lattice $\Lambda$, let $k\ge0$, and let $u_1,\dots,u_k\in\C^g$ with $u_1+\dots+u_k=0$. Each $\Phi_S$ depends only on the class of $S$ modulo $\Lambda$, and
\[
R_T(u;f)=\sum_{S\in T/\Lambda}\Phi_S(u;f)
\]
is a polynomial in $f$, homogeneous of degree $k-g-1$ \textup{(}the zero polynomial allowed\textup{)}, except for $(g,k)=(1,0)$. Thus $R_T(u;f)=0$ for $1\le k\le g$, and also for $k=0$ if $g\ge2$; for $k=g+1$, $R_T(u;f)$ does not depend on $f$.
\end{theorem}

\begin{proof}
Replacing $S$ by $S+n$, $n\in\Lambda$, multiplies $\varphi_S(u_j)$ by $e^{i\ip n{u_j}}$, hence the numerator by $e^{i\ip n{\sum u_j}}=1$, and does not change $x^S$ or $N_S$.

\emph{Dimension one.} The interval $[a,a+l]$ has $x=(-f/l,f/l)$ and $N=l$. For period length $L$ the order-zero sum is $\sum_{[a,a+l]}(-l/f^2)=-L/f^2$; this is the exception $(g,k)=(1,0)$. For $k=1$ we have $u_1=0$ and the numerator vanishes. For $k\ge2$ each term is proportional to $f^{k-2}$, and in particular
\[
R_T(\varepsilon u,-\varepsilon u;f)=-\sum_{[a,a+l]\bmod\Lambda}\frac{4\sin^2(\varepsilon lu/2)}{l}.
\]

Now suppose $g\ge2$. The $\Phi_S$ are rational in $f$, homogeneous of degree $k-g-1$. Their poles lie on the hyperplanes $\{\ip{\nabla\lambda^S_i}f=0\}$, and the pole of $\Phi_S$ along such a hyperplane is simple, since the facet normals of a simplex are pairwise non-parallel in dimension $g\ge2$.

\emph{The residue along one hyperplane.} Let $F=S\setminus\{m\}$ be a facet of $S$, let $\nu$ be the unit normal of $\operatorname{aff}F$ pointing towards $m$, and let $d$ be the distance of $m$ from $\operatorname{aff}F$. Then $\nabla\lambda^S_m=\nu/d$, and the pole along $H=\{\ip\nu f=0\}$ comes from $x^S_m=\ip\nu f/d$. For $f\in H$ the other coordinates satisfy $\sum_{l\in F}x_l=0$ and $\sum_{l\in F}x_lm_l=f$, so they are the barycentric data $x^F(f)$ of $F$ inside $\operatorname{aff}F$. Since $\vol(S)=d\vol_{g-1}(F)/g$, we have $N_S=d\,N_F$ with $N_F=(g-1)!\vol_{g-1}(F)$. Near $H$, $\prod_ix^S_i=(\ip\nu f/d)\prod_{l\in F}x^F_l+O(\ip\nu f^2)$ and $\varphi_S=\varphi_F+O(\ip\nu f)$, so the polar part of $\Phi_S$ along $H$ is
\begin{equation}\label{eq:resPhi}
\frac{\prod_j\varphi_F(u_j;f)}{d\,N_F\prod_{l\in F}x^F_l(f)}\cdot\frac{d}{\ip\nu f}=\frac{\Phi_F(u;f)}{\ip\nu f}\qquad(f\in H).
\end{equation}
This depends only on $F$ and on the orientation $\nu$.

\emph{Cancellation.} The facet $F$ lies in exactly one other simplex $S'=F\cup\{m'\}$ of $T$, on the other side of $\operatorname{aff}F$. For $S'$ the normal is $-\nu$, so its residue along $H$ is the negative of that of $S$. Moreover $S'$ is not a translate of $S$, and no simplex has two facets in the same class modulo $\Lambda$, since the facets of a simplex are pairwise non-parallel. So the summands with a pole along $H$ cancel in pairs, one pair for each class of facets parallel to $H$.

Thus $R_T(u;\cdot)$ is a rational function whose denominator is a product of linear forms and which is regular at the generic points of their zero sets. So it is a polynomial, and a homogeneous polynomial of negative degree vanishes.
\end{proof}

\noindent\emph{Tropical moments.} Expanding $\varphi_S(\varepsilon u;f)=i\varepsilon\ip fu-\frac{\varepsilon^2}2u^{\mathsf T}M_Su+O(\varepsilon^3)$ with $M_S=\sum_ix^S_im_im_i^{\mathsf T}$, Theorem~\ref{thm:tropCB} gives, for $u_j\in f^\perp$ with $\sum u_j=0$ and $2\le k\le g$,
\[
\sum_{S\in T/\Lambda}\frac{1}{N_S\prod_ix^S_i}\prod_{j=1}^k\mathrm{II}_S(u_j)=0,\qquad\mathrm{II}_S=M_S|_{f^\perp}.
\]
By Lemma~\ref{lem:CB} this is $\sum_SN_S\prod_j\mathrm{II}_S(u_j)/\det\mathrm{II}_S=0$. It is the cusp limit of Proposition~\ref{prop:c1}(c) at simplicial cusps \textup{(}Proposition~\ref{prop:tropCBlimit}\textup{)}.

\noindent The mechanism is the one behind Brion's identities for the Voronoi cell: a sum of rational functions of negative degree whose poles cancel in pairs across walls. There the variable is $\xi=zQf$ and the walls are those of the normal fan of $\operatorname{Vor}(\Z^g,Q)$. Here the variable is $f$ and the walls are the facet directions of $T$. For $g=1$, $k=2$ and $T=\{[n,n+1]\}$ one has $x=(-f,f)$ and $R_T=-4\sin^2(u_1/2)$.

The proof is local, so it also gives a statement for a single polytope. There the condition $\sum u_j=0$ is not needed.

\begin{proposition}[local form; circuits]\label{prop:tropCBlocal}
\textup{(a)} Let $P\subset\R^g$ be a $g$-dimensional polytope and let $T,T'$ be triangulations of $P$, with arbitrary vertices, that induce the same subdivision of $\partial P$. Then $\Phi_T=\Phi_{T'}$ for $k\le g$ and all $u_1,\dots,u_k\in\C^g$.

\textup{(b)} Let $D$ be a polytope with $g+2$ vertices and one affine relation $\sum c_im_i=0$, $\sum c_i=0$, and let $s=\#\{i:c_i\ne0\}$. Then the two triangulations $T_\pm=\{D\setminus\{m_i\}:\pm c_i>0\}$ satisfy $\Phi_{T_+}=\Phi_{T_-}$ for $k\le s-2$. In particular, if all $c_i\ne0$ then $\Phi_{T_+}=\Phi_{T_-}$ for $k\le g$.
\end{proposition}

\begin{proof}
(a) In $\Phi_T-\Phi_{T'}$ the residues along hyperplanes of interior facets cancel as in the proof of Theorem~\ref{thm:tropCB}. By \eqref{eq:resPhi}, the polar parts along a hyperplane of boundary facets are given by the sums of $\Phi_F$ over the boundary facets in that hyperplane, and these agree for $T$ and $T'$. So the difference is a polynomial of degree $k-g-1<0$, hence zero.

(b) The vertices with $c_i\ne0$ span a face $G$ of $D$ of dimension $s-2$, and $T_\pm$ induce on $G$ its two triangulations. Every proper face of $G$ omits a vertex of the support, so it is a simplex. We argue by induction on the dimension of a face $E\supseteq G$ of $D$ that $T_+$ and $T_-$ induce subdivisions of $E$ with the same $\Phi$ for $k\le s-2$. For $E=G$, (a) applies in $\operatorname{aff}G$, of dimension $s-2\ge k$, because the induced subdivisions of $\partial G$ are the same. For $E\supsetneq G$, a facet of $E$ not containing $G$ misses a vertex of the support, so it is a simplex and is not subdivided; on the facets of $E$ containing $G$, $\Phi$ agrees by induction. The argument of~(a) then applies in $\operatorname{aff}E$, with degree $k-\dim E-1<0$.
\end{proof}

\noindent The bound in~(b) is sharp in examples. For the square pyramid $\{0,e_1,e_2,e_1+e_2,e_3\}$ ($g=3$, $s=4$) the two triangulations give the same $\Phi$ for $k\le2$ and different values for $k=3$. For a full circuit with $g=4$ they agree for $k\le4$. In~(a), adding an interior vertex (a stellar subdivision of a simplex) does not change $\Phi$ for $k\le g$, but does for $k=g+1$.

\medskip\noindent\textbf{Model sums.} Let $D=\{m_i\}$ be a finite set of lattice points which affinely spans $\R^g$, with non-zero coefficients $\alpha_i$, and let $f$ be a direction. Put $X_i(y)=\alpha_ie^{2\pi i\ip{m_i}y}$ and $F_\alpha=\sum_iX_i$. The \emph{model Gauss system} of $D$ is the Gauss system $F_\alpha=0$, $\nabla F_\alpha\parallel f$ of the hypersurface $\{F_\alpha=0\}$ in the torus $\C^g/\Z^g$, that is, $\sum_iX_i=0$, $\sum_iX_im_i=\mu_yf$. In Section~\ref{sec:cusp} it is the leading part of the Gauss system of $\theta$ near a Delaunay cell $D$, with the coefficients $\alpha$ of the localization. The \emph{model sum} is
\[
M_D(\alpha;u;f)=\sum_{y}\frac{\mu_y^{\,g-1-k}\prod_{j=1}^k\sum_iX_i(y)e^{i\ip{m_i}{u_j}}}{\det\bigl(\sum_iX_i(y)m_im_i^{\mathsf T}\bigr)|_{f^\perp}},
\]
the sum running over the solutions $y\in\C^g/\Z^g$ of the model Gauss system, and the determinant being taken in an orthonormal basis. Up to a common normalization this is the contribution of the Gauss points near $D$ to the identity of Proposition~\ref{prop:c1}(a). For a simplex $S$ the solutions have $X=\mu\,x^S(f)$, there are $N_S$ of them, and they give equal terms; by Lemma~\ref{lem:CB} the model sum is $M_S=-|f|^2\Phi_S$, which is where the factor $N_S$ in $\Phi_S$ comes from. We first treat cells with one relation.

\begin{proposition}[model sums of circuits]\label{prop:circuitmodel}
Let $D$ be a lattice polytope with vertices $m_0,\dots,m_{g+1}$ that affinely generate $\Z^g$, and one affine relation $\sum c_im_i=0$, $\sum c_i=0$, with $c$ primitive. Let $s=\#\{i:c_i\ne0\}$ and $A=\prod\alpha_i^{c_i}$. Let $f$ be generic, and let $A\ne A_\infty=\prod_{c_i\ne0}c_i^{c_i}$ be such that the model system has simple solutions. Then
\[
M_D(\alpha;u;f)=-|f|^2\,\Phi_{T_-}(u;f)=-|f|^2\,\Phi_{T_+}(u;f)\qquad\text{for }k\le s-2 .
\]
In particular $M_D$ does not depend on the phases in this range. For $k\ge s-1$ the difference is $|f|^2$ times the residue at $t=\infty$ of the form $\omega$ below, and in general it depends on $A$.
\end{proposition}

\begin{proof}
\emph{Reduction to $\P^1$.} The solutions of $\sum X_i=0$, $\sum X_im_i=\mu f$ form the plane $X=\mu\,x(t)$, $x(t)=x^0+tc$, where $x^0$ is a fixed solution of $\sum x_i(1,m_i)=(0,f)$. Such an $X$ comes from a $y$, unique modulo $\Z^g$ because the $m_i$ affinely generate $\Z^g$, if and only if $L(t):=\prod_ix_i(t)^{c_i}=A$. The summand of $M_D$ is homogeneous of degree $0$ in $X$, so it is a function of $t$:
\[
\frac{\prod_j\psi_j(t)}{\det\bigl(\sum_ix_i(t)m_im_i^{\mathsf T}\bigr)|_{f^\perp}},\qquad\psi_j(t)=\sum_ix_i(t)e^{i\ip{m_i}{u_j}} .
\]

\emph{The determinant.} The $(g+1)$-subsets $S$ with $\det M_S\ne0$ are the $S_l=D\setminus\{m_l\}$ with $c_l\ne0$. By Cramer's rule, $(\det M_{S_l})_l$ is proportional to $c$, and since $c$ is primitive and the $(1,m_i)$ generate $\Z^{g+1}$, $\det M_{S_l}=\pm c_l$. By Lemma~\ref{lem:CB},
\[
\det\Bigl(\sum_ix_i(t)m_im_i^{\mathsf T}\Bigr)\Big|_{f^\perp}=-\frac1{|f|^2}\prod_ix_i(t)\sum_l\frac{c_l^2}{x_l(t)}=-\frac1{|f|^2}\prod_ix_i(t)\,\frac{L'(t)}{L(t)} .
\]

\emph{Residues.} Put $G(t)=\prod_j\psi_j(t)/\prod_ix_i(t)$ and $\omega=G(t)\,\frac{L(t)}{L(t)-A}\,dt$. At a simple root $t_r$ of $L=A$, $\operatorname{Res}_{t_r}\omega=G(t_r)L(t_r)/L'(t_r)$, so
\[
M_D=-|f|^2\sum_r\operatorname{Res}_{t_r}\omega .
\]
The other possible poles of $\omega$ are the zeros $t_l=-x^0_l/c_l$ of the $x_l$ with $c_l\ne0$, and $t=\infty$. The $x_l$ with $c_l=0$ are non-zero constants for generic $f$.
\begin{itemize}
\item At $t_l$ with $c_l>0$, $L$ vanishes to order $c_l$ and $G$ has a simple pole, so $\omega$ is regular.
\item At $t_l$ with $c_l<0$, $L$ has a pole and $L/(L-A)=1+O((t-t_l)^{|c_l|})$, so $\operatorname{Res}_{t_l}\omega=\operatorname{Res}_{t_l}G\,dt$. At $t=t_l$, $x(t_l)$ has $l$-th coordinate $0$, so its other coordinates are $x^{S_l}(f)$, and $\psi_j(t_l)=\varphi_{S_l}(u_j;f)$. Hence
\[
\operatorname{Res}_{t_l}G\,dt=\frac{\prod_j\varphi_{S_l}(u_j)}{c_l\prod_{i\in S_l}x^{S_l}_i}=-\frac{\prod_j\varphi_{S_l}(u_j)}{N_{S_l}\prod_{i\in S_l}x^{S_l}_i}=-\Phi_{S_l},
\]
since $N_{S_l}=|\det M_{S_l}|=|c_l|$.
\item At $t=\infty$, $L(t)\to\prod_{c_l\ne0}c_l^{c_l}=A_\infty\ne A$, because $\sum c_l=0$. The numerator of $G$ has degree at most $k$ and the denominator degree $s$, so $\omega=O(t^{k-s})\,dt$, and the residue at $\infty$ vanishes for $k\le s-2$.
\end{itemize}
By the residue theorem on $\P^1$, $\sum_r\operatorname{Res}_{t_r}\omega=\sum_{c_l<0}\Phi_{S_l}=\Phi_{T_-}$ for $k\le s-2$, so $M_D=-|f|^2\Phi_{T_-}$. Replacing $c$ by $-c$ (and $A$ by $A^{-1}$) gives $T_+$, in accordance with Proposition~\ref{prop:tropCBlocal}(b).
\end{proof}

\noindent The threshold $s-2$ is where the point $t=\infty$, that is $\mu=0$, the singular point of the model hypersurface, starts to contribute. The condition $A\ne A_\infty$, which reappears in Theorem~\ref{thm:troplimit2}, is exactly what keeps $\omega$ regular there.

For circuits whose support is not all of $D$, the corrections $\operatorname{Res}_\infty\omega_D$ do not vanish individually, but they cancel around the support.

\begin{proposition}[cancellation around a support face]\label{prop:starcancel}
Let $G$ be a lattice polytope of dimension $s-2$ with $s$ vertices and one relation $c$, $c_i=\pm1$. Let $D_1,\dots,D_r$ be the cells containing $G$ in a polyhedral subdivision of a neighbourhood of the relative interior of $G$. Assume that each $D_a=G\cup V_a$ has $g+2$ vertices, $c$ as its only relation, and vertices that affinely generate $\Z^g$, and that both triangulations of each $D_a$ are unimodular. Give the vertices of $G$ the same phases in all $D_a$, so that $A=\prod_{i\in G}\alpha_i^{c_i}$ is common to all of them. Then
\[
\sum_{a=1}^r\operatorname{Res}_{t=\infty}\omega_{D_a}=0\qquad\text{for all }k\le g\text{ and all }u_1,\dots,u_k .
\]
Hence $\sum_aM_{D_a}=-|f|^2\sum_a\Phi_{T_-(D_a)}$ for $k\le g$, where the $T_-(D_a)$ induce the same triangulation of $G$.
\end{proposition}

\begin{proof}
\emph{The residue at infinity.} Write $x(t)=x^0+tc$ for the cell $D=G\cup V$, and $t=1/\varepsilon$. For $i\in V$, $x_i(t)=x^0_i$ is constant, and for $i\in G$, $x_i=t(c_i+\varepsilon x^0_i)$. Then $\psi_j=t(\gamma_j+\varepsilon\beta_j)$ with
\[
\gamma_j=\sum_{i\in G}c_ie^{i\ip{m_i}{u_j}},\qquad\beta_j=\sum_{i\in D}x^0_ie^{i\ip{m_i}{u_j}},
\]
and
\[
\omega_D=-\varepsilon^{s-k-2}H_D(\varepsilon)\,d\varepsilon,\qquad H_D(\varepsilon)=\frac{\prod_j(\gamma_j+\varepsilon\beta_j)}{\prod_{i\in G}(c_i+\varepsilon x^0_i)\prod_{i\in V}x^0_i}\cdot\frac{L}{L-A},
\]
where $L=A_\infty\prod_{i\in G}(1+\varepsilon x^0_i/c_i)^{c_i}$. Hence $\operatorname{Res}_{t=\infty}\omega_D$ is, up to sign, the coefficient of $\varepsilon^{k-s+1}$ in $H_D$. It is homogeneous of degree $k-g-1$ in $f$, like $M_D$.

\emph{Its dependence on $f$.} Let $\pi\colon\R^g\to\R^g/\operatorname{span}(G-G)$ and $\bar D=\{\pi(G)\}\cup\pi(V)$, a simplex of dimension $n=g-s+2$. Projecting $\sum_ix^0_i(1,m_i)=(0,f)$ shows that $(x^0_i)_{i\in V}$, together with $\sum_{i\in G}x^0_i$, is the barycentric datum $x^{\bar D}(\pi f)$. In particular $x^0_i$, $i\in V$, does not depend on the choice of $x^0$. Fix $i_0\in G$ and normalize $x^0_{i_0}=0$. The other $x^0_i$, $i\in G$, then solve a unimodular simplicial system with right-hand side linear in $f$, so they are linear in $f$. The residue does not depend on the normalization. Thus
\[
\operatorname{Res}_\infty\omega_D=\frac{P_D(f)}{\prod_{i\in V}x^{\bar D}_i(\pi f)}
\]
with a polynomial $P_D$.

\emph{Cancellation.} By unimodularity of $D_a\setminus\{m_l\}=(G\setminus\{m_l\})\cup V_a$, the simplices $\bar D_a$ are unimodular in the quotient lattice. They form the star of the point $\pi(G)$ in a triangulation of a neighbourhood of it in $\R^n$. So the poles of $\sum_a\operatorname{Res}_\infty\omega_{D_a}$ lie on the hyperplanes $\{x^{\bar D_a}_m=0\}$, $m\in V_a$, that is, along the facets $\bar F=\bar D_a\setminus\{\pi m\}$ through $\pi(G)$. Each such $\bar F$ lies in exactly one other $\bar D_b=\bar F\cup\{\pi m'\}$, with $x^{\bar D_b}_{m'}=-x^{\bar D_a}_m$ by unimodularity. On the hyperplane, $x^0$ for $D_a$ has $m$-th coordinate $0$, so $H_{D_a}\cdot x^0_m$ is computed from the data of $D_a\setminus\{m\}=G\cup(V_a\setminus\{m\})=D_b\setminus\{m'\}$ alone, and equals $H_{D_b}\cdot x^0_{m'}$ there. So the polar parts cancel in pairs. The sum is therefore a polynomial, homogeneous of degree $k-g-1<0$, and vanishes. The last statement follows from Proposition~\ref{prop:circuitmodel}, whose formula $M_D=-|f|^2\Phi_{T_-}+|f|^2\operatorname{Res}_\infty\omega_D$ holds for every $k$.
\end{proof}

\noindent For $s=g+2$ the star consists of the single cell $D$ ($n=0$), and the statement is Proposition~\ref{prop:circuitmodel}.

\medskip\noindent\textbf{Cells with several relations.} The residue computations of Propositions~\ref{prop:circuitmodel} and~\ref{prop:starcancel} have a general form. It replaces the parameter $t$ by the direction $f$ itself. Here $D$ stands for a finite configuration of lattice points $m_0,\dots,m_n$, the monomials of the model, and its faces are the subsets lying on faces of the convex hull. For such a $D$ let
\[
\kappa(D)=\min\{\dim G:\ G\text{ a face of }D\text{, possibly }D\text{ itself, whose points are affinely dependent}\},
\]
with $\kappa(D)=\infty$ if the $m_i$ are affinely independent. So $\kappa(D)=\dim D$ if all proper faces are simplices, $\kappa(D)=s-2$ for a circuit with support of size $s$, and $\kappa(D)\ge1$ always.

The points of $D$, and of its faces, need not generate the lattice of their affine span, so we state the result for an arbitrary lattice. Let $\Lambda\subset\R^n$ be a lattice containing the points of a configuration $D$ that affinely spans $\R^n$, and let $M_D^\Lambda$ be defined as $M_D$, with $n$ in place of $g$ and the sum over the solutions $y\in\C^n/\Lambda^\vee$, where $\Lambda^\vee$ is the dual lattice. Thus $M_D=M_D^{\Z^g}$. In $\Phi_T$ we use the Euclidean normalized volume $N_S=n!\vol(S)$.

\begin{theorem}[model sums of cells]\label{thm:cellmodel}
Let $D$ be a full-dimensional configuration in a lattice $\Lambda$, with generic non-zero coefficients $\alpha$ and generic real direction $f$. For every triangulation $T$ of $D$ by its points and $1\le k\le\kappa(D)$,
\begin{equation}\label{eq:cellLambda}
M_D^\Lambda(\alpha;u;f)=-\frac{|f|^2}{\operatorname{covol}(\Lambda)}\,\Phi_T(u;f).
\end{equation}
In particular $M_D$ does not depend on the coefficients, and $\Phi_T$ does not depend on $T$. For a simplex the identity holds for every $k$.
\end{theorem}

The proof lifts the model to the cone over $D$, where the Gauss multiplier becomes a coordinate and the trace is a rational function on the whole target.

\emph{The homogeneous cone.} Let $D=\{m_i\}\subset\Lambda$ affinely span dimension $n$. Use lattice coordinates, set $L=\Z\oplus\Lambda$, $d=n+1$, $v_i=(1,m_i)$ and $K=\sum_i\R_{\ge0}v_i$. On the torus with character lattice $L$ put
\[
X_i=\alpha_i\chi^{v_i},\qquad G=\sum_iX_iv_i,\qquad P=\prod_{j=1}^k\sum_ib_{ji}X_i,\qquad J=\det\Bigl(\sum_iX_iv_iv_i^{\mathsf T}\Bigr),
\]
with arbitrary $b_{ji}$, and define $T_D(w)=\sum_{G(x)=w}P(x)/J(x)$ on generic fibres. For a simplex $S$ write $w=\sum_{i\in S}x^S_iv_i$ and $N_S=[L:\sum_{i\in S}\Z v_i]$, and set
\[
B_S(w)=\frac{\prod_j\sum_{i\in S}b_{ji}x^S_i}{N_S\prod_{i\in S}x^S_i}.
\]

\begin{conelemma}
For generic non-zero $\alpha_i$, any triangulation $\mathcal U$ with vertices among the given points, and $0\le k\le\kappa(D)$,
\[
T_D(w)=\sum_{S\in\mathcal U}B_S(w).
\]
For a simplex this holds for every $k$. This is an identity of rational functions on the full target $L_\C$, before taking the slice $w=(0,f)$.
\end{conelemma}

\begin{proof}
For a simplex, $G(x)=w$ forces $X_i=x^S_i$, the monomial map has degree $N_S$, and $J=N_S^2\prod_ix^S_i$. This includes the zero-dimensional simplex.

\emph{Finiteness.} Take the normal affine toric variety $Y=\operatorname{Spec}\C[K\cap L]$. The degree-one coordinates of $G$ have no common zero on any orbit other than the vertex: a common zero gives a singular point of the face Laurent hypersurface, since the first component is its equation and the others are its logarithmic derivatives. Generic coefficients avoid these finitely many face discriminants, by Bertini's theorem for base-point-free systems on the orbits. Thus the quotient of the positively graded coordinate ring by the components of $G$ is finite dimensional. Homogeneous lifts of a basis generate the ring over the algebra of those components, by induction on degree, so $G\colon Y\to L_\C$ is finite. It is dominant by dimension.

\emph{Rationality.} Let $\omega$ be the lattice-normalized logarithmic volume form on the torus and $dw$ the ordinary volume form in the same ordered basis. Then $G_*(P\omega)=T_D(w)\,dw$, since the derivative in logarithmic coordinates has determinant $J$. So $T_D$ is rational, and scaling the degree-one coordinates shows that it is homogeneous of degree $k-d$.

\emph{Residues.} We compute the residues in codimension one, where the normal source is regular at the generic points. At a general point of a divisor, a finite map has transverse coordinates $t=s^e$ and unramified tangential coordinates. The sheet sum of $s^a\,ds$ for $a\ge0$ has only regular terms, since a power survives only if $e$ divides $a+1$, and for $ds/s$ the $e$ sheets cancel the factor $1/e$. So regular forms have no branch pole, and the residue of a logarithmic trace is the trace of the boundary residue.

The toric logarithmic volume form has simple poles along the boundary divisors. A facet $F$ of $K$ maps onto its span by the face map $G_F$; lower orbits cannot contribute a polar divisor. Take the primitive inward equation $l_F$ and extend a basis of $L_F=L\cap\operatorname{span}F$ by a vector of $l_F$-height one. In these coordinates the transverse source form is $d\log s$, the transverse target form is $dl_F$, and the boundary volume forms are normalized in the same saturated lattice $L_F$. Since $P$ restricts to $P_F$, this gives
\[
(l_FT_D)|_{l_F=0}=T_F .
\]
The order of the transverse coordinate is the same on both sides of the comparison of volume forms, which fixes the sign. Interior preimages have zero residue. These are all possible divisorial poles.

\emph{Comparison.} The residues of the simplices of $\mathcal U$ along internal facets cancel, since the primitive inward equations have opposite signs. On each exterior facet the residue is the sum of the induced simplex terms. A simplicial facet satisfies the formula for all $k$. A dependent facet has $\kappa(F)\ge\kappa(D)\ge k$, so by induction on dimension its residue is $T_F$. The difference $T_D-\sum_{S\in\mathcal U}B_S$ is therefore a rational function without divisorial poles on affine space, hence a polynomial. For dependent $D$ we have $k\le\kappa(D)\le n$, so its degree $k-d$ is negative and it is zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cellmodel}]
On the slice $w=(0,f)$ the extra torus coordinate normalizes the non-zero Gauss multiplier $\mu_y$ to one, uniquely. This preserves the expression in the summands of $M_D^\Lambda$, which has degree zero in the model coefficients. In Euclidean coordinates its bordered denominator is
\[
J_{\mathrm{Euc}}=\det\begin{pmatrix}0&f^{\mathsf T}\\ f&H\end{pmatrix},\qquad H=\sum_iX_im_im_i^{\mathsf T},
\]
and for real $f\ne0$, $J_{\mathrm{Euc}}=-|f|^2\det(H|_{f^\perp})$ in an orthonormal basis. For a lattice basis matrix $B$ the Euclidean bordered determinant is $(\det B)^2$ times the lattice one, and the Euclidean normalized volume of a simplex is $|\det B|$ times the lattice one. With $b_{ji}=e^{i\ip{m_i}{u_j}}$ in physical coordinates,
\[
T_D(0,B^{-1}f)=-\operatorname{covol}(\Lambda)^2M_D^\Lambda/|f|^2,\qquad B_S(0,B^{-1}f)=\operatorname{covol}(\Lambda)\,\Phi_S .
\]
The cone identity gives $M_D^\Lambda=-|f|^2\Phi_T/\operatorname{covol}(\Lambda)$ in the range of the theorem. The rational continuation uses $T_D$, which involves no division by $f^{\mathsf T}f$, so there is no additional isotropic polar divisor. The degree $k-n-1$ belongs to the normalized trace $T_D$; $M_D$ itself has degree $k-n+1$. This proves \eqref{eq:cellLambda}. For related constructions of toric residues see \cite{CCD97}.
\end{proof}

\noindent For circuits, $\kappa=s-2$, and Theorem~\ref{thm:cellmodel} recovers Proposition~\ref{prop:circuitmodel} in the range $k\le s-2$; the explicit residue at infinity there also gives the correction beyond it. The proof shows where corrections come from when $k>\kappa(D)$: from the non-simplicial faces $G$ with $\dim G<k$, through the iterated residues along the hyperplanes containing $\operatorname{span}(G-G)$. For circuits these are the residues at infinity of Proposition~\ref{prop:circuitmodel}, and they cancel around $G$ by Proposition~\ref{prop:starcancel}.

\noindent\emph{Examples.} The following table lists, for some cells $D$, the dimension $g$, the rank $r$ of the lattice of affine relations, the number of model solutions and $\kappa(D)$. In the last four some faces, or $D$ itself, do not generate the lattice of their affine span.
\begin{center}\small
\begin{tabular}{lcccc}
\toprule
cell&$g$&$r$&solutions&$\kappa(D)$\\
\midrule
lattice pentagon $\{0,e_1,2e_1+e_2,e_1+2e_2,e_2\}$&$2$&$2$&$5$&$2$\\
$\{0,e_1,2e_1+e_2,e_2,e_1+e_2\}$ (a point inside an edge)&$2$&$2$&$3$&$1$\\
square pyramid&$3$&$1$&$2$&$2$\\
octahedron $\Delta(2,4)$, cell of $A_3$&$3$&$2$&$4$&$3$\\
triangular prism&$3$&$2$&$3$&$2$\\
full circuit $\{0,e_1,\dots,e_4,e_1+e_2+e_3-e_4\}$&$4$&$1$&$3$&$4$\\
hypersimplex $\Delta(2,5)$, cell of the banana graph&$4$&$5$&$11$&$3$\\
\midrule
rectangle $\{0,2e_1,e_2,2e_1+e_2\}$&$2$&$1$&$4$&$2$\\
parallelogram $\{0,e_1,e_1+3e_2,2e_1+3e_2\}$&$2$&$1$&$6$&$2$\\
pyramid over that rectangle, apex $e_1+e_3$&$3$&$1$&$4$&$2$\\
prism over $\{0,2e_1,e_2\}$&$3$&$2$&$6$&$2$\\
\bottomrule
\end{tabular}
\end{center}

The corrections beyond $\kappa$ cancel between cells, by the same residue argument. Put $\Delta_D=M_D+|f|^2\Phi_{T_D}$, where $T_D$ is a triangulation of $D$. By Theorem~\ref{thm:cellmodel}, $\Delta_D=0$ for $k\le\kappa(D)$.

\begin{theorem}[cancellation in clusters]\label{thm:cluster}
Let $\mathcal C$ be a finite set of $g$-dimensional point configurations $D$ as in Theorem~\ref{thm:cellmodel}, whose convex hulls have disjoint interiors and meet in common faces. Give each point one phase, used by all $D\ni m$, and choose triangulations $T_D$ that agree on common faces. Let $1\le k\le g$, and assume that every facet $F$ of a member of $\mathcal C$ with $\kappa(F)<k$ is a facet of exactly two members of $\mathcal C$. Then
\[
\sum_{D\in\mathcal C}\Delta_D(\alpha;u;f)=0 .
\]
In a periodic subdivision the same holds for the classes modulo $\Lambda$, if $\sum_ju_j=0$.
\end{theorem}

\begin{proof}
For a finite cluster subtract the triangulated trace from the cell trace on the full target, as in the cone identity. Internal facet residues cancel, since the two face configurations, coefficients and triangulations agree. The difference on an external facet $F$ vanishes if $\kappa(F)\ge k$, by the cone identity; if $\kappa(F)<k$, then $F$ is a facet of exactly two members, with opposite primitive inward equations, and the two residues cancel. The total is a polynomial of degree $k-n-1<0$ for $k\le n$. Restricting to $w=(0,f)$ proves the finite cluster formula.

For the periodic case take residues after slicing. Translation by a lattice vector $a$ acts on the lifted target by $(s,f)\mapsto(s,f+sa)$, fixing the slice. The exponential products are invariant for $\sum_ju_j=0$, and rescaling all coefficients or translating the source torus leaves the normalized trace unchanged. Thus it suffices that the face data match modulo translation. For $n\ge2$ one must check parallel facets whose distinct lifted polar hyperplanes coincide on the slice. Over a generic point $(0,f)$ of such a sliced hyperplane there are no preimages in orbits of codimension two or more: the span of a lifted face of affine dimension $\le n-2$ meets the slice in dimension $\le n-2$, and the vertex maps to zero. Finiteness separates the finitely many preimages into small neighbourhoods, each meeting at most one boundary divisor. Each local trace has at most a simple pole after slicing, so the restricted residues add. Interior facet pairs cancel with opposite primitive normals; for paired translates the restricted primitive equations agree up to this sign. The same negative-degree argument proves the periodic cluster cancellation. For $n=1$ the only requested order is $k=1$, where each cell already satisfies the identity.
\end{proof}

\section{The cusp limit of the Gauss trace}\label{sec:cusp}
Let $Q>0$, $f\in\R^g$, $\tau_t=X+\frac{it}{2\pi}Q$, $b=Qf$, so that $v\parallel f$. A point of $\Theta$ at which $\nabla\theta\parallel f$ lies, for large $t$, near $\tau_t\cdot(-p)$ with $p$ a vertex of $\operatorname{Vor}(\Z^g,Q)$: there $\theta$ is dominated by the terms $X_i$ of the vertices $m_0,\dots,m_g$ of the Delaunay cell of $p$, and the two conditions read $\sum_iX_i=0$, $\sum_iX_im_i\parallel f$, which for a simplex determine $X$ up to scale. So, when the Delaunay simplices are unimodular, the Gauss fibre has one point near each Voronoi vertex class; in general a simplex $D$ carries $N_D$ points, its normalized volume, and $\sum_DN_D=g!$ for a simplicial $Q$, and the summand of $\Psi$ tends to an exponential polynomial with frequencies $Q(f,p-m_i)$, the vertices $p-m_i$ of the Voronoi cell of $0$. On the other hand the Brion--Lawrence formula writes $z^gF_Q(z)$ as $\sum_{\text{vertices }q}r_qe^{izQ(f,q)}$ with $r_q$ the Fourier transform of the tangent cone at $q$, evaluated at $Qf$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.4]
\fill[gray!18] (0,0) -- (1,0) -- (0.5,0.8660) -- cycle;
\fill[gray!40] (1,0) -- (1.5,0.8660) -- (0.5,0.8660) -- cycle;
\begin{scope}\clip (-2.05,-0.92) rectangle (2.55,0.92);
\foreach \i/\j in {-2.5/-0.8660,-1.5/-0.8660,-0.5/-0.8660,0.5/-0.8660,1.5/-0.8660,-2/0,-1/0,0/0,1/0,2/0}{
  \foreach \a/\b in {1/0,0.5/0.8660,-0.5/0.8660}{\draw[gray!55,thin] (\i,\j) -- (\i+\a,\j+\b);}}
\draw[gray!55,thin] (-2,0.8660) -- (3,0.8660);
\end{scope}
\draw[very thick] (0.5,0.2887) -- (0,0.5774) -- (-0.5,0.2887) -- (-0.5,-0.2887) -- (0,-0.5774) -- (0.5,-0.2887) -- cycle;
\foreach \i/\j in {-2/0,-1/0,0/0,1/0,2/0,-1.5/0.8660,-0.5/0.8660,0.5/0.8660,1.5/0.8660,2.5/0.8660,-1.5/-0.8660,-0.5/-0.8660,0.5/-0.8660,1.5/-0.8660}{\fill (\i,\j) circle (1.1pt);}
\foreach \x/\y in {0.5/0.2887,-0.5/0.2887,0/-0.5774}{\fill (\x,\y) circle (1.8pt);}
\foreach \x/\y in {0/0.5774,-0.5/-0.2887,0.5/-0.2887,1/0.5774}{\filldraw[fill=white] (\x,\y) circle (1.8pt);}
\node[below,font=\scriptsize] at (0,-0.08) {$0$};
\end{tikzpicture}
\caption{Genus $2$. The Delaunay triangles of a generic form fall into two classes modulo $\Z^2$ (light and dark), and their circumcentres are the vertices of the Voronoi cell of $0$ (thick hexagon), of two classes (filled and open). For large $t$ the $g!=2$ points of a general Gauss fibre lie near $-\tau_tp$, one for each class $p$; the summand of $\Psi$ at the point of $p$ tends to an exponential polynomial with the frequencies $Q(f,p-m_i)$ given by the three vertices $m_i$ of the triangle of $p$, and the two limits add up to the Brion--Lawrence formula for the hexagon (Proposition~\ref{prop:vertexsum}, Theorem~\ref{thm:troplimit}).}\label{fig:cusp2}
\end{figure}

\begin{proposition}[local vertex identity]\label{prop:vertexsum}
For a Delaunay simplex $\{m_0,\dots,m_g\}$ with circumcentre $p$, let $r_i$ be the Brion coefficient of the vertex $p-m_i$ \textup{(}the Fourier transform at $\xi=Qf$ of the tangent cone of $\operatorname{Vor}(m_i)$ at $p$\textup{)}, $U$ the matrix with columns $m_j-m_0$, and $X$ the solution of $\sum X_i=0$, $\sum X_im_i=f$. Then, with $\mathrm{II}(X)=\sum_iX_im_im_i^{\mathsf T}$ restricted to $f^\perp$ \textup{(}orthonormal basis\textup{)},
\[
r_i=-\frac{(-i)^g\,|\det U|}{\det Q\,|f|^2}\cdot\frac{X_i}{\det\mathrm{II}(X)}.
\]
In particular, for unimodular simplices the factor in front of $X_i/\det\mathrm{II}(X)$ is the same for all simplices.
\end{proposition}
\begin{proof}
The tangent cone of $\operatorname{Vor}(m_0)$ at $p$, translated to $0$, is $K=\{y:\langle y,Q(m_j-m_0)\rangle\le0,\ j\ge1\}$. With $s=-(QU)^{\mathsf T}y\ge0$, $\int_Ke^{i\langle\xi,y\rangle}dy=|\det QU|^{-1}\int_{s\ge0}e^{-i\langle a,s\rangle}ds=|\det QU|^{-1}\prod_{j\ge1}(ia_j)^{-1}$ with $a=(QU)^{-1}\xi=U^{-1}f$. Since $\sum_{j\ge1}X_j(m_j-m_0)=f$, $a_j=X_j$; so $r_0=(-i)^g/(\det Q\,|\det U|\prod_{j\ne0}X_j)$, and the same computation at every vertex gives $r_i=(-i)^gX_i/(\det Q\,|\det U|\prod_jX_j)$. On the other hand $\sum X_i=0$ and $\sum X_im_i=f$ imply that $\sum_iX_i(m_i-c)(m_i-c)^{\mathsf T}$ restricted to $f^\perp$ does not depend on $c$; with $c=m_0$ it is the restriction of $A=U\operatorname{diag}(X_1,\dots,X_g)U^{\mathsf T}$, and $\det(A|_{f^\perp})=\det A\cdot f^{\mathsf T}A^{-1}f/|f|^2=(\det U)^2\prod_{j\ge1}X_j\cdot\sum_{j\ge1}X_j/|f|^2=-(\det U)^2\prod_jX_j/|f|^2$.
\end{proof}

\noindent Delaunay simplices of lattices of dimension $g\le4$ are unimodular, so for $g\le4$ and simplicial subdivisions the weights $\lambda^{g-2}/\det\mathrm{II}$ turn the Gauss-fibre sum exactly into the Brion--Lawrence vertex sum. In dimension $\ge5$ a Delaunay simplex of normalized volume $N=|\det U|$ carries $N$ Gauss points with equal summands, and their sum supplies exactly the factor $|\det U|$ (Step~6 of the proof of Theorem~\ref{thm:troplimit3}), so the same holds in every dimension. The factor is the number of solutions of the model Gauss system, so the identity is one between sums of local residues on both sides.

\begin{lemma}[no further points]\label{lem:nofurther}
Let $(A_\tau,\Theta)$ be a principally polarized abelian variety of dimension $g$ and $v\in\C^g\setminus\{0\}$. Suppose that the Gauss system $\theta=0$, $\nabla\theta\parallel v$ has $g!$ distinct solutions modulo periods at which $\nabla\theta\ne0$ and which are simple. Then it has no other solutions. In particular $\Theta$ is smooth and the Gauss fibre over $[v]$ consists of these $g!$ points.
\end{lemma}
\begin{proof}
The functions $\varphi_i=\partial_{w_i}\theta|_\Theta$, $w_i$ a basis of $v^\perp$, are sections of $L=\mathcal O(\Theta)|_\Theta$, and $L^{g-1}\cdot\Theta=g!$. Their common zero set contains the $g!$ given points, each with multiplicity one, and the singular points of $\Theta$. Suppose that it contains a further point $q$. Take $N$ with $L^N$ very ample and replace $\varphi_i$ by $\varphi_i^N+\epsilon r_i$ with general sections $r_i$ of $L^N$ vanishing at $q$. For general $r_i$ and small $\epsilon\ne0$ the new sections have a finite common zero set, of total multiplicity $N^{g-1}g!$. Near each of the $g!$ points the multiplicity $N^{g-1}$ of the $\varphi_i^N$ is conserved, and $q$ is a further common zero. This is a contradiction.
\end{proof}

\begin{theorem}[the cusp limit of $\Psi$]\label{thm:troplimit}
Let $Q>0$ be such that the Delaunay subdivision of $(\Z^g,Q)$ consists of simplices, and let $f\in\R^g$ be generic \textup{(}no vertex of $\operatorname{Vor}(\Z^g,Q)$ has an edge orthogonal to $Qf$, and $f$ is parallel to no proper face of a Delaunay simplex\textup{)}. Let $\tau_t=X_t+\frac{it}{2\pi}Q_t$ with $X_t$ real symmetric, $Q_t\to Q$, $t\to\infty$, and $b=Q_tf$. Then for large $t$:
\begin{enumerate}
\item[(a)] the Gauss fibre $\Gamma^{-1}([v])$ has exactly $N_p$ points in a bounded neighbourhood of $-\tau_tp_t$ for each class $p$ of vertices of $\operatorname{Vor}(\Z^g,Q)$ modulo $\Z^g$, where $p_t\to p$ is the circumcentre of the same Delaunay simplex for $Q_t$ and $N_p$ is its normalized volume, and no other points; if $Q_t=Q$, then $p_t=p$; there are $g!$ of them, and $N_p=1$ for all $p$ if $g\le4$;
\item[(b)] there are normalizing constants $N_t\ne0$ such that $N_t\Psi_{\tau_t,b}(z)\to z^gF_Q(z)$ locally uniformly in $z\in\C$, where $F_Q(z)$ is the Fourier transform of $\operatorname{Vor}(\Z^g,Q)$ along $f$, normalized by $F_Q(0)=1$, and the convergence is uniform in $X_t$.
\end{enumerate}
\end{theorem}
\begin{proof}
A simplicial $Q$ lies in an open secondary cone, so $Q_t$ stays in it for large $t$, and this is alternative~(1) of Theorem~\ref{thm:troplimit3} below, whose proof does not use the present theorem. For a simplex every phase lies in the good locus (Step~2 of that proof), the $N_p$ points near $-\tau_tp_t$ are the model solutions, and Steps~4 and~6 give the limit with $N_t=\kappa/\vol$.
\end{proof}

\medskip\noindent\textbf{Arbitrary Delaunay cells.} Theorem~\ref{thm:troplimit} assumes that all Delaunay cells are simplices. This fails exactly at the cusps that matter for Jacobians: for the period form of $K_{3,3}$ with generic edge lengths, for instance, the Delaunay subdivision has cells with $6=g+2$ vertices besides the unimodular simplices. Let $D$ be a Delaunay cell with $k$ vertices $m_i$ and centre $p$, let $R(D)\subset\Z^k$ be the lattice of affine relations, of rank $r=k-g-1$, with a basis $c^{(1)},\dots,c^{(r)}$, and put $A_{D,t}=(\prod_i\alpha_{i,t}^{c^{(j)}_i})_j\in(S^1)^r$. Let $\Delta_D\subset(\C^*)^r$ be the set of $A$ for which the model hypersurface $\{\sum_i\alpha_ie^{2\pi im_i^{\mathsf T}y}=0\}$ is singular (the reduced $A$-discriminant of the configuration $D$).

\noindent\emph{The cell-sum identity.} The extension from simplices to arbitrary cells rests on one fact. Let $D$ be a Delaunay cell, $T$ any triangulation of $D$ by its vertices, and $f$ and the phases generic. Then the sum over the model solutions of the contributions $\mu^{g-2}\det\mathrm{II}(X)^{-1}\sum_iX_iE_i$ of the Gauss system of $D$ does not depend on the phases, and equals the sum $-|f|^2e^{izQ(f,p)}\Phi_T(-zQf;f)$ computed from the simplices of $T$, with $\Phi_T$ the triangulation sum of Section~\ref{sec:trace}. This is the case $k=1$ of Theorem~\ref{thm:cellmodel}; it holds for all cells, including the octahedra of $A_3$ and the hypersimplex $\Delta(2,5)$ of the banana graph, and its proof, a residue argument in $f$, avoids any analysis of the cell sum near the discriminants in the space of phases.

\begin{theorem}[regular cusp limit for all cells]\label{thm:troplimit3}
Let $Q>0$ and $Q_t\to Q$. Write $b_t=Q_tf$ and $\tau_t=X_t+itQ_t/(2\pi)$. Assume $f$ is orthogonal to no Voronoi edge in the $Q$-metric and parallel to no proper face of a full-dimensional lattice simplex with vertices in one Delaunay cell. The good coefficient locus for a cell consists of vectors giving the normalized-volume number of distinct simple model roots in the torus in this direction. Each of the following alternatives is sufficient.
\begin{enumerate}
\item $Q_t\to Q$ stays in the same relatively open secondary cone as $Q$ for all large $t$. Take the $Q_t$-circumcentre $p_t$ of each cell. Require the phase classes to stay in a compact subset of the good locus. In particular this applies on fixed rays.
\item $t\|Q_t-Q\|$ stays bounded. Use the $Q$-circumcentre $p$. For each cell modulo translations require the actual complex coefficient vectors
\[
\alpha_{i,t}=\exp\Bigl(\pi i(m_i-p)^{\mathsf T}X_t(m_i-p)-\tfrac t2(Q_t-Q)[m_i-p]\Bigr)
\]
to stay in a compact subset of the good locus. This permits crossing a wall at bounded scaled distance.
\end{enumerate}
Under either alternative there are the normalized-volume number of Gauss points over each cell neighbourhood, the normalized trace converges locally uniformly to $z^gF_Q$, and $\Theta_{\tau_t}$ is smooth for large $t$. The regularity condition here excludes colliding model branches; Theorem~\ref{thm:collide} removes this restriction for smooth theta divisors.
\end{theorem}

\begin{proof}
\emph{Step 1: localization.} For a cell $D$ with centre $p$ and $y$ in a compact subset of $\C^g$,
\[
\theta(-\tau_tp+y\mid\tau_t)=e^{-\pi ip^{\mathsf T}\tau_tp}\sum_{m\in\Z^g}e^{\pi i(m-p)^{\mathsf T}X_t(m-p)-\frac t2Q_t[m-p]+2\pi im^{\mathsf T}y}.
\]
In (1) take $p=p_t$, the $Q_t$-circumcentre. The vertices of $D$ have the same value $\rho_t^2$ of $Q_t[m-p_t]$, and since the Delaunay subdivision of $Q_t$ is that of $Q$ and $Q_t\to Q$, there is $\gamma>0$ with $Q_t[m-p_t]\ge\rho_t^2+\gamma(1+|m|^2)$ for all other $m$ and all large $t$. In (2) take the $Q$-circumcentre $p$ and write $Q_t=Q+(Q_t-Q)$; then $Q[m-p]=\rho^2$ on $D$, $Q[m-p]\ge\rho^2+\gamma(1+|m|^2)$ otherwise, and $\frac t2|(Q_t-Q)[m-p]|\le C(1+|m|^2)$. In both cases
\[
\theta(-\tau_tp+y)=s_{p,t}\bigl(F_{\alpha_t}(y)+R_t(y)\bigr),\qquad F_\alpha(y)=\sum_{m_i\in D}\alpha_ie^{2\pi im_i^{\mathsf T}y},
\]
with $s_{p,t}=e^{-\pi ip^{\mathsf T}\tau_tp-\frac t2\rho^2}$, the coefficients $\alpha_{i,t}$ unimodular in (1) and as displayed in (2), with moduli bounded above and below, and $R_t\to0$ with all derivatives, uniformly on compact sets of $y$ and in $X_t$: the terms of $R_t$ are bounded by $e^{-\frac t2\gamma(1+|m|^2)+C(1+|m|^2)+2\pi|m||\Imm y|}$.

\emph{Step 2: the points near a cell.} With $X_i=\alpha_ie^{2\pi im_i^{\mathsf T}y}$ the model Gauss system $F_\alpha=0$, $\nabla F_\alpha\parallel f$ reads $\sum_iX_i=0$, $\sum_iX_im_i=\mu f$. Let $K$ be the compact set of coefficient vectors, in (1) the inverse image of the allowed phase classes in the unit torus. For $\alpha\in K$ the system has $N_D$ solutions $y_j(\alpha)$ in $\C^g/\Z^g$, all simple, with $\mu\ne0$. They depend continuously on $\alpha$, so there is $r>0$ such that the balls of radius $r$ around them are disjoint and the Jacobian of the system is bounded below on them, uniformly on $K$. The exact Gauss system of $\theta$ at $-\tau_tp+y$, divided by $s_{p,t}$, differs from the model system by terms tending to $0$ in $C^1$ on these balls (Step~1). So for large $t$ it has exactly one solution in each ball, it is simple, and $\nabla\theta\ne0$ there. This gives $N_D$ regular points of the Gauss fibre in $\Theta_{\mathrm{sm}}$ near $-\tau_tp$ for each class of cells. Points of different classes are different modulo periods, and $\sum_DN_D=g!$, the sum of the normalized volumes of the cells in a fundamental domain. For a simplex $D=\{m_0,\dots,m_g\}$ the model system determines $X$ up to $\mu$, and the ratios $X_i/X_0$ determine $e^{2\pi i(m_i-m_0)^{\mathsf T}y}$; so $y$ is determined modulo the lattice dual to the one spanned by the $m_i-m_0$, which contains $\Z^g$ with index $N_D=|\det U|$, and all solutions have the same $X$. All $X_i\ne0$ because $f$ is parallel to no proper face, and the Jacobian of the system is, up to non-zero factors, $\mu\det\mathrm{II}(X)$ with $\det\mathrm{II}(X)=-(\det U)^2\prod_iX_i/|f|^2\ne0$ by the proof of Proposition~\ref{prop:vertexsum}. So every phase vector of a simplex lies in the good locus.

\emph{Step 3: there are no other points, and $\Theta_{\tau_t}$ is smooth.} By Lemma~\ref{lem:nofurther} the Gauss fibre over $[v_t]$ consists of the $g!$ points of Step~2, and $\Theta_{\tau_t}$ has no singular points. For $g\ge3$ the smoothness also follows from \cite[Theorem~1.1]{CGS}: an indecomposable principally polarized abelian variety with singular theta divisor has Gauss degree less than $g!$, whereas the fibres near $[v_t]$ have at least $g!$ points; a decomposable one has no regular Gauss point at all.

\emph{Step 4: the summands.} At the point $\zeta=-\tau_tp+y_t$ near $y_j(\alpha_t)$, Step~1 gives: $\nabla\theta(\zeta)=s_{p,t}\,2\pi i(\mu f+o(1))$ and $\nabla^2\theta(\zeta)=s_{p,t}(2\pi i)^2(\sum_iX_im_im_i^{\mathsf T}+o(1))$, so the weight, which is homogeneous of degree $-1$ in $\theta$, is $s_{p,t}^{-1}$ times $\mu^{g-2}/\det\mathrm{II}(X)+o(1)$ and a factor common to all cells (the factor $2\pi i$ and the change from $v$ to $f$); $\theta(\zeta-e_z)=s_{p,t}(\sum_iX_ie^{-izQ_t(f,m_i)}+o(1))$, because $b_t=\frac{2\pi}tY_tf$, so that the shift by $e_z$ is $O(1/t)$ in the coordinate $h$ of $\zeta=a+\tau_th$; and $\Ree\langle v_t,\zeta\rangle=-(Y_t^{-1}b_t)^{\mathsf T}\Imm\zeta=Q_t(f,p)+O(1/t)$. The scale $s_{p,t}$ cancels. So, up to the common factor, the sum of the summands of the points near $-\tau_tp$ is $e^{izQ(f,p)}M_D(\alpha_t;-zQf;f)+o(1)$ on compact sets of $z$, with the model sum $M_D$ of Section~\ref{sec:trace}; in (1) use $p_t\to p$.

\emph{Step 5: the cell identity.} By Theorem~\ref{thm:cellmodel} with $k=1$, $M_D(\alpha;u;f)$ equals $-|f|^2\Phi_T(u;f)$ for every triangulation $T$ of $D$ and generic $\alpha$. On the open set of coefficient vectors with $N_D$ simple solutions $M_D$ is holomorphic in $\alpha$, and the generic vectors are dense in it. So the identity holds on $K$, and the cell sum does not depend on $\alpha_t$.

\emph{Step 6: evaluation.} Take a generic small perturbation $Q'$ of $Q$. Its Delaunay subdivision is a triangulation refining that of $Q$; let $T_D$ be its restriction to $D$. For a simplex with centre $p$, Proposition~\ref{prop:vertexsum} gives $N_D\,\mu^{g-2}\det\mathrm{II}(X)^{-1}\sum_iX_ie^{izQ'(f,p-m_i)}=\kappa^{-1}\sum_ir_{p-m_i}e^{izQ'(f,p-m_i)}$ with $\kappa$ independent of the simplex, because $N_D=|\det U|$ is the factor $|\det U|$ there. The points $p-m_i$, over all simplices modulo translation, are the vertices of $\operatorname{Vor}(0)$ for $Q'$, each once, and by the Brion--Lawrence formula for the simple polytope $\operatorname{Vor}(0)$ the sum is $\kappa^{-1}\vol\cdot z^gF_{Q'}$. Now let $Q'\to Q$. For fixed $f$ the barycentric data $X^S$ of each simplex do not change, its circumcentre tends to the centre of its cell, and the determinant of the form and the exponentials converge. The Voronoi cells of $Q'$ converge to that of $Q$, so $F_{Q'}\to F_Q$ locally uniformly. Hence $\sum_De^{izQ(f,p_D)}\bigl(-|f|^2\Phi_{T_D}(-zQf;f)\bigr)$, with the common normalization, is $z^gF_Q$. With Steps~4 and~5 this proves the theorem. The same argument with products of translates gives the limits of the trace identities \textup{(}Section~\ref{sec:tracelimits}\textup{)}.
\end{proof}

\noindent For $Q=I_2$, $p=(1/2,1/2)$, $(Q_t)_{ii}=1$ and $(Q_t)_{12}=t^{-1/2}$, the two pairs of square vertices have squared distances differing by $t^{-1/2}$. Their term moduli have ratio $e^{-\sqrt t/2}$ up to bounded factors at bounded $y$. Even recentering cannot change the modulus of the circuit coefficient invariant, $e^{-\sqrt t}$ or its reciprocal. This refutes use of a compact four-term phase model on that path; it does not refute the Fourier limit there.

On a fixed ray let $B_D$ be the closed set of phase classes outside the good locus. The bad classes lie in a proper algebraic discriminant locus, including possible losses of roots on toric faces and ramification in the chosen direction. Generic coefficients achieve the full normalized volume by toric non-degeneracy and the generic degree of the logarithmic Gauss map. Lemma~\ref{lem:realphases} treats the image of real parts in the phase torus. Compact containment in the good locus is imposed on the actual coefficients in regime (2).

\medskip\noindent\textbf{Cells with one affine relation.} For cells with $g+2$ vertices the good locus of Theorem~\ref{thm:troplimit3} is explicit, and the model Gauss system reduces to one equation in one variable. This covers the cusp of $K_{3,3}$ (Corollary~\ref{cor:graphcusp}).

Let $D$ have $g+2$ vertices $m_i$ with primitive affine relation $c$. Assume both triangulations are unimodular. Then $c_i\in\{0,1,-1\}$ and $N_D=\#\{i:c_i=1\}$ is its normalized volume. For the coefficients $\alpha_i$ of the local model put $A=\prod_i\alpha_i^{c_i}$.

\begin{theorem}[regular circuit cusps]\label{thm:troplimit2}
Suppose each maximal cell is a unimodular simplex or a circuit cell as above. Take a generic direction as in Theorem~\ref{thm:troplimit3} and either of the two paths specified there. For each circuit, require its coefficient class to stay in a compact regular set: in the coordinate below, $A$ avoids $0$, $\infty$, $A_\infty=\prod_{c_i\ne0}c_i^{c_i}$ and the branch values of $\varphi$. There are $N_D$ simple branches near the centre of each cell and $g!$ in total. With the normalization of Theorem~\ref{thm:troplimit} their sum converges locally uniformly to $z^gF_Q(z)$.
\end{theorem}
\begin{proof}
Normalize the Gauss multiplier to one and write $x=x^f+uc$ with $\sum_ix_i^f(1,m_i)=(0,f)$. The remaining equation is
\[
\varphi(u)=\prod_{c_i\ne0}(x_i^f+uc_i)^{c_i}=A .
\]
For generic $f$ the zeros and poles are distinct. Its degree is $N_D$ and its value at infinity is $A_\infty$. Under the hypotheses the roots are finite, distinct and have all coordinates non-zero. The vertices affinely generate the lattice by unimodularity, so each root gives one torus point. For full support the excluded point at infinity corresponds to a singular model at the exceptional coefficient value. For support contained in a proper face it lies on the toric boundary. Proposition~\ref{prop:circuitmodel} evaluates the sum over the roots for $k=1$. Thus the regular set of the statement lies in the good locus, and Theorem~\ref{thm:troplimit3} applies.
\end{proof}

\begin{corollary}\label{cor:graphcusp}
Let $\Gamma$ be a graph of genus $g$ with generic edge lengths whose period form $Q_\Gamma$ satisfies the hypothesis of Theorem~\ref{thm:troplimit2} \textup{(}for $g=4$ this includes $K_{3,3}$: its non-simplicial cells have six vertices, hence one affine relation, and their two triangulations are the Delaunay triangulations of nearby generic forms on the two sides of the cone of $Q_\Gamma$, hence unimodular\textup{)}. Then for every principally polarized abelian variety near the cusp of $Q_\Gamma$, in the sense of Theorem~\ref{thm:troplimit2}, $N_t\Psi_{\tau_t,Q_tf}\to z^gF_{\Gamma,f}$, and its zeros in compact subsets of $\C$ converge to the zeros of $z^gF_{\Gamma,f}$, which are real.
\end{corollary}

\noindent Thus the same graph Fourier transform occurs for all regular paths covered by Corollary~\ref{cor:graphcusp}. The reality of its limiting zeros follows from the transport determinant.

\noindent\emph{Smooth theta divisors near regular cusps.} Lemma~\ref{lem:nofurther} gives more than the count of the fibre: on the paths of Theorems~\ref{thm:troplimit}, \ref{thm:troplimit2} and~\ref{thm:troplimit3} the theta divisor $\Theta_{\tau_t}$ is smooth for large $t$, uniformly in the real parts. For a form $Q$ with simplicial Delaunay subdivision, applying this to sequences shows that there are a neighbourhood $U$ of $Q$ and $T<\infty$ such that $\Theta_\tau$ is smooth for all $\tau$ with $2\pi\Imm\tau/t\in U$ and $t>T$. Theta divisors of Jacobians of genus $g\ge4$ and of decomposable abelian varieties are singular. So for simplicial $Q$ and $g\ge4$ this proves the last statement of Theorem~\ref{thm:nojac} without \cite{ABr,BMV,MV}, and for every $g$ it shows that the Andreotti--Mayer locus of singular theta divisors can approach the cusp of $Q$ only through non-simplicial cells whose coefficient vectors leave the regular set. At the cusp of $K_{3,3}$ this is the singular phase of the six-vertex cells, where the Jacobians are (Corollary~\ref{cor:circuitcollide}). For the component of vanishing theta-nulls the statement can be seen directly: the leading terms of $\theta(\tau a+b\mid\tau)$, $a,b\in\{0,\frac12\}^g$, come from the points of $a+\Z^g$ of minimal $Q$-norm, which correspond to the vertices of a centrally symmetric face of the Delaunay subdivision centred at $-a$; in a simplicial subdivision this is a point or a segment, and for an even characteristic the two terms do not cancel. We have not found the general statement in the literature on the boundary of the Andreotti--Mayer loci.

\subsection{Realizable phases}\label{subsec:realphases}
\begin{lemma}[realizable phases]\label{lem:realphases}
Let $Q>0$, let $X$ be real symmetric and $\tau_t=X+\frac{it}{2\pi}Q$. For a non-simplicial Delaunay cell $D$ of $Q$, with vertices $m_i$ and a basis $c^{(1)},\dots,c^{(r)}$ of its affine relations, put $M^{(j)}_D=\sum_ic^{(j)}_im_im_i^{\mathsf T}$.
\begin{enumerate}
\item[(a)] $A_{D,t}=\bigl(e^{\pi i\operatorname{tr}(XM^{(j)}_D)}\bigr)_j$, independent of $t$.
\item[(b)] The map $X\mapsto(A_D(X))_D$ is a surjective homomorphism from the real symmetric matrices onto a subtorus $T_Q$ of $\prod_D(S^1)^{r_D}$, the product over the classes of non-simplicial cells.
\item[(c)] Suppose that for every non-simplicial cell $D$ the matrices $M^{(1)}_D,\dots,M^{(r)}_D$ are linearly independent, that is, no non-zero affine relation $c$ among the vertices of $D$ satisfies $\sum_ic_iP(m_i)=0$ for all polynomials $P$ of degree $\le2$. Then the set of $X$ for which $A_D(X)\notin B_D$ for all $D$ is open and dense, and for $X$ in a compact subset of it the phase classes stay in a compact subset of the good locus, so alternative~(1) of Theorem~\ref{thm:troplimit3} applies to $X_t=X$ and $Q_t=Q$.
\item[(d)] The criterion in (c) holds for every cell with one relation and $M_D\ne0$. It fails for the unit cube in dimension $g\ge4$, a Delaunay cell of $(\Z^g,I)$, since its vertices satisfy $\sum_v(-1)^{|v|}P(v)=0$ for all polynomials of degree $<g$. For such cells the realizable phases lie in a proper subtorus, and the hypothesis of Theorem~\ref{thm:troplimit3} has to be checked on it.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) In the localization of Step~1 of the proof of Theorem~\ref{thm:troplimit3}, the coefficient of $m$ near $-\tau_tp$ is $e^{\pi i(m-p)^{\mathsf T}\tau_t(m-p)}$, and for $m\in D$ its modulus $e^{-\frac t2Q[m-p]}$ is common to the vertices. So $\alpha_{i,t}=e^{\pi i(m_i-p)^{\mathsf T}X(m_i-p)}$ up to a common factor, and $\prod_i\alpha_{i,t}^{c_i}=e^{\pi i\operatorname{tr}(X\sum_ic_i(m_i-p)(m_i-p)^{\mathsf T})}$. Since $\sum_ic_i=0$ and $\sum_ic_im_i=0$, the matrix in the trace is $\sum_ic_im_im_i^{\mathsf T}$.

(b) The map is $X\mapsto\exp(\pi i\,L(X))$ with the linear map $L(X)=(\operatorname{tr}(XM^{(j)}_D))_{D,j}$. The real linear relations among the integral matrices $M^{(j)}_D$ are spanned by rational ones, so the image of $L$ is a rational subspace, and its image in the torus is a closed subtorus $T_Q$, onto which the map is a surjective homomorphism, hence open.

(c) Under the hypothesis the projection of $T_Q$ to the factor of $D$ is onto $(S^1)^{r_D}$. By the paragraph after Theorem~\ref{thm:troplimit3}, $B_D$ is contained in the trace of a proper complex algebraic set on the totally real torus, hence contained in the zero set of a real-analytic function which does not vanish identically, and so closed and nowhere dense. Its preimage in $T_Q$ under the surjective homomorphism of tori is closed and nowhere dense, and so is the finite union over $D$. The preimage of the complement under the open map of (b) is open and dense. The image of a compact subset is a compact set disjoint from the closed sets $B_D$. The quadratic reformulation holds because $\sum_ia_jc^{(j)}_i=0$ and $\sum_ia_jc^{(j)}_im_i=0$ already hold for every combination of relations.

(d) For one relation linear independence means $M_D\ne0$. For the cube, the alternating sum over the vertices is a finite difference of order $g$, which annihilates polynomials of degree $<g$; for $g\ge4$ this includes the quadratic ones and gives a non-zero affine relation with $M=0$.
\end{proof}

\subsection{A banana cusp where the smooth-locus trace loses cells}\label{subsec:banana}
For the trace $\Psi$, the regularity hypotheses of Theorems~\ref{thm:A} and~\ref{thm:troplimit3} cannot be dropped, even along smooth Jacobians and for a direction fixed in advance. Let $g\ge3$, $n=g+1$, $L=\{m\in\Z^n:\sum_im_i=0\}$ and $Q(x,y)=\sum_i\ell_ix_iy_i$ on $L_\R$, with $\ell_i>0$. This is the period form of the banana graph: two vertices joined by $n$ edges. We use the basis $e_j-e_n$, $j<n$, of $L$, and write $f^\flat=(f_1,\dots,f_g)^{\mathsf T}$ for the coordinates of $f\in L_\R$. Put $\sigma=\sum_i\ell_if_i$, $h_i(z)=e^{-iz\ell_if_i}$ and
\[
D(h)=\sum_if_i\prod_{j\ne i}(h_j-1)=\sum_{\emptyset\ne I\subsetneq\{1,\dots,n\}}(-1)^{n-|I|}\Bigl(\sum_{i\in I}f_i\Bigr)\prod_{i\in I}h_i ,
\]
and let $D_k$ be its part of degree $k$ in $h$. The second expression follows by expanding the products and using $\sum_if_i=0$. For a subset $S$ put $\nu_S=\sum_i\ell_if_i(\frac12-\mathbf 1_S(i))$, so that $e^{iz\sigma/2}\prod_{i\in S}h_i=e^{iz\nu_S}$.

\begin{theorem}[loss of cells at a banana cusp]\label{thm:banana}
Fix $g\ge3$, the lengths $\ell_i$, and a real $f\in L_\R$ such that
\begin{enumerate}
\item[(1)] $\sum_{i\in S}f_i\ne0$ for every non-empty proper subset $S\subset\{1,\dots,n\}$;
\item[(2)] the $2^n-2$ numbers $\nu_S$ for these subsets are distinct.
\end{enumerate}
These conditions hold outside finitely many hyperplanes. There are smooth hyperelliptic curves $C_t$, $t\ge t_0$, with marked period matrices
\[
\tau_t=\frac{it}{2\pi}Q+U_t,\qquad U_t\to U\ \text{complex symmetric},
\]
such that, with $Q_t=\frac{2\pi}t\Imm\tau_t$ and $b_t=Q_tf^\flat$:
\begin{enumerate}
\item[(a)] the fibre of the Gauss map of $\Theta_{\mathrm{sm}}$ over $[v_t]$ consists of exactly two points, and the restricted Hessian is non-degenerate at both; so $\Psi_{\tau_t,b_t}$ is defined as in Section~\ref{sec:gausstrace} and has two terms;
\item[(b)] with the normalizing constants $N_t$ of Theorem~\ref{thm:troplimit} and a constant $k\ne0$,
\[
N_t\Psi_{\tau_t,b_t}(z)\longrightarrow k\,e^{iz\sigma/2}\bigl(D_1+D_g\bigr)(h(z))\qquad\text{locally uniformly on }\C,
\]
whereas $z^gF_Q(z)=k\,e^{iz\sigma/2}D(h(z))$.
\end{enumerate}
The limit in \textup{(b)} has exactly the $2n$ frequencies $\nu_S$ with $|S|\in\{1,g\}$, and $z^gF_Q$ has all $2^n-2$ frequencies $\nu_S$. Since $2n<2^n-2$, no choice of scalar normalization gives the Fourier limit on this path.
\end{theorem}

Here $t\|Q_t-Q\|$ is bounded, so the path belongs to the regime of alternative~(2) of Theorem~\ref{thm:troplimit3}. By that theorem the coefficient vectors of the non-simplicial cells leave every compact subset of the good locus.

\begin{proof}
\emph{The centres.} We claim that there are distinct $a_1,\dots,a_n\in\C$, $a_n=0$, with
\[
\sum_i\frac{f_i}{x-a_i}=\frac1{\prod_i(x-a_i)} .\tag{$\dagger$}\label{eq:bananacentres}
\]
Put $a_n=0$ and impose $\sum_if_ia_i^k=0$ for $1\le k\le g-1$. These are $g-1$ homogeneous equations in $(a_1,\dots,a_g)$, so they have a non-zero solution. Suppose the $a_i$ take $r\le g$ distinct values. The equations of orders $0,\dots,r-1$ (order $0$ is $\sum f_i=0$) and the Vandermonde determinant of the distinct values show that the sum of the $f_i$ over each group of equal $a_i$ vanishes. By (1) there is only one group, so all $a_i=a_n=0$, a contradiction. Hence the $a_i$ are distinct. Expanding the left side of $(\dagger)$ at $x=\infty$, the numerator over the common denominator is the constant $\sum_if_ia_i^g$, and it is not zero by the full Vandermonde determinant. Rescale the $a_i$ to make it $1$.

For centres $a$ near this solution let $R_i(a)$ be the residue of $dx/\prod_j(x-a_j)$ at $a_i$. Then $\sum_iR_ia_i^k=0$ for $k<g$ and $=1$ for $k=g$, identically in $a$. If a variation with $da_n=0$ has $dR=0$, differentiation gives $\sum_{i<n}k\,a_i^{k-1}(f_i\,da_i)=0$ for $1\le k\le g$, a non-singular Vandermonde system; so $da=0$. Hence $a\mapsto R(a)$ is a local isomorphism from the centres with $a_n=0$ to $\{\sum R_i=0\}$.

\emph{The curves.} Consider
\[
C_{a,s}\colon\quad y^2=\prod_{i=1}^n\bigl((x-a_i)^2-s_i\bigr),\qquad\eta=dx/y .
\]
Fix disjoint circles $\sigma_i$ around the $a_i$, lifted to the sheet on which $y\sim\prod_i(x-a_i)$, and put $R_i(a,s)=\frac1{2\pi i}\int_{\sigma_i}\eta$. These functions are holomorphic near $s=0$, since the square roots can be expanded on the circles. They satisfy $\sum_iR_i=0$, because $\eta$ is holomorphic at infinity on this sheet, and $R_i(a,0)=R_i(a)$. By the implicit function theorem there is a holomorphic $a(s)$, $a_n(s)=0$, with $R_i(a(s),s)=f_i$ identically. For $s_i=e^{-t\ell_i}$ and $t$ large the $2n$ branch points are distinct, and $C_t=C_{a(s),s}$ is a smooth hyperelliptic curve of genus $g$.

The central fibre consists of two rational curves meeting in the $n$ points over the $a_i$, and near the $i$-th node the family is $(x-a_i+y_i)(x-a_i-y_i)=s_i$ with $y_i=y$ divided by a square root of the other factors. The vanishing cycles are the $\sigma_i$, and $\sum_i\sigma_i=0$ in homology. Take $A_j=\sigma_j$ for $j<n$ and $B_j$ crossing the $j$-th collar and returning through the $n$-th. By the Picard--Lefschetz formula and the boundedness of the regular part of the periods in plumbing coordinates \cite[Chapter~III]{Fay}, \cite{HN},
\[
\tau=\frac1{2\pi i}\sum_i\log s_i\,d_id_i^{\mathsf T}+U(a,s),
\]
with $d_i=e_i$ for $i<n$, $d_n=-(1,\dots,1)^{\mathsf T}$, and $U$ holomorphic near $s=0$. Since $\sum_i\ell_id_id_i^{\mathsf T}$ is the matrix of $Q$ in the basis $e_j-e_n$, this gives $\tau_t=\frac{it}{2\pi}Q+U_t$ with $U_t\to U(a(0),0)$. The $A$-periods of $\eta$ are $2\pi if_j$, so $\eta=2\pi i(f^\flat)^{\mathsf T}\omega$ in the normalized basis $\omega$. The direction of Section~\ref{sec:gausstrace} is $v_t=i(\Imm\tau_t)^{-1}b_t=\frac{2\pi i}tf^\flat$. So $[v_t]$ is the class of $\eta$, exactly, for every $t$.

\emph{The fibre.} Let $P_\pm$ be the two points over $x=\infty$. They are not branch points, they are exchanged by the hyperelliptic involution, and $(\eta)_0=(g-1)(P_++P_-)$. By Riemann's singularity theorem the points of $\Theta_{\mathrm{sm}}$ are the $A(D)-\Delta_R$ with $D$ effective of degree $g-1$ and $h^0(D)=1$, and the Gauss map sends such a point to the class of the unique differential vanishing on $D$. So the fibre over $[\eta]$ consists of the $D\le(g-1)(P_++P_-)$ with $h^0(D)=1$. A divisor $iP_++jP_-$ with $i,j\ge1$ contains the fibre $P_++P_-$ of the double cover, so $h^0\ge2$. For $D_\pm=(g-1)P_\pm$ the differentials $x^j\,dx/y$, $0\le j\le g-1$, have the distinct orders $g-1-j$ at $P_\pm$, so $h^0(K-D_\pm)=1$ and $h^0(D_\pm)=1$. The fibre therefore consists of the two points $\zeta_\pm=A(D_\pm)-\Delta_R$, and they are distinct.

Near $D_\pm$ the Abel map is a local isomorphism of $C^{(g-1)}$ onto $\Theta_{\mathrm{sm}}$. In these coordinates the Gauss map is the symmetric power of the hyperelliptic projection $\pi\colon C\to\P^1$: the differential vanishing on $D$ is $P(x)\,dx/y$, where $P$ has the zero divisor $\pi(D)$, and $(\P^1)^{(g-1)}$ is identified with the projective space of canonical differentials by $P$. This holds for reduced $D$, hence for all $D$ near $D_\pm$. Since $\pi$ is a local isomorphism at $P_\pm$, so is its symmetric power at $(g-1)P_\pm$, although this divisor is not reduced. So the Gauss map is unramified at $\zeta_\pm$, which is the non-degeneracy of the restricted Hessian. This proves (a).

\emph{The Delaunay cells.} For $v\in\Z^n$ the function $\sum_i\ell_i(m_i-v_i)(m_i-v_i-1)$ on $\Z^n$ is the difference of $\sum_i\ell_im_i^2$ and an affine function, it is non-negative, and it vanishes exactly on $v+\{0,1\}^n$. So the Delaunay cells of $(L,Q)$ are the slices of the unit cubes by $L_\R$: for $\sum_iv_i=-k$, $1\le k\le n-1$, the hypersimplex with vertices $v+\mathbf 1_S$, $|S|=k$. Its circumcentre is $p=\pi_\ell(v+\frac12\mathbf 1)$, with $\pi_\ell$ the projection to $L_\R$ orthogonal for $\sum_i\ell_ix_iy_i$, and $Q(f,p-m)=\nu_S$ for $m=v+\mathbf 1_S$. The cells with $k=1$ and $k=n-1$ are unimodular simplices, with one class each, and the others are not simplices. So the vertices of $\operatorname{Vor}(0)$ are the points $q_S=\pi_\ell(\frac12\mathbf 1-\mathbf 1_S)$, with frequencies $\nu_S$, and $q_S$ is a simple vertex for $|S|\in\{1,g\}$.

\emph{The two simplex charts.} The localization of Step~1 of the proof of Theorem~\ref{thm:troplimit3} at a Delaunay simplex uses only that simplex: its vertices are the nearest lattice points to its $Q_t$-circumcentre, with a uniform gap, for all $Q_t\to Q$ and uniformly in the real parts. For the simplex with $k=1$ the model solution of $\sum_iX_i=0$, $\sum_iX_im_i=f$ is $X_i=f_i$, and for $k=n-1$ it is $X_i=-f_i$. All coordinates are non-zero by (1). So each chart contains exactly one Gauss point for large $t$, it is simple, and its summand, multiplied by $N_t$, converges locally uniformly to
\[
\frac1{\vol}\sum_{i}r_{q}e^{izQ(f,q)},\qquad q=q_{\{i\}}\ \text{resp.}\ q=q_{\{i\}^c},
\]
with the Brion coefficients $r_q$ of these simple vertices (Proposition~\ref{prop:vertexsum}). The two charts are distinct modulo periods, so by (a) their points are $\zeta_\pm$ and there are no other terms. No statement about the other cells is used.

\emph{Comparison.} For the banana graph $|V|=2$, the reduced matrix $L_y+i\Lambda_f$ is the scalar $\sum_iy_i$, and the formula for $F_{\Gamma,f}$ at the beginning of Section~\ref{sec:degen} \cite[Theorem~6.2]{Core} reads $F_Q(z)=c_0z\prod_i\operatorname{sinc}\theta_i\cdot\sum_if_i\cot\theta_i$ with $\theta_i=\frac12\ell_if_iz$. Since $1/(h_i-1)=\frac i2(\cot\theta_i+i)$ and $\sum_if_i=0$,
\[
D(h)=\prod_j(h_j-1)\cdot\frac i2\sum_if_i\cot\theta_i ,
\]
and $\prod_j(h_j-1)$ is a constant times $e^{-iz\sigma/2}\prod_j\sin\theta_j$. Hence $z^gF_Q=k\,e^{iz\sigma/2}D(h)$ with $k\ne0$. By (1) and (2) this is an exponential polynomial with $2^n-2$ distinct frequencies $\nu_S$ and non-zero coefficients. Comparing with the Brion formula $\vol\cdot z^gF_Q=\sum_qr_qe^{izQ(f,q)}$ identifies $r_{q_S}e^{iz\nu_S}/\vol$ with the monomial of $S$. The sum of the two simplex packets is the part with $|S|\in\{1,g\}$, which is (b).
\end{proof}

\begin{corollary}[non-real zeros on a path of smooth Jacobians]\label{cor:banananonreal}
Let $g=4$, $\ell_i=1$ and $f=(12,6,3,-11,-10)$. On the path of Theorem~\ref{thm:banana}, for every large $t$ the trace $\Psi_{\tau_t,b_t}$ has a simple zero $z_t\to iy_*$, where $y_*=0.33568952\ldots\in(\log\frac43,\log\frac32)$ is the unique positive zero of $\sum_jf_j\cosh(f_jy)$. Both points of the fibre are smooth and unramified. The Fourier transform $F_Q$ has only real zeros. The same holds for all $f$ in a neighbourhood of this one in $L_\R$, with the path constructed after $f$.
\end{corollary}
\begin{proof}
The thirty sums of $f$ over non-empty proper subsets are $\pm1,\dots,\pm12,\pm15,\pm18,\pm21$, distinct and non-zero, and $\sigma=0$. Here $D_1+D_4=2\sum_jf_j\cos(f_jz)$, so the limit in Theorem~\ref{thm:banana}(b) is a non-zero multiple of $P(z)=\sum_jf_j\cos(f_jz)$. Put $H(y)=P(iy)=\sum_{k\ge1}m_ky^{2k}/(2k)!$ with $m_k=\sum_jf_j^{2k+1}$. Then $m_1=-360$, $m_2=-4200$, and $m_k>0$ for $k\ge3$, since $(\frac{11}{12})^7+(\frac{10}{12})^7<1$. So $H(y)/y^4$ is strictly increasing on $y>0$ from $-\infty$ to $+\infty$, and $H$ has exactly one positive zero, which is simple. The values $H(\log\frac43)<0<H(\log\frac32)$ give the bracket. Hurwitz's theorem gives the zeros $z_t$. All zeros of $F_Q$ are real by \cite[Corollary~6.5]{Core}; directly, off the real axis $\prod_j(h_j-1)\ne0$ and all $|f_j|\cot(\frac12|f_j|z)$ have imaginary parts of the same strict sign. The simple zero of $H$ persists under small real changes of $f$, and conditions (1), (2) are open.
\end{proof}

\begin{corollary}[the curve divisor restores the missing cells]\label{cor:bananadivisor}
On the path of Theorem~\ref{thm:banana} let $\kappa_t$ be the class with vanishing $A$-periods and $B$-periods $-b_t$. Then $Z(C_t,\kappa_t)$ converges on compact sets to the zero divisor of $z^gF_Q$. In particular $\ord_0\Delta_{C_t,\kappa_t}=g$ and $Z(C_t,\kappa_t)$ has no points in a given compact subset of $\C\setminus\R$ for large $t$, and $Z(C_t,\kappa_t)$ differs from the zero divisor of $\Psi_{\tau_t,b_t}$. For each large $t$, $Z(C_t,\kappa_t)$ is the limit of the zero divisors of $\Psi_{\tau_t,b'}$ as $b'\to b_t$ through directions with reduced canonical divisor.
\end{corollary}
\begin{proof}
The family $C_{a,s}$ is of the kind allowed in Theorem~\ref{thm:Bgeneral}(a), with the charts $\xi_i=x-a_i+y_i$, $\zeta_i=x-a_i-y_i$, $\xi_i\zeta_i=s_i$ and the parameter $a$, and $b_t=Q_tf^\flat\to Qf^\flat$ as in (b). The stable differential $\omega_f$ has a zero of order $g-1$ on each component. Theorem~\ref{thm:Bgeneral} gives the convergence, and the order at $0$ follows since $z^gF_Q$ has order exactly $g$ there and $\ord_0\Delta\ge g$ (Proposition~\ref{prop:pairing}). The limits of the two divisors differ by Theorem~\ref{thm:banana}(b). The last statement is Proposition~\ref{prop:dircompletion}.
\end{proof}

\begin{remark}[scope of the example]\label{rem:bananascope}
(i) The curves are smooth, but their theta divisors are singular, and the direction is exceptional on each $C_t$: the canonical divisor $(g-1)(P_++P_-)$ is not reduced. So Theorem~\ref{thm:A} does not apply. For a plumbing of the banana curve with component markings in general position, or for a general direction on the given path, $\omega_f$ has simple zeros and Theorems~\ref{thm:A} and~\ref{thm:B} do apply (Proposition~\ref{prop:genericsimple}). The path is adapted to the direction. The example says nothing about abelian varieties with smooth theta divisor.

(ii) In Corollary~\ref{cor:banananonreal} the limit has order $2$ at $z=0$, since $P''(0)=-m_1\ne0$, whereas $z^4F_Q$ and $\Delta_{C_t,\kappa_t}$ have order $4$. The trace identities of Proposition~\ref{prop:c1} fail for the two-point fibre: the terms of the points which have moved into the singular locus are missing.

(iii) For a general direction $b'$ near $b_t$ on the fixed curve $C_t$ the fibre has $2^{g-1}$ points, and $2^{g-1}-2$ of them tend to singular points of $\Theta$ as $b'\to b_t$. Corollary~\ref{cor:bananadivisor} is a statement about zero divisors. The scalar version, that $\Psi_{\tau_t,b'}$ itself has a limit as $b'\to b_t$ which, with the normalization $N_t$, tends to $z^gF_Q$, requires in addition the comparison of normalizations through a surviving branch; on the nodal curve the determinant is $D(h)$ and the two surviving Laplace terms are $D_1$ and $D_g$. We do not prove the scalar version here.

(iv) In terms of cells: by the proof of Theorem~\ref{thm:banana}, $k\,e^{iz\sigma/2}D_j(h(z))$ is, up to a constant common to all $j$, the Brion packet \cite[Section~2]{FayP} of the class of the hypersimplex $\Delta(j,n)$, $1\le j\le g$, and $z^gF_Q$ is the sum of these $g$ packets. The trace over the smooth locus keeps the packets of the two classes of simplices, $j=1$ and $j=g$. What it loses on these paths is the sum of the packets of the classes which are not simplices; for $g=4$ this is $D_2+D_3$, with $20$ of the $30$ frequencies. At the banana point the three-term relations of the two adjacent prism walls involve pieces of these packets which depend on the wall \cite[Remark~3.4]{FayP}.
\end{remark}

\section{Zeros near the cusp}\label{sec:zeros}
This section collects what the location of the zeros shows near a graph cusp. On compact sets the zeros converge to those of $z^gF$: for curves by Theorems~\ref{thm:B} and~\ref{thm:Bgeneral}, with Corollary~\ref{cor:forward}, and for principally polarized abelian varieties by the theorems of Section~\ref{sec:cusp}. This gives an asymptotic criterion (Section~\ref{subsec:zeroscompact}) and, at the level of sets, its converse (Section~\ref{subsec:nearcusp}). Away from compact sets the zeros of Jacobians at trivalent cusps avoid whole horizontal bands (Section~\ref{subsec:hband}), while at the cusp of $K_{3,3}$ there are fourfolds which are not Jacobians, with the same limit on compact sets, whose zeros enter a fixed band at horizontal distance of order $t$ (Section~\ref{subsec:K33}).

\subsection{Compact sets}\label{subsec:zeroscompact}
\begin{corollary}[a classical asymptotic Schottky criterion]\label{cor:classical}
\textup{(i)} Suppose the family satisfies Theorem~\ref{thm:B} and the hypotheses of Theorem~\ref{thm:A} on its sufficiently small smooth fibres. For each compact $K\subset\C\setminus\R$, $\Psi_{\tau(C_s),b}$ has no zeros on $K$ for all sufficiently large $t$. \textup{(ii)} Let $Q$ be as in Theorem~\ref{thm:troplimit} and assume that $F_Q$ has a non-real zero $z_0$ along $f$ \textup{(}by \cite{Core} this happens for some $f$ whenever $Q$ is not the period form of a metric graph\textup{)}. Then for every principally polarized abelian variety with period matrix $\tau_t$ as in Theorem~\ref{thm:troplimit}, $\Psi_{\tau_t,Q_tf}$ has a zero $z_t\to z_0$. \textup{(iii)} In the situation of \textup{(ii)}, with $\Imm z_0>0$ and $\delta=\frac12\Imm z_0$, for every large $t$ the non-real zeros of $\Psi_{\tau_t,Q_tf}$ recur along the whole real direction: there is $\ell_t>0$ such that every interval of length $\ell_t$ contains the real part of a zero $z$ with $\delta\le\Imm z\le\frac32\Imm z_0$, and these zeros have positive lower density.
\end{corollary}
\begin{proof}
(i) Theorem~\ref{thm:A} identifies the two zero divisors on $\C$; apply Corollary~\ref{cor:forward}. (ii) Apply Hurwitz's theorem to Theorem~\ref{thm:troplimit}. (iii) For every $\tau$ and $b$, $\Psi_{\tau,b}$ is a uniformly almost periodic function in every horizontal strip $|\Imm z|\le Y$: expanding each theta function of the summands in its Fourier series, it is the generalized Dirichlet series $\sum_j\sum_nw_je^{\pi in^{\mathsf T}\tau n-2\pi in^{\mathsf T}\zeta_j}e^{iz(h_j+n^{\mathsf T}b)}$, whose terms are bounded on the strip by $|w_j|e^{-\pi n^{\mathsf T}(\Imm\tau)n+2\pi|n||\Imm\zeta_j|+Y(|h_j|+|n||b|)}$, a summable bound since $\Imm\tau>0$. Fix $t$ so large that $|z_t-z_0|<\frac14\Imm z_0$, choose $r\in(0,\frac14\Imm z_0)$ such that $\Psi=\Psi_{\tau_t,Q_tf}$ has no zero on the circle $|z-z_t|=r$, and let $\mu>0$ be the minimum of $|\Psi|$ on it. By Bohr's theorem the real $\eta$ with $\sup_{|\Imm z|\le Y}|\Psi(z+\eta)-\Psi(z)|<\mu$, $Y=2\Imm z_0$, form a relatively dense set. For each of them Rouch\'e's theorem gives a zero of $\Psi$ in the disc $|z-z_t-\eta|<r$, and its imaginary part lies between $\delta$ and $\frac32\Imm z_0$. Choosing the $\eta$ in disjoint intervals gives the density bound.
\end{proof}

\noindent For $g\le3$ every positive definite $Q$ is a graph period form. In higher genus, part (ii) applies in non-graph directions where the limiting transform has a non-real zero. Theorem~\ref{thm:nojac} excludes Jacobians near the corresponding non-graph cusps. For every non-zero Gauss trace defined on a finite regular fibre, almost periodicity in strips makes its non-real zeros recur at bounded gaps along the real direction as soon as one such zero exists.

\begin{corollary}\label{cor:allcusps}
For a metric graph with generic edge lengths the conclusions of Corollary~\ref{cor:graphcusp} hold along the paths of Theorem~\ref{thm:troplimit3}. For a non-cographic $Q$ and a direction satisfying Theorem~\ref{thm:troplimit3} in which $F_Q$ has a non-real zero, the corresponding assertion of Corollary~\ref{cor:classical}\textup{(ii)} holds on those paths. Both conclusions follow by locally uniform convergence and Hurwitz's theorem.
\end{corollary}

\medskip\noindent\textbf{One direction suffices away from zonotopes.} By \cite[Theorem~13.1]{Core}, if a full-dimensional convex polytope is not a zonotope, then the directions along which its Fourier transform has only real zeros lie in countably many hyperplanes and one algebraic hypersurface. So the quantifier ``all directions'' in the Fourier--Schottky criterion can be replaced by ``a set of directions of positive measure'' (\cite[Corollary~13.4]{Core}), and at the cusps this gives the following.

\begin{corollary}[almost every direction at a non-zonotopal cusp]\label{cor:onedir}
Let $Q>0$ be a form whose Voronoi cell is not a zonotope. Then for almost every $f\in\R^g$ the function $F_{Q,f}$ has a non-real zero. Consequently, under the hypotheses of Corollary~\ref{cor:classical}\textup{(ii)} or of Corollary~\ref{cor:allcusps}, for almost every direction $f$ the Gauss traces $\Psi_{\tau_t,Q_tf}$ have non-real zeros converging to those of $F_{Q,f}$, recurring as in Corollary~\ref{cor:classical}\textup{(iii)}. A single direction chosen uniformly at random detects the non-Jacobian behaviour with probability one.
\end{corollary}
\begin{proof}
$F_{Q,f}$ is the Fourier transform of the Voronoi cell along $u=Qf$, and $f\mapsto Qf$ preserves null sets. Apply \cite[Theorem~13.1]{Core} and the cited corollaries.
\end{proof}

\noindent The forms whose Voronoi cell is a zonotope are those of regular matroids \cite{ER94,Core}. For these the one-direction question reduces to positive integral weights \cite[Corollary~13.5]{Core}. For $K_5$ with unit weights the good directions lie in countably many hyperplanes \cite[Theorem~A.7]{Core}; for the other non-cographic regular configurations with integral weights it is open whether the good directions can contain an open set.

\subsection{Curves near a cusp}\label{subsec:nearcusp}
The converse of Corollary~\ref{cor:classical}\textup{(i)} holds at the level of sets.
\begin{theorem}[curves near a cusp]\label{thm:nojac}
Let $Q>0$ be a positive definite form on $\R^g$, $g\ge2$. The following are equivalent: \textup{(1)} there are smooth curves with marked period matrices $\tau_j$ and $t_j\to\infty$ with $2\pi\Imm\tau_j/t_j\to Q$; \textup{(2)} $Q$ is the period form of a metric graph; \textup{(3)} $\operatorname{Vor}(\Z^g,Q)$ has only real Fourier zeros along every line. In particular, if $\operatorname{Vor}(\Z^g,Q)$ has a non-real Fourier zero in some direction, there are a neighbourhood $U$ of $Q$ and $T<\infty$ such that no $\tau$ with $2\pi\Imm\tau/t\in U$, $t>T$, is the period matrix of a smooth curve, uniformly in $\Ree\tau$.
\end{theorem}
\begin{proof}
(2)$\Leftrightarrow$(3) is the Fourier--Schottky theorem \cite[Theorem~1.1]{Core}, and (2)$\Rightarrow$(1) follows from the period expansion $\tau=\frac{it}{2\pi}Q_\Gamma+O(1)$ of the plumbing families of a stable curve with rational components and dual graph $\Gamma$ used in Section~\ref{sec:degen} \cite{Fay,HN}. We prove (1)$\Rightarrow$(2). We use three facts from the literature. (i) The Torelli map extends to a morphism $\bar t\colon\overline{\mathcal M}_g\to\overline{\mathcal A}_g^{\mathrm{Vor}}$ to the toroidal compactification for the second Voronoi fan \cite{ABr}. (ii) For a stable curve $C_0$ with dual graph $\Gamma$, $\bar t(C_0)$ lies in the stratum of the cone $\sigma(\Gamma)=\{\sum_e\ell_e\,x_ex_e^{\mathsf T}:\ell_e\ge0\}$, where the $x_e$ are the coordinate functionals of the edges on $H_1(\Gamma,\Z)$, and this cone is a cone of the second Voronoi fan in the forms on $H_1(\Gamma,\R)$ \cite{ABr,BMV,MV}. (iii) The second Voronoi fan is locally finite on the cone of positive definite forms.

Write $\tau_j=X_j+iY_j$ with $Y_j/t_j\to Q/2\pi$. By (iii) only finitely many cones of the fan meet a neighbourhood of the ray of $Q$, so after passing to a subsequence all $Y_j$ lie in one cone $\sigma$. Triangulate $\sigma$ without new rays and pass to a subsequence in one simplicial cone, with rays $v_1,\dots,v_m$ among those of $\sigma$. Write $Y_j=\sum_ks_{jk}v_k$, $s_{jk}\ge0$. After a further subsequence every $s_{jk}$ converges or tends to $\infty$. Let $K$ be the set of $k$ with $s_{jk}\to\infty$, and $\sigma'$ the smallest face of $\sigma$ containing $v_k$, $k\in K$. Then $Q/2\pi=\lim Y_j/t_j=\sum_{k\in K}\lim(s_{jk}/t_j)\,v_k\in\sigma'$. Moreover the distance of $\sum_{k\in K}s_{jk}v_k$ to every facet of $\sigma'$ tends to $\infty$, because no facet contains all $v_k$, $k\in K$, while the rest of $Y_j$ stays bounded. Since $X_j$ may be reduced modulo $\Z^{g\times g}$, the points $[\tau_j]$ converge in $\overline{\mathcal A}_g^{\mathrm{Vor}}$ to a point of the stratum of $\sigma'$.

Now let $C_j$ be the curves, and pass to a subsequence with $C_j\to C_0$ in $\overline{\mathcal M}_g$. By (i), $\bar t(C_0)=\lim[\tau_j]$ lies in the stratum of $\sigma'$, and by (ii) in that of $\sigma(\Gamma)$, $\Gamma$ the dual graph of $C_0$. Strata correspond to $\mathrm{GL}_g(\Z)$-orbits of cones, so $\sigma'=\gamma\,\sigma(\Gamma)\gamma^{\mathsf T}$ for some $\gamma\in\mathrm{GL}_g(\Z)$. Since $\sigma'$ contains the positive definite form $Q$, $H_1(\Gamma)$ has rank $g$, so all components of $C_0$ are rational, and $Q=\gamma\bigl(\sum_e\ell_ex_ex_e^{\mathsf T}\bigr)\gamma^{\mathsf T}$ with $\ell_e\ge0$. Contracting the edges with $\ell_e=0$ gives a metric graph of genus $g$, because $Q$ is non-degenerate, whose period form is $Q$ in the basis given by $\gamma$. This is (2).

For the last statement, suppose there are no such $U$ and $T$. Then there are smooth curves with period matrices $\tau_j$ and $t_j\to\infty$, $2\pi Y_j/t_j\to Q$. By (1)$\Rightarrow$(2)$\Rightarrow$(3), $\operatorname{Vor}(\Z^g,Q)$ has only real Fourier zeros along every line, a contradiction.
\end{proof}

\noindent Theorem~\ref{thm:nojac} contains little that is new. The equivalence (1)$\Leftrightarrow$(2) is a consequence of the extension of the Torelli map to the second Voronoi compactification \cite{ABr,BMV,MV}; we include the argument because we have not found it stated in this form. The equivalence with (3) is \cite[Theorem~1.1]{Core}, and the theorem depends on it. The Gauss trace is not used. The theorem serves to locate the cusps at which Corollary~\ref{cor:classical}(ii) applies.

\begin{remark}[individual theta quotients]\label{rem:noquotient}
If $\tau_j$ is as in (1) with $Q>0$, $f$ satisfies $k^{\mathsf T}Qf\ne0$ for all $0\ne k\in\Z^g$, and the quotients $\theta(w_j-\frac z{2\pi}Q_jf\mid\tau_j)/\theta(w_j\mid\tau_j)$ converge locally uniformly, then the limit is $e^{i\lambda z}$ times an exponential polynomial with finitely many real frequencies (only the lattice points of one Delaunay cell survive); by Riemann--Lebesgue it is not the Fourier transform of a Voronoi cell. This is why Theorem~\ref{thm:B} uses a different object.
\end{remark}

\subsection{Horizontal bands}\label{subsec:hband}
\begin{theorem}[horizontal bands]\label{thm:hband}
Let $C_s$ and $\kappa_s$ be as in Theorem~\ref{thm:B}, without the assumption that $\omega_f$ has simple zeros, and let $0<\varepsilon<R$.
\begin{enumerate}
\item[(a)] If $\Gamma$ is trivalent, then $Z(C_s,\kappa_s)\cap\{z:\varepsilon\le|\Imm z|\le R\}=\emptyset$ for all sufficiently large $t$.
\item[(b)] For arbitrary valences there is $c>0$ such that $Z(C_s,\kappa_s)\cap\{z:\varepsilon\le|\Imm z|\le R,\ |\Ree z|\le ct\}=\emptyset$ for all sufficiently large $t$.
\end{enumerate}
Both statements hold uniformly in the arguments of $s$. Where the canonical divisor of $\Omega_s$ is reduced, they hold for the zeros of the Gauss trace $\Psi_{\tau(C_s),b_s}$ by Theorem~\ref{thm:A}.
\end{theorem}
\begin{proof}
(a) Suppose not. Then there are $t_n\to\infty$, plumbings $s_n$ and zeros $z_n=x_n+iy_n$ of $\Delta_{C_{s_n},\kappa_{s_n}}$ with $\varepsilon\le|y_n|\le R$. After passing to a subsequence, $y_n\to y_0$ with $\varepsilon\le|y_0|\le R$, and the arguments of $s_n$ converge. No bound on $x_n$ is available, and none is used.

\emph{Independent transitions.} Define the bundle $\mathcal L$ of Step~2 of Section~\ref{sec:proofB} with independent transitions $h=(h_e)\in(\C^*)^E$ in place of $h_e(z)$; the substitution $h_e=e^{-iz\ell_ef_e}$ gives back the bundle of Step~2. At $z_n$, $|h_e|=e^{y_n\ell_ef_e}$, so $h(z_n)$ stays in a compact product of annuli, and after passing to a subsequence $h_e(z_n)$ converges to a limit $h_e^\infty$ with $|h_e^\infty|=e^{y_0\ell_ef_e}\ne1$. Fix an auxiliary point $R_0$ as in Definition~\ref{def:interp}. For every $(s,h)$, $H^0(\mathcal L_{s,h}^{-1}(-R_0))=0$: on $C_0$ a section vanishes on the component containing $R_0$, where its degree is $-1$, and, the transitions being non-zero and $\Gamma$ connected, on every component; on the smooth fibres the degree is negative. By duality $H^1(\omega\otimes\mathcal L_{s,h}(R_0))=0$, and by Grauert's theorem the twisted differentials with at most a simple pole at $R_0$ form a vector bundle of rank $g$ over the base times this compact set of transitions, with base change. We choose local frames of it.

\emph{The frames without a bound on $\Ree z$.} In Step~3 the primitives $H_v$ are $O(1/t)$ on the thick parts. Across an edge $e$ of a spanning tree the comparison factor is $e^{izd_{e,s}}$ with $d_{e,s}=\ell_ef_e+H_e-H_{q_e}$, which is real and $O(1/t)$ in the orientation of that step. Its modulus $e^{-y_nd_{e,s}}$ tends to $1$ whatever $x_n$ is, but its argument $x_nd_{e,s}$ need not tend to $0$. The same holds for the factors $e^{-izH_v}$ at the interpolation points. We normalize the frame at the root and remove the non-zero factor of the residue row.

\emph{Trivalent graphs.} Every component carries exactly one point of $D_0$, which is simple, and exactly one point of $D_s$ converges to it. After passing to a subsequence the remaining factors, of modulus tending to $1$, converge on each component to a unit phase, which we absorb into the frame $e_v$ of that component; this multiplies the edge transitions by unit factors. In the local frames above the matrices of the interpolation maps therefore converge to the matrix of the interpolation map of $C_0$ with edge transitions $e^{-i\varphi_e+y_0\ell_ef_e}$, $\varphi_e\in\R$; the ordinary differentials converge modulo the line of the limiting stable differential, as in Step~4. All transitions have modulus different from $1$. The elimination of the edge residues in Lemma~\ref{lem:residue} and Proposition~\ref{prop:nodalkernel} therefore reduces the kernel of the limit to the kernel of the rooted matrix $L_\eta+i\Lambda_f$, where
\[
\eta_e=f_e\cot\frac{\varphi_e+iy_0\ell_ef_e}2,\qquad\Imm\eta_e=-\frac{f_e\sinh(y_0\ell_ef_e)}{\cosh(y_0\ell_ef_e)-\cos\varphi_e}.
\]
All $\Imm\eta_e$ are non-zero and have the sign of $-y_0$. Since $i\Lambda_f$ is Hermitian, for a vector $\xi$ with root coordinate zero the imaginary part of $\xi^*(L_\eta+i\Lambda_f)\xi$ is $\sum_e\Imm\eta_e\,|\xi_{p_e}-\xi_{q_e}|^2$, which is definite on such vectors because $\Gamma$ is connected. So the limit is invertible, whereas the interpolation maps along the sequence were singular. This contradiction proves (a).

(b) First let $z_n$ be as above with $|x_n|/t_n\to0$. Then the comparison factors themselves tend to $1$. At multiple points we use the local polynomial $P_s$ and the bounded Hermite interpolation polynomial $q_s$ of Lemma~\ref{lem:critvalues} and Theorem~\ref{thm:Bgeneral}: on a fixed disc the factors from the holomorphic primitive, with exponents $O(|z|/t)$, and $e^{\frac{iz}{2t}q_s}$ tend to $1$ uniformly. By the integral formula for the remainder modulo $P_s$ the evaluation maps converge, including the jets at multiple points, and the same definiteness gives a contradiction. If no $c>0$ has the property (b), choose for $c=1/n$ a counterexample with $t_n\ge n$; then $|x_n|/t_n\le1/n\to0$, which has just been excluded.
\end{proof}

\subsection{Two families at the cusp of $K_{3,3}$}\label{subsec:K33}
Theorem~\ref{thm:hband} is not a consequence of the convergence on compact sets. Let $\Gamma=K_{3,3}$ with all edge lengths $1$. In the four free coordinates $(a,b,c,d)$ of the $3\times3$ flow matrices $\begin{pmatrix}a&b&*\\ c&d&*\\ *&*&*\end{pmatrix}$ with zero row and column sums, its period form and our direction are
\[
Q=\begin{pmatrix}4&2&2&1\\2&4&1&2\\2&1&4&2\\1&2&2&4\end{pmatrix},\qquad f=(3,13,15,9)^{\mathsf T},\qquad b=Qf=(77,91,97,95)^{\mathsf T}.
\]
Let $F_{Q,f}$ be the Fourier transform of the Voronoi cell along $f$, normalized by $F_{Q,f}(0)=1$.

\begin{theorem}[two families with one limit]\label{thm:K33bands}
Let $\tau_t=\frac{it}{2\pi}Q$. For $t$ large $\Theta_{\tau_t}$ is smooth, so $A_{\tau_t}$ is not a Jacobian, and the normalized Gauss traces $\Psi_{\tau_t,b}$ converge to $z^4F_{Q,f}$ uniformly on compact sets. There are $0<\varepsilon<R$ and $0<c<C$ such that, for $t$ large, $\Psi_{\tau_t,b}$ has zeros in the band $\varepsilon\le\Imm z\le R$, and the smallest value of $|\Ree z|$ over these zeros lies in $[ct,Ct]$. For the plumbings of $K_{3,3}$ with these $Q$ and $f$ the zero divisors of the interpolation determinants have the same limit on compact sets \textup{(}Theorem~\ref{thm:Bgeneral}\textup{)}, and the band contains none of their zeros for $t$ large \textup{(}Theorem~\ref{thm:hband}\textup{)}.
\end{theorem}
\begin{proof}
We use the local model of Theorem~\ref{thm:troplimit3}. For a Delaunay cell let $V$ be the matrix whose rows are its vertices $m_i$, and $p$ its centre; the model coordinates $X_i$ are normalized by $\sum_iX_i=0$ and $\sum_iX_im_i=f$. Up to translation the Delaunay subdivision of $Q$ consists of $18$ simplices and two cells with six vertices, the circuits. For one circuit, with the vertices ordered $e_1+e_4,e_2+e_3,e_1,e_2,e_3,e_4$,
\[
X=(r,\,40-r,\,3-r,\,r-27,\,r-25,\,9-r),\]\[r(r-27)(r-25)-(40-r)(3-r)(9-r)=2(r-1)(r-15)(r-36),
\]
so the circuit equation has three simple roots; the other circuit also gives three simple roots. The finite computation described below shows that in all cells the model coordinates and the determinants of the tangent Hessians are non-zero, that $f$ is parallel to no proper face of a lattice simplex in a cell and orthogonal in the $Q$-metric to no Voronoi edge, and that there are $24$ branches. So Theorem~\ref{thm:troplimit3}, on the fixed ray, gives the localization of the Gauss points, their count and the smoothness of $\Theta_{\tau_t}$, and Corollary~\ref{cor:graphcusp} gives the cell sum. A principally polarized abelian fourfold with smooth theta divisor is not a Jacobian, since the theta divisor of a Jacobian of genus four is singular.

Let $U$ be the $4\times3$ matrix whose upper three rows form $I_3$ and whose last row is $-\frac19(3,13,15)$; its columns span $f^\perp$. For a model branch $j$ put
\[
D_j=\det\bigl(U^{\mathsf T}V^{\mathsf T}\operatorname{diag}(X_i)\,VU\bigr),\qquad L_j=\sum_iX_i\log|X_i|,\qquad P_j(w)=\frac K{D_j}\sum_iX_i\,e^{iwf^{\mathsf T}Q(p-m_i)},
\]
with the common non-zero normalization $K$ of Theorem~\ref{thm:troplimit3}. Then $\sum_jP_j=w^4F_{Q,f}$, $P_j(0)=0$ and $P_j'(0)=-iK\,f^{\mathsf T}Qf/D_j$. Write the exact branch as $-\tau_tp+y_{j,t}$. Its height is $f^{\mathsf T}Qp-\frac{2\pi}tf^{\mathsf T}\Imm y_{j,t}$, and taking the logarithms of the absolute values of the model monomials and using the two normalizations gives $-2\pi f^{\mathsf T}\Imm y_j=L_j$ for the limit $y_j$.

Fix a real $s$ and put $x_t=4\pi\lfloor st/(4\pi)\rfloor$. Then $x_tb/(2\pi)$ is an integral vector, and since $2f^{\mathsf T}Qp\in\Z$ the phase of the leading height is $1$. Translating the exact theta formula by $x_t$ first and then expanding in a fixed window, the normalized trace at $x_t+w$ converges to
\[
G_s(w)=\sum_je^{isL_j}P_j(w).
\]
We have $G_s(0)=0$, and $B_1=\partial_sG_s'(0)|_{s=0}$ is a non-zero multiple of $\sum_jL_j/D_j$. Since the $X_i$ are rational, $\sum_jL_j/D_j$ is a rational combination of logarithms of primes, and the coefficient of $\log13$ is $-1027/646800$ (see below). Logarithms of distinct primes are linearly independent over $\Q$, so $B_1\ne0$.

As $s\downarrow0$, $s^{-4/3}G_s(s^{1/3}w)\to w^4+B_1w$ locally uniformly; this follows from $G_0(w)=w^4+O(w^5)$, $G_s(0)=0$ and the Taylor expansion in $(s,w)$. The three non-zero roots of $w^4+B_1w$ are simple, and one of them lies in the upper half-plane. So for a small fixed $s>0$ there is a closed disc in the upper half-plane with no zero of $G_s$ on its boundary and a zero inside. Choose a band containing it. By Rouch\'e's theorem the trace has a zero in the disc translated by $x_t$ for $t$ large; this gives the upper bound $Ct$.

Suppose the lower bound fails: there are zeros in the band with $|\Ree z|=o(t)$. Remove from the real part an integral multiple of $4\pi$, leaving a bounded remainder. The same exact translation shows that now all phases of the height corrections tend to $1$, so a subsequential limit is a real translate of $w^4F_{Q,f}(w)$. By the real-rootedness for graphs \cite{Core} it has no zero in the band, which contradicts locally uniform convergence. For the Jacobians apply Theorems~\ref{thm:Bgeneral} and~\ref{thm:hband}.
\end{proof}

\noindent\emph{The finite computation.} For $m=(a,b,c,d)\in\{0,1\}^4$ let $l(m)=(a+b,c+d,a+c,b+d,a+b+c+d)$. For $k\in\{0,1\}^4\times\{0,1,2,3\}$ take the points $m$ with $k\le l(m)\le k+1$ componentwise and keep the sets of affine rank $4$; these are the $20$ Delaunay cells modulo translation. In each cell solve the linear system for $X$; in a circuit impose in addition $\prod_{c_i=1}X_i=\prod_{c_i=-1}X_i$ for the primitive affine relation $c$. The centre $p$ is given by $2(m_i-m_0)^{\mathsf T}Qp=Q[m_i]-Q[m_0]$. The non-zero contributions to $\sum_jD_j^{-1}\sum_iX_i\operatorname{ord}_{13}(X_i)$ are $\frac1{200}$, $-\frac1{768}$, $-\frac1{352}$, $-\frac1{3200}$, $\frac{27}{70400}$ from simplices, each twice, and $-\frac{27}{15680}$ from a circuit, twice; the sum is $-\frac{1027}{646800}$. The same exact rational computation gives the $18+2$ cells, the $24$ branches, $X_i\ne0$ and $D_j\ne0$ for all branches, $X\ne0$ for all simplices with vertices in a circuit, $2f^{\mathsf T}Qp\in\Z$ at all centres, and $f^{\mathsf T}Q(p-p')\ne0$ for the centres of the $54$ pairs of adjacent cells. The analytic localization is that of Theorem~\ref{thm:troplimit3}.

\subsection{Finite $t$}\label{subsec:finitet}
All statements of this section are asymptotic. At finite $t$ the reality of the zeros fails already in genus two.

\begin{example}[a smooth genus $2$ curve whose non-trivial zeros are non-real]\label{ex:finite}
Let $T=\C/(\Z+i\Z)$, $a=\frac14$, $C\colon v^2=\wp(w)-\wp(a)$ (branched over $\pm a$, genus $2$), $\kappa=[\pi^*dx]$, $\Omega=\pi^*dw$, $D=P_++P_-$ the ramification points, $\alpha=dw/v$. With $\vartheta(w)=\theta_1(\pi w\mid i)$ and $u=iz/2\pi$, the function $G_z=e^{-zy}\vartheta(w+u)/\vartheta(w)$ is a meromorphic section of $L_z$ in frame $1$, and $\pi^*G_z\,\alpha$ spans $H^0(K_CL_z)$ when $u\notin\Z+i\Z$. The $2\times2$ problem is singular if and only if $S(u)=\vartheta(u+a)+\vartheta(u-a)=0$; the zeros of $S$ modulo $\Z+2i\Z$ are $0$ and $\frac12+i$, both simple. Hence the zeros of $E_{C,\kappa}$, the problem without the residue condition, are exactly $z=(4n+2)\pi-(2m+1)\pi i$: all non-real, at distance $\pi$ from the axis. With the residue condition of Definition~\ref{def:interp}, $\Delta_{C,\kappa}(z)$ is a unit times $\vartheta(u)S(u)$ (Example~\ref{ex:theta} with $s=1$). The factor $\vartheta(u)$ vanishes exactly at $z\in2\pi(\Z+i\Z)$, where $G_z$ is a holomorphic frame and $L_z$ is trivial; its real zeros are $z\in2\pi\Z$. At $z=0$ both factors vanish, since $\vartheta$ is odd, which gives the zero of order $g=2$ of Proposition~\ref{prop:pairing}. So the real zeros of $\Delta_{C,\kappa}$ are exactly the points $2\pi\Z$ at which $L_z$ is trivial, and all other zeros are non-real. Since $\Omega$ has the simple zeros $P_\pm$, Theorem~\ref{thm:genus2} gives the same for the Gauss trace $\Psi_{\tau,b}$.
\end{example}

\begin{example}[the theta graph as a limit]\label{ex:theta}
In Example~\ref{ex:finite} replace $i$ by $is$ ($T_s=\C/(\Z+is\Z)$, $u=isz/2\pi$) and add the residue condition of Definition~\ref{def:interp}. This gives $\Delta_s(z)=\vartheta_s(u)S_s(u)$. As $s\to0$ this is a degeneration as in Theorem~\ref{thm:B} to the theta graph with $\ell_e|f_e|=\frac12$ on all three edges, and indeed $\Delta_s(z)/(z^2\lim_{\zeta\to0}\Delta_s(\zeta)/\zeta^2)\to\operatorname{sinc}(z/2)\operatorname{sinc}(z/4)=F_{\Gamma,f}(z)$. The non-real zeros of $\Delta_s$ have $|\Imm z|\ge\pi/s$ and leave every compact set. (This example is not generic: $\kappa$ is pulled back from $T$, the secular zeros $z=2\pi(2n+1)$ sit at points where the limit bundle is trivial, and $\Lambda_f$ disappears after reduction; Example~\ref{ex:K4} is not subject to these restrictions.)
\end{example}

\noindent So the criterion of \cite{Core} does not extend to smooth curves in the naive form; reality is recovered only asymptotically (Theorem~\ref{thm:Bgeneral}, Corollary~\ref{cor:classical}).

\section{Limits of the trace identities}\label{sec:tracelimits}
This section returns to the trace identities of Section~\ref{sec:trace} at the cusps of Section~\ref{sec:cusp}: the classical identities degenerate to the tropical ones (Proposition~\ref{prop:tropCBlimit}, Corollary~\ref{cor:K33trace}). The completion of the trace and the cusp limit at colliding model roots are in Section~\ref{subsec:completed}.

\begin{proposition}[simplicial limit of the trace identities]\label{prop:tropCBlimit}
Under the hypotheses of Theorem~\ref{thm:troplimit} assume that $\Theta_{\tau_t}$ is smooth; this holds outside a proper real-analytic subset of the space of real symmetric matrices $X_t$. Let $1\le k\le g$, let $u_1,\dots,u_k\in\C^g$ with $\sum_ju_j=0$, and let $s_t(w)=\prod_j\theta(w+u_j/2\pi\mid\tau_t)$, a section of $\mathcal O(k\Theta)$. After one common normalization, the identity of Proposition~\ref{prop:c1}(a) for $s_t$, grouped by Delaunay simplex, converges to the identity $R_T(u;f)=0$ of Theorem~\ref{thm:tropCB}, for the Delaunay triangulation $T$ of $Q$.
\end{proposition}

\begin{proof}
The product of the $\theta(w+c_j)$ with $\sum c_j=0$ has the factor of automorphy of $\theta^k$, so $s_t\in H^0(\mathcal O(k\Theta))$. For a simplex $S$ of normalized volume $N_S$, Theorem~\ref{thm:troplimit}(a) gives $N_S$ regular branches near the vertex class $p$ of $S$. On each branch the leading model coefficients have the form $X_i=\mu\,x^S_i(f)$, by the localization in Step~1 of the proof of Theorem~\ref{thm:troplimit3}. In the local theta scale $s_{p,t}$:
\begin{itemize}
\item the multiplier is $\lambda=s_{p,t}\,t\,(\mu+o(1))$, since $v=\frac{2\pi i}tf$;
\item the restricted Hessian is $s_{p,t}(2\pi i)^2(\mu\,\mathrm{II}(x^S)+o(1))$;
\item each translate is $\theta(\zeta+u_j/2\pi)=s_{p,t}\bigl(\mu\,\varphi_S(u_j;f)+o(1)\bigr)$.
\end{itemize}
The powers of $s_{p,t}$ and of $\mu$ cancel in $\lambda^{g-1-k}s_t/\det\mathrm{II}$. By Lemma~\ref{lem:CB} and Proposition~\ref{prop:vertexsum},
\[
\det\mathrm{II}(x^S)=-N_S^2\prod_ix^S_i/|f|^2 .
\]
After multiplying by $-(2\pi i)^{2g-2}t^{k+1-g}/|f|^2$, the contribution of one branch is $\Phi_S/N_S+o(1)$. The error is additive even when a translated factor vanishes. Summation over the $N_S$ branches gives $\Phi_S+o(1)$, and summation over $S\in T/\Z^g$ gives the claim.
\end{proof}

\begin{corollary}[trace identities at the cusps of Theorem~\ref{thm:troplimit2}]\label{cor:K33trace}
At a cusp as in Theorem~\ref{thm:troplimit2}, group the Gauss points near the non-simplicial cells by the support face $G_D$ of the relation of $D$. Then for every $k\le g$ the identities of Proposition~\ref{prop:c1}(a) degenerate, group by group, to the tropical identities $R_T=0$ of Theorem~\ref{thm:tropCB}. Here $T$ is the triangulation obtained by choosing one triangulation of each support face and extending it to the cells around it. If all relations have full support, as at the cusps of $K_{3,3}$ ($N_D=3$), the degeneration holds cell by cell. At the cusps of the prism ($N_D=2$, $s=4$) it holds for the cells around each square face together; cell by cell it is guaranteed only for $k\le2$.
\end{corollary}

\begin{proof}
The simplicial terms converge as in Proposition~\ref{prop:tropCBlimit}. The proof of Theorem~\ref{thm:troplimit2} gives the convergence of the Gauss points to the model solutions. The convergence of the weights and of the products of translated theta functions follows from the localization in $C^2$, as in Proposition~\ref{prop:tropCBlimit}. So the terms of the $N_D$ Gauss points near $D$ converge to $M_D$, up to the common factor. A non-simplicial cell has exactly one relation, hence one support face, and the cells containing a support face $G$ are non-simplicial with relation supported on $G$. They share the phase $A_{D,t}$, which is a product over the vertices of $G$. Now apply Propositions~\ref{prop:circuitmodel} and~\ref{prop:starcancel}.
\end{proof}

\noindent Proposition~\ref{prop:starcancel} is the special case of the cells around one circuit face, and Theorem~\ref{thm:cluster} removes the restriction to circuits, so the hypothesis of Corollary~\ref{cor:K33trace} that every non-simplicial cell is a circuit can be dropped. In either regular regime of Theorem~\ref{thm:troplimit3} the localized branches converge to their cell models in the sense of the asymptotic expansions of Proposition~\ref{prop:tropCBlimit}. For $1\le k\le g$ the resulting sums agree with $R_T$ cell by cell when $k\le\kappa(D)$, and after grouping along facets of smaller $\kappa$ otherwise. The phases on common faces are understood modulo torus translation and a common scalar, which preserve the normalized trace.

So Proposition~\ref{prop:c1}(a) and Theorem~\ref{thm:tropCB} are the classical and tropical forms of one identity, with the same threshold $k\le g$. At $k=g+1$ both sides become constants. The classical sum is the invariant $\mathcal T(s)$, independent of the direction (\cite[Theorem~3.1]{GaussCB}(d)). The tropical sum $R_T(u)$ is independent of $f$. The proof of Proposition~\ref{prop:tropCBlimit} uses $k\le g$ only to conclude that the limit is $0$. For $k=g+1$ it gives $c_t\,\mathcal T(s_t)\to R_T(u)$ with explicit constants $c_t$. Theorem~\ref{thm:tropCB} is stronger than its limit statement: it holds for every periodic triangulation, with arbitrary vertices and weights $1/N_S$, whether or not it is a Delaunay subdivision, and in every dimension. The tropical identities are not Brion's identities. They do not involve $Q$, and they use the grouping of the vertices of $\operatorname{Vor}(\Z^g,Q)$ by Delaunay simplices, which the Fourier transform $F_Q$ does not retain; compare \cite[Proposition~4.1]{GaussS}.

\section{The completed trace}\label{sec:allppav}
This section constructs the completed trace of Theorem~\ref{main:intrinsic}. On a smooth theta divisor it is defined by local residues, and there it also extends the cusp limit to colliding model roots (Section~\ref{subsec:completed}). Definition~\ref{def:completed} needs a smooth theta divisor, and on a Jacobian the trace over the smooth locus can lose terms (Theorem~\ref{thm:banana}). This section defines one completion for every principally polarized abelian variety and every direction. On an indecomposable variety it is a sum of local traces on the closure of the conormal variety of $\Theta_{\mathrm{sm}}$, with the phase frozen on each connected component of the fibre (Section~\ref{subsec:conormal}). On every Jacobian, for every direction, it is the interpolation determinant up to a nowhere vanishing factor (Theorem~\ref{thm:jaccompleted}). On a product it is given by a product rule, and the degeneration of indecomposable varieties to a product produces this rule in general directions (Theorem~\ref{thm:productlimit}). The completion is not continuous in the direction at decomposable points (Proposition~\ref{prop:raydiff}).

\medskip\noindent\emph{Residue normalization.} For $v\in\C^g\setminus\{0\}$ let $F_v(\zeta,\lambda)=(\nabla\theta(\zeta)-\lambda v,\theta(\zeta))$ on $\C^g\times\C$. At a simple zero put $w_\zeta=\lambda_\zeta^{g-1}/\det DF_v(\zeta,\lambda_\zeta)$, and for a regular fibre
\[
\Psi^{\mathrm{res}}_{\tau,b}(z)=\sum_{\Gamma(\zeta)=[v]}w_\zeta\,e^{iz\Ree\langle v,\zeta\rangle}\,\theta(e_z-\zeta).
\]
\begin{lemma}\label{lem:resnorm}
Let $p_1,\dots,p_{g-1}$ be the basis of $v^\perp$ used in Section~\ref{sec:gausstrace} and $n\in\C^g$ with $\langle v,n\rangle=1$. Then $\lambda_\zeta^{g-2}/\det\mathrm{II}_\zeta=N(v)\,w_\zeta$ with $N(v)=\det(p_1,\dots,p_{g-1},n)^{-2}$, so $\Psi_{\tau,b}=N(v)\Psi^{\mathrm{res}}_{\tau,b}$.
\end{lemma}
\begin{proof}
Write $H=\nabla^2\theta(\zeta)$ and $P=(p_1,\dots,p_{g-1},n)$. Conjugating by $\operatorname{diag}(P,1)$ and expanding along the last row gives
\[
\det P^2\det\begin{pmatrix}H&v\\v^{\mathsf T}&0\end{pmatrix}=\det\begin{pmatrix}P^{\mathsf T}HP&e_g\\e_g^{\mathsf T}&0\end{pmatrix}=-\det\mathrm{II}_\zeta .
\]
Since $\nabla\theta=\lambda v$, $\det DF_v=-\lambda\det\begin{pmatrix}H&v\\v^{\mathsf T}&0\end{pmatrix}=\lambda\det\mathrm{II}_\zeta/\det P^2$.
\end{proof}

\noindent $N(v)$ does not depend on $n$. We write $\ell(\zeta)=\langle v,\zeta\rangle$, $h_z(\zeta)=e^{\frac{iz}2\ell(\zeta)}\theta(e_z-\zeta)$, so that the summand is $w_\zeta\,e^{\frac{iz}2\overline{\ell(\zeta)}}h_z(\zeta)$.

\subsection{Smooth theta divisors}\label{subsec:completed}
The trace $\Psi$ was defined for regular fibres. When $\Theta$ is smooth, the Gauss map is finite of degree $g!$ \cite[Section~4.4]{BL}, so the fibre over every $[v]$ is a finite scheme $Z_v\subset\Theta$ of length $g!$, the zero scheme of the functions $\varphi_i=\partial_{w_i}\theta|_\Theta$ for a basis $w_1,\dots,w_{g-1}$ of $v^\perp$. Equivalently, $Z_v$ is the critical scheme of the linear form $\ell(\zeta)=\langle v,\zeta\rangle$ on $\Theta$. We define the trace for all fibres by local residues. Two normalizations have to be made: the weight $\lambda^{g-2}/\det\mathrm{II}$ has to be written as a residue, and the phase $e^{iz\Ree\ell}$, which is not holomorphic, has to be replaced by a holomorphic germ at each point.

Let $\nu=\bigl(d\zeta_1\wedge\dots\wedge d\zeta_g/d\theta\bigr)|_\Theta$ be the Poincar\'e residue, fix $n\in\C^g$ with $\langle v,n\rangle\ne0$, and put $\lambda=\partial_n\theta/\langle v,n\rangle$ and $c_0=(-1)^{g-1}\det(w_1,\dots,w_{g-1},n)/\langle v,n\rangle$; the sign comes from the convention $d\zeta_1\wedge\dots\wedge d\zeta_g=d\theta\wedge\nu$, which is also used in Section~\ref{subsec:conormal}. On $Z_v$ the function $\lambda$ does not depend on $n$, and $c_0$ does not depend on $n$ at all. For a holomorphic germ $G$ at $p\in Z_v$ write $\Res_p[G]$ for the Grothendieck residue of $G\,\nu/(\varphi_1,\dots,\varphi_{g-1})$ at $p$.

\begin{definition}[completed trace]\label{def:completed}
Let $\Theta$ be smooth and $b\in\R^g\setminus\{0\}$. For $p$ in the support of $Z_v$ put
\[
T_p(z)=\frac1{c_0}\,e^{iz\Ree\ell(p)}\,\Res_p\Bigl[\lambda^{g-1}\,e^{\frac{iz}2(\ell-\ell(p))}\,\theta(\zeta-e_z)\Bigr],\qquad\widehat\Psi_{\tau,b}(z)=\sum_{p\in Z_v}T_p(z).
\]
\end{definition}

The factor $e^{\frac{iz}2(\ell-\ell(p))}$ is the canonical choice: $e^{iz\Ree\ell}\theta(\zeta-e_z)$ is a holomorphic section of a flat line bundle written in a unitary frame, and $e^{iz\Ree\ell}=e^{iz\Ree\ell(p)}\,e^{\frac{iz}2(\ell-\ell(p))}\,e^{\frac{iz}2\overline{(\ell-\ell(p))}}$, where the last factor is the unique frame with antiholomorphic logarithm and value $1$ at $p$.

\begin{theorem}[the completed trace]\label{thm:completed}
Let $\Theta$ be smooth.
\begin{enumerate}
\item[(a)] $T_p$ does not depend on the lift of $p$ or on $n$, and $\widehat\Psi_{\tau,b}$ is an entire function of $z$. If the fibre is regular, $\widehat\Psi_{\tau,b}=\Psi_{\tau,b}$.
\item[(b)] Suppose that at every multiple point $p$ of $Z_v$ the restricted Hessian $\mathrm{II}_p$ has rank $g-2$. Then $\widehat\Psi_{\tau',b'}\to\widehat\Psi_{\tau,b}$ locally uniformly on $\C$ as $(\tau',b')\to(\tau,b)$. In particular, if regular $(\tau',b')$ tend to $(\tau,b)$, the traces $\Psi_{\tau',b'}$ converge, with their normalization, to $\widehat\Psi_{\tau,b}$.
\item[(c)] For $g=2$ the hypothesis of \textup{(b)} always holds: $\widehat\Psi$ is continuous on the whole space of indecomposable period matrices and directions.
\item[(d)] For $g\ge2$ the identities of Proposition~\ref{prop:c1}\textup{(a)} hold for every direction: for $1\le k\le g$ and every $s\in H^0(\mathcal O(k\Theta)|_\Theta)$, read in the theta frame, $\sum_{p\in Z_v}\Res_p[\lambda^{g-k}s]=0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Let $\mu$ be the theta multiplier of a period $\tau m+m'$. On $\Theta$ one has $\partial_w\theta(\zeta+\tau m+m')=\mu\,\partial_w\theta(\zeta)$ for every $w$, so $\varphi_i$ and $\lambda$ are multiplied by $\mu$ and $\nu$ by $\mu^{-1}$. The residue symbol is multiplied by $\mu^{-(g-1)}$ when all $\varphi_i$ are multiplied by the unit $\mu$. The translate $\theta(\zeta-e_z)$ is multiplied by $\mu\,e^{izb^{\mathsf T}m}$, and $\Ree\ell$ changes by $\Ree\langle v,\tau m\rangle=-b^{\mathsf T}m$. So $T_p$ is unchanged. Two choices of $n$ change $\lambda$ by a combination of the $\varphi_i$. At a simple point, in local coordinates $y$ on $\Theta$ with $\partial\zeta/\partial y_k=\sum_la_{kl}w_l$ at $p$, we have $\det(\partial\varphi/\partial y)=\det\mathrm{II}_p\det a$ and $\nu=(c_0\det a/\lambda)\,dy$ at $p$. Hence $\Res_p[G]=c_0\,G(p)/(\lambda_p\det\mathrm{II}_p)$, and $T_p$ is the summand of $\Psi$.

(b) The period matrix $\tau'$ and the complex direction $v'$ are holomorphic parameters $s$ of the family of germs $(\Theta',\ell')$ at $p$. By the splitting lemma with parameters \cite[Section~11.1]{AGV} there are coordinates $(x,y_2,\dots,y_{g-1})$ on $\Theta'$ near $p$, holomorphic in $s$, with $\ell'=p_s(x)+\sum_iy_i^2$, where $p_0$ has a zero of order $m+1$ at $x=0$ and $m$ is the multiplicity of $p$. The points of $Z_{v'}$ near $p$ are the $(x_j,0)$ with $p_s'(x_j)=0$, with local ideals $(y,(x-x_j)^{m_j})$. Fix one of them, with value $\ell_*$ of $\ell'$, and put $c_j=p_s(x_j)-\ell_*$. For every $j$,
\[
e^{iz\Ree\ell'(x_j)}\,e^{\frac{iz}2(\ell'-\ell'(x_j))}=e^{iz\Ree\ell_*}\,e^{\frac{iz}2(\ell'-\ell_*)}\,E_j,\qquad E_j=e^{\frac{iz}2\overline{c_j}} .
\]
Let $q_s$ be the polynomial of Lemma~\ref{lem:critvalues} for $h=p_s-\ell_*$ and the roots $x_j$, and $\Phi_s=e^{\frac{iz}2q_s(x)}$. Then $\Phi_s\equiv E_j$ modulo the local ideal at $x_j$, and residues vanish on the local ideal, so the sum of the $T$ over the points near $p$ is
\[
\frac1{c_0}\,e^{iz\Ree\ell_*}\sum_j\Res_{(x_j,0)}\Bigl[\lambda^{g-1}e^{\frac{iz}2(\ell'-\ell_*)}\theta(\zeta-e_z)\,\Phi_s\Bigr].
\]
The total residue of a holomorphic numerator over the points near $p$ is given by an integral over a fixed cycle and is continuous in the numerator and in $s$. By Lemma~\ref{lem:critvalues} the coefficients of $q_s$ are $O(\delta^2)$ with $\delta$ the diameter of the cluster, so $\Phi_s\to1$ uniformly, for $z$ in compact sets. The limit is $T_p$.

(c) For $g=2$, $\Theta$ is a curve and the condition is empty. (d) For a regular fibre this is Proposition~\ref{prop:c1}(a), by the computation in (a). The left side is continuous in $v$, and regular values are dense.
\end{proof}

\begin{remark}[scope]\label{rem:completedscope}
(i) A simple fold of the Gauss map, the generic degeneration in real codimension one, has corank one, so \textup{(b)} applies. We do not know whether $\widehat\Psi$ is continuous at multiple points of higher corank: the argument needs a holomorphic function interpolating the conjugates of the critical values with small norm, and for critical points which are not quasi-homogeneous the function $\ell-\ell(p)$ is not in the Jacobian ideal. The definition requires $Z_v$ to be finite. On the hyperelliptic Jacobians of Theorem~\ref{thm:banana} the singular locus of $\Theta$ is contained in the Gauss system for every direction and has positive dimension for $g\ge4$, and the completion has to be made on the curve (Proposition~\ref{prop:dircompletion}, Corollary~\ref{cor:bananadivisor}) or on the conormal variety of $\Theta$ (Theorem~\ref{thm:jaccompleted}).

(ii) With $\widehat\Psi$ in place of $\Psi$, the hypothesis of simple model roots in Theorems~\ref{thm:troplimit2} and~\ref{thm:troplimit3} reduces to the condition that no model root leaves the torus, for multiple roots of corank one (Theorem~\ref{thm:collide}).
\end{remark}

\medskip\noindent\textbf{The cusp limit through colliding roots.} With the completed trace, the hypothesis of simple model roots in Theorems~\ref{thm:troplimit2} and~\ref{thm:troplimit3} can be replaced by the condition that no root is lost. For a cell $D$ with model function $F_\alpha(y)=\sum_i\alpha_ie^{2\pi im_i^{\mathsf T}y}$ and a direction $f$, the \emph{model Gauss system} is $F_\alpha=0$, $\partial_wF_\alpha=0$ for $w\in f^\perp$, on the torus $\C^g/\Z^g$. Let $\mathcal G_f(D)$ be the set of coefficient vectors $\alpha$ such that
\begin{enumerate}
\item[(i)] Bernstein's condition holds: for no non-zero weight vector does the corresponding system of initial forms have a solution in the torus \cite{Ber}; then the model Gauss system has exactly $N_D$ solutions counted with multiplicities, they are isolated, and they stay in a compact subset of the torus when $\alpha$ stays in a compact set of such vectors;
\item[(ii)] $\nabla F_\alpha\ne0$ at each solution;
\item[(iii)] at each multiple solution the Hessian of $F_\alpha$ restricted to $f^\perp$ has rank $g-2$.
\end{enumerate}
This is an open set containing the good locus of Theorem~\ref{thm:troplimit3}.

\begin{theorem}[the cusp limit through colliding roots]\label{thm:collide}
In the situation of Theorem~\ref{thm:troplimit3}, with either alternative for the path, assume that for every cell $D$ the coefficient vectors, respectively the phase classes, stay in a compact subset of $\mathcal G_f(D)$. Then $\Theta_{\tau_t}$ is smooth for large $t$, and
\[
N_t\,\widehat\Psi_{\tau_t,b_t}(z)\longrightarrow z^gF_Q(z)
\]
locally uniformly on $\C$, with the normalization $N_t$ of Theorem~\ref{thm:troplimit}. In particular, whenever the Gauss fibre of $\Theta_{\tau_t}$ over $[v_t]$ is regular, $N_t\Psi_{\tau_t,b_t}\to z^gF_Q$: the model roots may collide.
\end{theorem}
\begin{proof}
The localization of the proof of Theorem~\ref{thm:troplimit3} gives $\theta(-\tau_tp+y)=s_{p,t}(F_{\alpha_t}(y)+o(1))$ with all derivatives on compact sets. It suffices to treat a sequence $t_k\to\infty$ with $\alpha_{t_k}\to\alpha_0\in\mathcal G_f(D)$ for each cell.

\emph{Counting.} Choose disjoint balls around the distinct solutions of the model system of $\alpha_0$, with no solution on their boundaries. By (i) the solutions for $\alpha$ near $\alpha_0$ lie in these balls, with total multiplicity $N_D$. The exact Gauss system of $\theta$ at $-\tau_tp+y$, divided by $s_{p,t}$, is a small perturbation of the model system on the balls, so by Rouch\'e's theorem for holomorphic maps it has the same total multiplicity in each ball. By (ii), $\nabla\theta\ne0$ in the balls, so these are points of $\Theta_{\mathrm{sm}}$. The numbers $N_D$ over the cells modulo the lattice add up to $g!$. The argument in the proof of Lemma~\ref{lem:nofurther}, with the local multiplicities of the points in the balls in place of $1$, shows that the sections $\varphi_i$ have no further common zero. So $\Theta_{\tau_t}$ is smooth and all points of $Z_{v_t}$ lie in the balls.

\emph{A cluster.} Let $y_0$ be a solution for $\alpha_0$ of multiplicity $m$, and $B$ its ball. On $\Theta_{\tau_t}$ the linear form is $\ell=\langle v_t,\zeta\rangle=\mathrm{const}+\frac{2\pi i}t\langle f,y\rangle$. By (ii) the hypersurfaces $H_t=\{\theta(-\tau_tp+y)=0\}\cap B$ are smooth and converge to $\{F_{\alpha_0}=0\}$, and by (iii) the function $\tilde\ell=\langle f,y\rangle$ on the limit has a critical point of corank at most one at $y_0$. The coordinates of the splitting lemma are obtained from the implicit function theorem, so they exist on $H_t$ for large $t$ and converge: $\tilde\ell|_{H_t}=p_t(x)+\sum_iy_i'^2$, with $p_t'=u_tP_t$, $P_t$ monic of degree $m$ with roots tending to $0$. As in the proof of Theorem~\ref{thm:completed}(b), the sum of the terms $T_p$ of the points of $Z_{v_t}$ in $B$ equals
\[
\frac1{c_0}\,e^{iz\Ree\ell_*}\sum_{p\in B}\Res_p\Bigl[\lambda^{g-1}e^{\frac{iz}2(\ell-\ell_*)}\theta(\zeta-e_z)\,\Phi_t\Bigr],\qquad\Phi_t=e^{\frac{\pi z}tq_t(x)},
\]
where $q_t$ is the polynomial of Lemma~\ref{lem:critvalues} for the critical values of $\tilde\ell|_{H_t}$. Its coefficients are bounded, so $\Phi_t\to1$ and $e^{\frac{iz}2(\ell-\ell_*)}\to1$ uniformly on $B$, for $z$ in compact sets; here the factor $1/t$ is used, and the cluster need not shrink.

\emph{The limit.} The total residue over $B$ is an integral over a fixed cycle, so it depends continuously on the system and on the numerator. With the asymptotics of the weights, the translates and the heights from Step~4 of the proof of Theorem~\ref{thm:troplimit3}, the scales $s_{p,t}$ cancel and the sum over the balls of the cell $D$, multiplied by $N_t$, converges to the common constant times $e^{izQ(f,p)}\widehat M_D(\alpha_0;-zQf;f)$, where $\widehat M_D$ is the model sum of Section~\ref{sec:trace} with the sum over the simple solutions replaced by the total residue. On the set defined by (i) and (ii) $\widehat M_D$ is holomorphic in $\alpha$, and on the dense open subset of simple solutions it is $M_D$. By Theorem~\ref{thm:cellmodel} with $k=1$ it is the triangulation sum, independent of $\alpha$. The evaluation is completed as in the proof of Theorem~\ref{thm:troplimit3}.
\end{proof}

\begin{corollary}[circuit cells: only the singular phase is excluded]\label{cor:circuitcollide}
In Theorem~\ref{thm:troplimit2} the conclusion holds for $\widehat\Psi$, and $\Theta_{\tau_t}$ is smooth for large $t$, as soon as the circuit invariants $A$ of the cells stay in a compact subset of $\C^*\setminus\{A_\infty\}$; the branch values of $\varphi$ need not be avoided. It holds for $\Psi$ whenever the fibres are regular.
\end{corollary}
\begin{proof}
In the coordinate $u$ of the proof of Theorem~\ref{thm:troplimit2} the model Gauss scheme is the scheme $\varphi(u)=A$. For $A\ne0,\infty,A_\infty$ it has length $N_D$ and lies in the torus, and the model hypersurface is smooth at its points, which is (i) and (ii). A scheme defined by one equation in one variable is curvilinear, which is (iii).
\end{proof}

\noindent For $K_{3,3}$ the excluded value $A_\infty$ is the phase at which the model hypersurface of the six-vertex cell is singular. By the proof of \cite[Proposition~15.5]{GaussZ} the Jacobians near this cusp have phases tending to $A_\infty$. So at this cusp the completed trace has the Fourier limit for all principally polarized abelian fourfolds whose phases stay away from the singular phase, and their theta divisors are smooth. The remaining exception is a neighbourhood of the singular phase; it contains the Jacobians, for which Theorem~\ref{thm:Bgeneral} gives the limit of the divisor $Z$ on the side of curves.

\subsection{The conormal trace}\label{subsec:conormal}
Let $(A,\Theta)$ be indecomposable, so that $\Theta$ is irreducible. Let $\mathcal N\subset A\times(\C^g\setminus\{0\})$ be the closure of
\[
\mathcal N^\circ=\{(\zeta,w):\zeta\in\Theta_{\mathrm{sm}},\ w\in\C^*\nabla\theta(\zeta)\},
\]
and $\pi(\zeta,w)=w$. Then $\mathcal N$ is irreducible of dimension $g$, it is the $\C^*$-bundle over the closure $\mathcal N_P\subset A\times\P^{g-1}$ of the graph of the Gauss map of $\Theta_{\mathrm{sm}}$, and $\pi$ is proper since $A$ is compact. On $\mathcal N^\circ$ put $\lambda=\nabla\theta(\zeta)/w$, let $\nu$ be the Poincar\'e residue of Section~\ref{subsec:completed} \textup{(}$d\zeta_1\wedge\dots\wedge d\zeta_g=d\theta\wedge\nu$\textup{)}, and
\[
\Omega_0=(-1)^g\,\nu\wedge\frac{d\lambda}\lambda .
\]
Here $\nu$ and $\lambda$ are computed in the theta frame on the preimage of $\mathcal N$ in $\C^g\times\C^g$. Under a period $\nu$ is multiplied by the inverse of the theta multiplier, and $\lambda$ by the multiplier, so $\Omega_0$ is a form on this preimage which is twisted by the multiplier; only its products with translates of $\theta$, such as $h_z\Omega_0$ below, descend, up to a character.
\begin{lemma}\label{lem:weightform}
\textup{(a)} At a point of $\mathcal N^\circ$ where $\pi$ is a local biholomorphism, $\Omega_0=w_\zeta\,\pi^*(dw_1\wedge\dots\wedge dw_g)$, with $w_\zeta$ computed for the direction $w$.

\textup{(b)} For every resolution $\psi\colon W\to\mathcal N$, the form $\psi^*\Omega_0$ extends holomorphically to $W$.
\end{lemma}
\begin{proof}
(a) Consider $\Phi(\zeta,\lambda)=(\nabla\theta(\zeta)/\lambda,\theta(\zeta))$. At a point with $\nabla\theta=\lambda w$ one has $D\Phi=\operatorname{diag}(\lambda^{-1}I_g,1)\,DF_w$, so $\Phi^*(dw\wedge d\theta)=\lambda^{-g}\det DF_w\,d\zeta\wedge d\lambda=\lambda^{-g}\det DF_w\,d\theta\wedge\nu\wedge d\lambda$. Moving $d\theta$ to the front and restricting to $\Theta\times\C^*$ gives $(-1)^g\pi^*dw=\lambda^{-g}\det DF_w\,\nu\wedge d\lambda$.

(b) Over an affine chart $w_1\ne0$ of $\P^{g-1}$ write $\mu=w_1$. On $\mathcal N^\circ$, $\lambda\mu=\partial_1\theta$ is a function on $\Theta$, and $\nu\wedge d(\partial_1\theta)=0$ since it is a $g$-form pulled back from $\Theta$. Hence $\Omega_0=(-1)^{g+1}\nu\wedge d\mu/\mu$. By Ein and Lazarsfeld \cite{EL97} $\Theta$ is normal with rational singularities; it is a hypersurface, hence Gorenstein, so its singularities are canonical \cite[Theorem~5.22]{KM98}. Let $Y\to\mathcal N_P$ be a resolution. Then $Y\to\Theta$ is a resolution of $\Theta$, and $\nu$, which generates $\omega_\Theta$, pulls back to a holomorphic form on $Y$. On the $\C^*$-bundle $Y'$ over $Y$ the form $\Omega_0$ is therefore holomorphic, since $\mu\ne0$ on $\mathcal N$. For an arbitrary resolution $W$, choose a resolution $W''$ of the closure of the graph of the bimeromorphic map $W\dashrightarrow Y'$. The pull-back of $\Omega_0$ to $W''$ is holomorphic. Since $W$ is smooth, $W''\to W$ is biholomorphic outside the preimage of an analytic subset of $W$ of codimension at least two, and Hartogs' theorem extends $\psi^*\Omega_0$ across it.
\end{proof}

\begin{lemma}\label{lem:levelconst}
Let $\widetilde{\mathcal N}\subset\C^g\times\C^g$ be the preimage of $\mathcal N$. Then $\ell_v(\zeta)=\langle v,\zeta\rangle$ is constant on every connected component of $\widetilde{\mathcal N}\cap\pi^{-1}(v)$.
\end{lemma}
\begin{proof}
The holomorphic $1$-form $\alpha=\sum_iw_i\,d\zeta_i$ vanishes on $\widetilde{\mathcal N}^\circ$, since a tangent vector $(\dot\zeta,\dot w)$ there has $\dot\zeta\in T_\zeta\Theta=w^\perp$. Let $\psi\colon W\to\widetilde{\mathcal N}$ be a resolution. Then $\psi^*\alpha=0$ on a dense open set, hence on $W$. On $\psi^{-1}\pi^{-1}(v)$ the coordinate $w$ is constant, so $\psi^*\alpha=d(\ell_v\circ\psi)$ there, and $\ell_v\circ\psi$ is locally constant on $\psi^{-1}\pi^{-1}(v)$. Since $\psi$ is surjective, $\ell_v$ takes only countably many values on a connected component $\widetilde F$ of the fibre; being continuous, it is constant there.
\end{proof}

\begin{lemma}\label{lem:descent}
For $L=m+\tau n$ in the lattice, the form $h_z\Omega_0$ on $\widetilde{\mathcal N}$ is multiplied by $\gamma_L=e^{iz(b^{\mathsf T}n+\frac12\langle v,L\rangle)}$ under $\zeta\mapsto\zeta+L$, and $e^{\frac{iz}2\overline{\ell}}$ by $e^{\frac{iz}2\overline{\langle v,L\rangle}}$; the product of the two factors is $1$. If $\langle v,L\rangle=0$ then $\gamma_L=1$.
\end{lemma}
\begin{proof}
Let $\theta(\zeta+L)=c(\zeta)\theta(\zeta)$. On $\Theta$, $\nabla\theta$ and $\lambda$ are multiplied by $c$, $\nu$ by $c^{-1}$, and $d\lambda/\lambda$ changes by $dc/c$, which is killed by $\nu$. Further $\theta(e_z-\zeta-L)=c(\zeta)e^{izb^{\mathsf T}n}\theta(e_z-\zeta)$, and $\ell$ changes by $\langle v,L\rangle$. Finally $\langle v,m\rangle=ib^{\mathsf T}Y^{-1}m$ and $\langle v,\tau n\rangle=ib^{\mathsf T}Y^{-1}Xn-b^{\mathsf T}n$, so $\Ree\langle v,L\rangle=-b^{\mathsf T}n$. If $\langle v,L\rangle=0$ this gives $b^{\mathsf T}n=0$.
\end{proof}

Let $F$ be a connected component of $\pi^{-1}(v)\subset\mathcal N$; there are finitely many. Choose an open neighbourhood $U_F$ of $F$, with closure disjoint from the other components, of which $F$ is a deformation retract \cite{Loj64}, and a ball $B$ around $v$ such that $\pi\colon U_F\cap\pi^{-1}(B)\to B$ is proper. Let $\widetilde U$ be a component of the preimage of $U_F$ in $\widetilde{\mathcal N}$ and $\widetilde F\subset\widetilde U$ the preimage of $F$, which is connected. The stabilizer of $\widetilde U$ in the lattice is the image $L_F$ of $\pi_1(F)$. For $L\in L_F$ we have $\widetilde F+L=\widetilde F$, so $\langle v,L\rangle=0$ by Lemma~\ref{lem:levelconst}, and $h_z\Omega_0$ is $L_F$-invariant by Lemma~\ref{lem:descent}. So $h_z\Omega_0$ descends to a form $\Xi_z$ on $U_F\cap\mathcal N^\circ$, and $\ell(F)=\ell_v(\widetilde F)$ is defined; changing $\widetilde U$ multiplies $\Xi_z$ by some $\gamma_L$ and $e^{\frac{iz}2\overline{\ell(F)}}$ by $\gamma_L^{-1}$. Locally $\Xi_z$ is a holomorphic function times $\Omega_0$, so by Lemma~\ref{lem:weightform}(b) its pull-back to every resolution extends holomorphically.

\begin{proposition}[local traces]\label{prop:localtrace}
Let $\psi\colon W\to\mathcal N$ be a resolution, $\Xi$ a $g$-form on $U_F\cap\mathcal N^\circ$ whose pull-back extends holomorphically to $\psi^{-1}(U_F)$, and $f$ a bounded holomorphic function on $\psi^{-1}(U_F)$. For $w\in B$ outside a proper analytic subset put $T_f(w)=\sum f\,\Xi/\pi^*dw$, the sum over the points of $\pi^{-1}(w)\cap U_F$, all of which lie in $\mathcal N^\circ$ and are simple. Then $T_f$ extends holomorphically to $B$, and for $B'\Subset B$ there is $C$, depending on $\Xi$ but not on $f$, with $\sup_{B'}|T_f|\le C\sup|f|$.
\end{proposition}
\begin{proof}
The points of $B$ over which the fibre in $U_F$ meets $\mathcal N\setminus\mathcal N^\circ$ or contains a critical point of $\pi|_{\mathcal N^\circ}$ form the image of a proper analytic subset under a proper map, hence a proper analytic subset. Let $V=\psi^{-1}(U_F\cap\pi^{-1}(B))$ and $p=\pi\circ\psi$. Then $f\psi^*\Xi$ is a holomorphic $g$-form on $V$, and $p\colon V\to B$ is proper. Its direct image as a current is a $\bar\partial$-closed $(g,0)$-current on $B$, hence a holomorphic form $T\,dw$; at points outside the exceptional set $p$ is a finite unramified covering and $T=T_f$. Off that set, $|T|\le\sum|f|\,|\Xi/\pi^*dw|$, so $\int_B|T|\,dV\le c_g\sup|f|\int_V|\psi^*\Xi\wedge\overline{p^*dw}|$. The integral is finite, since $V$ is relatively compact in $\psi^{-1}(U_F)$ after shrinking $B$ slightly, and both forms are holomorphic there. The mean value inequality gives the bound on $B'$.
\end{proof}

\noindent $T_f$ is determined by its values at general $w$, so it does not depend on the resolution.

\begin{definition}[conormal trace]\label{def:conormaltrace}
For indecomposable $(A,\Theta)$ and $b\ne0$, let $t_F(z)$ be the value at $w=v$ of the function $T_1$ of Proposition~\ref{prop:localtrace} for the component $F$, with $\Xi=\Xi_z$ and $f=1$, and
\[
\widehat\Psi^{\mathrm{res}}_{\tau,b}(z)=\sum_Fe^{\frac{iz}2\overline{\ell(F)}}\,t_F(z),\qquad\widehat\Psi_{\tau,b}=N(v)\,\widehat\Psi^{\mathrm{res}}_{\tau,b},
\]
the sum over the connected components $F$ of $\pi^{-1}(v)$.
\end{definition}

\begin{proposition}\label{prop:conormalcompat}
\textup{(a)} $\widehat\Psi_{\tau,b}$ is well defined and entire in $z$. If $\pi^{-1}(v)\subset\mathcal N^\circ$ consists of simple points, $\widehat\Psi_{\tau,b}=\Psi_{\tau,b}$; the real directions with this property form a dense open set.

\textup{(b)} If $\Theta$ is smooth, $\widehat\Psi_{\tau,b}$ is the completed trace of Definition~\ref{def:completed}.
\end{proposition}
\begin{proof}
(a) Independence of $\widetilde U$ was shown above. At general $w$ the sum defining $T_1$ is holomorphic in $z$, and by Proposition~\ref{prop:localtrace} its value at $v$ is a mean value over a ball of such sums, locally bounded in $z$; so $t_F$ is entire. In the simple case each $F$ is a point, $t_F=w_\zeta h_z(\zeta)$ by Lemma~\ref{lem:weightform}(a), and Lemma~\ref{lem:resnorm} applies. The exceptional directions $w$ form a proper analytic subset of $\C^g$, and $v=iY^{-1}b$ runs through a totally real subspace of maximal dimension.

(b) If $\Theta$ is smooth then $\mathcal N=\mathcal N^\circ$ and $\pi^{-1}(v)$ is the Gauss fibre. Let $p$ be one of its points. For general $w$ near $v$, $T_1(w)$ is the total residue of $\lambda^{g-1}h_z\,\nu/(\varphi_1,\dots,\varphi_{g-1})$, divided by $c_0$, over the points near $p$ (the computation in the proof of Theorem~\ref{thm:completed}(a), with Lemma~\ref{lem:resnorm}). The total residue is an integral over a fixed cycle and is continuous in $w$, so $t_p=c_0^{-1}\Res_p[\lambda^{g-1}h_z]$. Since $e^{iz\Ree\ell(p)}e^{\frac{iz}2(\ell-\ell(p))}=e^{\frac{iz}2\overline{\ell(p)}}e^{\frac{iz}2\ell}$ and $\theta$ is even, $e^{\frac{iz}2\overline{\ell(p)}}t_p$ is the term $T_p$ of Definition~\ref{def:completed} in residue normalization.
\end{proof}

\subsection{Jacobians}\label{subsec:jaccompleted}
Let $C$ be a smooth curve of genus $g\ge2$ with period matrix $\tau_0$, $b_0\ne0$, $v_0=iY^{-1}b_0$, $\kappa_0$ the class of Section~\ref{sec:interp} with $\Omega_{\kappa_0}=v_0^{\mathsf T}\omega$, and $D_0=(\Omega_{\kappa_0})_0$. The Jacobian is indecomposable, so Definition~\ref{def:conormaltrace} applies.

\begin{lemma}\label{lem:jacfibre}
Every point $(\zeta,w)$ of $\mathcal N$ has $\zeta=A(S)-\Delta_R$ for an effective divisor $S$ of degree $g-1$ with $S\le(w^{\mathsf T}\omega)_0$. In particular $\pi$ is finite. Let $W_C\subset C^{(g-1)}\times(\C^g\setminus\{0\})$ be the closure of the set of $(S,w)$ with $S$ non-special and $S\le(w^{\mathsf T}\omega)_0$. Then $(S,w)\mapsto(A(S)-\Delta_R,w)$ is a proper bimeromorphic map $W_C\to\mathcal N$.
\end{lemma}
\begin{proof}
At $\zeta\in\Theta_{\mathrm{sm}}$ there is a unique non-special $S$ with $\zeta=A(S)-\Delta_R$, and $\nabla\theta(\zeta)$ is the coefficient vector of the differential vanishing on $S$ (proof of Proposition~\ref{prop:hessdiag}). The map $W_C\to A\times\C^g$ is proper, since $C^{(g-1)}$ is compact, and its image contains $\mathcal N^\circ$; so the image is $\mathcal N$. Over $\mathcal N^\circ$ it is inverted by $(\zeta,w)\mapsto(A^{-1}(\zeta),w)$, since $A$ is biholomorphic over $\Theta_{\mathrm{sm}}$. The fibre of $\pi$ over $w$ lies in the image of the finite set of $S\le(w^{\mathsf T}\omega)_0$.
\end{proof}

\begin{proposition}\label{prop:jacconv}
Let $b'\to b_0$ through directions for which $\pi^{-1}(v')$ consists of simple points of $\mathcal N^\circ$. Then $\Psi^{\mathrm{res}}_{\tau_0,b'}\to\widehat\Psi^{\mathrm{res}}_{\tau_0,b_0}$ locally uniformly on $\C$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:jacfibre} the fibre is finite. Let $p=(\zeta_0,v_0)$ be a point of the fibre, $\widetilde\zeta_0$ a lift, and $\mathcal S_p$ the finite set of $S\le D_0$ with $A(S)-\Delta_R=\zeta_0$. Let $x_i$ be the distinct points of $D_0$, with disjoint coordinate discs $B_i$, $x_i$ at the centre. For $S=\sum_ik_ix_i\in\mathcal S_p$ let $N_S=\prod_i\operatorname{Sym}^{k_i}B_i$, and lift $A$ on $N_S$ so that $A(S)-\Delta_R=\widetilde\zeta_0$. Let $\psi\colon W\to W_C$ be a resolution, so that $W\to\mathcal N$ is a resolution, and $\phi\colon W\to C^{(g-1)}$ the projection. The condition $\phi\le(w^{\mathsf T}\omega)_0$ is closed, so by compactness, for a small neighbourhood $U_p$ and a small ball $B$, the preimage $V$ of $U_p\cap\pi^{-1}(B)$ in $W$ has $\phi(V)\subset\bigcup_{S\in\mathcal S_p}N_S$.

Let $H'_i$ be the primitive of $\Omega_{v'}$ on $B_i$ with $H'_i(x_i)=0$. For $S'\in N_S$, written $S'=\sum_iS'_i$ with $S'_i$ in $B_i$, the additivity of the Abel map gives $\ell_{v'}(A(S')-\Delta_R)=\langle v',\widetilde\zeta_0\rangle+\sum_i\sum_{s\in S'_i}H'_i(s)$. The zeros of $\Omega_{v'}$ in $B_i$ have diameter $\delta_i(v')\to0$. Let $q'_i$ be the interpolation polynomial of Lemma~\ref{lem:critvalues} for the values $\overline{H'_i}$ at these zeros, after the affine normalization used in the proof of Proposition~\ref{prop:dircompletion}. Its coefficients minus $\overline{H'_i(r)}$ at one zero $r$ are $O(\delta_i^2)$, and $H'_i(r)\to0$, so $q'_i\to0$ uniformly on $B_i$. Put
\[
G_{v'}(S')=\prod_i\prod_{s\in S'_i}e^{\frac{iz}2q'_i(s)} ,
\]
a holomorphic function on $\bigcup N_S$ which tends to $1$ uniformly for $z$ in compact sets. At a point of $V$ over $v'$, $\phi\le(\Omega_{v'})_0$, so its points are zeros of $\Omega_{v'}$ and
\[
e^{\frac{iz}2\overline{\ell_{v'}}}=e^{\frac{iz}2\overline{\langle v',\widetilde\zeta_0\rangle}}\;G_{v'}\circ\phi .
\]
The fibre component $\{p\}$ is a point, so $U_p$ lifts to $\widetilde{\mathcal N}$ and we use Proposition~\ref{prop:localtrace} with $\Xi=\Omega_0$. Hence the part of $\Psi^{\mathrm{res}}_{\tau_0,b'}$ near $p$ is $e^{\frac{iz}2\overline{\langle v',\widetilde\zeta_0\rangle}}T_{f'}(v')$ with $f'=h'_z\cdot G_{v'}\circ\phi$, where $h'_z$ is $h_z$ for the direction $v'$. As $v'\to v_0$, $\sup_V|f'-h_z|\to0$ uniformly for $z$ in compact sets, so $T_{f'}(v')-T_{h_z}(v')\to0$ by Proposition~\ref{prop:localtrace}. The same bound gives equicontinuity in $w$, so $T_{h_z}(v')\to T_{h_z}(v_0)=t_p$. Summation over $p$ gives the claim.
\end{proof}

For the comparison with $\Delta$ we use the notation of the proof of Theorem~\ref{thm:A}: a basis $\omega_1',\dots,\omega_{g-1}'$ of $H^0(K_C)/\C\Omega$, the minors $p_S$, the constant $c_0$ of Lemma~\ref{lem:plucker}, and $r$ with $m_T'(0)=r\,p_T$. Let $\mathsf A$ be the matrix with $\omega_k=\mathsf A_{k0}\Omega+\sum_j\mathsf A_{kj}\omega'_j$.

\begin{lemma}\label{lem:jacweight}
For a reduced non-special $S\le D$, $w_{\zeta_S}=(-1)^{g-1}\det\mathsf A^2\,p_S^2/(\lambda_S\prod_{s\in S}\Omega'(s))$.
\end{lemma}
\begin{proof}
In the proof of Lemma~\ref{lem:resnorm} take $p_i=\omega(s_i)$ and any $n$ with $\langle v,n\rangle=1$. Since $\omega(s)=\mathsf A(0,\omega'(s))^{\mathsf T}$ for $s\in D$ and $v^{\mathsf T}\mathsf A=(1,0,\dots,0)$, $\det P=\pm\det\mathsf A\,p_S$. By Proposition~\ref{prop:hessdiag}, $\det\mathrm{II}=(-\lambda_S)^{g-1}\prod\Omega'(s)$ in this basis, and $\det DF_v=\lambda\det\mathrm{II}/\det P^2$.
\end{proof}

\begin{lemma}\label{lem:hodgerem}
Let $\kappa'\to\kappa_0$ through classes with reduced divisor $D'$. Group the points of $D'$ by the discs $B_i$, let $P_i$ be the monic polynomial of the points in $B_i$, and $V$ the product over $i$ of their Vandermonde determinants, for an ordering of $D'$ by clusters. Then $|c_0V|$ converges to a finite non-zero limit.
\end{lemma}
\begin{proof}
On $\C[x]/P_i$ use the basis $1,x,\dots,x^{m_i-1}$ and put $B_i(f,g)=\frac1{2\pi i}\oint fg\,dx/(u_iP_i)$, where $\Omega=u_iP_i\,dx$ on $B_i$. On classes of holomorphic functions this is the sum of the residues of $fg/\Omega$ in $B_i$. It is continuous in $\kappa'$ up to $\kappa_0$, and at $\kappa_0$ its matrix is a Hankel matrix with the entries $1/u_i(x_i)\ne0$ on the antidiagonal and $0$ below it (the entry $(j,k)$, $j+k>m_i-1$, is the residue of $x^{j+k}dx/(u_ix^{m_i})$ after translating $x_i$ to $0$), hence invertible. Let $\widetilde{\mathcal A}\subset R=\bigoplus_i\C[x]/P_i$ be the image of $H^0(K_C)$, with Pl\"ucker vector $\tilde p$ computed from $\omega'_j$. By the residue theorem it is isotropic for $\mathsf B=\bigoplus B_i$, and it has dimension $g-1=\frac12\dim R$ also at $\kappa_0$, since $h^0(K_C-D_0)=1$. So $\mathsf B\widetilde{\mathcal A}=\widetilde{\mathcal A}^\perp$ and $\wedge^{g-1}\mathsf B\,\tilde p=\tilde\lambda\star\tilde p$ with $\tilde\lambda\ne0$ continuous up to $\kappa_0$. Let $M$ be the block Vandermonde matrix from remainder to evaluation coordinates, $\det M=\pm V$. Then $p=\wedge^{g-1}M\tilde p$ and the form of Lemma~\ref{lem:plucker} is $M^{-\mathsf T}\mathsf BM^{-1}$. From $\star\wedge^{g-1}M=\det M\,\wedge^{g-1}M^{-\mathsf T}\star$ we get $\wedge^{g-1}(M^{-\mathsf T}\mathsf BM^{-1})p=(\tilde\lambda/\det M)\star p$, so $c_0=\pm\tilde\lambda/\det M$.
\end{proof}

\begin{theorem}[the completed trace on Jacobians]\label{thm:jaccompleted}
For every smooth curve $C$ of genus $g\ge2$ and every $b_0\ne0$ there is a nowhere vanishing entire function $u_0$ with
\[
\Delta_{C,\kappa_0}=u_0\,\widehat\Psi_{\tau_0,b_0} .
\]
In particular $Z(C,\kappa_0)$ is the zero divisor of $\widehat\Psi_{\tau_0,b_0}$, and $\Delta_{C,\kappa_0}\equiv0$ if and only if $\widehat\Psi_{\tau_0,b_0}\equiv0$. No hypothesis on $D_0$ is needed, and hyperelliptic curves are included.
\end{theorem}
\begin{proof}
Since $\Delta$ is defined up to units we use residue normalization. Choose $b'_n\to b_0$ with $D'_n$ reduced and $\pi^{-1}(v'_n)$ simple in $\mathcal N^\circ$; both are dense open conditions. As in the proof of Proposition~\ref{prop:dircompletion}, choose frames $\beta_k$ of $H^0(K_CL_z(R))$, holomorphic in $z$ and continuous in $\kappa'$, with $\beta_1(0)=\Omega_{\kappa'}$ and $\beta_{k+1}(0)=\omega'_k$; this is possible since $H^0(K_C(R))=H^0(K_C)$. Let $\Delta^{\mathrm{ev}}_n$ be the determinant of Definition~\ref{def:interp} in evaluation coordinates on $D'_n$, and $\Delta^G_n$ the determinant of the modified map of the proof of Theorem~\ref{thm:Bgeneral}, Step~4, in remainder coordinates modulo the $P_i$. Then $\Delta^{\mathrm{ev}}_n=\prod_jE_j\cdot\det M\cdot\Delta^G_n$, with $E_j(0)=1$, and $\Delta^G_n\to\Delta_0$ locally uniformly, where $\Delta_0$ is a determinant of $\widetilde E_{C,\kappa_0}$ in holomorphic frames. By Theorem~\ref{thm:A} and Lemma~\ref{lem:resnorm}, $\Delta^{\mathrm{ev}}_n=u_n\Psi^{\mathrm{res}}_n$ with $u_n$ entire and nowhere zero, so $\Delta^G_n=\tilde u_n\Psi^{\mathrm{res}}_n$ with $\tilde u_n=u_n/(\prod E_j\det M)$.

\emph{The value at zero.} The Laplace term of $S$ has derivative $\epsilon(S,T)p_Sr\,p_T$ at $0$, and the summand of $S$ has derivative $w_{\zeta_S}(-\lambda_Sv^{\mathsf T}b/2\pi)$. With Lemmas~\ref{lem:plucker} and~\ref{lem:jacweight},
\[
|\tilde u_n(0)|=\frac{2\pi|r|}{|v^{\mathsf T}b|\,|c_0V|\,|\det\mathsf A|^2} .
\]
Here $v^{\mathsf T}b=ib^{\mathsf T}Y^{-1}b\ne0$ and $\det\mathsf A$ is continuous and non-zero. Expanding $m_T$ along the residue row, which vanishes at $z=0$, and using $\beta_1(0)|_T=0$, gives $r=\pm\frac d{dz}\Res_R\beta_1|_{z=0}$. With $\beta_1=\Omega+z\dot\beta+O(z^2)$, the equation $\bar\partial\beta_1+iz\eta^{0,1}\wedge\beta_1=0$ gives $\bar\partial\dot\beta=-\frac i2\overline\Omega\wedge\Omega$ away from $R$, and Stokes' theorem gives $\Res_R\dot\beta=\frac1{4\pi}\int_C\overline\Omega\wedge\Omega$, whose modulus is $\frac1{4\pi}\int_Ci\Omega\wedge\overline\Omega>0$. With Lemma~\ref{lem:hodgerem}, $|\tilde u_n(0)|$ lies in a compact subset of $(0,\infty)$.

\emph{The limit.} By Proposition~\ref{prop:jacconv}, $\Psi^{\mathrm{res}}_n\to\widehat\Psi^{\mathrm{res}}_{\tau_0,b_0}$. If both limits are $\not\equiv0$, Hurwitz's theorem gives $Z(\Delta_0)=\lim Z(\Delta^G_n)=\lim Z(\Psi^{\mathrm{res}}_n)=Z(\widehat\Psi^{\mathrm{res}})$, and $u_0=\Delta_0/\widehat\Psi^{\mathrm{res}}$ is entire without zeros. If $\Delta_0\not\equiv0$ and $\widehat\Psi\equiv0$, take $\rho>0$ with $\Delta_0\ne0$ on $|z|=\rho$. Then $\min_{|z|=\rho}|\tilde u_n|\to\infty$, and the minimum principle for the zero-free $\tilde u_n$ gives $|\tilde u_n(0)|\to\infty$, a contradiction. If $\Delta_0\equiv0$ and $\widehat\Psi\not\equiv0$, the maximum principle gives $\tilde u_n(0)\to0$, again a contradiction. If both vanish identically, $u_0=1$.
\end{proof}

\noindent So on Jacobians the completion needs no hypothesis: Proposition~\ref{prop:dircompletion} assumed $\Delta_{C,\kappa}\not\equiv0$, and Remark~\ref{rem:completedscope}(i) noted that at the directions of Theorem~\ref{thm:banana} the completion had to be made on the curve. By Theorem~\ref{thm:jaccompleted} the conormal trace of $\Theta$ makes it from the theta function alone. On the paths of Theorem~\ref{thm:banana}, where the trace over the smooth locus loses packets, $\widehat\Psi$ has the zero divisor $Z(C_t,\kappa_t)$, which converges to that of $z^gF_Q$ (Corollary~\ref{cor:bananadivisor}).

\subsection{Products and their degenerations}\label{subsec:products}
A principally polarized abelian variety is uniquely a product of indecomposable ones, $A=A_1\times\dots\times A_k$, and $\theta=\theta_1\cdots\theta_k$ \cite{BL}. For $k\ge2$ the conormal variety of $\Theta_{\mathrm{sm}}$ projects into the union of the subspaces $\{w_j=0\ (j\ne i)\}$, so Definition~\ref{def:conormaltrace} is empty for general $v$. The deepest stratum $\Theta_1\times\dots\times\Theta_k$ has the conormal variety $\mathcal N_1\times\dots\times\mathcal N_k$ of dimension $g$, finite over general $v$, and its local traces with the form $\Omega_1\wedge\dots\wedge\Omega_k$ factor. With a sign fixed by Theorem~\ref{thm:productlimit} this leads to the following rule.

\begin{definition}[product rule]\label{def:productrule}
For $A=A_1\times\dots\times A_k$ and $b=(b_1,\dots,b_k)\ne0$ put $\widehat\Psi^{\mathrm{res}}_{\tau,b}=(-1)^{k-1}\prod_i\widehat\Psi^{\mathrm{res}}_{\tau_i,b_i}$ if all $b_i\ne0$, and $\widehat\Psi^{\mathrm{res}}_{\tau,b}=0$ if some $b_i=0$.
\end{definition}

\noindent The summand factors, $e^{\frac{iz}2\overline\ell}h_z=\prod_ie^{\frac{iz}2\overline{\ell_i}}h_{z,i}$, and if $b_i=0$ the factor $\theta_i(e_{z,i}-\zeta_i)=\theta_i(-\zeta_i)$ vanishes identically on $\Theta_i$. So the value $0$ is the value of the rule on $\mathcal N_1\times\dots\times\mathcal N_k$, where the form $h_z\,\Omega_1\wedge\dots\wedge\Omega_k$ vanishes identically. It is not a limit (Proposition~\ref{prop:raydiff}).

\medskip Let $\tau(t)$, $|t|<t_0$, be a holomorphic arc in the Siegel space with $\tau(0)=\operatorname{diag}(\tau_1,\tau_2)$, $g=g_1+g_2$, and let $\sigma\in\C^{g_1\times g_2}$ be the upper right block of $\tau'(0)$. By the heat equation $\theta_{\tau(t)}=\theta_1\theta_2+t\,u+O(t^2)$ locally uniformly with all derivatives, and on $S=\Theta_1\times\Theta_2$
\[
u|_S=u_\sigma=\frac1{2\pi i}\langle\nabla\theta_1,\sigma\nabla\theta_2\rangle ,
\]
since the diagonal blocks contribute multiples of $\theta_1$ or $\theta_2$. Let $Z_\sigma=\{u_\sigma=0\}\subset S$.

\begin{theorem}[products as limits]\label{thm:productlimit}
Let $\Theta_1$ and $\Theta_2$ be smooth, $b=(b_1,b_2)$ with $b_i\ne0$, $v_i=iY_i^{-1}b_i$, $v=(v_1,v_2)$, and assume
\begin{enumerate}
\item[(i)] $b_i$ is a regular direction for $\Theta_i$, $i=1,2$;
\item[(ii)] $v_1^{\mathsf T}\sigma v_2\ne0$;
\item[(iii)] $Z_\sigma$ is smooth, and $\ell_v|_{Z_\sigma}$ has only non-degenerate critical points.
\end{enumerate}
Then for $0<|t|$ small the fibre of the Gauss map of $\Theta_{\tau(t)}$ over $[v_t]$, $v_t=iY_t^{-1}b$, is regular, and
\[
\Psi^{\mathrm{res}}_{\tau(t),b}\longrightarrow-\Psi^{\mathrm{res}}_{\tau_1,b_1}\Psi^{\mathrm{res}}_{\tau_2,b_2}\qquad(t\to0)
\]
locally uniformly on $\C$. Its points are: two points near each $(q_1,q_2)$, $q_i$ in the Gauss fibre of $\Theta_i$ over $[v_i]$, each of weight $-\frac12w_{q_1}w_{q_2}+o(1)$; and one point near each critical point $\xi_*$ of $\ell_v|_{Z_\sigma}$, of weight $O(t)$, given in \eqref{eq:smallweight}.
\end{theorem}

\begin{proof}
We treat $v$ as a parameter near $(v_1,v_2)$; all estimates below are uniform in it. Gauss points are the critical points of $\ell=\langle v,\cdot\rangle$ on $\{\theta_t=0\}$, $d\theta_t=\lambda\,d\ell$.

\emph{Localization.} Since $|\nabla\theta_t|$ is bounded on a fundamental domain, $\lambda$ is bounded. If Gauss points converge to $\zeta\in\Theta_1\times A_2\setminus S$, then $\nabla\theta_0(\zeta)=(\theta_2\nabla\theta_1,0)$ is a limit of $\lambda v$; as $v_2\ne0$ the limit of $\lambda$ is $0$, while $\theta_2(\zeta_2)\nabla\theta_1(\zeta_1)\ne0$. The case $A_1\times\Theta_2$ is the same. So all Gauss points tend to $S$.

\emph{Coordinates.} Near a point of $S$ take $x=\theta_1(\zeta_1)$, $y=\theta_2(\zeta_2)$ and coordinates $\xi=(\xi_1,\xi_2)$ along $\Theta_1\times\Theta_2$, extended to $A_1\times A_2$; these are coordinates because $\Theta_i$ is smooth, and $\theta_0=xy$ exactly. Write $d\ell=a\,dx+b'\,dy+c\cdot d\xi$, so that $c|_S=d_\xi(\ell|_S)$. At a Gauss point $q_i$ of $\Theta_i$, $d\ell_i=\lambda_{q_i}^{-1}d\theta_i$, so $a=\lambda_{q_1}^{-1}$ and $b'=\lambda_{q_2}^{-1}$ at the pairs $q=(q_1,q_2)$. The Gauss equations are
\[
y+tu_x=\lambda a,\quad x+tu_y=\lambda b',\quad tu_\xi=\lambda c,\quad xy+tu=0,
\]
up to $O(t^2)$ with derivatives. By Lemma~\ref{lem:weightform}(a) and the transformation of $\det DF$, $w_\zeta=\lambda^{g-1}/(\det\mathcal M^2\det DG)$, where $G$ is the system above in the variables $(x,y,\xi,\lambda)$ and $\mathcal M=\partial(x,y,\xi)/\partial\zeta$. The critical points of $\ell|_S=\ell_1|_{\Theta_1}+\ell_2|_{\Theta_2}$ are the pairs $q=(q_1,q_2)$, and they are non-degenerate by (i).

\emph{Near $q$.} By (ii), $u(q)=\frac1{2\pi i}\lambda_{q_1}\lambda_{q_2}v_1^{\mathsf T}\sigma v_2\ne0$. The first two equations give $x,y=O(\lambda)+O(t)$, and the last gives $|xy|\asymp|t|$; hence $|\lambda|\asymp|t|^{1/2}$. With $s^2=t$ and $(x,y,\lambda)=s(X,Y,L)$ the system becomes $Y-La+O(s)=0$, $X-Lb'+O(s)=0$, $Lc(\xi)+O(s)=0$, $XY+u+O(s^2)=0$, analytic in $s$. At $s=0$ its solutions are $\xi=q$, $L^2ab'=-u(q)$, with Jacobian $\pm2L\,ab'\det(L\,\mathrm{Hess}\,\ell|_S(q))\ne0$. By the implicit function theorem there are exactly two Gauss points near $q$, and all Gauss points near $q$ are of this form. For the weight, factor $\lambda$ from the rows $\partial_\xi G$ and $G_\theta$; the limit matrix is block triangular with blocks $\begin{pmatrix}0&1&-a\\1&0&-b'\\a&b'&0\end{pmatrix}$ and $-\mathrm{Hess}\,\ell|_S(q)$, so $\det DG=\lambda^{g-1}(2ab'\det\mathrm{Hess}+o(1))$ up to a sign depending only on $g$. The same computation for $\Theta_i$, with $\mathcal M=\mathcal M_1\oplus\mathcal M_2$ and $\mathrm{Hess}=\mathrm{Hess}_1\oplus\mathrm{Hess}_2$, gives $w_{q_i}=\pm1/(\det\mathcal M_i^2\,a_i\det\mathrm{Hess}_i)$ with $a_1=a$, $a_2=b'$. So each of the two weights is $\epsilon_g\frac12w_{q_1}w_{q_2}+o(1)$ with a sign $\epsilon_g$ which depends only on $g$, and it can be read off from the model $\theta_t=xy+tu_0$, $\ell=ax+b'y+\frac12\sum_jh_j\xi_j^2$ with $\mathcal M=I$. There, at a Gauss point, the rows $G_\xi$ form the diagonal block $-\lambda\operatorname{diag}(h_j)$, and the remaining rows and columns give $\begin{pmatrix}0&1&-a\\1&0&-b'\\\lambda a&\lambda b'&0\end{pmatrix}$, whose determinant is $-2\lambda ab'$. Hence $\det DG=-2\lambda ab'(-\lambda)^{g-2}\prod h_j$ and $w=(-1)^{g+1}/(2ab'\prod h_j)$. For the factor $\Theta_1$, with $\theta_1=x$ and $\ell_1=ax+\frac12\sum h_j\xi_{1,j}^2$, the same expansion gives $\det DG^{(1)}=a(-\lambda_1)^{g_1-1}\prod h_{1,j}$ and $w_{q_1}=(-1)^{g_1-1}/(a\prod h_{1,j})$, and similarly for $\Theta_2$. So $w_{q_1}w_{q_2}=(-1)^g/(ab'\prod h_j)$ and $\epsilon_g=-1$.

\emph{Away from the pairs $q$.} If $c\ne0$ at the limit point, the third equation gives $\lambda=O(t)$, then $x,y=O(t)$ and $u=O(t)$: the limit lies on $Z_\sigma$. With $(x,y,\lambda)=t(X,Y,L)$ the system becomes $u(\xi)+O(t)=0$, $u_\xi-Lc+O(t)=0$, $Y=La-u_x+O(t)$, $X=Lb'-u_y+O(t)$. At $t=0$ the solutions are the critical points $\xi_*$ of $\ell|_{Z_\sigma}$ with $du_\sigma=L_*\,d\ell|_S$ at $\xi_*$; $L_*\ne0$ because $Z_\sigma$ is smooth, and $c(\xi_*)\ne0$ by (ii). The Jacobian is $\pm L_*\det\widehat B_*$ with $\widehat B_*=\begin{pmatrix}B_*&c\\c^{\mathsf T}&0\end{pmatrix}$, $B_*=\mathrm{Hess}_\xi(u_\sigma-L_*\ell|_S)(\xi_*)$, which is non-zero by (iii). So there is exactly one Gauss point near each $\xi_*$. Factoring $t$ from $G_\theta$, eliminating $x,y$ with the first two rows and expanding gives $\det DG=\pm t^{g-2}L_*\det\widehat B_*(1+O(t))$, hence
\begin{equation}\label{eq:smallweight}
|w_\zeta|=|t|\,\frac{|L_*|^{g-2}}{|\det\mathcal M|^2\,|\det\widehat B_*|}+O(|t|^2).
\end{equation}

\emph{Conclusion.} The points found are simple, with $\lambda\ne0$, so they lie in the smooth locus and the fibre is regular. The summands are bounded, and at the points near $q$ they converge to $e^{\frac{iz}2\overline{\ell_1(q_1)}}h_{z,1}(q_1)\,e^{\frac{iz}2\overline{\ell_2(q_2)}}h_{z,2}(q_2)$, since $\theta_t\to\theta_1\theta_2$ and $e_z=(e_{z,1},e_{z,2})$. The points near the $\xi_*$ contribute $O(t)$.
\end{proof}

\begin{proposition}[the hypotheses are general]\label{prop:productgeneric}
\textup{(a)} The $\sigma$ for which $Z_\sigma$ is singular lie in a proper algebraic subset. \textup{(b)} For $\sigma\ne0$ with $Z_\sigma$ smooth, the $b$ which violate \textup{(i)--(iii)} lie in a closed nowhere dense subset.
\end{proposition}
\begin{proof}
(a) The $u_\sigma$ are the sections $\sum\sigma_{jk}\partial_j\theta_1\,\partial_k\theta_2$ of $\mathcal O(\Theta_1)|_{\Theta_1}\boxtimes\mathcal O(\Theta_2)|_{\Theta_2}$ on the smooth projective variety $S$. They have no common zero, since $\nabla\theta_i\ne0$ on $\Theta_i$, so Bertini's theorem applies. (b) Regular directions are dense and open. Condition (ii) is $b_1^{\mathsf T}Y_1^{-1}\sigma Y_2^{-1}b_2\ne0$, a non-trivial real-analytic condition. For (iii) let $I=\{(\xi,w)\in Z_\sigma\times\C^g:d\ell_w|_{T_\xi Z_\sigma}=0\}$, a vector bundle over $Z_\sigma$ of dimension $g$. Its projection to $\C^g$ is proper, and $w$ is a regular value exactly when the critical points of $\ell_w|_{Z_\sigma}$ are non-degenerate. By Sard's theorem and Remmert's theorem the critical values form a proper analytic subset, which meets the totally real space $\{iY^{-1}b\}$ in a nowhere dense set.
\end{proof}

\noindent So for $\sigma$ outside a proper algebraic subset and general $b$, the degeneration of indecomposable varieties to $A_1\times A_2$ produces the product rule of Definition~\ref{def:productrule}. In the basis of the bordered-Hessian remark of Section~\ref{sec:gausstrace}, $N(v)=\det(p_1,\dots,p_{g-1},n)^{-2}=v^{\mathsf T}v=-|a|^2$ with $a=Y^{-1}b$, so $\Psi_{\tau(t),b}\to-\frac{N(v)}{N(v_1)N(v_2)}\Psi_{\tau_1,b_1}\Psi_{\tau_2,b_2}=\frac{|a|^2}{|a_1|^2|a_2|^2}\Psi_{\tau_1,b_1}\Psi_{\tau_2,b_2}$, with $a_i=Y_i^{-1}b_i$. The theorem says nothing about the pairs $q$ with $u(q)=0$: there the strict transform can have three sheets over $t$, as in the model $xy+ts$, $\ell=ax+a'y+\frac12s^2$, where $\lambda=-s^2/(aa')$ and $t=-s^3/(aa')$. Rank-one $\sigma$, which arise from separating nodes, have reducible $Z_\sigma$ and are not covered by Proposition~\ref{prop:productgeneric}(a); in genus $2+2$ they are treated in Proposition~\ref{prop:rankone}.
\medskip A separating node of two curves of genus two gives a rank-one $\sigma$, and $Z_\sigma$ is then a union of two components which cross. The limit still holds in general directions.

\begin{proposition}[a rank-one degeneration in genus $2+2$]\label{prop:rankone}
Let $g_1=g_2=2$, let $\Theta_1,\Theta_2$ be smooth, and let $\tau(t)$ be as above with $\sigma=2\pi i\,d_1d_2^{\mathsf T}$, $d_i\in\C^2\setminus\{0\}$. Write $D_i=\langle d_i,\nabla\rangle$ and $P_i=\Theta_i\cap\{D_i\theta_i=0\}$, and assume
\begin{enumerate}
\item[(i)] $D_i\theta_i|_{\Theta_i}$ has only simple zeros, $i=1,2$;
\item[(ii)] $b_i$ is a regular direction for $\Theta_i$ and $v_i^{\mathsf T}d_i\ne0$, $i=1,2$.
\end{enumerate}
Then for $0<|t|$ small the Gauss fibre of $\Theta_{\tau(t),\mathrm{sm}}$ over $[v_t]$ consists of simple points, and
\[
\Psi^{\mathrm{res}}_{\tau(t),b}\longrightarrow-\Psi^{\mathrm{res}}_{\tau_1,b_1}\Psi^{\mathrm{res}}_{\tau_2,b_2}\qquad(t\to0)
\]
locally uniformly on $\C$. If $A_{\tau(t)}$ is indecomposable, then $\pi^{-1}(v_t)\subset\mathcal N^\circ$, so $\widehat\Psi^{\mathrm{res}}_{\tau(t),b}=\Psi^{\mathrm{res}}_{\tau(t),b}$.
\end{proposition}

\begin{proof}
On $S$ we have $u_\sigma=(D_1\theta_1)(D_2\theta_2)$, so $Z_\sigma=(P_1\times\Theta_2)\cup(\Theta_1\times P_2)$, and its two components cross at the finite set $P_1\times P_2$. At a Gauss point $q_i$ of $\Theta_i$ over $[v_i]$, $D_i\theta_i(q_i)=\lambda_{q_i}v_i^{\mathsf T}d_i\ne0$, so $q_i\notin P_i$, and $v_1^{\mathsf T}\sigma v_2=2\pi i(v_1^{\mathsf T}d_1)(d_2^{\mathsf T}v_2)\ne0$. We follow the proof of Theorem~\ref{thm:productlimit}, with $v$ as a parameter near $(v_1,v_2)$. The localization, the analysis near the pairs $q$, and the analysis near a point of $Z_\sigma$ outside $P_1\times P_2$ are local, and their hypotheses hold there. On $(P_1\times\Theta_2)\setminus(P_1\times P_2)$ the function $\ell|_S$ is a constant plus $\ell_2|_{\Theta_2}$; its critical points are the points $(p_1,q_2)$, and they are non-degenerate since $b_2$ is regular. There $du_\sigma=D_2\theta_2(q_2)\,d(D_1\theta_1)\ne0$ by (i), so $L_*\ne0$. The same holds on $\Theta_1\times P_2$. So these parts give two points of weight $-\frac12w_{q_1}w_{q_2}+o(1)$ near each pair $q$ and one point of weight $O(t)$ near each $(p_1,q_2)$ and each $(q_1,p_2)$. It remains to treat the Gauss points which converge to a point $(p_1,p_2)\in P_1\times P_2$.

\emph{Coordinates.} Let $\theta_{i,t}$ be the theta function of the $i$-th diagonal block of $\tau(t)$. By (i), $x=\theta_{1,t}$, $r=D_1\theta_{1,t}$, $y=\theta_{2,t}$, $s=D_2\theta_{2,t}$ are coordinates near $(p_1,p_2)$, uniformly for small $t$, and the heat equation gives $\theta_{\tau(t)}=xy+t\,rs+t^2C$ with $C$ holomorphic in $(x,y,r,s,t)$. Put $\alpha=\partial_r\ell$, $\beta=\partial_s\ell$ at $(p_1,p_2)$. Since $x,r$ depend only on $\zeta_1$, $\alpha$ is the derivative of $\ell_1|_{\Theta_1}$ in the coordinate $r$ of $\Theta_1=\{x=0\}$; as $p_1$ is not a Gauss point, $\alpha\ne0$. Likewise $\beta\ne0$.

\emph{Reduction to one variable.} With $\lambda=t\mu$ the equations $d\theta_{\tau(t)}=\lambda\,d\ell$ read
\[
y+t^2C_x=t\mu\,\ell_x,\quad x+t^2C_y=t\mu\,\ell_y,\quad s+tC_r=\mu\,\ell_r,\quad r+tC_s=\mu\,\ell_s .
\]
At $\mu=t=0$ their linear part in $(x,y,r,s)$ is $(y,x,s,r)$, so they have a unique solution $X(\mu,t)$ near $(p_1,p_2)$ for small $(\mu,t)$. Every Gauss point near $(p_1,p_2)$ is of this form, since the third equation gives $\mu=(s+tC_r)/\ell_r\to0$. On $X$ one has $x,y=O(t)$, so $Q(\mu,t)=\theta_{\tau(t)}(X(\mu,t))/t$ is holomorphic, and the Gauss points near $(p_1,p_2)$ are the $X(\mu,t)$ with $Q(\mu,t)=0$. Put $L(\mu,t)=\ell(X(\mu,t))$. Differentiating $\theta_{\tau(t)}(X)$ in $\mu$ and using the equations gives
\[
Q_\mu=\mu\,L_\mu .
\]
At $t=0$, $x=y=0$, $s=\mu\ell_r$ and $r=\mu\ell_s$, so $L_\mu(0,0)=2\alpha\beta$. Hence $Q(\mu,t)=Q(0,t)+\mu^2U(\mu,t)$ with $U(0,0)=\alpha\beta\ne0$, and $Q(0,t)=O(t)$.

\emph{The weights.} If $Q(0,t)\ne0$, there are two simple roots, with $|\mu|^2=O(|t|)$ and $\lambda=t\mu\ne0$; they are simple points of $\Theta_{\tau(t),\mathrm{sm}}$. In the system $G$ in the variables $(x,y,r,s,\lambda)$, the rows of $\partial_r$ and $\partial_s$ are $t$ times the last two equations above, and the derivative in $\lambda$ is $t^{-1}\partial_\mu$. Eliminating $(x,y,r,s)$, whose Jacobian is a unit, gives $\det DG=\pm t^2Q_\mu(1+o(1))$. So
\[
|w_\zeta|\asymp\frac{|t\mu|^3}{|t|^2|\mu|\,|L_\mu|}\asymp|t|\,|\mu|^2=O(|t|^2).
\]
If $Q(0,t)=0$, the only root is $\mu=0$. There $\lambda=0$ and $\theta_{\tau(t)}=d\theta_{\tau(t)}=0$, so the point is a singular point of $\Theta_{\tau(t)}$ and not a Gauss point. It does not lie in $\pi^{-1}(v_t)$: $X(0,t)$ solves $d\theta_{\tau(t)}=0$ and does not depend on the direction, so $Q(0,t)=0$ for every direction near $v_t$, and then no direction near $v_t$ has a Gauss point near $(p_1,p_2)$.

\emph{Conclusion.} All Gauss points found are simple. The contributions near $P_1\times P_2$ and near the points $(p_1,q_2)$, $(q_1,p_2)$ tend to $0$, and the two points near each pair $q$ give $-w_{q_1}w_{q_2}$ times the limit summand, as in Theorem~\ref{thm:productlimit}. Every point of $\pi^{-1}(v_t)$ is a limit of Gauss points of directions near $v_t$; by the analysis above, uniform in the direction, it is a simple point of $\mathcal N^\circ$. Proposition~\ref{prop:conormalcompat}(a) gives the last statement.
\end{proof}

\begin{corollary}[a separating node]\label{cor:sepnode}
Let $C_1,C_2$ be smooth curves of genus two, $p_i\in C_i$ not a Weierstrass point, and let $C_t$ be obtained by plumbing $p_1$ and $p_2$ with parameter $t$. Let $b_i$ be regular for $J(C_i)$ with $\Omega_{\kappa_i}(p_i)\ne0$. Then $\widehat\Psi^{\mathrm{res}}_{J(C_t),b}\to-\Psi^{\mathrm{res}}_{J(C_1),b_1}\Psi^{\mathrm{res}}_{J(C_2),b_2}$ locally uniformly. If the limit is not identically zero, $Z(C_t,\kappa_t)$ converges to $Z(C_1,\kappa_1)+Z(C_2,\kappa_2)$ on compact sets, $\kappa_t$ being the class of $(\tau(t),b)$.
\end{corollary}
\begin{proof}
By Fay's degeneration formula for a separating node \cite[Chapter~III]{Fay}, the period matrix of $C_t$ is an arc as above with $\sigma=2\pi i\,d_1d_2^{\mathsf T}$, $d_i=\omega_i(p_i)$ the vector of normalized differentials at $p_i$, up to the normalization of $t$. In genus two $\Theta_i$ is a translate of the Abel--Jacobi image of $C_i$, with tangent line $\C\,\omega_i(x)$ at the image of $x$. Since $\nabla\theta_i\ne0$ is orthogonal to this tangent line for the bilinear pairing, $D_i\theta_i$ vanishes at the image of $x$ exactly when $\omega_i(x)$ is proportional to $\omega_i(p_i)$, that is, when $x$ lies in the canonical fibre $\{p_i,\iota p_i\}$, which has two points. The restriction $D_i\theta_i|_{\Theta_i}$ is a non-zero section of $\mathcal O(\Theta_i)|_{\Theta_i}\cong K_{C_i}$, of degree two, so these zeros are simple, and (i) holds. Condition (ii) is $v_i^{\mathsf T}\omega_i(p_i)=\Omega_{\kappa_i}(p_i)\ne0$. The Jacobian of the smooth curve $C_t$ is indecomposable, so Proposition~\ref{prop:rankone} applies. The last statement follows from Hurwitz' theorem and Theorem~\ref{thm:jaccompleted}.
\end{proof}

\noindent This limit differs from that of Theorem~\ref{main:products}(b). There the variety is a fixed product and the direction tends to a coordinate subspace. Here the directions of both factors are fixed and non-zero, and indecomposable varieties tend to the product. The product rule is the limit of the second kind, and the discontinuity concerns the first.

\subsection{No continuous completion at decomposable points}\label{subsec:noncont}
Write $\Psi^{\mathrm{res}}_{A_2,\beta}=\sum_ma_m(\beta)z^m$ for a factor $A_2$ of dimension $h$ and a direction $\beta$ with $\pi^{-1}(v_\beta)$ simple in $\mathcal N^\circ$. Replacing $\beta$ by $\varepsilon\beta$ keeps the Gauss points, replaces $\lambda$ by $\lambda/\varepsilon$, $\det DF$ by $\varepsilon\det DF$ and $e_z$ by $e_{\varepsilon z}$, so
\begin{equation}\label{eq:raylimit}
\Psi^{\mathrm{res}}_{A_2,\varepsilon\beta}(z)=\varepsilon^{-h}\Psi^{\mathrm{res}}_{A_2,\beta}(\varepsilon z)=\sum_ma_m(\beta)\,\varepsilon^{m-h}z^m .
\end{equation}
Always $a_0=\sum w_\zeta\theta(-\zeta)=0$, and if $h\ge2$ and $\Theta_2$ is smooth, $a_1=-\sum w_\zeta\lambda_\zeta\,v^{\mathsf T}\beta/2\pi=0$ by Proposition~\ref{prop:c1}(a) with $k=1$ and Lemma~\ref{lem:resnorm}. By \eqref{eq:raylimit} the limit along a ray is finite exactly when $a_m(\beta)=0$ for $m<h$. For $h=1$ the factor is an elliptic curve and $a_1\ne0$. On a Jacobian factor this holds for every $\beta$, since $\operatorname{ord}_0\Delta\ge h$ (Proposition~\ref{prop:pairing}) and Theorem~\ref{thm:jaccompleted}. On a factor of dimension four near the Jacobian locus $a_2(\beta)\ne0$ can occur, and then $\widehat\Psi$ is even unbounded near $(b_1,0)$ \cite[Corollary~4.14]{GaussR}; we do not use this.

For a factor of dimension two the limits along rays are finite, but they depend on the ray.

\begin{proposition}[different finite limits along rays]\label{prop:raydiff}
Let $C\colon y^2=xQ(x)$ be a curve of genus two, with $Q$ real and with distinct non-zero real roots. Take a symplectic basis whose $A$-cycles are the lifts of two bounded intervals between consecutive real branch points on which $xQ(x)>0$, and let $A_2=J(C)$, $E$ an elliptic curve and $b_1\ne0$. For real $d$ near $0$ let $\beta(d)$ be the real direction whose differential is a positive multiple of $i(x-d)\,dx/y$. Then for small $d\ne0$ the direction $\beta(d)$ is regular, the limits
\[
\lim_{\varepsilon\to0^+}\widehat\Psi^{\mathrm{res}}_{E\times A_2,(b_1,\varepsilon\beta(d))}(z)=-\Psi^{\mathrm{res}}_{E,b_1}(z)\,a_2(\beta(d))\,z^2
\]
exist locally uniformly, and
\[
a_2(\beta(d))=\mathcal A(d)+\mathcal K(d)\,|d|
\]
with $\mathcal A$, $\mathcal K$ real-analytic near $0$ and $\mathcal K(0)\ne0$. In particular these finite limits are not all equal, and $b\mapsto\widehat\Psi_{E\times A_2,b}$ has no continuous extension to $(b_1,0)$, even along the rays on which it has limits.
\end{proposition}
\begin{proof}
\emph{Real directions.} The $A$-periods of $dx/y$ and $x\,dx/y$ are integrals of real functions over the two intervals, so the normalized differentials are real combinations of them. The differential of a direction $b$ is $v^{\mathsf T}\omega$ with $v=iY^{-1}b\in i\R^2$, so the real directions correspond, up to positive factors, to the differentials $iR(x)\,dx/y$ with $R$ real of degree at most one. Hence $\beta(d)$ exists and depends real-analytically on $d$, and since $a_2$ is homogeneous of degree zero we may normalize it.

\emph{The fibre.} The Gauss fibre of $\Theta=A(C)-\Delta_R$ over $\beta(d)$ consists of the points $A(P)-\Delta_R$ with $P$ a zero of $\Omega_d=i(x-d)\,dx/y$. Near the Weierstrass point $P_0=(0,0)$ use the coordinate $t$ with $x=t^2$, $y=t\sqrt{Q(t^2)}$. Then $\Omega_d=2i(t^2-d)\,dt/\sqrt{Q(t^2)}$, and its zeros are $t=\pm\sqrt d$. For $d\ne0$ they are distinct, $\Theta$ is smooth and the Gauss map has degree two, so the fibre is regular, and $\Theta$ being smooth, $\widehat\Psi=\Psi$ there. Lift $\zeta(t)=A(P_t)-\Delta_R$ continuously on a disc around $t=0$, for both points. Then $\ell(\zeta(t))=\ell(\zeta(0))+s(t)$ with
\[
s(t)=\int_0^t\frac{2i(u^2-d)}{\sqrt{Q(u^2)}}\,du=t^3\varphi(d)\quad\text{at }t^2=d,\qquad\varphi(d)=2i\int_0^1\frac{v^2-1}{\sqrt{Q(dv^2)}}\,dv,\quad\varphi(0)=-\frac{4i}{3\sqrt{Q(0)}} ,
\]
and $s(-t)=-s(t)$.

\emph{The weights.} Apply Lemma~\ref{lem:jacweight} with $\omega'_1=dx/y=2\,dt/\sqrt{Q(t^2)}$: at $t^2=d$, $p=2/\sqrt{Q(t^2)}$ and $\Omega_d'=4it/\sqrt{Q(t^2)}$, so
\[
w_t\lambda_t=-\frac{\det\mathsf A^2\,p^2}{\Omega_d'}=\frac{V(d)}t,\qquad V(d)=\frac{i\det\mathsf A^2}{\sqrt{Q(d)}},\quad V(0)\ne0 .
\]
Since $\lambda_t$ is holomorphic in $t$ and non-zero near $0$, $w_t=W(t,d)/t$ with $W$ holomorphic in $t$.

\emph{The coefficient.} With $e=\beta/2\pi$ and since $\theta$ is even,
\[
a_2=\sum_{t=\pm\sqrt d}w_t\Bigl(-i\Ree\ell(\zeta(t))\,\lambda_t\langle v,e\rangle+\tfrac12e^{\mathsf T}\nabla^2\theta(\zeta(t))e\Bigr).
\]
Write $\Ree\ell=\Ree\ell(\zeta(0))+\frac12(s+\bar s)$. The constant contributes nothing, because $\sum w_t\lambda_t=0$ (Proposition~\ref{prop:c1}(a), $k=1$). The terms with $s$ and with $\nabla^2\theta$ are of the form $w_tG(t,d)$ with $G$ holomorphic in $t$, and $\sum_{t=\pm\sqrt d}G(t,d)W(t,d)/t$ is an even holomorphic function of $t$ evaluated at $t^2=d$, hence real-analytic in $d$. The remaining term is, using that $V(d)/t$ and $s$ are odd in $t$,
\[
-\frac i2\langle v,e\rangle\sum_{t=\pm\sqrt d}\frac{V(d)}t\,\overline{s(t)}=-i\langle v,e\rangle V(d)\,\overline{\varphi(d)}\,\frac{\bar t^{\,3}}t .
\]
For real $d$, $t$ is real if $d>0$ and purely imaginary if $d<0$, and in both cases $\bar t^{\,3}/t=|d|$. So $\mathcal K(d)=-i\langle v,e\rangle V(d)\overline{\varphi(d)}$, with $\langle v,e\rangle=i\beta^{\mathsf T}Y^{-1}\beta/2\pi\ne0$, and $\mathcal K(0)\ne0$.

\emph{The limits.} By \eqref{eq:raylimit} with $h=2$, $a_0=0$ and $a_1=0$, $\varepsilon^{-2}\Psi^{\mathrm{res}}_{A_2,\beta}(\varepsilon z)\to a_2(\beta)z^2$, and Definition~\ref{def:productrule} gives the limit. The one-sided derivatives of $a_2(\beta(d))$ at $d=0$ differ by $2\mathcal K(0)\ne0$, so $a_2(\beta(d))$ is not constant for small $d\ne0$; and $\Psi^{\mathrm{res}}_{E,b_1}\not\equiv0$.
\end{proof}

\noindent The values of $a_2$ are continuous at the branch direction $d=0$, in accordance with Theorem~\ref{thm:completed}(c); what the branch point produces is a kink, the term $\mathcal K|d|$, which comes from the conjugate of the height.

\subsection{The phase and the Gauss direction}\label{subsec:phase}
The vector $v=iY^{-1}b$ enters the trace twice: as the direction of the Gauss fibre, and in the phase. The next proposition shows that the phase is forced by the twist and that it determines the fibre. Write $\theta(\zeta+L)=c_L(\zeta)\theta(\zeta)$ for the factor of automorphy and $\overline{d\ell}=\sum_j\bar v_j\,d\bar\zeta_j$.

\begin{proposition}[the phase determines the direction]\label{prop:phaseforced}
Let $b\in\R^g\setminus\{0\}$ and $v=iY^{-1}b$.
\begin{enumerate}
\item[(a)] Let $\varphi\colon\C^g\to\R$ be $\R$-linear and $u^\varphi_z(\zeta)=e^{iz\varphi(\zeta)}\theta(e_z-\zeta)$. Then $u^\varphi_z(\zeta+L)=c_L(\zeta)\,u^\varphi_z(\zeta)$ for all lattice vectors $L$ and all $z$ in a non-empty open subset of $\C$ if and only if $\varphi=\Ree\ell$.
\item[(b)] For $\varphi=\Ree\ell$ the function $u_z=u^\varphi_z$ is a smooth section of $\mathcal O(\Theta)$, the summand of $\Psi_{\tau,b}$ at $\zeta$ is $(\lambda_\zeta^{g-2}/\det\mathrm{II}_\zeta)\,u_z(\zeta)$, and $\bar\partial u_z=\frac{iz}2\,u_z\,\overline{d\ell}$.
\item[(c)] For $\zeta\in\Theta_{\mathrm{sm}}$ the restriction of $\overline{d\ell}$ to $T_\zeta\Theta$ vanishes if and only if $\Gamma(\zeta)=[v]$. So for $z\ne0$ the Gauss fibre over $[v]$ is the zero set on $\Theta_{\mathrm{sm}}$ of the $(0,1)$-form $\beta_z=\frac{iz}2\,\overline{d\ell}|_{\Theta}$, which satisfies $\bar\partial(u_z|_\Theta)=\beta_z\,u_z|_\Theta$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) For $L=m+\tau n$ one has $c_L(\zeta)=e^{-\pi in^{\mathsf T}\tau n-2\pi in^{\mathsf T}\zeta}$. Since $\theta$ is even, $\theta(e_z-\zeta-L)=c_L(\zeta-e_z)\theta(\zeta-e_z)=e^{izb^{\mathsf T}n}c_L(\zeta)\theta(e_z-\zeta)$. Hence $u^\varphi_z(\zeta+L)=e^{iz(\varphi(L)+b^{\mathsf T}n)}c_L(\zeta)u^\varphi_z(\zeta)$, and $u^\varphi_z\not\equiv0$. The condition therefore says $e^{iz(\varphi(L)+b^{\mathsf T}n)}=1$ on an open set of $z$, that is $\varphi(L)=-b^{\mathsf T}n$, for every $L$. By the proof of Lemma~\ref{lem:descent}, $\Ree\langle v,L\rangle=-b^{\mathsf T}n$, so $\varphi=\Ree\ell$ satisfies this. Conversely, the lattice spans $\C^g$ over $\R$, so an $\R$-linear $\varphi$ is determined by its values on it.

(b) The first statement is (a), the second is the definition of $\Psi_{\tau,b}$, and the third follows from $\bar\partial\theta(e_z-\zeta)=0$ and $\bar\partial\Ree\ell=\frac12\overline{d\ell}$.

(c) $T_\zeta\Theta=\{\xi:\langle\nabla\theta(\zeta),\xi\rangle=0\}$ and $\overline{d\ell}(\xi)=\overline{\langle v,\xi\rangle}$. This vanishes on $T_\zeta\Theta$ if and only if $v\in\C\nabla\theta(\zeta)$, that is $\Gamma(\zeta)=[v]$. The formula for $\bar\partial(u_z|_\Theta)$ is (b).
\end{proof}

\noindent Thus the twist by $zb$ fixes the phase, and the phase fixes the fibre: the Gauss points are the points of $\Theta_{\mathrm{sm}}$ at which the $(0,1)$-form $\bar\partial(u_z|_\Theta)/u_z|_\Theta=\beta_z$ vanishes, and $\Psi$ sums $u_z$ over them with the residue weight. We record two consequences for the question whether $\Psi$ is a global residue (Section~\ref{sec:outlook}, problem~(8)).

First, the holomorphic part of $u_z$ does not fit the trace argument of Proposition~\ref{prop:c1}. Let $\Theta$ be smooth and $z$ real with $zb\notin2\pi\Z^g$. By the computation in (a), $\theta(e_z-\cdot)|_\Theta$ is a holomorphic section of $K_\Theta\otimes P|_\Theta$, where $P$ is the flat bundle with the unitary character $m+\tau n\mapsto e^{izb^{\mathsf T}n}$; this character is non-trivial, so $P$ is a non-trivial element of $\mathrm{Pic}^0(A)$. Restriction to $\Theta$ is injective on $\mathrm{Pic}^0(A)$ (by the Lefschetz theorem for $g\ge3$; for $g=2$, $\Theta$ is the curve itself). So $P|_\Theta$ is a non-trivial element of $\mathrm{Pic}^0(\Theta)$, and it is not isomorphic to any $\Gamma^*\mathcal O(j)=\mathcal O(j\Theta)|_\Theta$, which has degree $0$ only for $j=0$. The argument of Proposition~\ref{prop:c1} pushes forward sections of $K_\Theta\otimes\Gamma^*\mathcal O(k-1)$ along $\Gamma$, and so does not apply to the summands of $\Psi$. This is the point at which the trace argument stops for the translates of $\theta$.

Second, the residue of the Gauss system cannot be taken on $A\times\C$ for all fibres. The zero set of $F_v=(\nabla\theta-\lambda v,\theta)$ contains $\operatorname{Sing}\Theta\times\{0\}$. On a Jacobian of genus $g\ge5$, $\operatorname{Sing}\Theta$ is a translate of $W^1_{g-1}$ by the Riemann singularity theorem, of dimension at least $g-4\ge1$ \cite[Chapters~IV, V]{ACGH}, so these zeros are not isolated and the Grothendieck residue of $F_v$ there is not defined. The conormal variety of Section~\ref{subsec:conormal} takes the place of $A\times\C$, and Lemma~\ref{lem:levelconst} makes the antiholomorphic factor $e^{\frac{iz}2\overline\ell}$ of $u_z$ constant on every component of the fibre. Proposition~\ref{prop:residuecurrent} below shows that this is the residue of the summand itself.
To state it, let $\psi\colon W\to\mathcal N$ be a resolution and $p=\pi\circ\psi$, and choose the ball $B$ of Section~\ref{subsec:conormal} so small that $V=p^{-1}(B)$ is the disjoint union of the sets $V_F=\psi^{-1}(U_F)\cap V$. Put $s_j=w_j-v_j$, and on $V$ define $R_0=1$ and
\[
R_j=\bar\partial\Bigl(\Bigl[\frac1{s_j\circ p}\Bigr]R_{j-1}\Bigr)\qquad(1\le j\le g),
\]
the principal values being taken in the sense of pseudomeromorphic currents \cite[Section~2]{AW10}. The same construction on $B$ gives the Coleff--Herrera product $R^B_g$ of $s_1,\dots,s_g$, and $\int_BR^B_g\wedge\varphi\,dw=c_g\varphi(v)$ for test functions $\varphi$, with a constant $c_g\ne0$ depending only on $g$. Put $R_v=c_g^{-1}R_g$, a $(0,g)$-current with support in the compact set $p^{-1}(v)$, and $\langle R_v,\eta\rangle=\int_VR_v\wedge p^*\chi\,\eta$ for a $(g,0)$-form $\eta$, with $\chi$ a test function on $B$ equal to $1$ near $v$. By Lemma~\ref{lem:descent}, $u_z\Omega_0=e^{iz\Ree\ell}\theta(e_z-\zeta)\,\Omega_0$ is invariant under the lattice, so it is a form on $\mathcal N^\circ$; on $U_F$ it is $e^{\frac{iz}2\overline\ell}\,\Xi_z$, so its pull-back to $V$ extends smoothly.

\begin{proposition}[the conormal trace as a residue]\label{prop:residuecurrent}
For indecomposable $(A,\Theta)$ and $b\ne0$,
\[
\widehat\Psi^{\mathrm{res}}_{\tau,b}(z)=\bigl\langle R_v,\ \psi^*(u_z\Omega_0)\bigr\rangle .
\]
In particular the right-hand side does not depend on the resolution. It does not depend on the order of the coordinates either, in the following sense: the Coleff--Herrera product changes sign when two factors are exchanged, and if the order is changed, the reference volume form $dw$ and the constant $c_g$ are taken in the same order, so that the final scalar is unchanged.
\end{proposition}
\begin{proof}
(1) Let $\eta$ be a holomorphic $g$-form on $V_F$ and $p_*\eta=H\,dw$, with $H$ holomorphic (proof of Proposition~\ref{prop:localtrace}). We show $\langle R_v,\eta\rangle_F=H(v)$, the pairing taken over $V_F$. For a pseudomeromorphic current $T$ on $V_F$ and $\Ree a$ large, $p_*\bigl(|s_j\circ p|^{2a}(s_j\circ p)^{-1}T\bigr)=|s_j|^{2a}s_j^{-1}p_*T$, since the factor is a pulled-back $C^1$ function. Both sides are analytic in $a$, and their values at $a=0$ are $p_*([1/(s_j\circ p)]T)$ and $[1/s_j]\,p_*T$ \cite[Section~2]{AW10}. Further, $p_*$ commutes with $\bar\partial$ and with products by pulled-back forms, and $\bar\partial(T\wedge\eta)=\bar\partial T\wedge\eta$. By induction on $j$, $p_*(R_j\wedge\eta)=R^B_j\wedge H\,dw$, and pairing with $\chi$ gives $H(v)$.

(2) On $U_F$ the function $\ell$, computed on the lift $\widetilde U$, is holomorphic, since $\langle v,L\rangle=0$ for $L\in L_F$. On $\psi^{-1}(F)$ it is constant, equal to $\ell(F)$, by Lemma~\ref{lem:levelconst}. A pseudomeromorphic current with support in the zero set of a holomorphic function $f$ is annihilated by $\bar f$ \cite[Section~2]{AW10}; so $\overline{(\ell-\ell(F))}\,R_v=0$ on $V_F$. Write $e^{\frac{iz}2\overline\ell}=e^{\frac{iz}2\overline{\ell(F)}}\bigl(1+\overline{(\ell-\ell(F))}\,k\bigr)$ with $k$ smooth. Then
\[
\bigl\langle R_v,\psi^*(u_z\Omega_0)\bigr\rangle_F=e^{\frac{iz}2\overline{\ell(F)}}\bigl\langle R_v,\psi^*\Xi_z\bigr\rangle_F=e^{\frac{iz}2\overline{\ell(F)}}\,t_F(z),
\]
by (1) with $\eta=\psi^*\Xi_z$ and Proposition~\ref{prop:localtrace}. Summing over $F$ gives Definition~\ref{def:conormaltrace}.
\end{proof}

\noindent The right-hand side involves neither the components of the fibre nor the lifts: it is the residue of the summand form at the fibre over $v$, applied to the original smooth phase. The freezing of the phase in Definition~\ref{def:conormaltrace} is the identity $\overline{(\ell-\ell(F))}R_v=0$. On a simple fibre, (1) is the finite sum with the weights of Lemma~\ref{lem:weightform}(a). At a multiple point $q$ of a smooth $\Theta$, the same identity turns $e^{iz\Ree\ell}$ into $e^{iz\Ree\ell(q)}e^{\frac{iz}2(\ell-\ell(q))}$, which is the holomorphic germ of Definition~\ref{def:completed}.

\section{Relation to the literature and to the other parts of the series, and open problems}\label{sec:outlook}
\subsection{Literature}
The Gauss map of $\Theta$ is an established tool for the Schottky problem. Andreotti computed its degree for Jacobians ($\binom{2g-2}{g-1}$, and $2^{g-1}$ for hyperelliptic curves); Codogni, Grushevsky and Sernesi \cite{CGS} show that the degree is at most $g!-4$ on indecomposable non-generic loci and that the resulting Gauss loci give a weak solution of the Schottky problem for $g=4$; Codogni and Kr\"amer \cite{CK} prove semicontinuity of the degree in families; Kr\"amer \cite{Kr} obtains a weak solution in genus $5$ from characteristic cycles; and Auffarth, Codogni and Salvati Manni \cite{ACS} show that the points where Fay's trisecants of the Kummer variety meet $\Theta$ have the same Gauss image. Our counts ($20$ and $8$ points for non-hyperelliptic and hyperelliptic Jacobians of genus $4$, $24$ otherwise) reproduce the known degrees. In these sources we did not find the weighted push-forward $\Psi$, its identification with the interpolation determinant, its tropical limit as a Brion--Lawrence vertex sum, or the condition $c_2=0$. Proposition~\ref{prop:hessdiag} is elementary and is probably known in some form. The result of \cite{ACS} suggests a route from $\Psi$ to Krichever's trisecant criterion: trisecant points lie in a common Gauss fibre, which is exactly the set over which $\Psi$ sums. On the tropical side, Chua, Kummer and Sturmfels \cite{CKS} tropicalized the Schottky--Igusa form; Mandelshtam \cite{Man} showed that the tropical conditions coming from it, in the presentations considered there, only detect the matroidal locus; and Ji \cite{Ji} proved tropical analogues of the Matsusaka and Matsusaka--Ran criteria. These works pass from classical criteria to tropical ones; here the passage goes the other way, since the Fourier-analytic criterion of \cite{Core} is the cusp limit of the classical function $\Psi$.

\subsection{Relation to the other parts of the series}\label{subsec:twopapers}
The series as a whole is described in the introduction of \cite{Core}. Here we record how the present paper is used by the other parts and what its limits carry.

\emph{What the cusp limit carries, and what it does not.} The limit carries the function and its zeros (Theorem~\ref{thm:troplimit}, Corollary~\ref{cor:classical}). Along degenerations of curves it does not carry the positions of the nodes on the components of the stable curve; they appear in the expansion of the simple zeros in powers of $1/t$ (Proposition~\ref{prop:boundarymatrix}), in an example of genus three a cross-ratio of four nodes is recovered from the terms of order $1/t$ (Propositions~\ref{prop:crossratio} and~\ref{prop:twodirections}), and in a family of genus four a distance between two nodes is recovered from a splitting of order $t^{-1/2}$ (Theorem~\ref{thm:resonance4}); see Appendix~\ref{sec:nodepos}. Non-real zeros near a non-graph cusp recur along the whole real direction (Corollary~\ref{cor:classical}(iii)), as for the Voronoi cell itself. It does not carry three things. Real-rootedness is only asymptotic (Example~\ref{ex:finite}). The coefficient $c_2$ has trivial limit, so the equation $c_2=0$ of \cite{GaussR} is a purely classical phenomenon. And the leading order of the Jacobian test of \cite[Theorem~3.2]{GaussS} is blind at simplicial cusps (\cite[Proposition~4.1]{GaussS}(b)). The last point concerns leading terms at a single direction. After elimination of the Gauss points at eleven directions, the same rank relations have the correct tropical limit in genus four (\cite[Theorem~6.1]{GaussS}, \cite[Theorem~6.3]{GaussS} and \cite[Theorem~6.4]{GaussS}); and \cite[Theorem~A.1]{Core} shows why the leading terms cannot suffice, since on the cone of $K_5$ they are the same for forms with and without non-real zeros in a given direction. Conversely, the effective results of \cite[Section~B]{Core} have classical shadows. There, non-real zeros can be pushed to infinity while their mean imaginary part, the Jensen defect, stays fixed \cite[Theorem~B.4]{Core}; the dependence of the first non-real zero of $\Psi$ on the distance to the cusp is the classical analogue, which is not studied here.

\emph{What the cusp limit carries beyond $F_Q$.} The trace identities of Section~\ref{sec:trace} go further than the Fourier transform. The Brion--Lawrence formula behind $F_Q$ sums over the vertices of $\operatorname{Vor}(\Z^g,Q)$, and Brion's identities $\sum_qr_q\ip\xi q^j=0$, $j<g$, express that $z^gF_Q$ vanishes to order $g$. The tropical trace identities (Theorem~\ref{thm:tropCB}) group the same vertices by Delaunay simplices, a grouping that $F_Q$ forgets. They are proved by the same pole cancellation, and they have the same threshold $g$. They are exact limits of identities that hold on every abelian variety (Theorems~\ref{thm:cellmodel} and~\ref{thm:cluster}). So the classical theta function carries, at the cusp, the Delaunay structure itself and not only the Fourier transform of the Voronoi cell. This is the structure on which the combinatorics of \cite{Core} runs.

\subsection{Open problems}
(1) \cite[Theorem~3.3]{GaussS} connects one Gauss trace with Krichever's theorem \cite{Kri} through a three-term relation of convolution coefficients. Along degenerations to trivalent graphs satisfying the hypotheses of Theorem~\ref{thm:cellwise}, its limit is a relation among products of packets (Corollary~\ref{cor:tropfay}). How far can this limit be extended over the boundary? Is there a formula relating the rank drop of packets directly to the real-zero condition on $F_Q$? (2) \emph{Continuity of the completed trace.} The conormal trace of Section~\ref{sec:allppav} is defined for every principally polarized abelian variety and every direction, is $\Delta_{C,\kappa}$ up to a unit on Jacobians, and is not continuous in the direction at decomposable points (Proposition~\ref{prop:raydiff}). On which loci is it continuous in $(\tau,b)$? For smooth theta divisors, is it continuous at multiple points of corank $\ge2$ (Remark~\ref{rem:completedscope})? What do the degenerations to products excluded in Theorem~\ref{thm:productlimit} produce, in particular the rank-one $\sigma$ of a separating node in genus $g_1+g_2>4$, where the two components of $Z_\sigma$ cross along a set of positive dimension? For two curves of genus two, $Z(C_t,\kappa_t)$ converges to $Z(C_1,\kappa_1)+Z(C_2,\kappa_2)$ in general directions (Corollary~\ref{cor:sepnode}). At the cusps, what happens at multiple model roots of higher corank, and when a root tends to the toric boundary (Theorem~\ref{thm:collide})? (3) \emph{The inverse problem for the Gauss trace.} \cite[Theorem~3.3]{GaussR} is a uniqueness theorem with an explicit inverse. By \cite[Theorem~3.3]{GaussR}(d), the image of $\tau\mapsto\Psi_{\tau,b}$ inside the finite sums of translated theta functions is cut out by the equations of a Gauss fibre. An intrinsic description of this image in terms of the zero divisor alone would turn the theorem into an existence and classification statement. So would a description of how the zeros move under deformations of $\tau$, whose first-order part is the variation formula of \cite[Proposition~4.2]{GaussR}. \cite[Theorem~3.3]{GaussR}(c) gives stability with respect to the Fourier--Bohr coefficients. Stability with respect to the zero divisor itself, through the Hadamard product, is open. (4) \emph{Rigidity of Fourier zeros.} The analogous question on the tropical side, for non-cographic regular configurations, is \cite[Section~14.3]{Core}.

\appendix
\section{Refinements of the limit: cells and a Pl\"ucker identity}\label{sec:refine}
This section contains two refinements of Theorem~\ref{thm:B} which are not used in the proofs of the main theorems: the limit of the individual terms of $\Psi$, cell by cell (Section~\ref{sec:cellwise}), and a Pl\"ucker identity on the nodal curve (Section~\ref{ray:subsec}). The first is used in \cite{FayP} and the second in \cite{GaussS}. The terms of order $1/t$, which carry the positions of the nodes, are treated in Appendix~\ref{sec:nodepos}.

\subsection{The graph limit cell by cell}\label{sec:cellwise}
For trivalent graphs, Theorem~\ref{thm:B} holds packet by packet. Each class of maximal Delaunay cells contributes one theta determinant of the nodal curve, and the individual Gauss branches converge to these contributions.

Let $\Gamma$ be trivalent and bridgeless, so $|V|=2g-2$ and $|E|=3g-3$, and let $f$ be as in Theorem~\ref{thm:B}. On each $C_v\cong\P^1$ the differential $\omega_f$ has three simple poles and one simple zero $x_v$, so $D_0=\sum_vx_v$. Treat the $h_e$ as independent variables in $(\C^*)^E$. For $S\subset V$ with $|S|=g-1$, let $\mathcal L_{S,h}=\mathcal O_{C_0}(\sum_{v\in S}x_v)$ with the gluing $s_{p_e}(x_e^+)=h_e\,s_{q_e}(x_e^-)$, a line bundle of degree $g-1$, and let
\[
\theta_S(h)=\det\Bigl(\textstyle\bigoplus_vH^0\bigl(C_v,\mathcal O(x_v)^{\otimes1_S(v)}\bigr)\to\C^E,\quad(s_v)\mapsto\bigl(s_{p_e}(x_e^+)-h_e\,s_{q_e}(x_e^-)\bigr)_e\Bigr).
\]
The map is square, since $\sum_v(1+1_S(v))=|V|+g-1=|E|$. Its kernel is $H^0(\mathcal L_{S,h})$, so $\theta_S$ is a theta function of the compactified Jacobian of $C_0$. Values of functions need no frame, so $\theta_S$ is defined up to the order of rows and columns. An orientation $\sigma$ of $\Gamma$ has indegrees $\operatorname{in}_\sigma(v)$ and the monomial $h^\sigma=\prod_{e\colon\sigma(e)=(p_e\to q_e)}h_e$. Call $S$ \emph{admissible} if some totally cyclic orientation has $\operatorname{in}_\sigma=1+1_S$. For a totally cyclic $\sigma$ let $\varepsilon_\sigma\in\{\pm1\}^E$ be its sign vector relative to the reference orientation, and call $p_\sigma=\pi(-\varepsilon_\sigma/2)$ the \emph{vertex of $\sigma$}. Here $\pi$ is the $Q_\Gamma$-orthogonal projection of $\R^E$ onto $H_1(\Gamma,\R)$.

\begin{theorem}[the cell-wise form of Theorem~\ref{thm:B}]\label{thm:cellwise}
Let $\Gamma$ be trivalent and bridgeless and $f$ generic.
\begin{enumerate}
\item $\theta_S(h)=\sum_\sigma c_\sigma h^\sigma$, the sum over the orientations with $\operatorname{in}_\sigma=1+1_S$, and every $c_\sigma\ne0$.
\item For fixed $S$ the orientations with $\operatorname{in}_\sigma=1+1_S$ are either all totally cyclic or none is. The vertices of the Voronoi cell of $(H_1(\Gamma,\Z),Q_\Gamma)$ are the points $p_\sigma$, $\sigma$ totally cyclic. Two of them are congruent modulo $H_1(\Gamma,\Z)$, that is, centres of translates of the same maximal Delaunay cell, if and only if the orientations have the same indegrees. So the classes $D$ of maximal Delaunay cells correspond bijectively to the admissible $S$, $D\mapsto S(D)$.
\item Write $e^{-\frac{iz}2\sum_e\ell_ef_e}z^gF_{\Gamma,f}(z)=\sum_DP_D(z)$, where $P_D$ collects the Brion vertex terms of the vertices in the class $D$. The term of $p_\sigma$ is a constant times $h(z)^\sigma$, since $e^{-\frac{iz}2\sum\ell_ef_e}e^{izQ_\Gamma(f,p_\sigma)}=\prod_{\varepsilon_{\sigma,e}=1}h_e(z)$. Then, coefficientwise in independent $h$,
\[
P_D=c_D\,\theta_{S(D)}(h)\qquad(c_D\ne0).
\]
\item In the Laplace expansion of $\det\widetilde E_0$ along the columns of $H^0(\omega_{C_0})/\C\omega_f$, the term of $S\subset D_0$ is $\mu_S\,\theta_S(h)$ up to a factor common to all $S$, with $\mu_S=\pm\det[\omega'(S)]$ computed on $C_0$ and independent of $h$. Moreover $\mu_S=0$ if and only if $S$ is not admissible.
\item Suppose the hypotheses of Theorem~\ref{thm:A} hold on $C_s$ for large $t$. Label the Gauss points $\zeta_S$ by the subsets $S$ of the zeros of $\Omega_s$, which converge to subsets of $D_0$. Then the summands of $\Psi_{\tau_s,b}$, divided by a factor common to all $S$, converge to $\mu_S\,\theta_S(h(z))$. So the branches with admissible $S$ converge to multiples of the cell packets $P_D$, $S=S(D)$, and the others tend to $0$.
\item \textup{(}Higher valence.\textup{)} Let $\Gamma$ be bridgeless with all valences $\ge3$, and let $\omega_f$ have simple zeros, $|Z_v|=\deg v-2$ of them on $C_v$. Define $\theta_S$ for $S\subset D_0$, $|S|=g-1$, as above with $\mathcal O(S\cap Z_v)$ on $C_v$, and call $d_v=|S\cap Z_v|$ the multidegree of $S$. Then (1) holds with $\operatorname{in}_\sigma(v)=1+d_v$, (2) holds with multidegrees in place of $S$, and the packet of the class with multidegree $d$ is
\[
P_d=c\sum_{S\colon|S\cap Z_v|=d_v\ \forall v}\mu_S\,\theta_S(h)
\]
with one non-zero constant $c$. The sum is $0$ when $d$ is not realized by a totally cyclic orientation. A single $S$ is singled out only when $d$ determines it, as in the trivalent case.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Expand the determinant by rows. The row of $e$ contains the value of the $p_e$-section with coefficient $1$ and that of the $q_e$-section with coefficient $-h_e$. A non-zero term assigns each row to one endpoint, the \emph{head} of $e$, so that each $v$ receives exactly $1+1_S(v)$ rows. Put $\sigma(e)=(p_e\to q_e)$ when the head is $q_e$. The term then factors over the vertices. For $v\notin S$ the block is $(1)$. For $v\in S$, with incoming edges $e,e'$ at the points $a,a'$ in a coordinate on $C_v$, the block is $\det\begin{pmatrix}1&(a-x_v)^{-1}\\1&(a'-x_v)^{-1}\end{pmatrix}=\frac{a-a'}{(a-x_v)(a'-x_v)}\ne0$. Different assignments give different monomials, so there is no cancellation.

(2) For $U\subset V$, the number of edges leaving $U$ minus the number entering it is $\sum_{v\in U}(3-2\operatorname{in}_\sigma(v))$, which depends only on the indegrees. An orientation is totally cyclic if and only if no cut is crossed in one direction only, and that happens exactly when this difference equals $\pm|\delta U|$ for some $U$. This is a property of $S$. The Voronoi cell is the zonotope $\pi([-\frac12,\frac12]^E)$ \cite{Core}. Its vertex for a generic linear form $\xi\in H_1(\Gamma,\R)$ is $\pi(\varepsilon/2)$ with $\varepsilon_e=\operatorname{sign}\xi_e$, and the sign vectors of nowhere-zero real flows are those of the totally cyclic orientations, a set closed under $\varepsilon\mapsto-\varepsilon$. Let $p=\pi(\varepsilon/2)$ with $\varepsilon=-\varepsilon_\sigma$. For $\lambda\in H_1(\Gamma,\Z)$, $Q_\Gamma[\lambda-p]-Q_\Gamma[p]=\sum_e\ell_e\lambda_e(\lambda_e-\varepsilon_e)\ge0$, with equality if and only if $\lambda_e\in\{0,\varepsilon_e\}$ for all $e$. So the Delaunay cell with centre $p$ consists of these $\lambda$, which are the unions of directed cycles of $\sigma$ (with reversed orientation). The centre of the translate by $-\lambda$ is $p-\lambda=\pi((\varepsilon-2\lambda)/2)$, the vertex of the orientation obtained from $\sigma$ by reversing those cycles, which has the same indegrees. Conversely, if $\sigma,\sigma'$ have the same indegrees, $d=(\varepsilon_{\sigma'}-\varepsilon_\sigma)/2$ has entries in $\{0,-\varepsilon_{\sigma,e}\}$ and zero boundary, so $d\in H_1(\Gamma,\Z)$ lies in the cell of $p$ and $p_{\sigma'}=p-d$.

(3), (4) Let $\mathcal A(h)$ be the matrix of $\widetilde E_0$ written as a linear system. The unknowns are $[\alpha]$ in a fixed basis, the residues $r_e^\pm$ of $\beta$ at $x_e^\pm$, and the residue at $R$. The rows are the values at $D_0$, the residue at $R$, the residue theorem on each $C_v$, and the gluing rows $r_e^++h_er_e^-=0$. Each $h_e$ occurs in one row, so $\det\mathcal A$ is multilinear in $h$. By the proof of Proposition~\ref{prop:nodalkernel}, which works for every fixed $h\in(\C^*)^E$, $\det\mathcal A$ and $\det\mathcal B_\Gamma$ vanish at the same $h$. Both are multilinear, hence squarefree, so they agree up to a constant and a monomial. The monomial is trivial: every edge is reversed within a class of totally cyclic orientations (reverse a directed cycle through it), so both determinants contain monomials with and without each $h_e$. By Lemma~\ref{lem:residue}, $\det\mathcal B_\Gamma(h(z))$ is a constant times $e^{-\frac{iz}2\sum\ell_ef_e}z^gF_{\Gamma,f}(z)$. For generic $\ell$ the exponentials $h(z)^\sigma$, $\sigma\in\{0,1\}^E$, have distinct frequencies. So the coefficient of $h^\sigma$ in $\det\mathcal A$ is a constant times the Brion coefficient of $p_\sigma$ if $\sigma$ is totally cyclic, and $0$ otherwise. The Brion coefficients are homogeneous of degree $-g$ in $z$, so after the factor $z^g$ these are constants.

The Laplace expansion of $\det\mathcal A$ along the $\alpha$-columns, which are non-zero only in the rows of $D_0$, is $\sum_S\pm\det[\omega'(S)]\det\mathcal A_T$ with $T=D_0\setminus S$. Here $\mathcal A_T$ keeps the rows of $T$, of $R$, of the residue theorem and of the gluing. The same row expansion as in (1) shows that $\det\mathcal A_T$ is supported on the monomials $h^\sigma$ with $\operatorname{in}_\sigma=1+1_S$. On $C_v$ the columns are the three residues at its nodes, and the residue row and the row of $x_v$ if $x_v\in T$ use $1+1_T(v)$ of them, leaving $2-1_T(v)=1+1_S(v)$ for gluing rows. So the Laplace terms of different $S$ have disjoint supports. Further, $\det\mathcal A_T(h)=0$ exactly when there is a non-zero $\beta\in H^0(\omega_{C_0}\otimes\mathcal L_0)$ vanishing on $T$. Since $\omega_f$ trivializes $\omega_{C_0}(-D_0)$, such a $\beta$ is $\omega_f$ times a section of $\mathcal L_{S,h}$, so $\det\mathcal A_T$ and $\theta_S$ have the same zero set in $(\C^*)^E$. If no orientation has the indegrees $1+1_S$, then $\theta_S\equiv0$ and $\mu_S=0$. Indeed, by Hakimi's orientation theorem \cite{Hak65}, a form of Hall's theorem, there is then a set $U$ of vertices with $|E(U)|>|U|+|S\cap U|$, where $E(U)$ is the set of edges with both ends in $U$; and $U\ne V$, since $|E|=|V|+g-1=|V|+|S|$. The stable differentials supported on the components of $U$ correspond to the flows of the subgraph $(U,E(U))$, a space of dimension $|E(U)|-|U|+c(U)>|S\cap U|$, with $c(U)$ its number of components. So one of them, $\alpha\ne0$, vanishes on $S\cap U$, hence on $S$. It vanishes on the components outside $U$, so it is not a multiple of $\omega_f$, whose flow is non-zero on every edge. Hence the evaluation of $H^0(\omega_{C_0})/\C\omega_f$ on $S$ has a kernel, and $\mu_S=0$. Otherwise $\theta_S\not\equiv0$ by (1); both are multilinear, so $\det\mathcal A_T=\kappa_Th^m\theta_S$ with $\kappa_T\ne0$. Multiplying by $h_e^{\pm1}$ would change the indegrees at the ends of $e$, so $m=0$. Comparing the two expansions of $\det\mathcal A$ on the monomials of each class gives (3) and (4). Indeed, for non-admissible $S$ with $\theta_S\not\equiv0$ the class contains no totally cyclic monomial, so $\mu_S\kappa_T\theta_S=0$, hence $\mu_S=0$. For admissible $S$ the packet is non-zero, so $\mu_S\ne0$. Here the Brion coefficients are non-zero: the Laplace transform of a pointed full-dimensional cone is positive in the interior of its real convergence chamber, hence a non-zero rational function, and a generic $f$ avoids its zeros. Finally, the change from the frames of Step~4 of the proof of Theorem~\ref{thm:B} to this system multiplies all Laplace terms by a common factor.

(5) By Step~4 of the proof of Theorem~\ref{thm:B}, the matrices of $\widetilde E_{C_s,\kappa_s}$ converge entrywise to that of $\widetilde E_0$, in bases in which the first $g-1$ columns are ordinary differentials. So every Laplace term converges, and by Theorem~\ref{thm:A} the Laplace term of $S$ on $C_s$ is a common factor times the summand of $\zeta_S$. Apply (4).

(6) The proofs of (1)--(4) use valence three only to identify $S$ from the indegrees. In general the block of $v$ in (1) is the evaluation of $H^0(\mathcal O(S\cap Z_v))$ at $1+d_v$ distinct points off $S\cap Z_v$, which is invertible on $\P^1$. The cut count in (2) is $\sum_{v\in U}(\deg v-2\operatorname{in}_\sigma(v))$. In the Laplace expansion, $C_v$ has $\deg v$ residue columns, of which the residue row and the $|T\cap Z_v|=\deg v-2-d_v$ evaluation rows use $\deg v-1-d_v$, leaving $1+d_v$ for gluing rows. So the Laplace terms are supported on the monomials of their multidegree. Terms with the same multidegree may overlap, which is why only their sum is identified with the packet.
\end{proof}

\noindent Part~(2) also shows that a non-admissible $S$ is a bad choice for every orientation: some cut is crossed in one direction by all orientations with these indegrees. For the prism the non-admissible $S$ are the two triangles. The identity in (3) is in independent edge variables, so the ratios of the Brion coefficients within one class do not depend on the edge lengths. In fact the Brion coefficients themselves are independent of the lengths up to a common factor. In dual coordinates the Voronoi cell is the zonotope $\sum_e[-\frac12\ell_eb_e,\frac12\ell_eb_e]$, $b_e$ the edge functionals. Its vertex signs and tangent cones, measured in the unnormalized lattice measure, do not depend on the lengths.

\emph{Literature.} Orientations, the multidegree $\operatorname{in}_\sigma-1$, and the theta divisors of compactified Jacobians of nodal curves are established tools \cite{Cap09,CC19}. What is new here is the equality of each phase-corrected Fourier packet of the Voronoi cell with one determinant block, with the constants given by the canonical evaluation minors $\mu_S$. The result needs no classification of graphs and holds for non-planar dual graphs. It is a forward statement at the boundary and gives no converse for finite period matrices.

\begin{corollary}[a tropical Fay relation]\label{cor:tropfay}
Let $\Gamma$ be trivalent and bridgeless of genus $g\ge3$, let $v_1,\dots,v_4\in V$ be distinct and $E\subset V\setminus\{v_i\}$ with $|E|=g-3$, and put $S_{ij}=E\cup\{v_i,v_j\}$. If the six $S_{ij}$ are admissible, then the products
\[
P_{D_{12}}P_{D_{34}},\qquad P_{D_{13}}P_{D_{24}},\qquad P_{D_{14}}P_{D_{23}}
\]
of the cell packets of $z^gF_{\Gamma,f}$, $S(D_{ij})=S_{ij}$, are linearly dependent, with coefficients independent of $z$ and of the edge variables.
\end{corollary}

\begin{proof}
\emph{Fay configurations in a Gauss fibre.} On a smooth fibre $C_s$ let $p_1+\dots+p_{2g-2}$ be the zeros of $\Omega_s$, with $p_1,\dots,p_4$ converging to $x_{v_1},\dots,x_{v_4}$ and the zeros in $E$ converging to the $x_v$, $v\in E$. By Andreotti's description of the Gauss map, for a divisor $D$ of degree $g-1$ formed by these points with $h^0(D)=1$, the point $A(D)-\Delta$ is a smooth point of $\Theta$ whose Gauss image is the hyperplane of the canonical image of $\Omega_s$. So the six points $\zeta_{S_{ij}}=A(E+p_i+p_j)-\Delta$ lie in one Gauss fibre, and $\zeta_{S_{12}}+\zeta_{S_{34}}=\zeta_{S_{13}}+\zeta_{S_{24}}=\zeta_{S_{14}}+\zeta_{S_{23}}$, so the three pairs are centred. Fay's trisecant identity \cite[Chapter~II]{Fay} for $p_1,\dots,p_4$, with non-zero coefficients, relates the three products $\theta(w-\zeta_a)\theta(w-\zeta_b)$ of these pairs; the same configuration is used in the proof of \cite[Theorem~3.3]{GaussS}(c) for the converse direction. Fay's identity is thus a linear relation among the products $\theta(w-\zeta_a)\theta(w-\zeta_b)$ of the three centred pairs, valid for all $w$. On the line $w=e_z$ the products of the corresponding summands of $\Psi$ carry the same exponential factor $e^{iz\Ree\langle v,\zeta_a+\zeta_b\rangle}$, because the pairs are centred. So the products of summands satisfy a three-term relation with constant coefficients. Normalize the coefficient vector, divide by the square of the common factor of Theorem~\ref{thm:cellwise}(5), and pass to a convergent subsequence. The limit is a non-trivial relation among $\mu_{S_{12}}\mu_{S_{34}}\theta_{S_{12}}\theta_{S_{34}}$ and the other two products. These are multiples of the products of packets, by (3) and (4), with non-zero factors because the $S_{ij}$ are admissible. For generic lengths the relation holds coefficientwise in $h$, and the products of the $\theta_S$ do not depend on the lengths.
\end{proof}

\noindent Corollary~\ref{cor:tropfay} is the tropical limit of the relation behind \cite[Theorem~3.3]{GaussS}. In the limit it becomes a relation among products of Brion packets of the Fourier transform of the Voronoi cell. Whether the existence of such relations characterizes the period forms of metric graphs is a question on the tropical side, treated in the companion paper \cite{FayP}.

\subsection{A Pl\"ucker identity on the nodal curve}\label{ray:subsec}
The three-term relation of Corollary~\ref{cor:tropfay} has a companion with two terms and a second derivative. It has the form of the identity of Fay and Gunning, which characterizes Jacobians by a theorem of Grushevsky \cite{Gru10}, and it explains why the Rayleigh differences of the graph determinant are squares \cite[Proposition~6.6]{Core}.

Let $C_0$ be a stable curve with rational components $C_v$ and dual graph $\Gamma$ without loops, as in Section~\ref{sec:degen}, and let $h\in(\C^*)^E$. Let $D=\sum_vD_v$ be a divisor supported on smooth points of $C_0$, with $\deg D_v\ge-1$ for all $v$ and $\deg D=g-1$. A section of $\mathcal O(D_v)$ on $C_v$ is a rational function, so its values at the nodes need no frame. Put
\[
\theta[D](h)=\det\Bigl(\textstyle\bigoplus_vH^0\bigl(C_v,\mathcal O(D_v)\bigr)\to\C^E,\quad(s_v)\mapsto\bigl(s_{p_e}(x_e^+)-h_e\,s_{q_e}(x_e^-)\bigr)_e\Bigr).
\]
The map is square because $\sum_v(\deg D_v+1)=|E|$; the determinant is defined up to a non-zero constant, it is multi-affine in $h$, and for $D=\sum_{v\in S}x_v$ it is $\theta_S$. For edges $e,e'$ put $T_e=h_e\partial_{h_e}\theta[D]$ and
\[
R_{ee'}=T_e\,T_{e'}-\theta[D]\cdot h_e\partial_{h_e}h_{e'}\partial_{h_{e'}}\theta[D].
\]

\begin{lemma}[three-term Pl\"ucker relation]\label{ray:plucker}
Let $B$ be an $(N-2)\times N$ matrix and $r_1,\dots,r_4$ row vectors of length $N$, and write $[r_ir_j]$ for the determinant of $B$ with the rows $r_i,r_j$ appended. Then $[r_1r_2][r_3r_4]-[r_1r_3][r_2r_4]+[r_1r_4][r_2r_3]=0$.
\end{lemma}

\begin{proposition}[the Fay--Gunning identity on the nodal curve]\label{ray:nodal}
Let $x\in C_v$ and $y\in C_w$ be distinct smooth points outside the support of $D$; if $v\ne w$ assume $\deg D_v\ge0$ and $\deg D_w\ge0$. Let $t$ be a coordinate on $C_v$, respectively $C_w$, and for an edge $e$ at $v$ let $a_{e,v}$ be the coordinate of its node on $C_v$. Put
\[
u_e=\frac{\epsilon_{e,v}}{x-a_{e,v}}\quad(e\ni v),\qquad v_{e'}=\frac{\epsilon_{e',w}}{y-a_{e',w}}\quad(e'\ni w),
\]
with $\epsilon_{e,v}=1$ if $v=q_e$ and $-1$ if $v=p_e$. Then there are constants $c_1$ and $c_2\ne0$, independent of $h$, with
\[
\theta[D+x-y]\cdot\theta[D-x+y]=c_1\,\theta[D]^2+c_2\sum_{e\ni v,\ e'\ni w}u_e\,v_{e'}\,R_{ee'} .
\]
\end{proposition}
\begin{proof}
Let $W=\bigoplus_{v'}H^0(C_{v'},\mathcal O(D_{v'}+x+y))$, where $x$ and $y$ are added on their components; $\dim W=|E|+2$. Let $B$ be the matrix of the $|E|$ gluing conditions on $W$ in a basis of $W$. For $s\in W$ write $s=\rho/(t-x)+\varepsilon+O(t-x)$ on $C_v$ near $x$ and put $\operatorname{res}_x(s)=\rho$, $\operatorname{ev}_x(s)=\varepsilon$; likewise at $y$. The common kernel of $\operatorname{res}_x,\operatorname{res}_y$ is $\bigoplus H^0(\mathcal O(D_{v'}))$, that of $\operatorname{res}_y,\operatorname{ev}_y$ is the space of sections for $D+x-y$, and that of $\operatorname{res}_x,\operatorname{ev}_x$ the space for $D-x+y$. Hence, with non-zero constants,
\[
[\operatorname{res}_x\operatorname{res}_y]=c_0\,\theta[D],\qquad[\operatorname{res}_y\operatorname{ev}_y]=c_+\,\theta[D+x-y],\qquad[\operatorname{res}_x\operatorname{ev}_x]=c_-\,\theta[D-x+y].
\]
For $x'$ near $x$ on $C_v$ and $y'$ near $y$ on $C_w$ let $G(x',y')$ be the determinant of $B$ with the rows $s\mapsto(x'-x)s(x')$ and $s\mapsto(y'-y)s(y')$ appended. Since $(x'-x)s(x')=\operatorname{res}_x(s)+(x'-x)\operatorname{ev}_x(s)+O((x'-x)^2)$, the function $G$ is analytic, and at $(x,y)$
\[
G=[\operatorname{res}_x\operatorname{res}_y],\quad G_{x'}=[\operatorname{ev}_x\operatorname{res}_y],\quad G_{y'}=[\operatorname{res}_x\operatorname{ev}_y],\quad G_{x'y'}=[\operatorname{ev}_x\operatorname{ev}_y].
\]
By Lemma~\ref{ray:plucker},
\begin{equation}\tag{P}\label{ray:eqG}
\bigl(G\,G_{x'y'}-G_{x'}G_{y'}\bigr)(x,y)=[\operatorname{res}_x\operatorname{ev}_x]\,[\operatorname{res}_y\operatorname{ev}_y]=c_+c_-\,\theta[D+x-y]\,\theta[D-x+y].
\end{equation}
On the other hand, for $x'\ne x$, $y'\ne y$ the common kernel of the two appended rows is the space of sections for $D+x+y-x'-y'$. Multiplication by $(t-x)/(t-x')$ on $C_v$ and by $(t-y)/(t-y')$ on $C_w$ maps it isomorphically onto the space of sections for $D$, and multiplies the value at a node $a$ on $C_v$ by $(a-x)/(a-x')$, likewise on $C_w$. So in the gluing conditions $h_e$ is replaced by $\rho_e(x',y')h_e$, where $\rho_e$ is the quotient of the factors at the two ends of $e$, up to a factor of each row which does not depend on $h$. Hence
\[
G(x',y')=\kappa(x',y')\,\theta[D]\bigl(\rho(x',y')\,h\bigr)
\]
with $\kappa$ analytic, independent of $h$, and $\kappa(x,y)=c_0\ne0$. Here $\log\rho_e$ is a sum of a function of $x'$ and a function of $y'$, $\partial_{x'}\log\rho_e=u_e$ at $x'=x$ for $e\ni v$ and $0$ otherwise, and $\partial_{y'}\log\rho_{e'}=v_{e'}$ at $y'=y$ for $e'\ni w$. Writing $\Theta(x',y')=\theta[D](\rho h)$, we get at $(x,y)$: $\Theta_{x'}=\sum_eu_eT_e$, $\Theta_{y'}=\sum_{e'}v_{e'}T_{e'}$, $\Theta_{x'y'}=\sum_{e,e'}u_ev_{e'}h_e\partial_{h_e}h_{e'}\partial_{h_{e'}}\theta[D]$, and
\[
G\,G_{x'y'}-G_{x'}G_{y'}=(\kappa\kappa_{x'y'}-\kappa_{x'}\kappa_{y'})\,\Theta^2+\kappa^2\,(\Theta\,\Theta_{x'y'}-\Theta_{x'}\Theta_{y'}),
\]
the mixed terms cancelling. With \eqref{ray:eqG} this is the assertion, with $c_2=-c_0^2/(c_+c_-)$.
\end{proof}

\begin{corollary}[Rayleigh differences in the edge variables]\label{ray:edges}
For edges $e\ne e'$ let $r_e^\pm$ be the rows $s\mapsto s(x_e^\pm)$, so that the row of $e$ in the matrix of $\theta[D]$ is $r_e^+-h_er_e^-$. Then
\[
R_{ee'}=-h_eh_{e'}\,[r_e^+r_e^-]\cdot[r_{e'}^+r_{e'}^-],
\]
where the brackets are taken over the rows of the other edges. The factor $[r_e^+r_e^-]$ is the determinant of the problem in which the sections vanish at both branches of the node $e$ and no condition is imposed at the node $e'$; it does not depend on $h_e$ and $h_{e'}$.
\end{corollary}
\begin{proof}
Write $\theta[D]=\alpha+\beta h_e+\gamma h_{e'}+\delta h_eh_{e'}$ with $\alpha=[r_e^+r_{e'}^+]$, $\beta=-[r_e^-r_{e'}^+]$, $\gamma=-[r_e^+r_{e'}^-]$, $\delta=[r_e^-r_{e'}^-]$. Then $R_{ee'}=h_eh_{e'}(\beta\gamma-\alpha\delta)$, and $\alpha\delta-\beta\gamma=[r_e^+r_e^-][r_{e'}^+r_{e'}^-]$ by Lemma~\ref{ray:plucker}.
\end{proof}

\begin{proposition}[the residue system]\label{ray:residue}
In the matrix $\mathcal B_\Gamma$ of Lemma~\ref{lem:residue} write the row of the edge $e$ as $h_e\,\mathsf u_e+\mathsf v_e$, where $\mathsf u_e(r,\psi)=r_e+f_e\psi_{q_e}$ and $\mathsf v_e(r,\psi)=-r_e-f_e\psi_{p_e}$ are, up to sign, the residues of $\beta$ at $x_e^-$ and at $x_e^+$ in the proof of Proposition~\ref{prop:nodalkernel}. For $e\ne e'$ and $\mathcal D=\det\mathcal B_\Gamma=\alpha+\beta h_e+\gamma h_{e'}+\delta h_eh_{e'}$,
\[
\alpha\delta-\beta\gamma=[\mathsf v_e\mathsf u_e]\cdot[\mathsf v_{e'}\mathsf u_{e'}] .
\]
Under $y_e=-if_e(1+h_e)/(h_e-1)$ and $\mathcal D=c\prod_e(h_e-1)\det(L_y+i\Lambda_f)$ \textup{(}Lemma~\ref{lem:residue}\textup{)} this is the identity of \cite[Proposition~6.6]{Core}: a Rayleigh difference of a multi-affine polynomial is multiplied by a non-zero factor under a M\"obius transformation of each variable.
\end{proposition}
\begin{proof}
Lemma~\ref{ray:plucker} with the rows $\mathsf v_e,\mathsf v_{e'},\mathsf u_e,\mathsf u_{e'}$.
\end{proof}

\begin{remark}[smooth curves; what the limit does and does not give]\label{ray:smooth}
(i) On a smooth curve $C$ with a general line bundle $L$ of degree $g-1$ and points $p\ne q$, the same relation among the four functionals $\operatorname{res}_p,\operatorname{ev}_p,\operatorname{res}_q,\operatorname{ev}_q$ on the two-dimensional space $H^0(L(p+q))$ underlies the classical identity of Fay \cite[Corollary~2.12]{Fay} and Gunning,
\[
\theta(e+p-q)\,\theta(e-p+q)=c_1\,\theta(e)^2+c_2\bigl(\theta\,\partial_U\partial_V\theta-\partial_U\theta\,\partial_V\theta\bigr)(e),\qquad U=\omega(p),\ V=\omega(q),
\]
and by a theorem of Grushevsky \cite[Theorem~1]{Gru10}, which rests on Krichever's theorem on semidegenerate trisecants, an indecomposable principally polarized abelian variety is a Jacobian if and only if such an identity holds for some point $P\ne0$ in place of $p-q$ and some vectors $U,V$. Proposition~\ref{ray:nodal} is the same identity on $C_0$. Theorem~\ref{ray:uniform} below obtains both from one determinantal identity, so no passage to the limit is needed to compare them.

(ii) Together with \cite[Propositions~4.4 and~6.6]{Core} this relates the two criteria of the series. Real zeros in all directions are equivalent to the non-negativity of the Rayleigh differences of $P_A$; at a graph cusp these are products by Proposition~\ref{ray:residue}, and squares of absolute values for real $y$; and the product structure is the one which Fay's identity has on every curve. The equivalences live on different levels: classically for a single theta function, tropically for the whole trace. For a single cell model the leading terms of the classical identity do not distinguish the graph cusps \cite[Proposition~7.3]{GaussS}.
\end{remark}

\begin{theorem}[one identity on smooth and on nodal curves]\label{ray:uniform}
Let $C$ be either a smooth curve of genus $g\ge2$ or a stable curve with rational components and dual graph without loops, and let $x\ne y$ be smooth points with local coordinates. In the first case let $L$ be a line bundle of degree $g-1$ with $h^0(L)=0$, let $W=H^0(C,L(x+y))$, of dimension $2$, with local frames of $L$ at $x$ and $y$, and let $B$ be the empty matrix. In the second case let $D$, $W$ and the matrix $B$ of the gluing conditions be as in Proposition~\ref{ray:nodal} and its proof. Define $\operatorname{res}_x,\operatorname{ev}_x,\operatorname{res}_y,\operatorname{ev}_y$ on $W$ as in that proof, and let $G(x',y')$ be the determinant of $B$ with the rows $s\mapsto(x'-x)s(x')$ and $s\mapsto(y'-y)s(y')$ appended. Then
\begin{equation}\tag{P$'$}\label{ray:eqGG}
\bigl(G\,G_{x'y'}-G_{x'}G_{y'}\bigr)(x,y)=[\operatorname{res}_x\operatorname{ev}_x]\cdot[\operatorname{res}_y\operatorname{ev}_y] .
\end{equation}
\begin{enumerate}
\item[(a)] On a stable curve with rational components, \eqref{ray:eqGG} is the identity of Proposition~\ref{ray:nodal}.
\item[(b)] On a smooth curve, let $e\in\C^g$ be a lift of the point of $L$, so that $\theta(e)=0$ if and only if $h^0(L)>0$, let $A$ be the Abel map, and $U=\omega(x)$, $V=\omega(y)$. Then, for $e$ in an open set, \eqref{ray:eqGG} reads
\[
\varphi(e)\,\theta\bigl(e+A(x)-A(y)\bigr)\,\theta\bigl(e-A(x)+A(y)\bigr)=\psi(e)\,\theta(e)^2+\bigl(\theta\,\partial_U\partial_V\theta-\partial_U\theta\,\partial_V\theta\bigr)(e)
\]
with $\psi$ analytic and $\varphi$ analytic without zeros. This is the identity of Fay \cite[Corollary~2.12]{Fay} and Gunning, by which $\varphi$ and $\psi$ are constants.
\end{enumerate}
So the product structure of the Rayleigh differences at a graph cusp \textup{(}Corollary~\ref{ray:edges}, Proposition~\ref{ray:residue}\textup{)} and the identity which characterizes Jacobians \textup{(}Remark~\ref{ray:smooth}\textup{(i))} are the same three-term Pl\"ucker relation among $\operatorname{res}_x,\operatorname{ev}_x,\operatorname{res}_y,\operatorname{ev}_y$.
\end{theorem}
\begin{proof}
The four functionals are well defined on $W$, and $(x'-x)s(x')=\operatorname{res}_x(s)+(x'-x)\operatorname{ev}_x(s)+O((x'-x)^2)$, so $G$ is analytic near $(x,y)$ with $G=[\operatorname{res}_x\operatorname{res}_y]$, $G_{x'}=[\operatorname{ev}_x\operatorname{res}_y]$, $G_{y'}=[\operatorname{res}_x\operatorname{ev}_y]$ and $G_{x'y'}=[\operatorname{ev}_x\operatorname{ev}_y]$ at $(x,y)$. Lemma~\ref{ray:plucker} gives \eqref{ray:eqGG}. In the nodal case this is \eqref{ray:eqG}, and the rest of the proof of Proposition~\ref{ray:nodal} gives (a).

(b) Let $L$ vary in a small open set $\mathcal U$ of $\operatorname{Pic}^{g-1}(C)$, with frames and a basis of $W$ depending analytically on $L$; all brackets are then analytic in $L$, and a change of the basis multiplies both sides of \eqref{ray:eqGG} by the same factor. The common kernel of the two rows of $G(x',y')$ is $H^0(L(x+y-x'-y'))$. So $G$ vanishes exactly where $\theta\bigl(e+A(x)+A(y)-A(x')-A(y')\bigr)$ does, and its determinant generates the Fitting ideal of the first cohomology of the Poincar\'e bundle, which defines $W_{g-1}$, the theta divisor with its reduced structure \cite[Chapters~IV and~VII]{ACGH}. Hence $G=\kappa\,\Theta$ with $\Theta(e,x',y')=\theta\bigl(e+A(x)+A(y)-A(x')-A(y')\bigr)$ and $\kappa$ analytic without zeros. In the same way $[\operatorname{res}_x\operatorname{ev}_x]$, whose kernel is $H^0(L(y-x))$, is a unit times $\theta(e+A(y)-A(x))$, and $[\operatorname{res}_y\operatorname{ev}_y]$ a unit times $\theta(e+A(x)-A(y))$. As in the proof of Proposition~\ref{ray:nodal},
\[
G\,G_{x'y'}-G_{x'}G_{y'}=(\kappa\kappa_{x'y'}-\kappa_{x'}\kappa_{y'})\,\Theta^2+\kappa^2\,(\Theta\,\Theta_{x'y'}-\Theta_{x'}\Theta_{y'}),
\]
and at $(x,y)$, $\Theta_{x'}=-\partial_U\theta(e)$, $\Theta_{y'}=-\partial_V\theta(e)$ and $\Theta_{x'y'}=\partial_U\partial_V\theta(e)$. Dividing \eqref{ray:eqGG} by $\kappa^2$ gives the displayed identity.
\end{proof}

\noindent In (b) the Pl\"ucker relation gives the identity of Fay and Gunning up to the two analytic factors $\varphi,\psi$; that these are constants is taken from \cite{Fay} and is not reproved here. What the theorem adds is that the nodal identity, and with it the Hermitian squares on the tropical side, come from the same relation among the same four functionals, without a limiting argument.

\section{Node positions in the corrections to the limit}\label{sec:nodepos}
The limits of Sections~\ref{sec:degen} and~\ref{sec:cusp} depend on the metric graph and the circulation only, and, for components of positive genus, on the components (Theorem~\ref{thm:partial}). The positions of the nodes on the components of the stable curve are forgotten. This section shows that they return in the next terms, and that they can be read from the zeros. This is a basic property of the Gauss trace near the boundary. No other result of this paper or of the other parts of the series depends on it, and it is not needed for the questions about Jacobians and the Schottky problem treated there. The section can be skipped. In Section~\ref{subsec:crossratio} the components are rational, a simple zero moves at order $1/t$, and in an example of genus three a cross-ratio of four nodes is recovered from one zero in each of two directions. In Section~\ref{subsec:resonance} a component of positive genus is kept, two zeros converge to a common zero of the graph factor and a component factor, and they split at order $t^{-1/2}$; in a family of genus four the splitting recovers a distance between two nodes.

\subsection{The motion of simple zeros and a cross-ratio}\label{subsec:crossratio}
Here the components are rational, as in Theorem~\ref{thm:Bgeneral}. We first show that for a fixed plumbing family the position of a simple zero has an expansion in powers of $1/t$ which is computed on the stable curve (Proposition~\ref{prop:boundarymatrix}). Then we evaluate the first coefficient in an example of genus three: for one adapted family and one direction (Proposition~\ref{prop:crossratio}), where it depends on the plumbing coordinates, and for arbitrary coordinates and two directions (Proposition~\ref{prop:twodirections}), where the imaginary parts do not.

\emph{Boundary data.} Fix the stable curve $C_0$, the coordinates $\xi_e,\zeta_e$ at its nodes, the lengths $\ell$ and the circulation $f$ as at the beginning of this section, and base points $b_v\in U_v$. In contrast to Theorem~\ref{thm:Bgeneral} we assume that $\omega_f$ has simple zeros. For a real circulation $m\in H_1(\Gamma,\R)$ let $\omega_m$ be the stable differential with the residues $m_e$ at $x_e^+$, and $H_{m,v}$ the primitive of $\Ree\omega_m$ on $C_v$ minus its nodes with $H_{m,v}(b_v)=0$. At the two branches of an edge $e$,
\[
H_{m,p_e}=m_e\log|\xi_e|+k_e^+(m)+o(1),\qquad H_{m,q_e}=-m_e\log|\zeta_e|+k_e^-(m)+o(1),
\]
with real numbers $k_e^\pm(m)$ which are linear in $m$ and depend on the coordinates. For small $q\ge0$ let $m=m(q)\in H_1(\Gamma,\R)$ and $d=d(q)\in\R^V$, $d_{v_0}=0$, be the solution of
\[
\ell_e\,m_e+q\,\bigl(k_e^-(m)-k_e^+(m)+d_{q_e}-d_{p_e}\bigr)=\ell_ef_e\qquad(e\in E).\tag{$\sharp$}\label{eq:flowsystem}
\]
There are $|E|=g+|V|-1$ equations and unknowns. For $q=0$ the solution is $m=f$. Writing $m=f+qn$ and dividing by $q$, the homogeneous part at $q=0$ is $\ell_en_e+d_{q_e}-d_{p_e}=0$; multiplying by $n_e$ and summing over the edges gives $\sum_e\ell_en_e^2=0$, since circulations are orthogonal to coboundaries, and then $d=0$. So the solution is unique and real-analytic in $q$ near $0$. Put
\[
\mathcal G_v=H_{m(q),v}+d_v(q)\qquad\text{on }C_v .
\]
Let $D_0(q)$ be the zero divisor of $\omega_{m(q)}$; its points are simple and analytic in $q$. The \emph{boundary matrix} $M(z,q)$ is the matrix, in bases which are analytic in $(z,q)$, of the map
\[
([\alpha],\beta)\longmapsto\Bigl(\bigl(e^{-izq\,\mathcal G_v(p)}\beta-\alpha\bigr)(p)\ \ (p\in D_0(q)\cap C_v,\ v\in V),\ \ \Res_R\beta\Bigr)
\]
on the nodal curve, where $[\alpha]\in H^0(\omega_{C_0})/\C\omega_{m(q)}$ and $\beta\in H^0(\omega_{C_0}\otimes\mathcal L_0(R))$ as in Section~\ref{sec:nodal}, with the gluing by $h_e=e^{-iz\ell_ef_e}$ for the fixed $f$. For $q=0$ it is the matrix of $\widetilde E_0(z)$.

\begin{proposition}[a boundary matrix for the motion of a simple zero]\label{prop:boundarymatrix}
Assume that $\omega_f$ has simple zeros and that $z_0\ne0$ is a simple zero of $z^gF_{\Gamma,f}$. Let $C_s$ be the plumbing with the fixed coordinates, $|s_e|=e^{-t\ell_e}$ and arbitrary arguments, and $\kappa_s$ the class \eqref{eq:kappas}. Then for $t$ large $Z(C_s,\kappa_s)$, which is the zero divisor of the Gauss trace $\Psi_{\tau(C_s),b}$, has exactly one point $z(t)$ near $z_0$, and for every $N$
\[
z(t)=\mathcal Z(1/t)+O(t^{-N}),
\]
uniformly in the arguments of $s$, where $\mathcal Z(q)$ is the zero of $\det M(\cdot,q)$ near $z_0$; it is real-analytic in $q$. So $z(t)$ has an asymptotic expansion in powers of $1/t$ whose coefficients are computed on the stable curve with its coordinates and do not depend on the arguments of the $s_e$. If $u$ and $\lambda$ span the right and the left kernel of $M(z_0,0)$, then
\[
z(t)=z_0+\frac{A_1}t+O(t^{-2}),\qquad A_1=-\frac{\lambda\,\partial_qM(z_0,0)\,u}{\lambda\,\partial_zM(z_0,0)\,u} .
\]
\end{proposition}
\begin{proof}
\emph{The differential.} By Step~1 of the proof of Theorem~\ref{thm:B}, $t\Omega_s=2\pi i\,(\mu^\flat)^{\mathsf T}\omega$ with the real vector $\mu^\flat=tY^{-1}b/2\pi$. Let $\mu=\mu(s)\in H_1(\Gamma,\R)$ be the circulation with these coordinates. Since the frame $\omega$ is holomorphic in $s$ (Lemma~\ref{lem:periods}), $t\Omega_s=\omega_\mu+O(|s|)$ on the thick parts, and the zeros of $\Omega_s$ are simple and within $O(|s|)$ of those of $\omega_\mu$.

\emph{The collars.} For a path from $b_{p_e}$ to $b_{q_e}$ through the collar of $e$, the function $\int\omega_k-\frac{(c_k)_e}{2\pi i}\log s_e$ is holomorphic in $s$ near $0$; this is the statement on the regular parts of the periods in plumbing coordinates \cite[Chapter~III]{Fay}, \cite{HN} used in the proof of Theorem~\ref{thm:banana}, for an open path. Its value at $s=0$ is computed on $C_0$ by cutting the path at $|\xi_e|=\delta$ and $|\zeta_e|=\delta$. Taking real parts of the combination with the coefficients $2\pi i\mu^\flat$,
\[
\Ree\int_{b_{p_e}}^{b_{q_e}}t\Omega_s=\mu_e\log|s_e|+k_e^+(\mu)-k_e^-(\mu)+O(|s|)\,|\mu| .
\]

\emph{The equations.} Let $\mathcal G_{s,v}$ be the primitive of $\Ree t\Omega_s$ on the part of $C_s$ belonging to $v$ with $\mathcal G_{s,v}(b_v)=d_{s,v}$, where the real numbers $d_{s,v}$ are defined by $d_{s,v_0}=0$ and the condition that $\mathcal G_{s,p_e}-\mathcal G_{s,q_e}=-t\ell_ef_e$ on the collars of the edges of a spanning tree. The periods of $\Ree\Omega_s$ over the $B_j$ are $-Q_\Gamma(c_j,f)$, so the same holds on the collars of the other edges. By the preceding step this says $-t\ell_e\mu_e+k_e^+(\mu)-k_e^-(\mu)+d_{s,p_e}-d_{s,q_e}=-t\ell_ef_e$ up to $O(|s|)$; so $(\mu,d_s)$ satisfies \eqref{eq:flowsystem} with $q=1/t$ up to an error $O(t^{-1}|s|)$. As the system is non-degenerate, uniformly for small $q$ after the division by $q$ above, $(\mu,d_s)=(m(q),d(q))+O(|s|)$.

\emph{The matrix.} Since $\mathcal G_{s,p_e}-\mathcal G_{s,q_e}=-t\ell_ef_e$ on every collar, the numbers $\lambda_v$ in Step~3 of the proof of Theorem~\ref{thm:B} are all equal to $1$ when the primitives $H_v=\mathcal G_{s,v}/t$ are used: a section which is $b\,e_v$ on the part of $v$ has the coefficient $b\,e^{-iz\mathcal G_{s,v}/t}$ in frame $1$, and $\mathcal G_{s,v}=\mathcal G_v+O(|s|)$ on the thick part. With holomorphic frames as in Step~4 of that proof, and with the points of $D_s$ ordered as those of $D_0(q)$, the matrix of $\widetilde E_{C_s,\kappa_s}(z)$ is therefore $M(z,1/t)+O(|s|)$, locally uniformly in $z$ and uniformly in the arguments; here the change from the basis of $H^0(K)/\C\Omega_s$ to that of $H^0(\omega_{C_0})/\C\omega_{m(q)}$ is also $1+O(|s|)$. Now $|s|\le e^{-t\min\ell_e}$ is smaller than every power of $1/t$.

\emph{The zero.} $M$ is holomorphic in $z$ and real-analytic in $q$, and $\det M(\cdot,0)=\det\widetilde E_0$ has a simple zero at $z_0$ by Proposition~\ref{prop:nodalkernel} and Lemma~\ref{lem:residue}. The implicit function theorem gives $\mathcal Z(q)$, and Rouch\'e's theorem gives exactly one zero $z(t)$ of $\Delta_{C_s,\kappa_s}$ near $z_0$, with $z(t)-\mathcal Z(1/t)=O(|s|)$. The zeros of $\Omega_s$ are simple, so Theorem~\ref{thm:A} identifies $Z(C_s,\kappa_s)$ with the zero divisor of $\Psi$. Finally choose a kernel vector $u(q)$ of $M(\mathcal Z(q),q)$, analytic in $q$, differentiate $M(\mathcal Z(q),q)u(q)=0$ at $q=0$ and multiply by $\lambda$ from the left.
\end{proof}

\noindent The proposition says what an observer of the zeros can and cannot see to finite order in $1/t$. A tangent direction $\dot r$ of the moduli of $C_0$ is detected in the coefficient of $1/t$ of the zero if and only if $d_rA_1[\dot r]\ne0$; it is not enough that $A_1\ne0$. For several zeros or several directions $f$ the differentials of the coefficients are put together, and full rank of the resulting map gives local recovery. The coefficients depend on the plumbing coordinates through the constants $k_e^\pm$, and the arguments of the $s_e$ do not enter at any order. Multiple zeros of the limit, and the information of exponential size, are outside the scope of the proposition.

\emph{The family.} Let $\Gamma$ have the vertices $A,B,C$ and the five edges
\begin{align*}
e_1,e_2&\colon A\to B,&(f_e,\ell_e)&=(1,1);\\
e_3,e_4&\colon A\to C,&(f_e,\ell_e)&=(-1,\tfrac14);\\
e_5&\colon B\to C,&(f_e,\ell_e)&=(2,\tfrac14).
\end{align*}
Then $f$ is a circulation with non-zero coordinates, $g=3$, and
\[
h_{e_1}=h_{e_2}=e^{-iz},\qquad h_{e_3}=h_{e_4}=e^{iz/4},\qquad h_{e_5}=e^{-iz/2}.
\]
Fix $r\in\C\setminus\{0,1\}$ and a square root $k$ of $r$. On $C_A$, with the coordinate $x$, put the nodes $x_{e_1}^+,x_{e_2}^+,x_{e_3}^+,x_{e_4}^+$ at $0,\infty,1,r$, so that $r$ is a cross-ratio of the four nodes. On $C_B$ and on $C_C$, with the coordinate $y$, put $x_{e_1}^-,x_{e_2}^-$, respectively $x_{e_3}^-,x_{e_4}^-$, at $1,-1$, and $x_{e_5}^+$, respectively $x_{e_5}^-$, at $0$. Let
\[
W_A=\frac{x}{(x-1)(x-r)},\qquad W_B=\frac{y^2}{y^2-1},\qquad W_C=\frac{y^2-1}{y^2}.
\]
Then $\omega_f=d\log W_v$ on $C_v$. Since $d\log W_A=(r-x^2)\,dx/(x(x-1)(x-r))$, its zeros are the points $p_\pm=\pm k$ of $C_A$ and the points $y=\infty$ of $C_B$ and of $C_C$; they are simple, and $W_B(\infty)=W_C(\infty)=1$.

Choose coordinates $\xi_e$ at $x_e^+$ and $\zeta_e$ at $x_e^-$ in which $W_{p_e}=\xi_e^{f_e}$ and $W_{q_e}=\zeta_e^{-f_e}$, and let $C_t$ be the curve obtained by the plumbing $\xi_e\zeta_e=s_e$ with $|s_e|=e^{-t\ell_e}$, the arguments of the $s_e$ being arbitrary. After multiplication of the coordinates by constants, which makes them defined on unit discs, this is a plumbing family as at the beginning of this section, with $|s_e|$ a constant multiple of $e^{-t\ell_e}$. On $\xi_e\zeta_e=s_e$ we have $f_e\,d\xi_e/\xi_e=-f_e\,d\zeta_e/\zeta_e$, so the forms $d\log W_v$ glue to a holomorphic differential on $C_t$; let $\Omega_t$ be $1/t$ times this differential. Its periods over the circles $\sigma_e$ are $2\pi if_e/t$, and $H_v=t^{-1}\log|W_v|$ is a primitive of $\Ree\Omega_t$ on the part of $C_t$ belonging to $v$, with
\[
H_{p_e}-H_{q_e}=\frac{f_e}t\log|s_e|=-\ell_ef_e\qquad\text{on the collar of }e .\tag{$\ast$}\label{eq:exactjump}
\]
So $\Ree\Omega_t$ has vanishing $A$-periods and the $B$-periods $-Q_\Gamma(c_j,f)$: for every $t$, $\Omega_t$ is the differential of the class $\kappa_t$ of \eqref{eq:kappas}, with $b=Qf^\flat$, and its zero divisor consists of the four points above. In this family the zeros of the differential do not move: in the notation of Proposition~\ref{prop:boundarymatrix}, $m(q)=f$ and $d(q)=0$ for all $q$, if the base points are chosen with $|W_v(b_v)|=1$; then $H_{f,v}=\log|W_v|$ and all $k_e^\pm(f)$ vanish. We give the short direct proof.

\begin{proposition}[a cross-ratio in the displacement of a trace zero]\label{prop:crossratio}
In the family above, for $t$ large:
\begin{enumerate}
\item[(a)] $z_0=2\pi$ is a simple zero of $z^3F_{\Gamma,f}$; the canonical divisor of $\Omega_t$ is reduced, so that $Z(C_t,\kappa_t)$ is the zero divisor of the Gauss trace $\Psi_{\tau_t,b}$; and this divisor has exactly one point $z(t)$ near $2\pi$, which is simple.
\item[(b)] Uniformly in the arguments of the $s_e$,
\[
z(t)=2\pi+\frac{2\pi}t\,S(k)+O(t^{-2}),\qquad S(k)=\log|1-k^2|+\frac{k+k^{-1}}2\,\log\Bigl|\frac{1+k}{1-k}\Bigr| .
\]
\item[(c)] $S(-k)=S(k)$, so $S$ is a function of $r=k^2$. It is real-analytic with values in $\C$, and at $k=2$ its differential has real rank two: the derivatives in the directions $1$ and $i$ are $\frac12+\frac38\log3$ and $\frac{3i}8\log3$. Hence, near $r=4$, the cross-ratio $r$ is determined by the coefficient of $1/t$ of the single zero $z(t)$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{The simple zero of the limit.} At $z_0$ we have $h=(1,1,i,i,-1)$. Take $v_0=C$ in Lemma~\ref{lem:residue}. The equations \eqref{eq:residue} of $e_1,e_2$ give $\psi_A=\psi_B=:\psi$, those of $e_3,e_4,e_5$ give $r_3=r_4=-\psi/(i-1)$ and $r_5=-\psi$, and the two equations $Br=0$ give $r_1+r_2=r_5$ and $r_1+r_2=-r_3-r_4$. So $\psi(i+1)/(i-1)=0$, and the kernel of $\mathcal B_\Gamma(z_0)$ is spanned by $r=(1,-1,0,0,0)$, $\psi=0$. In the same way the left kernel is spanned by the difference of the equations of $e_1$ and $e_2$. The derivative of the equation of $e_j$, $j=1,2$, with respect to $z$ at the kernel vector is $h_{e_j}'(z_0)r_j=-ir_j$, so the pairing of the left kernel, the derivative of the matrix and the kernel is $-2i\ne0$. Hence $\det\mathcal B_\Gamma$ has a simple zero at $z_0$, and so has $z^3F_{\Gamma,f}$, by Lemma~\ref{lem:residue}.

\emph{The matrix on $C_t$.} We use the notation of the proof of Theorem~\ref{thm:B}. By \eqref{eq:exactjump}, in Step~3 of that proof $e^{iz(H_e-H_{q_e})}=h_e$ exactly, so all $\lambda_v$ are equal to $1$: a section which is $b\,e_v$ on the part of $C_t$ belonging to $v$ has the coefficient $b\,|W_v|^{-iz/t}$ in frame $1$. Take the bases of Step~4; here $t\Omega_t=2\pi i\,(f^\flat)^{\mathsf T}\omega$ exactly. The frames $\omega_k$ and $\beta_j$ are holomorphic in $s$, and $|s_e|\le e^{-t/4}$. So the matrix of $\widetilde E_{C_t,\kappa_t}(z)$ is $M(z,1/t)+O(e^{-t/4})$, locally uniformly in $z$ and uniformly in the arguments of $s$, where $M(z,\varepsilon)$ is the matrix, in the bases $\omega_k(0)$, $\beta_j(0,z)$, of the map on the nodal curve
\[
([\alpha],\beta)\longmapsto\Bigl(\bigl(E_p\,\beta-\alpha\bigr)(p)\ \ (p\in D_0),\ \ |W_C(R)|^{-iz\varepsilon}\Res_R\beta\Bigr),\qquad E_p=|W_v(p)|^{-iz\varepsilon}\ \text{ for }p\in C_v .
\]
$M$ is entire in $(z,\varepsilon)$, and $M(z,0)$ is the matrix of $\widetilde E_0(z)$, whose determinant has a simple zero at $z_0$ by Proposition~\ref{prop:nodalkernel} and the first step. By the implicit function theorem $\det M(\cdot,\varepsilon)$ has exactly one zero $z^0(\varepsilon)$ near $z_0$ for small $\varepsilon$, it is simple and analytic in $\varepsilon$, and by Rouch\'e's theorem $\Delta_{C_t,\kappa_t}$ has exactly one zero $z(t)$ near $z_0$, with $z(t)=z^0(1/t)+O(e^{-t/4})$. The four zeros of $\Omega_t$ are distinct, so Theorem~\ref{thm:A} applies. This proves (a), and (b) is reduced to $\frac{d}{d\varepsilon}z^0(0)=2\pi S(k)$.

\emph{The first order term.} As in the proof of Proposition~\ref{prop:nodalkernel}, an element of the kernel of $M(z,\varepsilon)$ is given by a differential $\alpha$ with the residues $r_e$ at $x_e^+$ and $-r_e$ at $x_e^-$, and by $\beta$ with
\[
\beta_B=\alpha_B+\psi_B\,\omega_f,\qquad\beta_C=\alpha_C+\psi_C\,\omega_f,\qquad\beta_A=\alpha_A+\psi_A\,\omega_f+\chi .
\]
Here we have used $E_p=1$ at the zeros on $C_B$ and $C_C$, and $\chi$ is a section of $\omega_{\P^1}(N_A)$ on $C_A$ with $\chi(p_\pm)=(E_{p_\pm}^{-1}-1)\,\alpha_A(p_\pm)$; it is determined modulo $\omega_{f,A}$. The gluing condition \eqref{eq:gluing} for $e_j$, $j=1,2$, with $h=e^{-iz}$, reads $h\,(r_j+\psi_B)=r_j+\psi_A+\Res_{x_{e_j}^+}\chi$. Subtracting the two,
\[
(h-1)\,(r_1-r_2)=\Res_0\chi-\Res_\infty\chi .\tag{$\ast\ast$}\label{eq:twoedges}
\]
The right-hand side does not depend on the choice of $\chi$, because $\omega_{f,A}$ has the residue $1$ at both points. Along the curve $z=z^0(\varepsilon)$ the kernel has dimension one. Choose a kernel element which is analytic in $\varepsilon$ and equal, for $\varepsilon=0$, to the generator found in the first step: $r=(1,-1,0,0,0)$, $\psi=0$, so that $\alpha_A=dx/x$. With $H_\pm=\log|W_A(p_\pm)|$ we have $E_{p_\pm}^{-1}-1=iz_0\varepsilon H_\pm+O(\varepsilon^2)$, hence $\chi=iz_0\varepsilon\,\chi_1+O(\varepsilon^2)$ modulo $\omega_{f,A}$, where $\chi_1(p_\pm)=H_\pm\cdot(dx/x)(p_\pm)$. Write
\[
\chi_1=\Bigl(c+d\,\frac{x}{x-r}\Bigr)\frac{dx}x=c\,\frac{dx}x+d\,\frac{dx}{x-r},\qquad c+\frac{d}{1\mp k}=H_\pm ,
\]
with the residues $c$ at $0$ and $-(c+d)$ at $\infty$. Differentiating \eqref{eq:twoedges} at $\varepsilon=0$, where $h=1$, $h'=-i$ and $r_1-r_2=2$, gives $-2i\,\frac{d}{d\varepsilon}z^0(0)=iz_0\,(2c+d)$, that is,
\[
\frac{d}{d\varepsilon}z^0(0)=-\pi\,(2c+d),\qquad 2c+d=2H_+-(H_+-H_-)\frac{(1+k)^2}{2k} .
\]
Now $W_A(\pm k)=-(k\mp1)^{-2}$, so $H_\pm=-2\log|k\mp1|$ and $H_+-H_-=2\Lambda$ with $\Lambda=\log|(1+k)/(1-k)|$. Since $(1+k)^2/k=k+k^{-1}+2$ and $-4\log|1-k|-2\Lambda=-2\log|1-k^2|$,
\[
2c+d=-2\log|1-k^2|-(k+k^{-1})\Lambda=-2\,S(k).
\]

\emph{Part \textup{(c)}.} $S(-k)=S(k)$ because both $k+k^{-1}$ and $\Lambda$ change their sign. The derivative of $\log|g(k)|$ in the direction $w\in\C$ is $\Ree(w\,g'/g)$. At $k=2$, $g'/g$ is $\frac43$ for $1-k^2$ and $-\frac23$ for $(1+k)/(1-k)$, and the derivative of $(k+k^{-1})/2$ is $\frac38$. So the derivative of $S$ in the direction $w$ is $\frac43\Ree w+\frac38w\log3-\frac56\Ree w$, which gives the two values. They are linearly independent over $\R$, and $dr/dk=4$ at $k=2$.
\end{proof}

\begin{remark}[dependence on the smoothing]\label{rem:crossratiosmoothing}
(i) The coefficient $S$ is not an invariant of the stable curve $C_0$ and of $(\ell,f)$. Replace $W_A$ by $e^cW_A$ with a constant $c\in\C$. This multiplies the coordinates $\xi_e$ at the four nodes of $C_A$ by constants, and so defines another plumbing of the same stable curve with the same $|s_e|$; equivalently, the lengths are changed by terms of order $1/t$. The numbers $H_\pm$ increase by $\Ree c$, and the proof gives $S-\Ree c$ in place of $S$. If $c=c(r)$ is holomorphic with $c(4)=0$, its derivative at $r=4$ can be chosen such that the differential of $\Ree(S-\Ree c)$ vanishes there; the real rank in Proposition~\ref{prop:crossratio}(c) then drops to one. So (c) is a statement about the family fixed above. In general the coefficient of $1/t$ mixes the cross-ratio with the first order data of the plumbing coordinates. Its imaginary part,
\[
\Imm S(k)=\Imm\Bigl(\frac{k+k^{-1}}2\Bigr)\log\Bigl|\frac{1+k}{1-k}\Bigr| ,
\]
is not affected by these changes.

(ii) $\Imm S(k)\ne0$ unless $k$ is real, purely imaginary or of absolute value one. For the other cross-ratios $\Imm z(t)=\frac{2\pi}t\Imm S(k)+O(t^{-2})$: the zero of the Gauss trace near $2\pi$ is not real for large finite $t$, and tends to the real axis at the rate $1/t$. This is a quantitative form, on smooth curves near the boundary, of the statement that the reality of the zeros belongs to the limit only (Example~\ref{ex:finite}).

(iii) The computation is short because the zeros of $\Omega_t$ do not move, so that the term of order $1/t$ comes from the comparison of frame $1$ with the frames $e_v$ alone. For arbitrary plumbing coordinates the zeros move, and Proposition~\ref{prop:boundarymatrix} applies; Proposition~\ref{prop:twodirections} uses it to recover the cross-ratio when the coordinates are unknown.
\end{remark}

\emph{Two directions.} We keep the graph $\Gamma$, the lengths and the stable curve $C_0=C_0(r)$ of the family above, but now with \emph{arbitrary} coordinates $\xi_e,\zeta_e$ at the nodes, independent of $t$, and plumbing parameters with $|s_e|=e^{-t\ell_e}$ and arbitrary arguments. For $0<p<2$ consider the circulation
\[
f^{(p)}=(1,\,1,\,-p,\,-(2-p),\,2)\qquad\text{on }(e_1,\dots,e_5),
\]
so that $f^{(1)}$ is the circulation used so far, and let $\kappa^{(p)}_s$ be the class \eqref{eq:kappas} for $f^{(p)}$. On $C_A$,
\[
\omega_{f^{(p)}}=\frac{dx}x-p\,\frac{dx}{x-1}-(2-p)\,\frac{dx}{x-r},\qquad H_p(x)=\log|x|-p\log|x-1|-(2-p)\log|x-r|,
\]
and the zeros of $\omega_{f^{(p)}}$ on $C_A$ are the roots $X,Y$ of $x^2-(p-1)(r-1)\,x-r$; in particular $XY=-r$. Put
\[
I_p(r)=\Imm\Bigl(\frac{1+r}{2\,(X-Y)}\Bigr)\cdot\bigl(H_p(X)-H_p(Y)\bigr),
\]
which does not change when $X$ and $Y$ are exchanged. For $p=1$, $X,Y=\pm k$ and $I_1=\Imm S(k)$.

\begin{proposition}[a cross-ratio from two directions]\label{prop:twodirections}
Let $0<p<2$ and let $r\in\C\setminus\{0,1\}$ be such that $X\ne Y$.
\begin{enumerate}
\item[(a)] $z_0=2\pi$ is a simple zero of $z^3F_{\Gamma,f^{(p)}}$, and for $t$ large the Gauss trace of $C_s$ in the direction of $f^{(p)}$ has exactly one zero $z_p(t)$ near $2\pi$.
\item[(b)] With real numbers $h_A,h_B$ which depend on $p$, $r$ and on the coordinates at the nodes,
\[
z_p(t)=2\pi+\frac{2\pi}t\,\bigl(-c-\tfrac d2-h_A+h_B\bigr)+O(t^{-2}),\qquad\text{where}\quad c+d\,\frac{P}{P-r}=H_p(P)\ \text{ for }P=X,Y .
\]
Consequently
\[
\Imm z_p(t)=\frac{2\pi}t\,I_p(r)+O(t^{-2}),
\]
and the coefficient $I_p(r)$ depends neither on the coordinates at the nodes nor on the arguments of the plumbing parameters.
\item[(c)] Let $U$ be the connected component containing the small positive reals of the open set of $r\in\C\setminus\{0,1\}$ at which, for $p=1$ and $p=\frac12$, $X\ne Y$ and $X,Y\notin\{0,1,r\}$. The Jacobian determinant $J(r)$ of the map $r\mapsto\bigl(I_1(r),I_{1/2}(r)\bigr)$ from $U\subset\R^2$ to $\R^2$ is real-analytic and not identically zero, so it is non-zero on an open dense subset of $U$. Near every such $r$ the cross-ratio is determined by the two real numbers $\lim_{t\to\infty}t\,\Imm z_p(t)/2\pi$, $p=1,\frac12$, read from one zero of the Gauss trace of the same curves in each of the two directions, without any knowledge of the plumbing coordinates.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) At $z_0$ the holonomies are $h=(1,1,e^{i\pi p/2},e^{i\pi(2-p)/2},-1)$. With $v_0=C$ the equations \eqref{eq:residue} give $\psi_A=\psi_B=\psi$, $r_3=-p\,\psi/(h_3-1)$, $r_4=-(2-p)\,\psi/(h_4-1)$, $r_5=-\psi$, $r_1+r_2=r_5$ and $r_1+r_2=-r_3-r_4$. Since $1/(e^{i\vartheta}-1)=-\frac12-\frac i2\cot\frac\vartheta2$, the last two equations give $\psi\cdot\bigl(p\cot\frac{\pi p}4+(2-p)\cot\frac{\pi(2-p)}4\bigr)=0$, and the bracket is positive. So the kernel is spanned by $r=(1,-1,0,0,0)$, $\psi=0$, as for $p=1$, and the rest of the first step of the proof of Proposition~\ref{prop:crossratio} applies without change. On $C_B$ the differential $\omega_{f^{(p)}}$ is the same as before, and on $C_C$ it has one simple zero, at $y=1/(1-p)$. So Proposition~\ref{prop:boundarymatrix} applies.

(b) We compute $A_1$ of Proposition~\ref{prop:boundarymatrix}. For $q=0$ and $z=z_0$ the kernel element is $\alpha$ with $\alpha_A=dx/x$, $\alpha_C=0$ and $\beta=\alpha$ on every component. Let $(\alpha_q,\beta_q)$ be a kernel element along $z=\mathcal Z(q)$, analytic in $q$, and denote derivatives at $q=0$ by a dot. Differentiating the conditions $\bigl(e^{-izq\mathcal G_v(p)}\beta_q-\alpha_q\bigr)(p)=0$ at the points $p=p(q)$ of $D_0(q)$ gives
\[
(\dot\beta-\dot\alpha)(p)=iz_0\,\mathcal G_v(p)\,\alpha(p)\qquad(p\in D_0(0)\cap C_v);
\]
the motion of the points does not contribute because $\beta-\alpha$ vanishes identically for $q=0$. On $C_B$, with its one zero $p_B$, this means $\dot\beta_B-\dot\alpha_B=iz_0h_B\,\alpha_B+\dot\psi_B\,\omega_f$ with $h_B=\mathcal G_B(p_B)$. On $C_A$ we have $\mathcal G_A=H_p+h_A$ with a real constant $h_A$, and $\dot\beta_A-\dot\alpha_A=iz_0\chi_1+\dot\psi_A\,\omega_f$, where $\chi_1(P)=(H_p(P)+h_A)\cdot(dx/x)(P)$ for $P=X,Y$; so
\[
\chi_1=\Bigl(c+h_A+d\,\frac{x}{x-r}\Bigr)\frac{dx}x,\qquad\Res_0\chi_1-\Res_\infty\chi_1=2\,(c+h_A)+d .
\]
The gluing condition \eqref{eq:gluing} for $e_j$, $j=1,2$, is $h\Res_{x_{e_j}^-}\beta+\Res_{x_{e_j}^+}\beta=0$ with $h=e^{-iz}$. Its derivative at $q=0$ along $z=\mathcal Z(q)$, where $h=1$ and $\frac{d}{dq}h=-iA_1$, is
\[
iA_1r_j-iz_0h_B\,r_j-\dot\psi_B+\dot\psi_A+iz_0\Res_{x_{e_j}^+}\chi_1=0,
\]
because the residues of the stable differential $\dot\alpha$ at the two branches cancel. Subtracting the equations for $j=1,2$, with $r_1-r_2=2$, gives $A_1=z_0\,(h_B-h_A-c-\frac d2)$. Now $c$ and $d$ are determined by $c+d\,v(P)=H_p(P)$, $v(x)=x/(x-r)$. From $XY=-r$ one finds $\bigl(\frac12-v(X)\bigr)/\bigl(v(X)-v(Y)\bigr)=-\frac12-(1+r)/(2(X-Y))$, hence
\[
c+\frac d2=H_p(X)-\Bigl(\frac12+\frac{1+r}{2\,(X-Y)}\Bigr)\bigl(H_p(X)-H_p(Y)\bigr),
\]
and $\Imm(c+\frac d2)=-I_p(r)$, because $H_p$, $h_A$ and $h_B$ are real.

(c) Write $A_p=(1+r)/(2(X-Y))$ and $L_p=H_p(X)-H_p(Y)$, so that $I_p=L_p\Imm A_p$. On $U$ the roots can be followed analytically and $I_p$ is real-analytic. Conjugating $r$ conjugates $X,Y$ and $A_p$ and does not change $L_p$, so $I_p(\bar r)=-I_p(r)$. For small $x>0$ the roots are real, and $A_p$ and $L_p$ are real there. Hence $I_p(x+iy)=y\,f_p(x)+O(y^3)$ with $f_p=A_p'L_p$, by the Cauchy--Riemann equations for $A_p$, and
\[
J(x+iy)=y\,W(x)+O(y^3),\qquad W=f_1'f_{1/2}-f_1f_{1/2}'=-f_1^2\Bigl(\frac{f_{1/2}}{f_1}\Bigr)' .
\]
For $p=1$, $X=\sqrt x$, $Y=-\sqrt x$, $A_1=(1+x)/(4\sqrt x)$ and $L_1=2\log\frac{1+\sqrt x}{1-\sqrt x}$, so $f_1(x)=-\frac1{2x}+O(1)$. For $p=\frac12$, $X\to\frac12$ and $Y=-x/X=-2x+O(x^2)$, so $A_{1/2}=(1+x)/\sqrt{1+14x+x^2}$ and $A_{1/2}'(0)=-6$, while $H_{1/2}(X)=O(1)$ and $H_{1/2}(Y)=\log|Y|-\frac32\log|Y-x|+O(1)=-\frac12\log x+O(1)$. So $f_{1/2}(x)=-3\log x+O(1)$. The quotient $f_{1/2}/f_1=6x\log x+O(x)$ tends to $0$ and is not identically zero, so it is not constant, and $W$ vanishes only on a discrete subset of a small interval $(0,\delta)$. At the other points of this interval $J(x+iy)\ne0$ for small $y\ne0$. Since $U$ is connected and $J$ is real-analytic, $J$ is non-zero on an open dense subset of $U$, and the inverse function theorem gives the last statement.
\end{proof}

\begin{remark}[what the two directions add]\label{rem:twodirections}
In Proposition~\ref{prop:crossratio} one complex coefficient is used and the plumbing family is prescribed; by Remark~\ref{rem:crossratiosmoothing} the result depends on it. In Proposition~\ref{prop:twodirections} two imaginary parts are used, and the plumbing coordinates and the arguments may be unknown; the two directions and the labelling of the branches are known. For a positive real cross-ratio with real $X,Y$ both imaginary parts vanish, and these observables do not distinguish directions along the real axis; this is why the rank is shown at a non-real point. The statement is a local recovery from asymptotic coefficients. It does not give the cross-ratio from the zeros at one finite $t$, and global injectivity is not claimed. Theorem~\ref{thm:resonance4} recovers positions of nodes by a different mechanism: a component of genus two is kept, and a distance between two of its nodes is read from the splitting of order $t^{-1/2}$ of two zeros in one direction.
\end{remark}

\subsection{Resonance of a graph zero and a component zero}\label{subsec:resonance}
We return to the setting of Section~\ref{subsec:partial}. When the graph factor and one component factor have a common simple zero, the two zeros of $\Delta_{C_s,\kappa_s}$ which converge to it split at the scale $t^{-1/2}$, and the size of the splitting depends on the positions of the nodes. We compute the splitting in general (Proposition~\ref{prop:resonance}) and show, in a family of genus four, that it determines locally the distance between two nodes on a component of genus two (Theorem~\ref{thm:resonance4}).

We keep the setting and the notation of the proof of Theorem~\ref{thm:partial}. Before the limit, write the matrix of Step~6 as $M_t=\begin{pmatrix}A_t&R_t\\ J_t&D_t\end{pmatrix}$, with the collar rows and the graph columns first, and the row at a collar zero on the side of $q_e$ read as $\zeta_*\theta/d\zeta$, so that it gives the residue in $\zeta$. The rows are values of $\beta-\alpha$ (Definition~\ref{def:interp}). For a node $x$ of $C_v$ on the edge $e$ put $\epsilon_x=-1$ if $x=x_e^+$ and $\epsilon_x=1$ if $x=x_e^-$. Let $\omega_{\Gamma,f}$ be the stable differential on $C_0$ with residues $f_e$ at $x_e^+$ and $-f_e$ at $x_e^-$ and with zero $a_{v,i}$-periods; by Step~1 it is the limit of $t\Omega_{g,s}$.

\begin{lemma}\label{lem:partialrates}
Uniformly on $K$ and in the arguments of $s$,
\[
A_t=G+O(\log t/t),\qquad D_t=\bigoplus_vB_v+O(\log t/t),\qquad tR_t\to R,\qquad J_t\to J,
\]
where $R$ and $J$ are as follows.
\textup{(a)} Let an internal coefficient vector define $\alpha_v\in H^0(K_{C_v})$ and $\beta_v\in H^0(K_{C_v}L_{C_v,z})$ on each $C_v$. Its image under $R$ has the entry $\epsilon_xf_e\,(\beta_v-\alpha_v)(x)/\omega_v(x)$ at the collar row of the node $x$ of $C_v$, with $\beta_v$ read in frame~$1$.
\textup{(b)} $J$ is the matrix of the values, at the points of the $D_v$ and in frame~$1$, of the following sections on $C_0$: $-\omega^0_k$ for the column of $\omega_k$; $\omega_{\Gamma,f}$ on $C_v$ and $0$ on the other components for the column of $t\Omega_{v,s}$; and the section itself at $s=0$ for the column of an edge section.
\end{lemma}

\begin{proof}
We follow the proof of Theorem~\ref{thm:partial} and keep track of the rates. On the thick parts, the normalized differentials and the frame of $\pi_*(\omega\otimes\mathcal L)$ are holomorphic in $s$. The blocks $\tau_c,\tau_m$ are holomorphic at $s=0$. So all of them differ from their values at $s=0$ by $O(\max_e|s_e|)$, which is $O(t^{-N})$ for every $N$. In Step~1 the Schur complement then gives $\nu_{v,i}=\nu^0_{v,i}+O(1/t)$, so $\Omega_s-\omega_v=O(1/t)$ on the thick parts. Every error in the integration of $\Ree\Omega_s$ along $B_j$ is therefore $O(1/t)$, and $t\rho=f+O(1/t)$. Hence the interior zeros of $\Omega_s$ move by $O(1/t)$, $\xi_e^+=-\rho_e/a(0)\,(1+O(1/t))$, and in the same way $\zeta_*=\rho_e/(\omega_{q_e}/d\zeta)(x_e^-)\,(1+O(1/t))$ on the side of $q_e$. By Step~4 the frames are $1+O(\log t/t)$. In Step~5 the collar entries of the graph columns are their residues up to $O(1/t)$, and $t\xi_*a(\xi_*)=-f_e+O(1/t)$. This gives the rates for $A_t$ and $D_t$.

An internal section $\theta$ has residues $O(\max|s_e|)$ at the collars. Write $\theta=(\rho_e(s)+\xi a_\theta+\zeta b_\theta)\,d\xi/\xi$ as in Lemma~\ref{lem:collars}. At the collar zero on its own side, $\xi_*\theta/d\xi=\xi_*\,(\theta/d\xi)(x)+O(t^{-2})$, and $t\xi_*\to-f_e/(\omega_v/d\xi)(x)$; on the side of $q_e$ the same holds with $\zeta$ and with $+f_e$. On the other branch of the same collar $b_\theta$ vanishes at $s=0$, because $\theta$ is zero on the other component there. So that entry is $O(t\max|s_e|)$. On the collars of the other components $\theta$ is $O(\max|s_e|)$. This proves (a). For (b), the columns $\omega_k$ and the edge sections converge on the thick parts. Since $\Omega_s$ vanishes at an interior zero $d_t$,
\[
t\Omega_{v,s}(d_t)=-t\Omega_{g,s}(d_t)-\sum_{w\ne v}t\Omega_{w,s}(d_t).
\]
Here $t\Omega_{g,s}\to\omega_{\Gamma,f}$, and $t\Omega_{w,s}=O(t\max|s_e|)$ on $C_v$ for $w\ne v$. The ordinary part enters the rows with the sign $-$.
\end{proof}

\begin{proposition}[resonance]\label{prop:resonance}
In the setting of Theorem~\ref{thm:partial}, let $Z$ be an interior point of $K$ with the following properties: $\det\mathcal B_\Gamma$ has a simple zero at $Z$; for one vertex $v_1$, $\Delta_{C_{v_1},\kappa_{v_1}}$ has a simple zero at $Z$; and $\Delta_{C_v,\kappa_v}(Z)\ne0$ for $v\ne v_1$. Let $u_g$ and $l_g$ span the right and left kernels of $G(Z)$. Let $u_c$ and $l_c$ span those of $B_{v_1}(Z)$, extended by $0$ to the other components. Put
\[
a=l_gG'(Z)u_g,\quad d=l_cB_{v_1}'(Z)u_c,\quad b=l_gRu_c,\quad c=l_cJu_g,\quad\gamma=\frac{bc}{ad}.
\]
Then $a,d\ne0$, and $\gamma$ does not depend on the choice of the kernel vectors or of the bases. The two zeros $z_1(t),z_2(t)$ of $\Delta_{C_s,\kappa_s}$ which converge to $Z$ satisfy, in a suitable order, $\sqrt t\,(z_{1,2}(t)-Z)\to\pm\sqrt\gamma$, uniformly in the arguments of $s$. In particular $t\,(z_1(t)-z_2(t))^2\to4\gamma$.
\end{proposition}

\begin{proof}
By Corollary~\ref{cor:partialdivisor} exactly two zeros converge to $Z$. A simple zero of the determinant of a holomorphic matrix is a point of corank one, at which the derivative of the determinant is a non-zero multiple of $l\,M'u$. Since $\det G$ is a constant times $\det\mathcal B_\Gamma$ and $\det B_{v_1}$ is a unit times $\Delta_{C_{v_1},\kappa_{v_1}}$, this gives $a,d\ne0$. Rescaling a kernel vector rescales $\gamma$'s numerator and denominator by the same factor. A change of bases by holomorphic matrices $P(z),Q(z)$ replaces $G'$ by $PG'Q+P'GQ+PGQ'$, and the last two terms are killed by the kernel vectors. So $\gamma$ is well defined.

Put $\varepsilon=t^{-1/2}$. Multiply the collar rows of $M_t$ by $\varepsilon^{-1}$ and the graph columns by $\varepsilon$; the determinant does not change. The off-diagonal blocks become $\varepsilon\,tR_t$ and $\varepsilon J_t$. Fix $W>|\gamma|^{1/2}$ and let $z=Z+\varepsilon w$ with $|w|\le W$. By Lemma~\ref{lem:partialrates} and Cauchy's estimates,
\[
A_t=G(Z)+\varepsilon wG'(Z)+o(\varepsilon),\qquad D_t=B(Z)+\varepsilon wB'(Z)+o(\varepsilon),\qquad B=\bigoplus_vB_v.
\]
Choose constant bases in which the first row is $l_g$ (resp.\ $l_c$) and the first column is $u_g$ (resp.\ $u_c$). In them $G(Z)=0\oplus G_1$ and $B(Z)=0\oplus B_1$ with $G_1,B_1$ invertible. The two kernel indices carry the block
\[
\varepsilon\begin{pmatrix}aw&b\\ c&dw\end{pmatrix}+o(\varepsilon).
\]
Its coupling to the remaining indices is $O(\varepsilon)$, and the remaining block is $G_1\oplus B_1+O(\varepsilon)$. By the Schur complement,
\[
\det M_t=\det G_1\det B_1\,\varepsilon^2\bigl(ad\,w^2-bc+o(1)\bigr)
\]
uniformly for $|w|\le W$. By Hurwitz's theorem the zeros with $|w|<W$ converge to the roots of $w^2=\gamma$, with multiplicity. They lie at distance $O(\varepsilon)$ from $Z$, so they are the two zeros of Corollary~\ref{cor:partialdivisor}.
\end{proof}

\noindent If $\gamma=0$ the proposition says only that both zeros are $o(t^{-1/2})$ from $Z$. If $\gamma\ne0$, the zeros split exactly at the scale $t^{-1/2}$. This is larger than the displacement $O(\log t/t)$ of a simple zero. We now show that $\gamma\ne0$ occurs and depends on the positions of the nodes.

\medskip\noindent\textbf{A family of genus four.} Let $C$ be a curve of genus two and $\kappa_C\in H^1(C,\R)$. Assume that $\omega=\Omega_{C,\kappa_C}$ has simple zeros $D$, and that $Z>0$ is a simple zero of $\Delta_{C,\kappa_C}$ at which $L_{C,Z}$ is holomorphically non-trivial. Such curves exist by Proposition~\ref{prop:genus2resonant}. Fix $p\in C\setminus D$ and put $H(x)=\int_p^x\omega$ near $p$. The level set $\{\Ree H=0\}$ is, near $p$, a real-analytic arc $\Lambda$ through $p$. On it $H=iy$ with a real coordinate $y$, and $|y(x)|$ is the length for $|\omega|$ of the sub-arc from $p$ to $x$. Let $U$ be a simply connected neighbourhood of $\Lambda$ with $U\cap D=\emptyset$, and let $e_\Lambda$ be the flat section of $L_{C,Z}$ over $U$ with $e_\Lambda=1$ on $\Lambda$. In frame~$1$, $e_\Lambda=e^{-iZ\Ree H}$; as a flat section it is holomorphic.

Let $(\alpha_c,\beta_c)$ span the kernel of the map $E$ of $(C,\kappa_C)$ at $Z$ (without $R$), and let $l_c$ be the functional $v\mapsto\sum_{x\in D}c_x\,v(x)/dx_x$ spanning its left kernel. Here $x_x$ are the coordinates of the rows and the values are read in frame~$1$. Since $l_c$ vanishes on the values at $D$ of $H^0(K_C)$ and of $H^0(K_CL_{C,Z})$, Serre duality gives the following. There is a meromorphic function $\varphi\in H^0(\mathcal O_C(D))$, unique up to an additive constant, and a unique $\psi\in H^0(L_{C,Z}^{-1}(D))$, both with principal part $c_x/x_x$ at every $x\in D$. Frame~$1$ is holomorphic to second order at the simple zeros of $\omega$. On $U$ put
\[
F_+=\frac{\beta_c/e_\Lambda-\alpha_c}{\omega},\qquad F_-=\psi e_\Lambda-\varphi .
\]
These are holomorphic functions on $U$, and $F_\pm'$ denotes $dF_\pm/dH$.

Let $C'$ be an elliptic curve and $\kappa'\in H^1(C',\R)$ with $L_{C',Z}$ non-trivial. Let $p',r'\in C'$ be distinct points joined by an arc along which $\Ree\int\Omega_{C',\kappa'}=0$. For $r\in\Lambda\setminus\{p\}$ let $C_0$ be the stable curve obtained by gluing $p$ to $p'$ and $r'$ to $r$. Its graph $\Gamma$ has the vertices $C,C'$ and the edges $e_1\colon C\to C'$ with $x_{e_1}^+=p$, $x_{e_1}^-=p'$, and $e_2\colon C'\to C$ with $x_{e_2}^+=r'$, $x_{e_2}^-=r$. Take $\ell_1=\ell_2=\pi/Z$ and $f_{e_1}=f_{e_2}=1$. Take the plumbing family of Theorem~\ref{thm:partial}, with the sub-arc of $\Lambda$ and the arc on $C'$ as the paths of (P2). The genus is $4$. Let $K$ be a closed disc about $Z$ on which $L_{C,z}$ and $L_{C',z}$ are non-trivial and on which $Z$ is the only zero of $z\,\Delta_{C,\kappa_C}(z)\,(1-e^{-2\pi iz/Z})$.

\begin{theorem}[splitting of two zeros in genus four]\label{thm:resonance4}
In this family:
\begin{enumerate}
\item[(a)] Exactly two zeros $z_1(t),z_2(t)$ of $\Delta_{C_s,\kappa_s}$ in $K$ converge to $Z$. The limit divisor on $K$ is $2Z$, for every $r$.
\item[(b)] With $d=l_cB_C'(Z)(\alpha_c,\beta_c)\ne0$,
\[
\lim_{t\to\infty}t\bigl(z_1(t)-z_2(t)\bigr)^2=\frac{2iZ}{\pi d}\,\bigl(F_+(r)-F_+(p)\bigr)\bigl(F_-(r)-F_-(p)\bigr),
\]
uniformly in the arguments of $s$. The right-hand side does not depend on the normalization of $(\alpha_c,\beta_c)$ and $l_c$, and the constant does not depend on $r$.
\item[(c)] There is a closed subset of $C\setminus D$ with empty interior such that, for $p$ outside it, $F_+'(p)F_-'(p)\ne0$. For such $p$ there are $y_0>0$ and $c_p>0$ such that, for $0<|y(r)|<y_0$,
\[
W(r)=\lim_{t\to\infty}\sqrt t\,|z_1(t)-z_2(t)|=c_p\,|y(r)|\,\bigl(1+O(y(r))\bigr),\qquad c_p=2\Bigl(\frac{Z\,|F_+'(p)F_-'(p)|}{2\pi|d|}\Bigr)^{1/2}.
\]
$W$ is real-analytic and strictly monotone in $y(r)$ on $(0,y_0)$ and on $(-y_0,0)$. Hence, for known $C$, $\kappa_C$, $p$, $\Lambda$ and side, $W(r)$ determines the $|\omega|$-length of the arc from $p$ to $r$.
\end{enumerate}
\end{theorem}

\begin{proof}
(P1) holds since $p,r\notin D$ and $\Omega_{C',\kappa'}$ has no zeros, (P2) holds by the choice of the paths, and (P3) holds on $K$. The cycle space of $\Gamma$ is spanned by $e_1+e_2$. By Lemma~\ref{lem:residue}, $\det\mathcal B_\Gamma$ is a non-zero constant times $h_1h_2-1=e^{-2\pi iz/Z}-1$, which has a simple zero at $Z$. Since $\Delta_{C',\kappa'}=1$, Corollary~\ref{cor:partialdivisor} gives (a), and Proposition~\ref{prop:resonance} applies with $v_1=C$.

\emph{The graph block.} Take $C'$ as the root for $\psi$, so $\psi_{C'}=0$. Write $\psi=\psi_C$, $r$ for the ordinary residue on both edges, and $R_1,R_2$ for the coefficients of the edge sections. The four collar rows, at the zeros on the side of $C$ and of $C'$ on $e_1$ and on the side of $C'$ and of $C$ on $e_2$, are
\[
R_1-r+\psi,\qquad -h_1^{-1}R_1+r,\qquad R_2-r,\qquad -h_2^{-1}R_2+r-\psi.
\]
This is Step~6, with the twisted value $-h_e^{-1}R_e$ on the side of $q_e$. At $Z$, where $h_1h_2=1$,
\[
u_g=(r,\psi,R_1,R_2)=(1,\,1-h_1,\,h_1,\,1),\qquad l_g=(-h_2,-1,-1,-h_2),\qquad a=i(\ell_1+\ell_2)=\frac{2\pi i}Z .
\]

\emph{The coefficient $b$.} By Lemma~\ref{lem:partialrates}(a), $Ru_c$ has the entry $-F_+(p)$ at the first row and $F_+(r)$ at the fourth, and $0$ at the rows on $C'$. Here we use that frame~$1$ equals $e_\Lambda$ on $\Lambda$. So $b=-h_2\,(F_+(r)-F_+(p))$.

\emph{The coefficient $c$.} On $C$ both $\omega^0_1$ and $\omega_{\Gamma,f}$ restrict to the differential $\eta$ of the third kind with residues $1$ at $p$ and $-1$ at $r$ and zero $a$-periods. The edge sections have residues $1$ at $p$ and $-h_2^{-1}$ at $r$ in the node frames, which equal frame~$1$ at $p$ and $r$ by (P2). By Lemma~\ref{lem:partialrates}(b), $Ju_g$ consists of the values at $D$ of $h_1(\beta'-\eta)$. Here $\beta'$ is the section of $K_CL_{C,Z}(p+r)$ with residues $1$ at $p$ and $-1$ at $r$ given by the edge sections, and $h_2^{-1}=h_1$ at $Z$. By the choice of $\psi$ and $\varphi$ and the residue theorem for the meromorphic differentials $\psi\beta'$ and $\varphi\eta$,
\[
l_c(\beta'|_D)=\sum_{x\in D}\Res_x\psi\beta'=(\psi e_\Lambda)(r)-(\psi e_\Lambda)(p),\qquad l_c(\eta|_D)=\sum_{x\in D}\Res_x\varphi\eta=\varphi(r)-\varphi(p).
\]
So $c=h_1\,(F_-(r)-F_-(p))$. A change of the representative of $\beta'$ modulo $H^0(K_CL_{C,Z})$, or of $\eta$ modulo $H^0(K_C)$, does not change $c$, because $l_c$ vanishes on these values. Hence
\[
4\gamma=\frac{4bc}{ad}=-\frac{4h_1h_2}{ad}\,\Delta F_+\Delta F_-=\frac{2iZ}{\pi d}\,\Delta F_+\Delta F_-,\qquad\Delta F_\pm=F_\pm(r)-F_\pm(p),
\]
and (b) follows from Proposition~\ref{prop:resonance}. $F_+$ is linear in $(\alpha_c,\beta_c)$ and $F_-$ in $l_c$, as is $d$ in each of them.

\emph{Non-degeneracy.} Let $U_0\subset C\setminus D$ be simply connected and $e_0$ a flat section of $L_{C,Z}$ on $U_0$. Since $Z$ is real, the frame-$1$ value of $e_0$ has constant modulus. For $p\in U_0$ we have $e_\Lambda=e_0/e_0(p)$. With the holomorphic functions $B=\beta_c/(e_0\omega)$ and $A=\alpha_c/\omega$, therefore,
\[
F_+'(p)=e_0(p)B'(p)-A'(p),\qquad F_-'(p)=\frac{(\psi e_0)'(p)}{e_0(p)}-\varphi'(p).
\]
These are real-analytic functions of $p$, and we claim that neither vanishes on an open set. Suppose that the first does, and that $B'\not\equiv0$ there. Then $e_0(p)=A'/B'$ is meromorphic with constant modulus, hence constant. That is, $Z\Ree\int\omega$ is locally constant, which is impossible. If $B'\equiv0$, then also $A'\equiv0$. Then $\alpha_c\in\C\omega$ and $\beta_c=k\,\omega\otimes e_0$ near $p$ for a constant $k$. Continue $e_0$ along a loop with holonomy $\ne1$; one exists since $L_{C,Z}$ is non-trivial. Since $\beta_c$ and $\omega$ are single-valued, $k=0$, so $(\alpha_c,\beta_c)=0$, a contradiction. For the second function, if $\varphi'\equiv0$ on an open set then $\varphi$ is constant, all $c_x$ vanish, and $l_c=0$; otherwise the same argument with $e_0(p)=(\psi e_0)'/\varphi'$ applies. Hence the zero sets are closed with empty interior, which gives the first assertion of (c).

\emph{Recovery.} On $\Lambda$, $H(r)=iy(r)$, so $\Delta F_\pm=iyF_\pm'(p)\,(1+O(y))$, and by (b) $4\gamma=y^2g(y)$ with $g$ real-analytic and $|g(0)|=c_p^2$. So $W=2|\gamma|^{1/2}=|y|\,|g(y)|^{1/2}$, where $|g|^{1/2}$ is real-analytic and positive near $0$. Its derivative on $(0,y_0)$ is $|g(0)|^{1/2}+O(y)>0$, and similarly on $(-y_0,0)$.
\end{proof}

\noindent The limits are taken for each fixed $r\ne p$ with $t\to\infty$ first; uniformity as $r\to p$ is not claimed. The recovery is on one side of $p$: the leading coefficient $c_p$ is the same on both sides, and the direction of the splitting in $\C$ is not determined. The data used are the two zeros of one direction which converge to the common zero, through $|z_1-z_2|$ only. So no labelling of the zeros is needed.

To construct the component $C$ we use a symmetry of real curves.

\begin{lemma}\label{lem:realcurve}
Let $\iota$ be an antiholomorphic involution of $C$ with $\iota^*\kappa=\kappa$. Then $Z(C,\kappa)$ is invariant under $z\mapsto-\bar z$, with multiplicities.
\end{lemma}

\begin{proof}
Put $T\theta=\overline{\iota^*\theta}$ for forms. Since $\iota^*\eta$ is harmonic and represents $\kappa$, $\iota^*\eta=\eta$; so $T\Omega$ is holomorphic with real part $\eta$, $T\Omega=\Omega$, and $\iota(D)=D$. $T$ maps $H^0(K_C)$ to itself, and it preserves frame~$1$. If $\bar\partial\beta+iz\eta^{0,1}\wedge\beta=0$, then, since $\iota^*$ exchanges types and $\overline{\iota^*\eta^{0,1}}=\eta^{0,1}$,
\[
\bar\partial T\beta=\overline{\iota^*\bar\partial\beta}=-i(-\bar z)\,\eta^{0,1}\wedge T\beta,
\]
so $T$ maps $H^0(K_CL_z(R))$ to $H^0(K_CL_{-\bar z}(\iota R))$. Thus $T$ intertwines $\widetilde E_{C,\kappa}(z)$, with the point $R$, and $\widetilde E_{C,\kappa}(-\bar z)$, with the point $\iota R$, by conjugate-linear isomorphisms of the sources and of the targets. Apply $T$ to bases holomorphic in $z$; this gives bases holomorphic in $w=-\bar z$. So $w\mapsto\overline{\Delta(-\bar w)}$ is a unit times the determinant with the point $\iota R$. The zero divisor does not depend on the point (Section~\ref{sec:interp}).
\end{proof}

\begin{proposition}\label{prop:genus2resonant}
There are a curve $C$ of genus two and $\kappa_C\in H^1(C,\R)$ with the following properties: $\Omega_{C,\kappa_C}$ has simple zeros, and $\Delta_{C,\kappa_C}$ has a simple zero $Z\in(0,\frac\pi2)$ at which $L_{C,Z}$ is non-trivial. One can take $Z$ arbitrarily close to $Z_0=\arccos\frac{\sqrt{10}-2}6$.
\end{proposition}

\begin{proof}
Let $\Gamma$ be the theta graph: two vertices $P,Q$ and three edges $e_1,e_2,e_3\colon P\to Q$, with $\ell_e=1$ and $f=(1,2,-3)$. With $\psi_Q=0$ the system \eqref{eq:residue} reads $(h_e-1)r_e=f_e\psi_P$, $r_1+r_2+r_3=0$. So, up to sign,
\[
\det\mathcal B_\Gamma=\sum_ef_e\prod_{j\ne e}(h_j-1)=4(\cos z-1)(-6\cos^2z-4\cos z+1),
\]
using $h_e=e^{-izf_e}$ and $h_1h_2h_3=1$. This has a simple zero at $Z_0$, where $6\cos^2z+4\cos z-1=0$ and $\sin z\ne0$. By Lemma~\ref{lem:residue}, $Z_0$ is a simple zero of $F_{\Gamma,f}$.

Take the stable curve of Section~\ref{sec:degen} with real nodes $x_e^\pm\in\P^1(\R)$, real coordinates $\xi_e,\zeta_e$ and $s_e=e^{-t}>0$. Complex conjugation then defines an antiholomorphic involution $\iota$ of $C_s$. It reverses the circles $\sigma_e$. The cycles $B_j$ can be chosen in its fixed locus, along arcs of $\P^1(\R)$ and the real points of the collars. So $\iota^*\kappa_s=\kappa_s$ by \eqref{eq:kappas}. Since $\Gamma$ is trivalent, Theorem~\ref{thm:B} applies. For $t$ large $\Omega_s$ has simple zeros, and in a small closed disc $K_0$ about $Z_0$, symmetric under $z\mapsto\bar z$, $\Delta_{C_s,\kappa_s}$ has exactly one zero, which is simple. Lemma~\ref{lem:realcurve} makes $Z(C_s,\kappa_s)$ invariant under $z\mapsto-\bar z$. By Theorem~\ref{thm:genus2} it is the zero divisor of $\Psi_{\tau,b}$, which is even since $e_{-z}=-e_z$ and $\theta$ is even. So it is invariant under $z\mapsto\bar z$, and the zero $Z$ in $K_0$ is real. For real $z$ the bundle $L_z$ is unitary flat, and it is holomorphically trivial only if its holonomies $e^{-iz\kappa_s(\gamma)}$ are trivial. The $A_k$-holonomies are $1$. The $B_j$-holonomies are $e^{izQ_\Gamma(c_j,f)}$, and $Q_\Gamma(c_j,f)=4,5$ for $c_1=e_1-e_3$, $c_2=e_2-e_3$. So triviality requires $e^{iZ}=1$, which fails near $Z_0\in(0,\frac\pi2)$.
\end{proof}

\noindent Coincidences of higher multiplicity, coincidences of a graph zero with zeros of several components, and the simultaneous limits $r\to p$, $t\to\infty$ are not treated.

\end{document}